\documentclass[11pt,a4paper,twoside,leqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[mathscr]{eucal}
\usepackage{enumitem,needspace,etoolbox,microtype,fancyhdr}
\usepackage[a4paper,inner=30mm,outer=26mm,top=28mm,bottom=29mm,
            headheight=15pt,footskip=20pt]{geometry}
\usepackage[hypertexnames=false,hidelinks,bookmarksopen=true,bookmarksopenlevel=1]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Plurigenera and the Period Map in Degree Two},
  pdfauthor={Kefeng Liu and Yang Shen},
  pdfsubject={Invariance of plurigenera for proper holomorphic submersions with Kaehler fibers},
  bookmarksdepth=4}

\allowdisplaybreaks[1]
\theoremstyle{plain}
\newtheorem{principal}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\preto{\principal}{\par\Needspace{9\baselineskip}}
\preto{\theorem}{\par\Needspace{9\baselineskip}}
\preto{\lemma}{\par\Needspace{6\baselineskip}}
\preto{\proposition}{\par\Needspace{7\baselineskip}}
\preto{\corollary}{\par\Needspace{6\baselineskip}}
\BeforeBeginEnvironment{proof}{\par\Needspace{5\baselineskip}}

\makeatletter
\newcommand{\resultbookmark}[2]{%
  \bookmark[level=#1,dest=\@currentHref]{Theorem \@currentlabel. #2}}
\newcommand{\auxbookmark}[3]{%
  \bookmark[level=#1,dest=\@currentHref]{#2 \@currentlabel. #3}}
\newcommand{\proofanchor}[3]{%
  \phantomsection\label{proof:#1}%
  \bookmark[level=#3,dest=\@currentHref]{Proof of #2 \getrefnumber{#1}}%
  \setcounter{proofstep}{0}\def\currentproof{#1}\ignorespaces}
\makeatother
\newcounter{proofstep}
\newcommand{\proofstep}[1]{%
  \par\Needspace{4\baselineskip}\smallskip\noindent
  \stepcounter{proofstep}\phantomsection
  \label{step:\currentproof:\arabic{proofstep}}%
  {\itshape Step \theproofstep. \enspace #1.}\enspace\ignorespaces}

\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cM}{\mathcal M}
\newcommand{\cT}{\mathcal T}
\newcommand{\cV}{\mathcal V}
\newcommand{\cR}{\mathcal R}
\newcommand{\MA}{\operatorname{MA}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\osc}{\operatorname{osc}}
\newlist{assumptions}{enumerate}{1}
\newlist{assertions}{enumerate}{1}
\setlist[assumptions]{label=\textup{(\alph*)},leftmargin=2.15em,labelsep=.55em,
  topsep=3pt plus 1pt,itemsep=2.5pt plus 1pt,parsep=0pt,beginpenalty=10000,endpenalty=8500}
\setlist[assertions]{label=\textup{(\roman*)},leftmargin=2.15em,labelsep=.55em,
  topsep=4pt plus 1pt,itemsep=3pt plus 1pt,parsep=0pt,beginpenalty=10000}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\cA}{\mathcal A}
\newcommand{\cF}{\mathcal F}
\newcommand{\cH}{\mathcal H}
\newcommand{\cI}{\mathcal I}
\newcommand{\cK}{\mathcal K}
\newcommand{\cL}{\mathcal L}
\newcommand{\cO}{\mathcal O}
\newcommand{\cP}{\mathcal P}
\newcommand{\cS}{\mathcal S}
\newcommand{\cU}{\mathcal U}
\newcommand{\cW}{\mathcal W}
\newcommand{\cX}{\mathcal X}
\newcommand{\cY}{\mathcal Y}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\ddc}{dd^{c}}
\newcommand{\ii}{\mathrm i}
\newcommand{\dbar}{\bar\partial}
\newcommand{\eps}{\varepsilon}
\newcommand{\BC}{\mathrm{BC}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\frgl}{\mathfrak{gl}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\prg}[2]{K_{#1}^{\otimes #2}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Vol}{vol}
\DeclareMathOperator{\PSH}{PSH}
\DeclareMathOperator{\Flag}{Flag}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\res}{res}
\DeclareMathOperator{\cl}{cl}

\title{Plurigenera and the Period Map in Degree Two}
\author{Kefeng Liu}
\address{Mathematical Sciences Research Center, Chongqing University of Technology,
Chongqing 400054, China\newline
Department of Mathematics, University of California at Los Angeles,
Los Angeles, CA 90095-1555, USA}
\email{liu@math.ucla.edu}

\author{Yang Shen}
\address{Mathematical Sciences Research Center, Chongqing University of Technology,
Chongqing 400054, China}
\email{syliuguang2007@163.com}

\begin{document}

\begin{abstract}
Let \(S\) be a connected complex manifold and \(f\colon\cX\to S\)
a proper holomorphic submersion with connected K\"ahler fibers \(X_s\).
We prove that the plurigenera \(P_m(X_s)\) are independent of
\(s\) for all \(m\ge1\).
We reduce the proof to the extension of pluricanonical forms over
a disk. If the central fiber \(X_0\) carries a nonzero pluricanonical
form, we construct a singular Hermitian metric of semipositive
curvature on the relative canonical bundle over a smaller disk.
For every \(m\ge1\) and every nonzero \(\sigma\in H^0(X_0,K_{X_0}^{\otimes m})\),
the restriction of this metric to \(X_0\) is less singular than
the metric induced by \(\sigma\).
The period map in degree two allows us to vary the K\"ahler class
while keeping the coefficients of the exceptional divisors constant
on each common resolution. We use this constancy to prove horizontal
positivity for the fiberwise Monge--Amp\`ere potentials. A normalized
upper limit across the walls of the minimal model program gives
the required metric. The proof uses neither a K\"ahler metric on
the total space nor the abundance conjecture for compact K\"ahler
manifolds.
\end{abstract}

\maketitle
\tableofcontents

\setlength{\parskip}{3pt plus 1pt minus .5pt}
\setlength{\baselineskip}{14.5pt}

\setcounter{section}{-1}
\section{Introduction}\label{sec:introduction}

Let \(f\colon\cX\to\Delta\) be a proper holomorphic submersion
over the unit disk with connected K\"ahler fibers \(X_t\).
A difficulty in extending pluricanonical forms from \(X_0\) is
that a K\"ahler class on \(X_0\) need not remain of type \((1,1)\)
under parallel transport. Even after shrinking the disk, the local
system \(R^2f_*\R\) may have no flat section taking values in the
K\"ahler cones of the fibers (Proposition~\ref{prop:twistor}).

We perturb the canonical class of each fiber by a K\"ahler class.
For a K\"ahler form \(\omega_t\) on \(X_t\), we write
\(\cl(\omega_t)=[\omega_t]_{\mathrm{dR}}/(2\pi)\) and consider
\[
                  c_1(K_{X_t})+\eps\cl(\omega_t),\qquad \eps>0 .
\]
On a fixed common resolution, the exceptional coefficients in
the decomposition \eqref{eq:class-id} are linear functions of the
perturbed class. We use the period map in degree two to vary \(\cl(\omega_t)\)
while keeping these coefficients constant. This enables us to
compare the Monge--Amp\`ere potentials on different fibers and to
construct a single metric for the extension of pluricanonical forms
in all degrees.

\subsection{Pluricanonical forms}

For a proper holomorphic submersion \(f\colon\cX\to S\) of
relative dimension \(n\), write \(X_s=f^{-1}(s)\) for \(s\in S\)
and \(\cX_U=f^{-1}(U)\) for \(U\subset S\). For each integer
\(m\ge1\), set
\[
 K_{\cX/S}=\det\Omega^1_{\cX/S},\qquad
 \cF_m=f_*\cO_{\cX}(\prg{\cX/S}{m}),\qquad
 P_m(X_s)=\dim_\C H^0(X_s,\prg{X_s}{m}).
\]
The identification
\(K_{\cX/S}|_{X_s}=K_{X_s}\) gives a restriction map on germs and
a base change map on fibers. We distinguish them by writing
\begin{equation}\label{eq:fiber-map}
\begin{aligned}
 \res_{s,m}\colon (\cF_m)_s&\longrightarrow H^0(X_s,\prg{X_s}{m}),\\
 \rho_{s,m}\colon (\cF_m)_s\otimes_{\cO_{S,s}}\C(s)
        &\longrightarrow H^0(X_s,\prg{X_s}{m}),
\end{aligned}
\end{equation}
where \(\C(s)=\cO_{S,s}/\mathfrak m_s\) is the residue field.

\begin{principal}[Invariance of plurigenera]\label{thm:invariance}
\resultbookmark{3}{Invariance of plurigenera}
Suppose that
\begin{assumptions}
\item \(f\colon\cX\to S\) is a proper holomorphic submersion
onto a connected complex manifold \(S\),
\item each fiber \(X_s\) is connected and K\"ahler.
\end{assumptions}
Then for every integer \(m\geq 1\) the following hold.
\begin{assertions}
\item The function \(s\mapsto P_m(X_s)\) is constant on \(S\).
\item The sheaf \(\cF_m\) is locally free of rank \(P_m(X_s)\).
\item For every \(s\in S\), the map \(\rho_{s,m}\) is an isomorphism.
\item For every \(s\in S\) there is an open neighborhood \(U\) of
\(s\) such that the restriction map
\[
 H^0(\cX_U,\prg{\cX/S}{m})\longrightarrow H^0(X_s,\prg{X_s}{m})
\]
is surjective. Equivalently, \(\res_{s,m}\) is surjective.
\end{assertions}
\end{principal}\nopagebreak

We prove Theorem~\ref{thm:invariance} in
\hyperref[proof:thm:invariance]{\S\ref*{subsec:proof-a}},
after constructing a metric on the relative canonical bundle.

Siu proved the invariance of plurigenera for smooth projective
families, first for varieties of general type \cite{Siu98} and
then in general \cite[Corollary~0.3]{Siu02}. He formulated
the conjecture for compact K\"ahler fibers in
\cite[Conjecture~0.4]{Siu02}. For a K\"ahler morphism over a
disk, Chen, Rao and Wang proved invariance near the origin when
the canonical bundle of the central fiber is nef
\cite[Theorem~1.4]{CRW}. In a sequel, Chen, Rao and Wang proved
that for a Fujiki one-parameter degeneration with relatively nef
canonical bundle, the restriction maps to the central fiber for
all pluricanonical bundles are surjective in every cohomological
degree after shrinking the disk \cite[Theorem~1.2]{CRWII}.
Li, P\u aun, Wang and Zhou treated the invariance of plurigenera
for families with K\"ahler total space \cite[Theorem~1.2]{LPWZ}.

Hu and Liu state the general invariance theorem in
\cite[Corollary~1.2]{HL} as a consequence of their work on
logarithmic plurigenera. In Section~\ref{sec:models} we follow
part of their argument for deforming birational models
\cite[Proposition~2.2]{HL}. Our proof of invariance uses an
estimate for the singularities of a metric on the relative
canonical bundle. Once the plurigenera are constant,
Grauert's theorem \cite{Grauert} gives
Theorem~\ref{thm:invariance}\textup{(ii)} and~\textup{(iii)}.

\subsection{A single metric for all degrees}

We write \(\Delta_r=\{t\in\C:|t|<r\}\) and \(\Delta=\Delta_1\).
After pullback by a holomorphic disk in \(S\), the problem is to
extend forms from the central fiber \(X=X_0\) of a proper
holomorphic submersion \(f\colon\cX\to\Delta\).
Let \(e\) be a local holomorphic frame of \(K_{\cX/\Delta}\).
A nonzero section \(\sigma=g(e|_X)^{\otimes m}\) of
\(K_X^{\otimes m}\) induces a singular metric on \(K_X\) with
local weight \(m^{-1}\log|g|^2\). We seek a metric on
\(K_{\cX/\Delta}\) with plurisubharmonic local weights \(\Phi_e\)
such that, for every \(m\ge1\) and every such \(\sigma\),
\begin{equation}\label{eq:local-weight}
                 \Phi_e|_X\ge \frac1m\log|g|^2-C_\sigma .
\end{equation}
Under \(e'=ae\) both weights change by \(-\log|a|^2\) on \(X\).
Thus the same constant \(C_\sigma\) works in every frame.

We use \(d^c=\tfrac{\ii}{2}(\dbar-\partial)\), so
\(\ddc=\ii\partial\dbar\). For a smooth Hermitian metric
\(h_*\) on \(K_{\cX/\Delta}\), put
\[
 p_*=-\log|e|_{h_*}^2,\qquad
 \theta=\ii\Theta_{h_*}(K_{\cX/\Delta})=\ddc p_* .
\]
Writing the desired metric as \(h=h_*e^{-\Psi}\), we have
\(\Phi_e=p_*+\Psi\). The function \(\Psi\) is independent of
the frame. All restrictions of the weights refer to their
plurisubharmonic representatives.

\begin{principal}[A metric on the relative canonical bundle]\label{thm:metric}
\resultbookmark{3}{A metric on the relative canonical bundle}
Suppose that
\begin{assumptions}
\item \(f\colon\cX\to\Delta\) satisfies the hypotheses of
Theorem~\ref{thm:invariance}, with fibers of dimension \(n\geq1\),
\item \(P_{m_0}(X)>0\) for some integer \(m_0\geq1\).
\end{assumptions}
Then, for any smooth Hermitian metric \(h_*\) on
\(K_{\cX/\Delta}\), there exist \(0<r<1\) and an upper
semicontinuous function
\(\Psi\colon\cX_{\Delta_r}\to[-\infty,\infty)\) with the following
properties.
\begin{assertions}
\item The metric \(h=h_*e^{-\Psi}\) on \(K_{\cX_{\Delta_r}/\Delta_r}\)
has plurisubharmonic weights \(p_*+\Psi\). In particular,
\(\ii\Theta_h=\theta+\ddc\Psi\geq0\) on \(\cX_{\Delta_r}\).
\item The restriction \(\Psi|_X\) is not identically \(-\infty\).
\item For every \(m\geq1\) and every nonzero
\(\sigma\in H^0(X,K_X^{\otimes m})\) there is a constant \(C_\sigma\)
such that
\begin{equation}\label{eq:metric-lower}
 \Psi|_X\ \geq\ \frac{1}{m}\log|\sigma|_{h_*^{\otimes m}}^2-C_\sigma
                       \quad\text{on }X .
\end{equation}
\end{assertions}
\end{principal}\nopagebreak

We prove Theorem~\ref{thm:metric} in
\hyperref[proof:thm:metric]{\S\ref*{subsec:proof-b}}.

The disk and the metric in Theorem~\ref{thm:metric} are
independent of the degree and of the section. Only the
constant \(C_\sigma\) in \eqref{eq:metric-lower} depends on
the chosen section.

\subsection{Outline of the proof}

The link between the two theorems is the exponent \(m-1\) in
the adjoint bundle
\[
 K_{\cX/\Delta}^{\otimes m}
       =K_{\cX/\Delta}\otimes K_{\cX/\Delta}^{\otimes(m-1)} .
\]
With the metric \(h^{\otimes(m-1)}\) on the second factor,
\eqref{eq:local-weight} gives, almost everywhere on \(X\),
\[
 |g|^2 e^{-(m-1)\Phi_e|_X}
             \le e^{(m-1)C_\sigma}|g|^{2/m}.
\]
The right-hand side is locally integrable, even along the zero
divisor of \(\sigma\). Theorem~\ref{thm:adjoint} therefore gives
a holomorphic extension of \(\sigma\) over a
smaller disk. The connecting class is annihilated by the base
coordinate. Two estimates for its quotient norm force it to
vanish without any assumption of torsion freeness on the first
higher direct image.

On each disk we extend a basis and evaluate it along finitely
many local sections of the submersion. The resulting determinant
and upper semicontinuity give constancy of the plurigenus near the
center. Disks in complex lines suffice to prove constancy on a
coordinate ball in \(S\). Only then do we apply Grauert's theorem
to the original map \(f\colon\cX\to S\). We give this argument in
Section~\ref{sec:main-proof}.

The construction of the metric in Theorem~\ref{thm:metric}
requires control of both the size and the horizontal variation
of the fiberwise potentials. To describe the variation, put
\(E_t=H^{1,1}(X_t,\R)\) and let
\(\pi_t\colon H^2(X_t,\R)\to E_t\) be the Hodge projection.
A frame at \(t\) is an ordered real basis of \(E_t\). We choose
its first vector to be \(\cl(\omega_t)\). As the frame varies
near this basis, its first vector ranges over a neighborhood
of \(\cl(\omega_t)\) in the K\"ahler cone.

Let \(\ell\) be a flat section of \((R^2f_*\Q)^\vee\) whose
complexification vanishes on \(H^{2,0}(X_t)\) for every \(t\).
It also vanishes on \(H^{0,2}(X_t)\) by conjugation. Consequently
\(\ell\pi_t=\ell\) after extension of scalars to \(\R\). In
Section~\ref{sec:periods} we construct local sections of the
frame bundle that preserve the values of all such functionals
and realize the first and mixed second derivatives needed for
the curvature calculation.

Section~\ref{sec:models} uses the minimal model program twice.
We first deform a fixed sequence of contractions and flips
leading to a minimal model of \(X_0\). On the resulting resolution
we determine the order of vanishing of the volumes in
Section~\ref{sec:volume}. This order fixes the normalization of
the potentials. For the horizontal variation in
Section~\ref{sec:positivity}, we use a model adapted to the
perturbed class. This model can change with the perturbation.
Off the walls, the functionals giving the exceptional coefficients
have precisely the vanishing property described above.

We use termination with scaling for ordinary pairs
\cite[Theorem~1.1]{HW}, the cone and contraction results of
Hacon and Xie \cite{HX} and relative canonical models for projective
bimeromorphic morphisms \cite[Theorem~1.16]{Fujino}. The only
positivity required of the canonical class on the first model is
nefness. We use neither the abundance conjecture for compact K\"ahler
manifolds nor the good minimal model conclusion of
\cite[Corollary~1.2]{HW}.

The remaining difficulty is analytic. In the absence of an
exceptional divisor, a scalar equation for the Schur complement
gives horizontal positivity by the minimum principle.
When the fiber metric degenerates, the same argument would
require control of horizontal derivatives near the exceptional
locus. Propositions~\ref{prop:vertical-intrinsic}
and~\ref{prop:density-variation} give estimates for variations
of the density on a fixed fiber. To allow both the fiber and
the frame to vary, we solve a Dirichlet problem with a small
elliptic term in the frame variables in
Appendix~\ref{sec:dirichlet}. An entropy estimate in
Appendix~\ref{sec:entropy} identifies the limit of these
solutions with the fiberwise potentials. Positivity passes
to the limit as an inequality of distributions.

In Section~\ref{sec:limit} we take an upper limit over the
perturbations. At a point of contact with a smooth upper test,
we vary the frame to avoid the walls and use the horizontal
inequality on a single model. This yields a plurisubharmonic
weight on \(K_{\cX/\Delta}\) after adding a smooth function of
the base variable.

\section{Extension of adjoint forms}\label{sec:adjoint}

We first show how integrability on the central fiber implies
holomorphic extension of an adjoint form. The obstruction is a
cohomology class annihilated by the base coordinate. We shall
estimate its norm as the metric is rescaled in the base direction.

Let \(f\colon\cX\to\Delta\) be a proper holomorphic submersion
with connected K\"ahler fibers of dimension \(n\geq1\).
We put \(X=X_0\) and write
\(\iota\colon X\hookrightarrow\cX\) for the inclusion.
For a holomorphic line bundle \(L\) on \(\cX\) set
\[
 L_0=\iota^*L,\qquad \cL=K_{\cX/\Delta}\otimes L,\qquad
 \cL_0=\iota^*\cL=K_X\otimes L_0 .
\]
The two maps in the extension problem are the restriction
\(\res_L\) and the connecting homomorphism \(\partial_L\) in
\begin{equation}\label{eq:connecting}
 (f_*\cO_{\cX}(\cL))_0
 \xrightarrow{\ \res_L\ } H^0(X,\cL_0)
 \xrightarrow{\ \partial_L\ } (R^1 f_*\cO_{\cX}(\cL))_0 .
\end{equation}
The defining exact sequence on \(\cX\) is
\[
 0\longrightarrow\cO_{\cX}(\cL)
 \xrightarrow{\ \cdot f^*t\ }\cO_{\cX}(\cL)
 \longrightarrow\iota_*\cO_X(\cL_0)\longrightarrow0 .
\]

Write \(h_L=e^{-\phi}\) for a singular Hermitian metric in a
local frame \(e_L\) of \(L\). For a plurisubharmonic weight with
\(\phi_0=\phi|_X\not\equiv-\infty\), the multiplier ideal
\(\cI(h_L|_X)\subset\cO_X\) consists of the holomorphic germs \(a\)
for which \(|a|^2e^{-\phi_0}\) is locally integrable.
For \(u\in H^0(X,\cL_0)\), write \(u=\tau\otimes e_L|_X\)
locally. The intrinsic squared norm of \(u\) is the density
\[
                 |u|^2_{h_L|_X}
                 =\ii^{\,n^2}\tau\wedge\overline{\tau}\,e^{-\phi_0}.
\]
Thus the subspace of interest is
\begin{equation}\label{eq:multiplier}
 H^0\bigl(X,\cO_X(\cL_0)\otimes\cI(h_L|_X)\bigr)
   =\left\{u\in H^0(X,\cL_0):\int_X |u|^2_{h_L|_X}<\infty\right\}.
\end{equation}

\begin{theorem}[Adjoint extension over a disk]\label{thm:adjoint}
\resultbookmark{2}{Adjoint extension over a disk}
Let \(f\colon\cX\to\Delta\) be a proper holomorphic submersion
with connected K\"ahler fibers, and let
\(L\) be a holomorphic line bundle on \(\cX\).
Suppose that
\begin{assumptions}
\item the local weights of \(h_L\) are plurisubharmonic on \(\cX\),
\item the restriction \(h_L|_X\) is defined, that is, the restricted
weights are not identically \(-\infty\).
\end{assumptions}
Then the following hold.
\begin{assertions}
\item The restriction and connecting maps in \eqref{eq:connecting}
satisfy
\[
 H^0\bigl(X,\cO_X(\cL_0)\otimes\cI(h_L|_X)\bigr)
                \ \subseteq\ \im\res_L=\ker\partial_L .
\]
\item For every \(u\) in the space \eqref{eq:multiplier} there exist
\(0<r_u<1\) and a section
\begin{equation}\label{eq:adjoint-extension}
 \widetilde u\in H^0(\cX_{\Delta_{r_u}},K_{\cX/\Delta}\otimes L),
                  \qquad \iota^*\widetilde u=u .
\end{equation}
\end{assertions}
\end{theorem}\nopagebreak

The proof is given \hyperref[proof:thm:adjoint]{at the end of this section}.

Theorem~\ref{thm:adjoint} gives no estimate for the weighted
\(L^2\)-norm of \(\widetilde u\) on the total space.
In Section~\ref{sec:main-proof} we will apply the theorem to
\(L=K_{\cX/\Delta}^{\otimes(m-1)}\) with the metric induced by
Theorem~\ref{thm:metric}. For \(m=1\) we use the constant metric
on \(\cO_{\cX}\). The local analytic inputs are strong openness
\cite{GZopen} and \(L^2\) extension on a coordinate ball
\cite[Theorem~2.2]{GZext}.

\subsection{The connecting form}

The connecting homomorphism is computed by lifting a form
from the central fiber, applying \(\dbar\), and dividing by
the base coordinate. We choose the lift so that the quotient
is square integrable. To work with finitely many coordinate
charts, we shrink and rescale the disk so that \(f\) extends across
\(\partial\Delta\). We choose the charts, cutoffs and smooth
background metrics, including \(\omega\) and \(h_{\rm ref}\),
on a neighborhood of \(f^{-1}(\overline\Delta)\). The local frames
extend across the closures of the smaller coordinate charts.
In this section put
\(N=n+1\), denote \(f^*t\) by \(t\), and use \(dt\wedge{}\) to pass
from relative to absolute forms of top degree. We write
\(\cA^{a,b}(Y,L)\) for smooth \(L\)-valued forms of bidegree
\((a,b)\) on \(Y\), and \(\cA_c^{a,b}\) for the subspace of
compactly supported forms.

The torsion estimate below requires a Hermitian form whose
restriction to each fiber is K\"ahler. To construct one, we
first vary the class of a given K\"ahler form within the real
\((1,1)\) subbundle. For a family of auxiliary Hermitian metrics
on the fibers let
\(G_t\) be the Green operator of the Dolbeault Laplacian on
\((0,2)\)-forms, extended by zero on its kernel.

\begin{lemma}[Projection to Dolbeault cohomology]\label{lem:green}
\auxbookmark{3}{Lemma}{Projection to Dolbeault cohomology}
Let \(\omega_0\) be a K\"ahler form on \(X\), and take the
auxiliary metrics to be smooth in \(t\). Then
\begin{assertions}
\item the real linear maps
\[
   H^2(X_t,\R)\longrightarrow H^{0,2}_{\dbar}(X_t),\qquad
              [\xi]\longmapsto[\xi^{0,2}]
\]
are surjective and have kernels forming a smooth real vector
bundle with fiber \(H^{1,1}(X_t)\cap H^2(X_t,\R)\),
\item after shrinking \(\Delta\), one can choose a smooth
family of closed real two-forms \(\xi_t\) with
\([\xi_t]\in H^{1,1}(X_t,\R)\) and \(\xi_0=\omega_0\),
\item for every family \((\xi_t)\) in \textup{(ii)}, the forms
\[
 \gamma_t=\dbar_t^*G_t\xi_t^{0,2},\qquad
 \omega_t=\xi_t-d_{X_t}(\gamma_t+\overline \gamma_t)
\]
depend smoothly on \(t\), satisfy \(\dbar_t \gamma_t=\xi_t^{0,2}\)
and give K\"ahler forms \(\omega_t\) after shrinking once more.
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:green}{Lemma}{4}
The only issue in solving for \(\gamma_t\) is smooth dependence
on \(t\). Upper semicontinuity and
\(\sum_{p+q=k}h^{p,q}(X_t)=b_k(X)\) give constant Hodge numbers.
Hence the harmonic projections and Green operators vary smoothly
by elliptic theory. The map in \textup{(i)} is the Hodge
projection, with real right inverse \(a\mapsto a+\bar a\).
Its kernel is the real \((1,1)\) subbundle.

In a differentiable trivialization we extend \([\omega_0]\)
to a smooth section of the kernel. Adding to \(\omega_0\)
a linear combination of fixed closed real representatives
of a basis of \(H^2(X,\R)\), with coefficients vanishing at
\(0\), realizes the section by \(\xi_t\). Since
\(\xi_t^{0,2}\) is \(\dbar_t\)-exact,
\[
 \dbar_t\dbar_t^*G_t\xi_t^{0,2}=\xi_t^{0,2}.
\]
Thus \(\omega_t\) is real, closed and of type \((1,1)\).
We have \(\gamma_0=0\), so compactness gives positivity for small \(|t|\).
\label{endproof:lem:green}
\end{proof}

Extending the forms \(\omega_t\) to the total space leaves
only terms containing a base differential in the torsion.
Their norms will decrease under rescaling.

\begin{lemma}[Choice of a Hermitian form]\label{lem:fibermetric}
\auxbookmark{3}{Lemma}{Choice of a Hermitian form}
Let \(\omega_0\) be a K\"ahler form on \(X\).
Then, after shrinking the disk, there is a smooth Hermitian form
\(\omega\) on \(\cX\) such that
\begin{assertions}
\item \(\omega|_X=\omega_0\) and \(d_{X_t}(\omega|_{X_t})=0\)
for all \(t\),
\item every component of \(\partial\omega\) in relative
coordinates contains \(dt\) or \(d\bar t\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:fibermetric}{Lemma}{4}
For the required extension of the forms in
Lemma~\ref{lem:green}, a smooth complex splitting
\(T^{1,0}\cX=T^{1,0}_{\cX/\Delta}\oplus H\) suffices.
The orthogonal sum of \(\omega_t\) on the vertical bundle
and \(f^*(\ii\,dt\wedge d\bar t)\) on \(H\) defines \(\omega\).
Since \((\partial\omega)|_{X_t}=\partial_{X_t}\omega_t=0\),
each nonzero term contains \(dt\) or \(d\bar t\).
\label{endproof:lem:fibermetric}
\end{proof}

For the rest of the section we fix \(\omega\) as in
Lemma~\ref{lem:fibermetric} and \(u\) in \eqref{eq:multiplier},
and set \(dV_\omega=\omega^N/N!\). Our sign convention is that
a smooth lift \(S\) with \(\dbar S=tW\) represents
\(\partial_L u\) by \(W\). We choose the lift so that the
squared norms of both forms have a common integrability
exponent strictly greater than one.

\begin{lemma}[Integrability of the connecting form]\label{lem:lift}
\auxbookmark{3}{Lemma}{Integrability of the connecting form}
Assume the hypotheses of Theorem~\ref{thm:adjoint}.
After shrinking \(\Delta\), there exist \(p>1\) and forms
\(S\in\cA^{N,0}(\cX,L)\), \(W\in\cA^{N,1}(\cX,L)\)
with the following properties.
\begin{assertions}
\item In relative frames, \((S/dt)|_X=u\). Moreover,
\(\dbar S=tW\), \(\dbar W=0\), and the germ of \([W]\)
represents \(\partial_Lu\).
\item Both \(|S|^2_{\omega,h_L}\) and
\(|W|^2_{\omega,h_L}\) belong to \(L^p(\cX,dV_\omega)\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:lift}{Lemma}{4}
A smooth lift \(S\) obtained by patching local holomorphic
lifts has \(\dbar S\) supported on their overlaps. To control
\(W=t^{-1}\dbar S\), we need an estimate for the differences
of the lifts after division by \(t\). A ramified change of
coordinate supplies the required power of \(|t|\).

\proofstep{A ramified coordinate}
The ramified cover requires a little more integrability
than the weight \(\phi_i|_X\) provides directly. Subtraction
of constants makes the local weights negative on slightly
larger product polydisks. On their central slices we apply
strong openness and then shrink the polydisks, retaining a
cover of \(X\). By \cite[Theorem~1.1]{GZopen} there is a common
\(a>0\) on a finite cover of \(X\) by product charts such
that the coefficients of \(u\) are square integrable with
weight \((1+a)\phi_i|_X\). Choose \(q\in\mathbb N\) with
\(\gamma=1/q<\min(a,1)\). On the cover \(t=\zeta^q\),
\cite[Theorem~2.2]{GZext} gives an extension of each coefficient
from \(\zeta=0\) with weight \((1+a)\phi_i(z,\zeta^q)\).
The pole is \(\log|\zeta|^2\) up to a constant and the gain
function is one. Extending the coefficient in the chosen frame
keeps the ramification factor of \(dt\) out of the averaging.
Averaging over the \(q\)-th roots of unity preserves the
central value and does not increase the weighted norm. The invariant
coefficient descends to the \(t\)-chart. Restoring the absolute
top form gives a holomorphic lift \(S_i\) of \(u\).
In coefficient norms and coordinate volume \(dV\), the
Jacobian of \(t=\zeta^q\) gives
\[
    \int |S_i|^2 e^{-(1+a)\phi_i}|t|^{-2+2\gamma}\,dV<\infty .
\]

\proofstep{Division on an overlap}
The lifts \(S_i,S_k\) agree along \(X\), so
\(S_i-S_k=tG_{ik}\) with \(G_{ik}\) holomorphic on the
overlap. In a common frame of weight \(\phi\) the estimate
for the lifts gives integrability of
\(|G_{ik}|^2e^{-(1+a)\phi}|t|^{2\gamma}\).
To remove the factor \(|t|^{2\gamma}\), choose
\(1<p<(1+a)/(1+\gamma)\) and put \(b=p/(1+a)\).
For \(G=G_{ik}\) we have
\[
 (|G|^2e^{-\phi})^p
 =\bigl(|G|^2e^{-(1+a)\phi}|t|^{2\gamma}\bigr)^b
      |G|^{2(p-b)}|t|^{-2\gamma b}.
\]
On smaller overlaps \(G\) is bounded. H\"older's inequality
applies since \(\gamma b/(1-b)<1\). The same \(p\) works for
\(S_i\), whose weighted integral has the stronger base factor.

\proofstep{The global representative}
For a subordinate partition of unity \((\chi_i)\), the lift
\(S=\sum_i\chi_i S_i\) satisfies, on the \(k\)-th chart,
\[
 \dbar S=\sum_i\dbar\chi_i\wedge(S_i-S_k)
        =t\sum_i\dbar\chi_i\wedge G_{ik}.
\]
The local sums defining \(W=\sum_i\dbar\chi_i\wedge G_{ik}\)
agree off \(X\) and hence across \(X\) by smoothness.
The identity \(\dbar S=tW\) gives \(\dbar W=0\) and identifies
the germ of \([W]\) with \(\partial_Lu\). The estimates for
\(S_i,G_{ik}\) on the finite cover give \textup{(ii)}.
\label{endproof:lem:lift}
\end{proof}

Once \(W\) is exact over a smaller disk, a primitive of \(W\)
corrects the lift \(S\) without changing its restriction to \(X\).

\begin{lemma}[Vanishing of the obstruction]\label{lem:obstruction}
\auxbookmark{3}{Lemma}{Vanishing of the obstruction}
Let \(S,W\) be as in Lemma~\ref{lem:lift}. Then the following
conditions are equivalent.
\begin{assertions}
\item \(u\in\im\res_L\) in \eqref{eq:connecting}.
\item \(\partial_Lu=0\) in \((R^1f_*\cO_{\cX}(\cL))_0\).
\item For some \(r>0\) there is
\(v\in\cA^{N,0}(\cX_{\Delta_r},L)\) with \(\dbar v=W\)
on \(\cX_{\Delta_r}\). For any such \(v\), the relative form
\((S-tv)/dt\) is a holomorphic section of \(\cL\) extending \(u\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:obstruction}{Lemma}{4}
The obstruction in \eqref{eq:connecting} is the germ of
\([W]\) by Lemma~\ref{lem:lift}. Exactness gives
\(\textup{(i)}\Leftrightarrow\textup{(ii)}\).
By the direct limit description of the stalk, \textup{(ii)}
means that \([W]\) vanishes on some \(\cX_{\Delta_r}\).
Dolbeault's theorem gives \(\dbar v=W\) on \(\cX_{\Delta_r}\).
Conversely, any such solution satisfies
\[
 \dbar(S-tv)=tW-t\dbar v=0,\qquad
 ((S-tv)/dt)|_X=u .
\]
This proves \(\textup{(iii)}\Rightarrow\textup{(i)}\).
\label{endproof:lem:obstruction}
\end{proof}

To detect a nonzero obstruction by duality we need closed range
for \(\dbar\) on smooth forms. Since the first higher direct
image may have torsion, we use jets of its sections of all orders.

Put \(\cE=\cO_{\cX}(K_{\cX}\otimes L)\),
\(\cM=R^1 f_*\cE\) and
\(\cZ^{N,1}=\ker(\dbar\colon\cA^{N,1}(\cX,L)\to
\cA^{N,2}(\cX,L))\). Shrink the disk so that there is a
surjection \(\cO_\Delta^{r_1}\to\cM\).
Using the Leray identification
\(H^1(\cX,\cE)=H^0(\Delta,\cM)\), choose smooth closed
representatives \(W_i\) for the \(r_1\) generators. For
\(y\in\Delta\), \(k\ge1\), denote the induced jet map by
\[
 j_{y,k}\colon\cO(\Delta)^{r_1}\longrightarrow
                         \cM_y/\mathfrak m_y^k\cM_y .
\]

\begin{lemma}[Jets of the first direct image]\label{lem:jets}
\auxbookmark{3}{Lemma}{Jets of the first direct image}
Equip the spaces of smooth forms with the topology of smooth
convergence on compact sets and \(\cO(\Delta)\) with the
compact-open topology. Then
\begin{assertions}
\item the map of Fr\'echet spaces
\[
 \begin{aligned}
 \mathcal S\colon\cA^{N,0}(\cX,L)\oplus\cO(\Delta)^{r_1}
            &\longrightarrow\cZ^{N,1},\\
 (v,g)&\longmapsto\dbar v+\sum_{i=1}^{r_1}(f^*g_i) W_i
 \end{aligned}
\]
is continuous, surjective and open,
\item \(\mathcal S^{-1}(\im\dbar)=
\cA^{N,0}(\cX,L)\oplus\bigcap_{y\in\Delta,\ k\ge1}\ker j_{y,k}\)
is closed, where the image is taken in \(\cZ^{N,1}\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:jets}{Lemma}{4}
To detect exactness in the presence of torsion in \(\cM\),
we need all the jets of a section of \(\cM\).

\proofstep{The open mapping theorem}
The kernel of \(\cO_\Delta^{r_1}\to\cM\) is coherent.
Cartan's theorem B on \(\Delta\) therefore gives a surjection
\(q\colon\cO(\Delta)^{r_1}\to H^0(\Delta,\cM)\).
Under the Leray isomorphism, \(q(g)\) is the class of
\(\sum_i(f^*g_i)W_i\). Subtracting a representative of the
class of a closed form leaves an exact form. Thus
\(\mathcal S\) is onto. Cauchy estimates give continuity in
\(g\), and \(\dbar\) is continuous in the smooth topology.
The target is a closed subspace of a Fr\'echet space, so the
open mapping theorem applies.

\proofstep{Detection of the zero section}
For each \(y\), the module \(\cM_y\) is finite over the
Noetherian local ring \(\cO_{\Delta,y}\). Krull's intersection
theorem gives
\[
 q(g)_y=0
 \ \Longleftrightarrow\
 q(g)_y\in\bigcap_{k\ge1}\mathfrak m_y^k\cM_y
 \ \Longleftrightarrow\
 j_{y,k}(g)=0\quad(k\ge1).
\]
Each \(j_{y,k}\) factors continuously through the Taylor
coefficients of orders \(0,\ldots,k-1\) at \(y\).
Intersecting their closed kernels over \(y,k\) gives
\textup{(ii)}.
\label{endproof:lem:jets}
\end{proof}

The description of exact forms in terms of jets now allows us
to separate any nonzero class from the space of coboundaries
by a compactly supported form.

\begin{lemma}[Compactly supported dual forms]\label{lem:dualform}
\auxbookmark{3}{Lemma}{Compactly supported dual forms}
Let \(\cE,\cZ^{N,1}\) be as in Lemma~\ref{lem:jets}.
Then, on a sufficiently small disk,
\begin{assertions}
\item The image of
\(\dbar\colon\cA^{N,0}(\cX,L)\to
\cZ^{N,1}\) is closed for the topology of smooth convergence on compact sets.
\item If \([W]\ne0\) in \(H^1(\cX,\cE)\), there exists
\(\beta\in\cA_c^{0,N-1}(\cX,L^\vee)\) such that
\[
           \dbar\beta=0,\qquad I=\int_{\cX}W\wedge\beta\ne0.
\]
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:dualform}{Lemma}{4}
The desired pairing concerns ordinary cohomology on the
noncompact space \(\cX\). We first separate the class by a
current and then preserve the pairing while smoothing the current.

\proofstep{Separation}
The open surjection \(\mathcal S\) of
Lemma~\ref{lem:jets} is a quotient map. Its inverse image of
\(\im\dbar\) is closed, hence so is \(\im\dbar\).
If \(W\notin\im\dbar\), Hahn--Banach gives a continuous
functional on \(\cZ^{N,1}\) vanishing on \(\im\dbar\) and taking
value \(1\) at \(W\). An extension to all smooth \((N,1)\)-forms
is a compactly supported \(L^\vee\)-valued current \(T\) of
bidegree \((0,N-1)\). Its vanishing on exact forms gives
\(\dbar T=0\).

\proofstep{A smooth representative with compact support}
Smooth forms and currents give fine Dolbeault resolutions of
\(\cO_{\cX}(L^\vee)\). The inclusion induces an isomorphism
on compactly supported cohomology. Hence
\(T=\beta+\dbar R\) with \(\beta\) smooth and \(\dbar\)-closed and both
\(\beta,R\) compactly supported. Since \(\dbar W=0\),
\(\int_{\cX}W\wedge\beta=\langle T,W\rangle=1\).
\label{endproof:lem:dualform}
\end{proof}

\subsection{Local Bergman kernels and complete metrics}

The dual pairing will be estimated with respect to smooth
metrics on the complement of an analytic set. We regularize
the coefficient metric by local Bergman kernels, keeping
track of the curvature error on overlaps.

Let \(h_{\rm ref}\) be a smooth reference metric on \(L\).
We choose coordinate balls \(U_i'\Subset U_i\) such that
\(L|_{U_i}\) is trivial and \(f^{-1}(\overline\Delta)\subset
\bigcup_i U_i'\). For \(j\ge1\) set
\[
 B_{ij}(x)=\sup\biggl\{|a(x)|^2:
    a\in\cO(U_i),\
    \int_{U_i}|a|^2 e^{-j\phi_i}\,dV\le1\biggr\}.
\]
Choose smooth real cutoffs \(\chi_i\) supported in \(U_i'\)
with \(\sum_i\chi_i^2=1\). We express the kernels in a common
local frame of \(L^{\otimes j}\) before forming the sum
\(B_j=\sum_i\chi_i^2B_{ij}\).

\begin{proposition}[Curvature of the glued metrics]\label{prop:bergman}
\auxbookmark{3}{Proposition}{Curvature of the glued metrics}
Under the metric assumptions of Theorem~\ref{thm:adjoint},
let \(\phi_j=j^{-1}\log B_j\) and \(h_j=e^{-\phi_j}\).
Then the following bounds are uniform in \(j\).
\begin{assertions}
\item On \(U_i'\) one has
\(c e^{j\phi_i}\le B_{ij}\le C e^{C'j}\).
On \(U_i'\cap U_k'\), \(C^{-1}B_{kj}\le B_{ij}\le C B_{kj}\).
\item The set \(Z_j=\{B_j=0\}\) is a proper analytic subset.
On \(Y_j=\cX\setminus Z_j\) the metric \(h_j\) is smooth and
\begin{equation}\label{eq:bergman-bounds}
 c h_{\rm ref}\le h_j\le C h_L,\qquad
                  \ii\Theta(h_j)\ge -Cj^{-1}\omega .
\end{equation}
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:bergman}{Proposition}{4}
The curvature of \(h_j\) is \(j^{-1}\ddc\log B_j\).
To bound the negative contribution of the cutoff derivatives,
we compare the evaluation norms on overlaps uniformly in \(j\).

\proofstep{Comparison of evaluation norms}
We first bound the evaluation norm on a single chart \(U_i\).
Point extension with pole \(N\log(|z-x|^2/D^2)\),
\(D>\operatorname{diam}U_i\), gives the lower bound for
\(x\in U_i'\) with \(\phi_i(x)>-\infty\).
The upper bound follows from the submean inequality and the
upper bound for \(\phi_i\).

For the comparison at \(x\in U_i'\cap U_k'\) we transfer a
section of unit norm on \(U_i\) to \(U_k\) without changing its
value at \(x\). A ball \(B_x\) of fixed radius about \(x\)
lies in \(U_i\cap U_k\). In the frame over \(U_k\) the section
has coefficient \(a\) on \(B_x\). The change of weight cancels
the transition factor, so the weighted norm of \(a\) on \(B_x\)
is uniformly bounded.

Let \(\zeta\) be a cutoff supported in \(B_x\) and equal to one
on a concentric ball of half the radius. The estimate of
\cite[Chapter~VIII, Theorem~6.9]{Dem} on \(U_k\) gives a solution
of \(\dbar v=\dbar(\zeta a)\) with uniformly bounded norm for
the weight \(j\phi_k+N\log|z-x|^2+C|z|^2\), since
\(\supp\dbar\zeta\) stays a fixed distance from \(x\).
The pole forces \(v(x)=0\). Thus \(\zeta a-v\) is holomorphic on
\(U_k\), has value \(a(x)\) at \(x\), and has \(j\phi_k\)-weighted
norm bounded by a constant independent of \(x,j\).
This proves \(B_{ij}(x)\le C B_{kj}(x)\).
Interchanging \(i\) and \(k\) gives the reverse bound.

\proofstep{Differentiation of the sum}
The derivative of the sum can be estimated without dividing
by any individual cutoff. In a common frame let \(F_i\) be
the vector of coefficients of an orthonormal basis of the
weighted Bergman space on \(U_i\), so \(B_{ij}=\|F_i\|^2\).
The locally bounded evaluation norm makes \(F_i\) holomorphic
with values in \(\ell^2\). In a unit complex direction \(z\) put
\(V_i=\chi_i\partial_z F_i+2(\partial_z\chi_i)F_i\).
Direct differentiation gives
\[
 \begin{aligned}
 \partial_zB_j&=\sum_i\langle V_i,\chi_i F_i\rangle,\\
 \partial_z\partial_{\bar z}B_j
 &=\sum_i\|V_i\|^2+
     2\sum_i\bigl(\chi_i\partial_z\partial_{\bar z}\chi_i
       -|\partial_z\chi_i|^2\bigr)\|F_i\|^2 .
 \end{aligned}
\]
On \(\supp\chi_i\), comparison with a kernel whose cutoff is
bounded below gives \(\|F_i\|^2\le C B_j\).
Cauchy--Schwarz now bounds \(|\partial_zB_j|^2\) by
\(B_j\sum_i\|V_i\|^2\), leaving
\(\partial_z\partial_{\bar z}\log B_j\ge-C\) on \(Y_j\).

\proofstep{The zero set}
On \(\{\chi_i\ne0\}\) the comparison of kernels identifies
\(Z_j\) with the common zero set of the entries of \(F_i\).
Thus \(Z_j\) is analytic. The lower bound for \(B_{ij}\)
excludes every \(x\) with \(\phi_i(x)>-\infty\) from \(Z_j\),
so \(Z_j\) is proper. Taking \(j\)-th roots in the evaluation
bounds gives the metric inequalities in \eqref{eq:bergman-bounds}.
\label{endproof:prop:bergman}
\end{proof}

For integration by parts on \(Y_j\), the metric must be
complete both near \(Z_j\) and over the boundary of the disk.
With \(\phi_{\rm ref}\) denoting the weights of \(h_{\rm ref}\),
we put on \(Y_j\)
\[
\begin{gathered}
 \chi=-\log(1-|t|^2),\qquad
 \sigma=\ddc\chi=\frac{\ii\,dt\wedge d\bar t}{(1-|t|^2)^2},\\
 \tau_j=\phi_j-\phi_{\rm ref}-C_j\le-e^2,\qquad
 \psi_j=\frac{1}{\log(-\tau_j)},\qquad a_j=\log\log(-\tau_j).
\end{gathered}
\]
The constant \(C_j\) is chosen once for each \(j\).
Only the coefficient of \(\sigma\) will vary.

\begin{lemma}[Complete Hermitian metrics]\label{lem:complete}
\auxbookmark{3}{Lemma}{Complete Hermitian metrics}
For each \(j\) choose \(0<d_j\le1\) sufficiently small and set
\(g_{\lambda,j}=\omega+\lambda\sigma+d_j\ddc\psi_j\).
Then for every \(\lambda\ge1\) the following hold.
\begin{assertions}
\item The metric is complete on \(Y_j\) and
\[
 g_{\lambda,j}\ge\tfrac12\omega+\lambda\sigma+
        d_j\ii\partial a_j\wedge\dbar a_j,\qquad
 |\partial g_{\lambda,j}|_{g_{\lambda,j}}\le C\lambda^{-1/2},
\]
where \(C\) is independent of \(j\) and \(\lambda\).
\item There are functions \(\xi_R\in C^\infty_c(Y_j,[0,1])\)
tending to \(1\) pointwise as \(R\to\infty\) with
\(\sup|d\xi_R|_{g_{\lambda,j}}\le C_j'/R\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:complete}{Lemma}{4}
To control both ends of \(Y_j\) we use the exhaustion
\(u_j=\chi+a_j\). For \(s\le-e^2\), the functions
\(b(s)=1/\log(-s)\) and \(a(s)=\log\log(-s)\) satisfy
\[
 0<b'(s)=\frac{-1}{s\log^2(-s)}\le1,\qquad
 b''(s)=\left(1+\frac2{\log(-s)}\right)a'(s)^2 .
\]
By \eqref{eq:bergman-bounds} and smoothness of the reference
metric, \(\ddc\tau_j\ge-C_*\omega\). Thus
\[
 \ddc\psi_j\ge-C_*\omega+\ii\partial a_j\wedge\dbar a_j .
\]
The choice \(d_j C_*\le1/2\) gives the metric bound.
Since \(\ii\partial\chi\wedge\dbar\chi=|t|^2\sigma\),
\(|du_j|_{g_{\lambda,j}}\le C(1+d_j^{-1/2})\).
Properness of \(f\) and \(a_j\to\infty\) along \(Z_j\)
make \(u_j\) proper. The gradient bound gives completeness
and the cutoffs \(\xi_R=\eta(u_j/R)\), with
\(0\le\eta\le1\) smooth, equal to \(1\) on \([0,1]\) and
zero on \([2,\infty)\). Finally \(\partial g_{\lambda,j}=
\partial\omega\), and each term contains a base covector of
norm \(O(\lambda^{-1/2})\) by Lemma~\ref{lem:fibermetric}.
\label{endproof:lem:complete}
\end{proof}

\subsection{The norm of a Dolbeault class}

We compare the squared quotient norm of \([W]\) at
\(\lambda=1\) and \(\lambda=j\).
At the first scale the dual pairing gives a uniform lower
bound whenever the class is nonzero.

We equip \(L\) with \(h_{j,A}=h_je^{-A\chi}\), \(A>0\), and
write \(\|\cdot\|_{\lambda,j}\) and \(\|\cdot\|_{\lambda,j}^\vee\)
for the \(L^2\) norms defined by \(g_{\lambda,j}\) with coefficients
in \(L\) and \(L^\vee\), respectively. The squared quotient norm is
\begin{equation}\label{eq:quotient}
 F_j(\lambda)=\inf_{v\in\mathcal D_{\lambda,j}}
                         \|W-\dbar v\|_{\lambda,j}^2,
\end{equation}
where \(\mathcal D_{\lambda,j}\) is the maximal domain of
\(\dbar\colon L^2_{N,0}(Y_j,L)\to L^2_{N,1}(Y_j,L)\).
The infimum uses the restriction of the form \(W\) to \(Y_j\).

\begin{lemma}[A lower bound from duality]\label{lem:pairing}
\auxbookmark{3}{Lemma}{A lower bound from duality}
Let \(S,W\) be as in Lemma~\ref{lem:lift}.
Then the following estimates hold.
\begin{assertions}
\item \(\|S\|_{\lambda,j}+\|W\|_{\lambda,j}\le C\) for
\(\lambda\ge1\) and \(j\ge1\).
\item If \(\beta\) is as in Lemma~\ref{lem:dualform}\textup{(ii)},
then \(\|\beta\|_{1,j}^\vee\le C_{A,\beta}\) and
\[
 \int_{Y_j}(W-\dbar v)\wedge\beta=I
                         \quad(v\in\mathcal D_{1,j}).
\]
In particular \(F_j(1)\ge c_A>0\) uniformly in \(j\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:pairing}{Lemma}{4}
To bound \(F_j(1)\) from below, we pair every representative
of \([W]\) with the same dual form \(\beta\). Although
\(K_\beta=\supp\beta\) is compact in \(\cX\), the set
\(K_\beta\cap Y_j\) need not be compact in \(Y_j\).
We therefore need both a uniform dual norm bound and a
justification of integration by parts on \(Y_j\).

\proofstep{The missing index}
The norms of \(S,W,\beta\) involve different powers of the
eigenvalues of the metric. For \(S\), the determinant of
\(g_{\lambda,j}\) cancels from the squared density.
For \(W\), one inverse metric remains, bounded by
\(2\omega^{-1}\). Thus \eqref{eq:bergman-bounds} and
Lemma~\ref{lem:lift} give \textup{(i)}. For \(\beta\) we use
an \(\omega\)-unitary coframe diagonalizing \(g_{1,j}\), with
eigenvalues \(\mu_1,\ldots,\mu_N\). In the squared density of
the component missing \(d\bar z_k\) only \(\mu_k\) survives.
On \(K_\beta\) the dual coefficient metric is
uniformly bounded by \(C_{A,\beta}h_{\rm ref}^{-1}\). Hence
\[
 |\beta|^2_{g_{1,j},h_{j,A}^{-1}}\,dV_{g_{1,j}}
       \le C_{A,\beta}\,g_{1,j}\wedge\omega^{N-1}
       \quad\text{on }K_\beta\cap Y_j .
\]

\proofstep{Trace mass across the analytic set}
The dual norm is now controlled by the trace mass of \(g_{1,j}\)
on \(K_\beta\cap Y_j\). A finite cover of \(K_\beta\) by
coordinate balls \(B'\Subset B\Subset\cX\) reduces the
estimate to \(B'\cap Y_j\). On \(B\cap Y_j\) we have
\[
 0<g_{1,j}\le\ddc v_j,\qquad
 v_j=C|z|^2+d_j\psi_j ,
\]
where \(C\) dominates \(\omega+\sigma\) in Euclidean coordinates.
The \(v_j\) are uniformly bounded and plurisubharmonic, so they
extend across \(Z_j\cap B\) with the same bounds. Write
\(\omega_e=\ddc|z|^2\). For \(0\le\zeta\in C^\infty_c(B)\)
equal to one on \(B'\), positivity gives
\[
 \int_{B'\cap Y_j}g_{1,j}\wedge\omega^{N-1}
 \le C'\int_B \zeta\,\ddc v_j\wedge\omega_e^{N-1}
 = C'\int_B v_j\,\ddc\zeta\wedge\omega_e^{N-1}\le C'' .
\]
Summing over the cover proves the dual norm bound.

\proofstep{Pairing on the complete manifold}
To show that the pairing annihilates \(\dbar v\) for
\(v\in\mathcal D_{1,j}\), we keep \(j\) fixed and test the
distributional derivative against \(\xi_R\beta\). Since
\(\dbar\beta=0\), Lemma~\ref{lem:complete} gives
\[
 \left|\int_{Y_j}\xi_R\,\dbar v\wedge\beta\right|
 \le C_N\sup_{Y_j}|d\xi_R|_{g_{1,j}}\,
                \|v\|_{1,j}\|\beta\|_{1,j}^\vee
 \longrightarrow 0.
\]
The integrand without \(\xi_R\) is integrable. As \(Z_j\) has
measure zero, the limiting pairing of \(W-\dbar v\) with
\(\beta\) is \(I\). Cauchy--Schwarz gives
\(F_j(1)\ge |I|^2/(C_N C_{A,\beta}^2)\), after increasing
\(C_{A,\beta}\) to bound the dual norm.
\label{endproof:lem:pairing}
\end{proof}

To propagate this lower bound to \(\lambda=j\), we differentiate
the quotient norm while keeping the coefficient metric fixed.
For fixed \(j\) let \(\cB_j\) be the closure of
\(\dbar\mathcal D_{1,j}\) in \(L^2_{N,1}(Y_j,L)\).
Denote by \(\alpha_\lambda\) the projection of \(W\) onto
\(\cB_j^\perp\) for the inner product at \(\lambda\).
Write \(g=g_{\lambda,j}\) and \(\Lambda_g=(g\wedge)^*\).

\begin{proposition}[Variation in the base direction]\label{prop:variation}
\auxbookmark{3}{Proposition}{Variation in the base direction}
For \(j\ge1\) and \(A>0\) fix the coefficient metric \(h_{j,A}\).
Then the following hold on \(1\le\lambda<\infty\).
\begin{assertions}
\item The function \(F_j\) is smooth and satisfies
\begin{equation}\label{eq:quotient-derivative}
 -F_j'(\lambda)=\int_{Y_j}
 \langle[\sigma\wedge,\Lambda_g]\alpha_\lambda,\alpha_\lambda\rangle
 \,dV_g.
\end{equation}
\item There is a constant \(C\), independent of \(A,j,\lambda\),
such that
\[
 0\le -AF_j'(\lambda)\le C(\lambda^{-1}+j^{-1})F_j(\lambda).
\]
\item At \(\lambda=j\) one has
\(F_j(j)\ge F_j(1)\exp[-(C/A)(\log j+1-1/j)]\).
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:variation}{Proposition}{4}
The metric \(g_{\lambda,j}\) and the weight of \(h_{j,A}\)
vary in the same base direction. The derivative of the norm
introduces \([\sigma\wedge,\Lambda_g]\), and the curvature
of \(h_{j,A}\) contains \(A\sigma\). The Hermitian identity
therefore controls \(-AF'_j\) by \(F_j\).

\proofstep{Orthogonal representatives}
To differentiate the infimum in \eqref{eq:quotient} we realize
all the orthogonal representatives in one Hilbert space.
The inequalities \(g_{1,j}\le g_{\lambda,j}\le\lambda g_{1,j}\)
identify the maximal domains and the closures of their spaces
of coboundaries. Let \(P\) denote orthogonal projection onto
\(\cB_j\) for \(\lambda=1\), and let \(G_\lambda\) represent
the inner product at \(\lambda\) relative to the one at \(1\).
On \((N,1)\)-forms the volume density cancels the determinant
from the holomorphic indices. Only the inverse metric on the
antiholomorphic index varies. Since \(\sigma\le g_{1,j}\),
the inverse matrix formula gives smooth dependence in operator
norm, and \(PG_\lambda|_{\cB_j}\) is bounded below on \(\cB_j\).
Consequently
\[
 \alpha_\lambda=W-(PG_\lambda|_{\cB_j})^{-1}PG_\lambda W,
 \qquad \dot\alpha_\lambda\in\cB_j.
\]
In differentiating \(F_j(\lambda)=\|\alpha_\lambda\|_{\lambda,j}^2\)
the mixed term vanishes by orthogonality. In a \(g\)-unitary
frame diagonalizing \(\sigma\), the negative derivative of the
inverse metric multiplies the component with index \(\bar k\)
by the \(k\)-th eigenvalue of \(\sigma\). This is the action of
\([\sigma\wedge,\Lambda_g]\), proving
\eqref{eq:quotient-derivative} and its nonnegativity.

\proofstep{The first order terms}
The possible loss in the curvature estimate comes from the
torsion of \(g=g_{\lambda,j}\). Write \(D'+D''\) for the
Chern connection of \(h_{j,A}\) and put
\(\cT=[\Lambda_g,\partial g\wedge]\), using graded commutators.
For compactly supported smooth \((N,1)\)-forms \(v\), put
\(Q'(v)=\|D'v\|^2+\|(D')^*v\|^2\), and define \(Q''\) with
\(D''\) in place of \(D'\). The Hermitian identity
\cite[Chapter~VII, Theorem~1.2]{Dem} reads
\[
 \Delta''=\Delta'+[\ii\Theta(h_{j,A})\wedge,\Lambda_g]
             +[D',\cT^*]-[D'',\overline{\cT}^{\,*}].
\]
After pairing with \(v\), the two torsion commutators are bounded in
absolute value by
\(
 C\lambda^{-1/2}\|v\|(\sqrt{Q'(v)}+\sqrt{Q''(v)})
\)
by Lemma~\ref{lem:complete}. We move the derivative in
\(D'\cT^*\) to the second argument, and likewise for
\(D''\overline{\cT}^{\,*}\). Thus no derivative of the torsion
occurs in the estimate. On \((N,1)\)-forms the curvature
commutator preserves the order of Hermitian forms. Using
\(\ii\Theta(h_{j,A})\ge A\sigma-C\omega/j\) and \(\omega\le2g\),
we obtain
\begin{equation}\label{eq:first-order}
 A\bigl([\sigma\wedge,\Lambda_g]v,v\bigr)+\tfrac12Q'(v)
 \le C Q''(v)+C(\lambda^{-1}+j^{-1})\|v\|^2 .
\end{equation}

\proofstep{Removal of the cutoff}
For the minimizing representative \(\alpha_\lambda\), both
terms of \(Q''\) vanish. Indeed, \(\dbar W=0\) and
\(\cB_j\subset\ker\dbar\) give \(\dbar\alpha_\lambda=0\)
in distributions, while orthogonality gives
\((D'')^*\alpha_\lambda=0\). Interior elliptic regularity
makes \(\alpha_\lambda\) smooth. With \(v=\xi_R\alpha_\lambda\)
in \eqref{eq:first-order}, only derivatives of \(\xi_R\)
contribute to \(Q''(v)\), so
\(Q''(v)\le C_N\sup|d\xi_R|_g^2F_j(\lambda)\to0\).
The commutator is bounded because \(\lambda\sigma\le g\),
and \(Q'(v)\ge0\). The limit as \(R\to\infty\)
in \eqref{eq:first-order}, together with \eqref{eq:quotient-derivative},
now gives \textup{(ii)}. Multiplication by the integrating factor
\(\exp[(C/A)(\log\lambda+(\lambda-1)/j)]\) yields \textup{(iii)}.
\label{endproof:prop:variation}
\end{proof}

Away from \(X\) the form \(S/t\) is a primitive of \(W\).
Cutting it off near \(X\) yields an upper bound whose decay
exponent is independent of \(A\).

\begin{lemma}[A cutoff near the central fiber]\label{lem:tubecut}
\auxbookmark{3}{Lemma}{A cutoff near the central fiber}
Let \(p\) be the exponent in Lemma~\ref{lem:lift}.
Then the following upper bounds hold.
\begin{assertions}
\item For \(0<\rho<1/4\), \(j\ge1\) and \(\lambda\ge1\),
\[
 F_j(\lambda)\le C\bigl(\rho^{2(1-1/p)}+\lambda^{-1}\rho^{-4}\bigr).
\]
\item With \(\rho=j^{-1/8}\) and \(j\) sufficiently large,
\(F_j(j)\le Cj^{-b}\), where \(b=\min\{(1-1/p)/4,1/2\}>0\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:tubecut}{Lemma}{4}
To approximate \(W\) by an exact form off \(X\) we use
\(v=\zeta_\rho S/t\), with a smooth base cutoff
\(0\le\zeta_\rho\le1\) equal to zero on \(|t|\le\rho\)
and one on \(|t|\ge2\rho\), with \(|d\zeta_\rho|\le C/\rho\).
Then
\[
 W-\dbar v=(1-\zeta_\rho)W-t^{-1}\dbar\zeta_\rho\wedge S .
\]
On the annulus \(\rho\le |t|\le2\rho\) we have
\(|t^{-1}\dbar\zeta_\rho|_{g_{\lambda,j}}^2\le C/(\lambda\rho^4)\).
Lemma~\ref{lem:pairing}\textup{(i)} therefore gives
\(v\in\mathcal D_{\lambda,j}\). By \eqref{eq:bergman-bounds},
the metric bound of Lemma~\ref{lem:complete} and H\"older's
inequality,
\[
 \begin{aligned}
 F_j(\lambda)
 &\le C\int_{|t|\le2\rho}|W|^2_{\omega,h_L}\,dV_\omega
          +\frac C{\lambda\rho^4}\|S\|_{\lambda,j}^2\\
 &\le C\bigl(\rho^{2(1-1/p)}+\lambda^{-1}\rho^{-4}\bigr).
 \end{aligned}
\]
For \((\lambda,\rho)=(j,j^{-1/8})\) the two powers are
\(j^{-(1-1/p)/4}\) and \(j^{-1/2}\).
\label{endproof:lem:tubecut}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:adjoint}]
\proofanchor{thm:adjoint}{Theorem}{3}
A nonzero connecting class would give two incompatible
decay rates for the same quotient norm. Since the class is
annihilated by \(t\), restriction away from \(X\) cannot detect
it. The pairing with a compactly supported dual form supplies
the required lower bound.

\proofstep{A fixed obstruction}
In relative dimension zero the map \(f\) is an isomorphism
and local triviality of \(L\) gives the assertion. Assume
\(n\ge1\) and fix \(u\) as in \eqref{eq:multiplier}.
After shrinking \(\Delta\), Lemmas~\ref{lem:fibermetric}
and~\ref{lem:lift} give the Hermitian form \(\omega\), the lift
\(S\) and its connecting form \(W\). Suppose that the germ
\(\partial_Lu\) is nonzero. Then \([W]\ne0\) on \(f^{-1}(\Delta_r)\)
for every \(0<r<1\). After a further shrinking,
Lemmas~\ref{lem:jets} and~\ref{lem:dualform} give a compactly
supported \(\dbar\)-closed form \(\beta\) with
\(\int W\wedge\beta\ne0\). We fix the disk and \(\beta\)
throughout the estimates.

\proofstep{Two rates for the same class}
Let \(p>1\) be the exponent of Lemma~\ref{lem:lift} and
\(b=\min\{(1-1/p)/4,1/2\}\). The constant \(C_0\) in
Proposition~\ref{prop:variation}\textup{(iii)} is independent
of \(A\). We choose \(A>C_0/b\) once. By
Lemma~\ref{lem:pairing} and Proposition~\ref{prop:variation},
\[
 c_A e^{-C_0/A}j^{-C_0/A}
       \le F_j(1)e^{-(C_0/A)(\log j+1-1/j)}
       \le F_j(j) .
\]
Lemma~\ref{lem:tubecut} bounds the last member by
\(Cj^{-b}\). Multiplication by \(j^{C_0/A}\) and passage to
the limit contradict \(c_A>0\).

\proofstep{Holomorphic extension}
We have proved \(\partial_Lu=0\). Exactness of
\eqref{eq:connecting} gives \textup{(i)}.
Lemma~\ref{lem:obstruction} supplies a smooth solution
\(\dbar v=W\) on a neighborhood of the central fiber.
The form \((S-tv)/dt\) on that neighborhood gives
\eqref{eq:adjoint-extension}.
\label{endproof:thm:adjoint}
\end{proof}

\section{The period map and varying K\"ahler classes}\label{sec:periods}

A K\"ahler class on the central fiber may cease to have type
\((1,1)\) under parallel transport. We use the period map in
degree two to vary the class within the K\"ahler cone while
preserving the values of the linear functionals that define
the walls in Section~\ref{sec:models}. For the horizontal
curvature calculation we also need to realize the first and
mixed second derivatives of the class at the level of forms.

\subsection{The real bundle of classes of type \texorpdfstring{\((1,1)\)}{(1,1)}}

The Hodge decomposition gives a projection onto the space
of real \((1,1)\)-classes on each fiber. To differentiate this
projection we work over a disk as in Section~\ref{sec:adjoint}
and choose a flat
marking \(R^2 f_*\Q\simeq\underline{V_\Q}_\Delta\), where
\(V_\Q=H^2(X,\Q)\). We use the resulting identifications
\(H^2(X_t,\Q)\simeq V_\Q\). Put \(V=V_\Q\otimes_\Q\R\) and
\(V_\C=V\otimes_\R\C\). Write \(h^{2,0}=h^{2,0}(X_t)\) and \(d=h^{1,1}(X_t)\).
These Hodge numbers are constant. The period map in degree two is
\begin{equation}\label{eq:period}
 \begin{aligned}
 \Phi_2\colon\Delta&\longrightarrow\Flag(h^{2,0},h^{2,0}+d;V_\C),\\
 t&\longmapsto
  \bigl(F_t^2=H^{2,0}(X_t)\ \subset\
        F_t^1=H^{2,0}(X_t)\oplus H^{1,1}(X_t)\bigr).
 \end{aligned}
\end{equation}
Here \(\Flag(h^{2,0},h^{2,0}+d;V_\C)\) parametrizes pairs of nested
subspaces of dimensions \(h^{2,0}\) and \(h^{2,0}+d\). For \(h^{2,0}=0\)
the flag variety is a point. Write
\(\mathscr V=R^2f_*\C\otimes_\C\cO_\Delta\) and let \(F^j\)
denote its Hodge subbundles. The map \(\Phi_2\) is holomorphic.
The Gauss--Manin connection satisfies Griffiths transversality
\cite{Gr},
\[
 \nabla\colon\mathscr V\longrightarrow
             \mathscr V\otimes\Omega^1_\Delta,\qquad
 \nabla F^2\subset F^1\otimes\Omega^1_\Delta .
\]
We also denote by \(\nabla\) the induced flat connection on
smooth sections. No flat polarizing form is fixed.

Write \(E_t=V\cap F_t^1=H^{1,1}(X_t,\R)\) and
\(E=\coprod_{t\in\Delta}E_t\to\Delta\). Let
\(\pi_t\colon V_\C\to H^{1,1}(X_t)\) be projection along
\(H^{2,0}(X_t)\oplus H^{0,2}(X_t)\). Its restriction to \(V\)
takes values in \(E_t\). The induced real connection is
\[
 \nabla^{1,1}\colon C^\infty(\Delta,E)\longrightarrow
       C^\infty(\Delta,T^*_\R\Delta\otimes E),\qquad
                  u\longmapsto\pi\nabla u .
\]
The following countable set of flat linear functionals indexes
the hyperplanes in Section~\ref{sec:models}.
\begin{equation}\label{eq:dual-system}
 \mathscr R=\{\ell\in V_\Q^\vee\setminus\{0\}:
       \ell_\C(F_t^2)=0\ \text{for all }t\in\Delta\}.
\end{equation}
We use the same letter for a rational functional
and its real extension. Each \(\ell\in\mathscr R\) satisfies
\(\ell\pi_t=\ell\) on \(V\).

\subsection{Perturbations of the canonical class}

We perturb the canonical class by small positive multiples
of K\"ahler classes ranging over a neighborhood in each \(E_t\).
For a closed real two-form or current \(\xi\) on a manifold write
\(\cl(\xi)=[\xi]_{\mathrm{dR}}/(2\pi)\).
In particular \(k=\cl(\theta|_{X_t})=c_1(K_{X_t})\in V\) is
independent of \(t\). After shrinking the disk, choose a smooth
family of K\"ahler forms \(\omega_t\) on the fibers and a smooth
frame \(e(t)\colon\R^d\xrightarrow{\sim}E_t\) whose first
column is \(\cl(\omega_t)\). For the standard basis vectors
\(\mathbf e_a\) of \(\R^d\), let \(\eta_a(t)\) be the
\(\omega_t\)-harmonic representatives with
\(\cl(\eta_a(t))=e(t)\mathbf e_a\). Thus \(\eta_1(t)=\omega_t\).
For \(w\in\R^d\) and \(\eps>0\) put
\begin{equation}\label{eq:perturbation}
 \begin{aligned}
 \eta(t,w)&=\omega_t+\sum_{a=1}^d w^a\eta_a(t),\\
 \cl(\eta(t,w))&=e(t)(\mathbf e_1+w),\\
 \alpha_\eps(t,w)&=k+\eps\cl(\eta(t,w))\in E_t .
 \end{aligned}
\end{equation}
Fix radii \(0<R<R_1\) and \(\Lambda>1\) so that, after a further
shrinking of \(\Delta\),
\begin{equation}\label{eq:comparison}
 \Lambda^{-1}\omega_t\leq\eta(t,w)\leq\Lambda\omega_t
             \qquad(t\in\Delta,\ |w|\leq R_1).
\end{equation}

\subsection{Derivatives on the frame bundle}

The connection \(\nabla^{1,1}\) lifts differentiation on the
disk to the frame bundle of \(E\). Varying the first column
of a frame will account for all the perturbations in
\eqref{eq:perturbation} with \(|w|\le R\).

Let \(G=\GL_d^+(\R)\) be the group of real \(d\times d\) matrices
of positive determinant, with Lie algebra \(\frgl_d(\R)\).
In the trivialization determined by \(e(t)\), the oriented
frame bundle of \(E\) is \(\Delta\times G\). We write
\[
 \mathbf E\colon\Delta\times G\longrightarrow\Hom_\R(\R^d,V),
 \qquad \mathbf E(t,M)=e(t)M,\qquad
 w(M)=M\mathbf e_1-\mathbf e_1 .
\]
We denote the first column of this frame by
\[
 \mathbf E_1(t,M)=\mathbf E(t,M)\mathbf e_1
                  =\cl\bigl(\eta(t,w(M))\bigr).
\]
Let \(G_0\Subset G\) be an open neighborhood of \(I\) with
\(|w(M)|<R_1\) for \(M\in\overline{G_0}\). We take \(R\) small enough
that \(M(w)=I+w\mathbf e_1^{\,T}\in G_0\) for \(|w|\leq R\).
For differentiation on \(\Delta\times G_0\) we pull back
functions of \((t,w)\) by \((t,M)\mapsto(t,w(M))\).

For \(A\in\frgl_d(\R)\) define vector fields on \(G\) by
\[
 (W_A)_M=AM,\qquad (Y_A)_M=MA .
\]
Their flows are left and right multiplication by \(\exp(sA)\),
respectively. On a function \(v\), for instance,
\[
 W_Av(M)=\left.\frac{d}{ds}\right|_{s=0}v(\exp(sA)M).
\]
We extend \(W_A\) complex linearly in \(A\). With
\(\Gamma(t)=e(t)^{-1}\pi_t\nabla_{\partial_t}e(t)\in\frgl_d(\C)\),
the lifts for the projected connection are
\[
 D=\partial_t-W_\Gamma,\qquad
 \bar D=\partial_{\bar t}-W_{\overline\Gamma}.
\]
They act on smooth functions on \(\Delta\times G\), and on
marked cohomology by columns. To make the mixed second
derivative of \(\mathbf E\) vanish, we subtract a vertical
vector field from the symmetrized derivative. More precisely,
we put
\begin{equation}\label{eq:drift}
 \begin{aligned}
 \mathscr L_{\rm sym}&=\tfrac12(D\bar D+\bar D D),\\
 A_0(t)&=e(t)^{-1}\pi_t(\mathscr L_{\rm sym}\mathbf E)(t,I)
                         \in\frgl_d(\R),\\
 \mathscr L&=\mathscr L_{\rm sym}-W_{A_0}.
 \end{aligned}
\end{equation}

In relative holomorphic coordinates \((t,z^1,\ldots,z^n)\) on
\(\cX\), the operators \(D,\bar D,\mathscr L\) act with \(z\) fixed.
For the projection \(p_1\colon\cX\times G_0\to\cX\), write
\(\cA^{1,1}_\R(\cX;G_0)\) for smooth sections of
\(p_1^*\Lambda^{1,1}_\R T^*\cX\). We identify
\(\ii\sum T_{a\bar b}\,dz^a\wedge d\bar z^b\) with its Hermitian
matrix, putting \(z^0=t\). The operator on functions is
\begin{equation}\label{eq:horizontal-hessian}
 \begin{aligned}
 \cH\colon C^\infty(\cX\times G_0,\R)&\longrightarrow
                         \cA^{1,1}_\R(\cX;G_0),\\
 v&\longmapsto
 \begin{pmatrix}
  \mathscr L v&D\partial_{\bar j}v\\
  \bar D\partial_i v&\partial_i\partial_{\bar j}v
 \end{pmatrix}.
 \end{aligned}
\end{equation}
Indices \(i,j\) run from \(1\) to \(n\). Only changes of relative
holomorphic coordinates independent of \(M\) are used.
For functions independent of \(M\), \(\cH v=\ddc v\).

Write a parameter-dependent form \(T\) in blocks as
\[
 T=\begin{pmatrix}h_{0\bar0}&H\\ H^*& P\end{pmatrix},\qquad
 H=(H_{\bar j}),\qquad P=(P_{i\bar j}).
\]
We will use the two identities
\begin{equation}\label{eq:compatibility}
     DP_{i\bar j}=\partial_i H_{\bar j},\qquad
     \mathscr L P_{i\bar j}=\partial_i\partial_{\bar j}h_{0\bar0}.
\end{equation}
These prescribe horizontal derivatives of the vertical block \(P\).
The full form \(T\) need not be closed on \(\cX\).

\subsection{Sections of the frame bundle}

To realize \(D\) and \(\mathscr L\) at a given frame as
\(\partial_t\) and \(\partial_t\partial_{\bar t}\), we restrict
functions on the frame bundle to a suitable local section.
We construct the section by projecting an affine map in the
marked cohomology onto the moving \((1,1)\) subspace.

For \(s\in\Delta\) and \(M_*\in G_0\) put \(a=(D\mathbf E)(s,M_*)\).
On a sufficiently small disk \(U\) about \(s\) define
\begin{equation}\label{eq:graph}
 \begin{aligned}
 M(t)&=e(t)^{-1}\pi_t\bigl(
       \mathbf E(s,M_*)+(t-s)a+(\bar t-\bar s)\overline a\bigr),\\
 j\colon U&\longrightarrow\Delta\times G_0,\qquad
                    t\longmapsto(t,M(t)).
 \end{aligned}
\end{equation}
The map \(j\) is a smooth section of the real frame bundle in
the chosen trivialization. It passes through \((s,M_*)\).

\begin{theorem}[Horizontal derivatives of the moving class]\label{thm:periods}
\resultbookmark{3}{Horizontal derivatives of the moving class}
Fix the marking and the frame in \eqref{eq:period}--\eqref{eq:drift}.
Then the following hold.
\begin{assertions}
\item Columnwise, \(D\mathbf E\) has type \((0,2)\) and
\(\bar D\mathbf E\) has type \((2,0)\). Moreover,
\[
 \mathscr L\mathbf E=0,\qquad
 D\ell(\alpha_\eps)=\bar D\ell(\alpha_\eps)
     =\mathscr L\ell(\alpha_\eps)=0\quad(\ell\in\mathscr R).
\]
\item For every smooth function \(v\) near \(j(s)\), the section
in \eqref{eq:graph} satisfies
\begin{equation}\label{eq:realize}
 \partial_t(v\circ j)(s)=Dv(j(s)),\qquad
 \partial_t\partial_{\bar t}(v\circ j)(s)=\mathscr L v(j(s)).
\end{equation}
The derivatives of \(M\) at \(s\) through order two are bounded
uniformly for \((s,M_*)\) in compact subsets of \(\Delta\times G_0\).
\item For every \(\ell\in\mathscr R\) and every \(\eps>0\),
\[
 \ell\bigl(\alpha_\eps(t,w(M(t)))\bigr)
    =\ell\bigl(\alpha_\eps(s,w(M_*))\bigr)
                                      \qquad(t\in U).
\]
\item After shrinking the disk, there is a positive definite
\(\Omega\in\cA^{1,1}_\R(\cX;G_0)\) satisfying
\eqref{eq:compatibility} with
\[
             \Omega|_{X_t\times\{M\}}=\eta(t,w(M)).
\]
\end{assertions}
\end{theorem}\nopagebreak

The proof is given \hyperref[proof:thm:periods]{at the end of this section}.

\subsection{The projected connection and its second derivative}

A vertical vector field on the frame bundle can cancel only
the \((1,1)\) component of the second derivative of
\(\mathbf E\). To see why the other components vanish, we
compute modulo \(F^1\) and use complex conjugation.

We choose a holomorphic trivialization of \(\mathscr V/F^1\) and let
\(q_F(t)\colon V_\C\to\C^{h^{2,0}}\) be the quotient map in this
trivialization. The restriction of \(\partial_tq_F\) to \(F_t^1\)
is intrinsic, up to change of frame in the target.

\begin{lemma}[The second derivative of the frame]\label{lem:projected}
\auxbookmark{3}{Lemma}{The second derivative of the frame}
For the flat marking in \eqref{eq:period} let
\(\mathscr L_{\rm sym}\) be as in \eqref{eq:drift}.
Then
\begin{assertions}
\item \((\partial_tq_F)|_{F_t^2}=0\),
\(D\mathbf E\in(H^{0,2}(X_t))^d\) and
\(\bar D\mathbf E\in(H^{2,0}(X_t))^d\),
\item \(q_F\,\mathscr L_{\rm sym}\mathbf E
=-(\partial_tq_F)\bar D\mathbf E=0\), and
\(\mathscr L_{\rm sym}\mathbf E=e(t)A_0(t)M\),
\item \(-W_{A_0}\) is the unique drift of the form \(W_{B(t)}\)
for which \((\mathscr L_{\rm sym}+W_{B(t)})\mathbf E=0\).
Each of \(D,\bar D,\mathscr L\) commutes with all \(Y_A\)
for constant \(A\in\frgl_d(\R)\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:projected}{Lemma}{4}
The drift can remove the whole second derivative only if
\(\mathscr L_{\rm sym}\mathbf E\) already has type \((1,1)\).
Griffiths transversality gives this type constraint through
the holomorphic quotient map \(q_F\).

\proofstep{First derivatives}
For a holomorphic section \(u\) of \(F^2\), Griffiths
transversality gives
\((\partial_tq_F)u=-q_F\nabla_{\partial_t}u=0\).
Holomorphicity of \(q_F\) and \(q_F\mathbf E=0\) give
\(q_F\bar D\mathbf E=0\). Since
\(\pi_t\bar D\mathbf E=0\) by the definition of \(\Gamma\),
\(\bar D\mathbf E\) takes values in \(F_t^2\).
Conjugation gives the assertion about \(D\mathbf E\).

\proofstep{The mixed derivative}
Both orders of differentiation give the same cross term.
Indeed,
\[
 0=\mathscr L_{\rm sym}(q_F\mathbf E)
   =q_F\mathscr L_{\rm sym}\mathbf E+
       (\partial_tq_F)\bar D\mathbf E .
\]
The last summand vanishes by \textup{(i)}. The columns of
\(\mathscr L_{\rm sym}\mathbf E\) are real and belong to \(F_t^1\),
hence to \(E_t\). Since \(W_B M=BM\), applying either lift
to a matrix of the form \(C(t)M\) preserves that form.
Evaluation at \(M=I\) now gives
\(\mathscr L_{\rm sym}\mathbf E=e(t)A_0(t)M\).
The equation \(e(t)(A_0+B)M=0\) forces \(B=-A_0\).
Left multiplication commutes with right multiplication,
and \(Y_A\) differentiates none of the coefficients depending
only on \(t\). This proves \textup{(iii)}.
\label{endproof:lem:projected}
\end{proof}

We now compare the derivatives along the section \eqref{eq:graph}
with the operators in \eqref{eq:drift}. For a smooth function
\(F\) on \(U\), possibly vector-valued,
we call
\[
  \bigl(F,\partial_t F,\partial_{\bar t}F,
                   \partial_t\partial_{\bar t}F\bigr)\big|_{t=s}
\]
its mixed jet at \(s\).

\begin{lemma}[Realization by a smooth section]\label{lem:graph}
\auxbookmark{3}{Lemma}{Realization by a smooth section}
Fix \((s,M_*)\in\Delta\times G_0\).
Then the following properties hold.
\begin{assertions}
\item The mixed jet at \(s\) of the matrix \(M(t)\) in
\eqref{eq:graph} is
\((M,DM,\bar DM,\mathscr LM)|_{(s,M_*)}\), where \(M\)
on the right is the coordinate matrix on \(G\).
\item The mixed jet at \(s\) of \(e(t)M(t)\) is
\((e(s)M_*,a,\bar a,0)\). For each \(\ell\in\mathscr R\),
\(\ell(e(t)M(t))=\ell(e(s)M_*)\) column by column on \(U\).
\item For \(v\in C^\infty(\cX\times G_0,\R)\),
its restriction \(v_j(x)=v(x,M(f(x)))\) on \(\cX_U\)
satisfies \(\ddc v_j=\cH v(\cdot,M_*)\) as forms on the ambient tangent
spaces at points of \(X_s\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:graph}{Lemma}{4}
We need a section whose mixed jet at \(s\) realizes
\(D,\bar D,\mathscr L\) and whose columns in the marking
have constant \(\ell\)-values on \(U\) for all
\(\ell\in\mathscr R\). The vanishing of \(\mathscr L\mathbf E\)
allows us to impose the second condition by projection without
altering the jet.

\proofstep{The prescribed jet}
A quadratic polynomial suffices to realize the three
operators at \((s,M_*)\). With \(P=(DM)(s,M_*)\) and
\(Q=(\mathscr L M)(s,M_*)\), let
\[
 \widehat M(t)=M_*+(t-s)P+(\bar t-\bar s)\bar P+|t-s|^2Q .
\]
Since \(Q\) is real, \(\widehat M(t)\in G_0\) for \(t\) close
to \(s\). For a smooth function \(v(t,M)\), the first
derivatives of \(v(t,\widehat M(t))\) at \(s\) are
\(Dv,\bar Dv\) at \((s,M_*)\). In the mixed derivative, the
second derivatives of \(v\) occur with the coefficients of
\(\tfrac12(D\bar D+\bar D D)\), and the coefficient of the
matrix differential of \(v\) is \(Q\). The mixed derivative
is thus \((\mathscr Lv)(s,M_*)\). In particular,
Lemma~\ref{lem:projected} gives
\[
 \left.\partial_t\partial_{\bar t}
       \bigl(e(t)\widehat M(t)\bigr)\right|_{t=s}
       =(\mathscr L\mathbf E)(s,M_*)=0 .
\]

\proofstep{Projection of an affine function}
The vanishing mixed derivative allows us to replace
\(e(t)\widehat M(t)\), to the prescribed order at \(s\),
by the affine function
\(F(t)=\mathbf E(s,M_*)+(t-s)a+(\bar t-\bar s)\bar a\).
Applying \(\pi_t\) preserves equality of the jets and fixes
\(e(t)\widehat M(t)\). Thus \(e(t)M(t)=\pi_t F(t)\) has the
jet in \textup{(ii)}, and application of \(e(t)^{-1}\) on
\(E_t\) gives \textup{(i)}. Moreover,
\(\ell\pi_t=\ell\) and \(\ell_\C(a)=\ell_\C(\bar a)=0\)
give \(\ell(\pi_t F(t))=\ell(\mathbf E(s,M_*))\) throughout \(U\).
For \(v\) in \textup{(iii)}, the chain rule with the fiber
coordinates held fixed gives the base entry of \(\ddc v_j\).
Applying the first derivative formulas to the fiber derivatives
of \(v\) gives the two mixed blocks.
\label{endproof:lem:graph}
\end{proof}

\subsection{Lifting the vertical form}

It remains to realize \eqref{eq:compatibility} by an extension
of the fiberwise K\"ahler forms. We first choose the mixed
coefficients and then adjust the horizontal coefficient by
a potential on each fiber.

For a smooth real \((1,1)\)-form \(\Omega\) extending
\(\eta(t,w(M))\), let \(P,H,h_{0\bar0}\) denote its blocks.
The two differences in \eqref{eq:compatibility} are
\begin{equation}\label{eq:defects}
 A_{i\bar j}=DP_{i\bar j}-\partial_iH_{\bar j},\qquad
 \cD_{i\bar j}=\mathscr L P_{i\bar j}
                      -\partial_i\partial_{\bar j}h_{0\bar0}.
\end{equation}
Both expressions are unchanged by addition of \(\cH v\).
On the graph in \eqref{eq:graph} let \(\Omega_j\) denote the
form obtained by evaluating the coefficients at \(M(t)\).
On the inverse image of a smaller disk choose a smooth lift
\(U=\partial_t+V^i\partial_i\) of type \((1,0)\).
Write \(d_X\) for the fiber differential and
\[
 C=(\iota_U d\Omega_j)|_{\rm vert},\qquad
 R=(\iota_{\bar U}\iota_Ud\Omega_j)^{0,1}|_{\rm vert}.
\]
The Lie derivative of a vertical form along a projectable
field is taken on vertical arguments.

Let \(\mathbb H_X\) and \(G_X\) denote the harmonic projection
and the Green operator of the de Rham Laplacian of \(\omega_s\)
on \(X_s\). We use the same convention for the
\(\partial_X\)-Laplacian, with Green operator \(G_\partial\).

To correct \(C\) by changing the mixed row of \(\Omega\), we
need a primitive of \(C-\mathbb H_XC\) of type \((0,1)\).

\begin{lemma}[A primitive of pure type]\label{lem:primitive}
\auxbookmark{3}{Lemma}{A primitive of pure type}
Let \(C\) be a closed complex two-form on \(X_s\) such that
\(C^{2,0}=0\). Put
\[
 \lambda=d_X^*G_X C,\qquad
 u=\partial_X^* G_\partial\lambda^{1,0},\qquad
 \alpha=\lambda^{0,1}-\dbar_Xu.
\]
Then
\begin{assertions}
\item \(\lambda^{1,0}=h+\partial_X u\) for a harmonic
\((1,0)\)-form \(h\), and
\(d_X\alpha=C-\mathbb H_X C\),
\item the map \(C\mapsto\alpha\) is complex linear and
takes smooth families of such forms to smooth families.
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:primitive}{Lemma}{4}
To remove the \((1,0)\) component of \(\lambda\) it suffices
to subtract a closed form. Hodge decomposition and the
K\"ahler identities give
\[
 d_X\lambda=C-\mathbb H_X C,\qquad
 \partial_X\lambda^{1,0}=(C-\mathbb H_X C)^{2,0}=0 .
\]
The \(\partial_X\)-decomposition is therefore
\(\lambda^{1,0}=h+\partial_Xu\) with \(d_Xh=0\).
Thus \(\alpha=\lambda-h-d_Xu\) has the required derivative.
All the operators are complex linear. Their smooth dependence
follows from elliptic theory and constancy of the Hodge numbers.
\label{endproof:lem:primitive}
\end{proof}

For the contraction \(C\) defined above, the harmonic part
is determined by the first derivative of the K\"ahler class.
Its Hodge type allows us to remove the entire \((1,1)\) component.

\begin{lemma}[The mixed coefficients]\label{lem:mixed}
\auxbookmark{3}{Lemma}{The mixed coefficients}
Let \(\Omega\) be any smooth real \((1,1)\)-extension of the
chosen vertical forms. Then
\begin{assertions}
\item \(C\) is closed on the fibers, and on \(X_s\)
its de Rham class is \(2\pi D\mathbf E_1\) with
\(C^{1,1}=\ii A_{i\bar j}\,dz^i\wedge d\bar z^j\),
\item for \(\alpha\) supplied by Lemma~\ref{lem:primitive}
on \(X_s\), extend \(\alpha\) by zero on the chosen horizontal
space. Adding \(dt\wedge\alpha+d\bar t\wedge\overline\alpha\)
at each \((s,M_*)\) changes only the mixed block in this
splitting. The resulting
\(C|_{X_s}\) is the harmonic representative of \(2\pi D\mathbf E_1\).
It has type \((0,2)\), and \(A=0\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:mixed}{Lemma}{4}
The mixed row must cancel the \((1,1)\) component of \(C\)
without changing the vertical form. We first identify the
cohomology class that survives the correction.

\proofstep{The class on \(X_s\)}
Cartan's formula on vertical arguments gives
\[
 C=(\mathcal L_U\Omega_j)|_{\rm vert}
       -d_X\bigl((\iota_U\Omega_j)|_{\rm vert}\bigr).
\]
The first term is the Lie derivative of the closed fiber form,
so \(d_X C=0\). Its class at \(s\) is the Gauss--Manin derivative
of \(2\pi\mathbf E_1(t,M(t))\), namely \(2\pi D\mathbf E_1\) by
Lemma~\ref{lem:graph}. The vertical part of \(U\) contributes
zero to \(C\) because \(d_X\eta=0\). Thus \(C^{2,0}=0\) and
\[
 C_{i\bar j}=\ii(DP_{i\bar j}-\partial_iH_{\bar j})
             =\ii A_{i\bar j}
 \quad\text{on }X_s .
\]

\proofstep{The sign of the correction}
For \(\Theta=dt\wedge\alpha+d\bar t\wedge\overline\alpha\)
we have \((\iota_U d\Theta)|_{\rm vert}=-d_X\alpha\).
By Lemma~\ref{lem:primitive} the new contraction on \(X_s\)
is \(C-d_X\alpha=\mathbb H_XC\). It has type \((0,2)\) by
Lemma~\ref{lem:projected}\textup{(i)}, so \(A=0\).
The correction is smooth in \((s,M_*)\) and has only mixed
components in the splitting defined by \(U\).
\label{endproof:lem:mixed}
\end{proof}

With \(A=0\), we can change \(h_{0\bar0}\) freely without
affecting the first identity in \eqref{eq:compatibility}.
The remaining question is whether the form determined by
\(\cD\) is \(\ddc_X\)-exact.

\begin{proposition}[The horizontal coefficient]\label{prop:lie}
\auxbookmark{3}{Proposition}{The horizontal coefficient}
Assume that
\begin{assumptions}
\item the vertical block of \(\Omega\) is \(\eta(t,w(M))\),
\item the mixed coefficients have been chosen as in
Lemma~\ref{lem:mixed}\textup{(ii)} at every parameter.
\end{assumptions}
Then
\begin{assertions}
\item \(\Xi=\ii\cD_{i\bar j}\,dz^i\wedge d\bar z^j\) defines
a closed real \((1,1)\)-form on \(X_s\) satisfying
\begin{equation}\label{eq:lie}
       (\mathcal L_{\bar U} C)^{1,1}-\Xi=\partial_X R .
\end{equation}
\item The harmonic projection of \(\Xi\) is zero.
There is a unique real \(q\) on \(X_s\) with
\(\ddc_X q=\Xi\) and \(\int_{X_s} q\,\omega_s^n=0\).
\item The functions \(q\) vary smoothly with \((s,M_*)\).
Replacing \(h_{0\bar0}\) by \(h_{0\bar0}+q\) gives
\eqref{eq:compatibility}. On a compact parameter set one
may add a constant to \(h_{0\bar0}+q\) to obtain a positive
definite form.
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:lie}{Proposition}{4}
The correction of \(h_{0\bar0}\) requires a solution of
\(\ddc_X q=\Xi\) on \(X_s\). To compute the harmonic part of
\(\Xi\), we relate it to the second Gauss--Manin derivative
of the vertical class along \(j\) in \eqref{eq:graph}.

\proofstep{The contraction with two lifts}
The identity \eqref{eq:lie} must account for the derivatives
of the vertical component of \(U\). In relative coordinates
we take all base derivatives along \(j\). On \(X_s\),
Lemma~\ref{lem:mixed} gives \(C^{1,1}=0\) and
\(\partial_i C_{\bar k\bar j}=0\), since a harmonic
\((0,2)\)-form is antiholomorphic. The double contraction
of \(d\Omega_j\) on \(X_s\) is therefore
\[
 R_{\bar j}=\ii(\partial_{\bar j}h_{0\bar0}
                      -\partial_{\bar t}H_{\bar j})
                    +\bar V^k C_{\bar k\bar j}.
\]
Although the vertical derivatives of \(C^{1,1}\) vanish on
\(X_s\), its base derivative need not vanish. We compute
\(\partial_{\bar t}C_{i\bar j}\) from
\(C_{i\bar j}=\ii(\partial_tP_{i\bar j}-\partial_iH_{\bar j})\)
on \(f^{-1}(U)\) before restricting to \(X_s\).
The bracket \([\bar U,\partial_i]\) contributes the term
\((\partial_i\bar V^k)C_{\bar k\bar j}\), so on \(X_s\)
\[
 (\mathcal L_{\bar U} C)_{i\bar j}
  =\ii(\mathscr L P_{i\bar j}
          -\partial_i\partial_{\bar t}H_{\bar j})
     +(\partial_i\bar V^k)C_{\bar k\bar j}.
\]
In the difference with \(\partial_iR_{\bar j}\), the two
terms involving \(\partial_i\bar V^k\) cancel. This proves
\eqref{eq:lie} and shows that \(\Xi\) is independent of the
coordinates. The vertical differential commutes locally with
\(\mathscr L\), so closedness of the vertical block gives
\(d_X\Xi=0\).

\proofstep{The second Gauss--Manin derivative}
The term \(\partial_XR\) in \eqref{eq:lie} has zero harmonic
projection on the K\"ahler manifold \(X_s\). It remains to
compute the class of \(\mathcal L_{\bar U}C\). By Cartan's
formula, \([C|_{X_t}]\) is the derivative of
\(2\pi\mathbf E_1(t,M(t))\) in the marked cohomology. Taking the
conjugate derivative at \(s\), we obtain
\[
 [(\mathcal L_{\bar U}C)|_{X_s}]
      =2\pi(\mathscr L\mathbf E_1)(s,M_*)=0
\]
by Lemmas~\ref{lem:projected} and~\ref{lem:graph}.
Harmonic projection respects type, so \(\mathbb H_X\Xi=0\).

\proofstep{A normalized potential}
Since \(\Xi\) is exact, the \(\partial\dbar\)-lemma on
\(X_s\) gives \(q\), uniquely determined by the mean-zero
condition. Inverting the scalar Laplacian on functions of
mean zero in the trace equation gives smooth dependence on
\((s,M_*)\). Replacing \(h_{0\bar0}\) by \(h_{0\bar0}+q\)
subtracts \(\ddc_X q\) from \(\Xi\) and leaves \(A\) unchanged.
On a compact parameter set a constant strictly larger than
\(\sup(HP^{-1}H^*-h_{0\bar0}-q)\) makes the Schur complement
of \(P\) positive.
\label{endproof:prop:lie}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:periods}]
\proofanchor{thm:periods}{Theorem}{3}
Two properties of the same connection are needed. Its
second derivative must be realized by ordinary sections of
the frame bundle, and the classes along each section must
respect every functional in \(\mathscr R\).

\proofstep{The differential operators and the walls}
Lemma~\ref{lem:projected} gives the types of the two first
derivatives and
\[
 \mathscr L\mathbf E=e(t)A_0(t)M-e(t)A_0(t)M=0 .
\]
A real flat \(\ell\in\mathscr R\) annihilates both \(F^2\)
and its conjugate. Since \(k\) is flat, evaluation on the first
column gives all three vanishings for \(\alpha_\eps\).
Lemma~\ref{lem:graph} identifies the mixed jet of \(j\)
at \(s\) and gives the constant value of \(\ell(e(t)M(t))\)
on \(U\). The chain rule gives \eqref{eq:realize}, and
\eqref{eq:graph} gives the bounds for all derivatives of
\(M(t)\) through order two by smooth dependence on
\((t,s,M_*)\) near the diagonal over a compact parameter set.
This proves \textup{(i)}--\textup{(iii)}.

\proofstep{From cohomology to a positive form}
A smooth complex splitting extends \(\eta(t,w(M))\)
by zero on the horizontal summand. Lemma~\ref{lem:mixed}
corrects its mixed row so that the remaining contraction
has type \((0,2)\). By Proposition~\ref{prop:lie}, the
second defect then has a unique potential of fiberwise
mean zero. Addition of this potential to the horizontal
entry removes the defect without changing the mixed row.
On a smaller closed disk and \(\overline{G_0}\) all corrections
are smooth and \(P\) is uniformly positive by
\eqref{eq:comparison}. The construction extends to these
compact parameter sets by first taking a slightly larger
frame neighborhood with positive vertical block.
One constant added to the horizontal entry makes its
Schur complement positive throughout. This gives \(\Omega\)
and proves \textup{(iv)}.
\label{endproof:thm:periods}
\end{proof}

\section{Minimal models and the variation of the class}\label{sec:models}

The volume estimate in Section~\ref{sec:volume} uses a single
minimal model of the central fiber. For the horizontal inequality
in Section~\ref{sec:positivity} we need a model on which the
transform of \(k+\eps\kappa\), for a K\"ahler class \(\kappa\),
remains K\"ahler under small variations of the fiber and the
class. We construct such models away from
the rational hyperplanes defined by \(\mathscr R\) and a
countable set of base points. The same functionals that define
the hyperplanes give the coefficients of the exceptional terms.

\subsection{Finite sequences of contractions and flips}

Both constructions begin by deforming a finite sequence of steps
of the minimal model program from one fiber to a neighborhood of
that fiber. We first specify how we compare classes on the
possibly singular spaces that occur in the sequence.

On a normal complex space \(Y\) let \(\mathscr{PH}_Y\)
denote the sheaf of real pluriharmonic functions, locally the real
parts of holomorphic functions. A closed real \((1,1)\)-form with
local potentials is given by smooth potentials in local ambient
embeddings whose differences on overlaps are pluriharmonic.
For a K\"ahler form the potentials can be chosen strictly
plurisubharmonic. We use the natural map
\[
 H^{1,1}_{\BC}(Y,\R)=H^1(Y,\mathscr{PH}_Y)\longrightarrow H^2(Y,\R)
\]
with the normalization of Section~\ref{sec:periods}. It is injective
for compact K\"ahler spaces with rational singularities
\cite[Definition~2.12 and the discussion following it]{HX}.
We then regard a Bott--Chern class as a class in \(H^2(Y,\R)\).
A class is nef if it belongs to the closure of the
K\"ahler cone. On a compact K\"ahler manifold, a class is
pseudoeffective if it contains a closed positive current and big
if it contains a K\"ahler current. A K\"ahler current dominates
a positive multiple of a smooth K\"ahler form.

For a \(\Q\)-Cartier divisor \(F\) put
\(\cl(F)=l^{-1}c_1(\cO_Y(lF))\) for any positive integer \(l\)
such that \(lF\) is Cartier. We extend \(\cl\) by real linearity
and write \([F]\) for the current of integration with multiplicities.

For a normal space \(Y\), \(\omega_Y^{[l]}\) denotes the double
dual of \(\omega_Y^{\otimes l}\). We use the convention that \(Y\)
is strongly \(\Q\)-factorial if every rank-one reflexive sheaf on
\(Y\) has an invertible positive reflexive power. Canonical and
terminal singularities have their usual discrepancy meanings.
The relative canonical class of a normal space \(g\colon\cY\to U\)
flat over a smooth disk is denoted by \(K_{\cY/U}\), with
\(\omega_{\cY/U}^{[l]}=\omega_\cY^{[l]}\otimes g^*K_U^{-l}\).
An equality of rational canonical divisors on a common resolution
is understood via the natural comparison of these sheaves in a
common Cartier multiple.

Fix \(s\in\Delta\). A sequence of \(N_0\geq 0\) \(K\)-negative steps
on \(X_s\) consists of diagrams
\begin{equation}\label{eq:steps}
 X^{(i)}\xrightarrow{\ h_i\ } S_i
       \xleftarrow{\ h_i^+\ }X^{(i+1)},\qquad
 X^{(0)}=X_s,\qquad 0\leq i<N_0 .
\end{equation}
The spaces \(X^{(i)}\) are strongly \(\Q\)-factorial terminal
compact K\"ahler spaces. Each \(h_i\) is the bimeromorphic
contraction of a \(K_{X^{(i)}}\)-negative extremal ray.
In a divisorial contraction \(h_i^+\) is the identity. In a flip
both maps are small and \(K_{X^{(i+1)}}\) is \(h_i^+\)-ample.
The empty sequence is allowed.

A deformation of \eqref{eq:steps} over a disk \(U\) about \(s\)
is a sequence of diagrams
\[
 \cX^{(i)}\xrightarrow{\ \mathfrak h_i\ }\cS_i
   \xleftarrow{\ \mathfrak h_i^+\ }\cX^{(i+1)},\qquad
                  \cX^{(0)}=\cX_U ,
\]
in which the structure morphisms \(\cX^{(i)}\to U\) and
\(\cS_i\to U\) are proper and flat. Both arrows are projective
bimeromorphic morphisms over \(U\) and restrict over \(s\) to
the arrows in \eqref{eq:steps}.
Let \(\cY=\cX^{(N_0)}\) and let \(g\colon\cY\to U\) be its
structure morphism. A common resolution of \(\cX_U\) and
\(\cY\) is a diagram
\begin{equation}\label{eq:resolution}
 \cX_U\xleftarrow{\ \mu\ }\cZ\xrightarrow{\ r\ }\cY,\qquad
                         q=f\circ\mu=g\circ r\colon\cZ\to U ,
\end{equation}
where \(\cZ\) is smooth and \(\mu,r\) are modifications.
Write \(Z_t=q^{-1}(t)\), \(Y_t=g^{-1}(t)\) and denote the induced
maps by \(\mu_t\colon Z_t\to X_t\) and \(r_t\colon Z_t\to Y_t\).
A prime divisor is \(r\)-exceptional if its image has codimension
at least two in \(\cY\). A divisor is \(r\)-exceptional if every
component of its support is.

\begin{theorem}[Deformation of a finite sequence]\label{thm:finite}
\resultbookmark{3}{Deformation of a finite sequence}
Suppose that
\begin{assumptions}
\item \(f\colon\cX\to\Delta\) is as in Section~\ref{sec:adjoint},
\item a finite sequence \eqref{eq:steps} is given on \(X_s\).
\end{assumptions}
Then there is a disk \(U\) about \(s\) with the following
properties.
\begin{assertions}
\item The sequence admits a deformation over \(U\).
Each \(\cX^{(i)}\) has canonical singularities and
\(K_{\cX^{(i)}/U}\) is \(\Q\)-Cartier.
\item In \eqref{eq:resolution} one can take \(\mu\) to be a
sequence of blowups with smooth centers and \(r\) to be
projective. Every \(\mu\)-exceptional prime divisor is
\(r\)-exceptional.
\item There is an effective \(r\)-exceptional \(\Q\)-divisor
\(F\) on \(\cZ\) such that
\begin{equation}\label{eq:comparison-divisor}
              \mu^*K_{\cX_U/U}=r^*K_{\cY/U}+F .
\end{equation}
\item Over \(U\setminus\{s\}\), the map \(q\) is a submersion.
For \(t\in U\setminus\{s\}\), \(Z_t\) is a compact K\"ahler manifold
and \(Y_t\) is a normal compact K\"ahler space with rational
singularities. Both \(\mu_t\) and \(r_t\) are modifications,
and \(F|_{Z_t}\) is \(r_t\)-exceptional.
\item If \(K_{X_s}\) is pseudoeffective, there is a choice of
the sequence \eqref{eq:steps}, obtained by scaling a K\"ahler
class, for which \(K_{Y_s}\) is nef.
\end{assertions}
\end{theorem}\nopagebreak

The proof is given \hyperref[proof:thm:finite]{at the end of~\S\ref*{proof:thm:finite}}.

The distinguished fiber of \(\cZ\) in \eqref{eq:resolution}
can be singular or reducible. The comparison
\eqref{eq:comparison-divisor} is made on the smooth total space
\(\cZ\). In terms of line bundles it reads
\[
 \mu^*\prg{\cX_U/U}{l}
  \simeq r^*\omega_{\cY/U}^{[l]}\otimes\cO_{\cZ}(lF)
\]
for all sufficiently divisible \(l\), via the natural
identification on the common isomorphism locus.

Parts~\textup{(i)}--\textup{(iv)} concern zero boundary and a
terminal distinguished fiber. The construction follows the argument
of Hu and Liu in \cite[Proposition~2.2]{HL}. The inputs include
deformation of contractions \cite[Theorem~4.7]{HLR}, relative
canonical models over a normal analytic target
\cite[Theorem~1.16]{Fujino} and stability of the K\"ahler property
under small flat deformations \cite[Proposition~5]{Nam}.
Part~\textup{(v)} uses termination with scaling
\cite[Theorem~1.1]{HW}. The projectivity assumption in the relative
construction concerns the morphisms to the contraction targets.
The submersion \(f\) need not be projective.

\subsection{The hyperplanes attached to a contraction}

To follow \(k+\eps \kappa\) through a contraction we separate off
the multiple of the canonical class that has the same degree
on the contracted ray. The coefficient of this multiple is
linear in the class.

We denote the K\"ahler cone of \(X_t\) by \(\cK_t\subset E_t\).
In this section \(\kappa\in\cK_t\) denotes a K\"ahler class,
so that \(\kappa=\cl(\omega)\) for a K\"ahler form \(\omega\) on
\(X_t\). The parameter for the perturbed class is a triple
\[
 (t,\eps,\kappa)\in\cP
       =\{(t,\eps,\kappa)\in\Delta\times\R_{>0}\times V:
                      \kappa\in\cK_t\}.
\]
We regard \(\cP\) as an open subset of the
pullback of \(E\) to \(\Delta\times\R_{>0}\). For each
\(\ell\in\mathscr R\) the wall in the space of classes is the
hyperplane \(\ker\ell\subset V\). At fixed \(t,\eps\) its
equation in the variable \(\kappa\) is
\begin{equation}\label{eq:wall}
                         \ell(k+\eps \kappa)=0 .
\end{equation}
Only the intersections with \(\cK_t\) are relevant.

For a sequence \eqref{eq:steps} starting from \(X_s\), we use
the marking \(H^2(X_s,\Q)\simeq V_\Q\). Put
\(k_i=c_1(K_{X^{(i)}})\) and choose an irreducible rational curve
\(C_i\subset X^{(i)}\) spanning the contracted ray. The maps
\[
 \begin{aligned}
 T_i&\colon V_\Q\to H^2(X^{(i)},\Q),&
 c_i&\colon V_\Q\to\Q,\\
 \gamma_i&\colon V_\Q\to H^2(S_i,\Q)
 \end{aligned}
\]
are determined by \(T_0=\id\) in the marking and the relations
\begin{equation}\label{eq:transport}
 \begin{aligned}
 c_i(a)&=\frac{T_i a\cdot C_i}{k_i\cdot C_i},\\
 h_i^*\gamma_i(a)&=T_i a-c_i(a)k_i,\\
 T_{i+1}a&=(h_i^+)^*\gamma_i(a)+c_i(a)k_{i+1}
                   \qquad(a\in V_\Q).
 \end{aligned}
\end{equation}
The dot in \eqref{eq:transport} denotes evaluation on the fundamental class of a
curve. For descent of real degree-two classes and the induced map on
Bott--Chern classes, see \cite[Lemma~2.37 and Proposition~4.3]{HX}
and the descent argument in \cite[Proposition~5]{Nam}.
We use the same letters for the real linear extensions.

Fix \((t_*,\eps_*,\kappa_*)\in\cP\) with \(K_{X_{t_*}}\) pseudoeffective.
The scaling program starts at the K\"ahler class \(k+M_0\kappa_*\)
for \(M_0>\eps_*\) sufficiently large.
With \(\lambda_{-1}=M_0\), the nef threshold on the \(i\)-th
model is
\[
 \lambda_i=\min\{\lambda\in[0,\lambda_{i-1}]:
                   k_i+\lambda T_i \kappa_*\ \text{is nef}\}.
\]
The sequence used for \(k+\eps_* \kappa_*\) consists of the steps with
thresholds \(\lambda_i>\eps_*\). If \(\lambda_i=\eps_*\),
the program stops before the \(i\)-th contraction. For the steps
performed, the coefficients in \eqref{eq:transport} satisfy
\begin{equation}\label{eq:normal-coeffs}
   c_i(k)=1,\qquad c_i(\kappa_*)=-1/\lambda_i,\qquad
   c_i(k+\eps_* \kappa_*)=1-\eps_*/\lambda_i .
\end{equation}

\subsection{The positive part on a simultaneous resolution}

To differentiate the fiberwise potentials we need a resolution
that varies smoothly with the fiber and serves for all nearby
perturbations. Over a disk \(U\subset\Delta\) we write the
diagram as
\begin{equation}\label{eq:wall-model}
 \cX_U\xleftarrow{\ \mu\ }\cW\xrightarrow{\ r\ }\cY,\qquad
       p=f\circ\mu=g\circ r\colon\cW\to U,\qquad g\colon\cY\to U .
\end{equation}
Here a simultaneous resolution means that \(p\) is a proper
holomorphic submersion, \(g\) is proper and flat, and both
\(\mu_t\colon W_t\to X_t\) and \(r_t\colon W_t\to Y_t\)
are modifications for every \(t\in U\), where
\(W_t=p^{-1}(t)\) and \(Y_t=g^{-1}(t)\). A divisor on \(\cW\)
has relative simple normal crossings if each component is smooth
over \(U\) and its reduced support is locally defined by a product
of distinct fiber coordinates. For forms on the fibers of \(g\),
smooth dependence on parameters refers to local potentials in
fixed ambient embeddings.

\begin{theorem}[Decomposition off the walls]\label{thm:walls}
\resultbookmark{3}{Decomposition off the walls}
There exists a set \(\Sigma\subset\Delta\) of at most countably
many points with the following property. Suppose that
\begin{assumptions}
\item \((s,\eps,\kappa)\in\cP\) and \(s\notin\Sigma\),
\item \(K_{X_s}\) is pseudoeffective,
\item \(\ell(k+\eps \kappa)\ne0\) for every \(\ell\in\mathscr R\).
\end{assumptions}
Then there are a disk \(U\) about \(s\) and an open neighborhood
\(\cU\subset\cP|_U\) of \((s,\eps,\kappa)\) with the following properties.
\begin{assertions}
\item There is one simultaneous resolution \eqref{eq:wall-model}
over \(U\), with \(\mu\) a composition of blowups along smooth
centers. Each \(W_t\) is K\"ahler, and each \(Y_t\) is a normal
K\"ahler space with rational singularities.
\item For some integer \(N_0\geq0\) there are effective
\(\Q\)-divisors \(F_i\) on \(\cW\) and functionals
\(c_i\in\mathscr R\) for \(0\le i<N_0\).
The supports of the \(F_i\) and the exceptional divisors of
\(\mu\) together have relative simple normal crossings.
Their components are \(r_t\)-exceptional on each fiber.
\item There is a linear map \(\widetilde T\colon V\to H^2(\cY,\R)\).
For \(\iota_t\colon Y_t\hookrightarrow\cY\) put
\(\mathsf T_t=\iota_t^*\widetilde T\colon V\to H^2(Y_t,\R)\)
and \(F_{i,t}=F_i|_{W_t}\). For all \(t\in U\) and \(a\in V\) we have
\begin{equation}\label{eq:class-id}
       \mu_t^*a=r_t^*\mathsf T_t a+\sum_{i<N_0}c_i(a)\cl(F_{i,t})
               \quad\text{in }H^2(W_t,\R).
\end{equation}
\item For every \((t,\eps',\kappa')\in\cU\) and
\(\alpha=k+\eps'\kappa'\), all \(c_i(\alpha)\) are strictly
positive. There are K\"ahler forms \(\omega_{Y,t,\alpha}\) depending
smoothly on the parameters, with
\(\cl(\omega_{Y,t,\alpha})=\mathsf T_t\alpha\).
\item With
\begin{equation}\label{eq:positive-part}
 P_{t,\alpha}=r_t^*\omega_{Y,t,\alpha},\qquad
 N_{t,\alpha}=\sum_{i<N_0}c_i(\alpha)F_{i,t},
\end{equation}
the decomposition and orthogonality relations are
\[
 \begin{aligned}
 \mu_t^*\alpha&=\cl(P_{t,\alpha})+\cl(N_{t,\alpha}),\\
 \cl(A)\cdot\cl(P_{t,\alpha})^{n-1}&=0
       &&\text{for every \(r_t\)-exceptional prime divisor \(A\).}
 \end{aligned}
\]
\end{assertions}
\end{theorem}\nopagebreak

The proof is given \hyperref[proof:thm:walls]{at the end of this section}.

Countably many of the open sets \(\cU\) suffice to cover
the triples \((s,\eps,\kappa)\) satisfying \textup{(a)--(c)}.
In each diagram the \(c_i\) come from \eqref{eq:transport} at
the starting point \((t_*,\eps_*,\kappa_*)\) of a scaling program.
Here \(t_*\) can lie outside \(U\). The scaling data can be chosen
so that \(\pi_t \kappa_*\) is K\"ahler and
\(c_i(\pi_t \kappa_*)=-1/\lambda_i\) throughout \(U\). Formula
\eqref{eq:class-id} requires no deformation of the curves \(C_i\).
The criterion for the transformed nef and big class in
part~\textup{(iv)} is \cite[Theorem~1.7]{HX}, applied with the
nef part given on the initial model by the positive perturbation.

\subsection{Deforming one step}

Given a contraction on the distinguished fiber, we first deform
the contraction and then take the relative canonical model of
its target. To recover the prescribed step on the distinguished
fiber, we must compare discrepancies before and after restriction.

We use log discrepancies \(A(E,V,B)\), normalized to be
\(1-\operatorname{ord}_E B\) on divisors of \(V\). Thus a terminal
space has \(A(E,V,0)>1\) on exceptional divisors. For a reduced
irreducible Cartier fiber \(V_0\) we use the purely log terminal
(plt) condition on \((\cV,V_0)\). In particular every divisor
exceptional over \(\cV\) has positive log discrepancy for this pair.

Let \(a\colon W\to\cV\) and \(b\colon W\to\cV^+\) be the two
projections from a common resolution over a disk \(U\).
For a common Cartier multiple \(l\) let \(J_a(l)\) be the divisor
of the natural meromorphic comparison
\[
 a^*\omega_{\cV/U}^{[l]}\longrightarrow K_{W/U}^{\otimes l}.
\]
The analogous divisor for \(b\) is \(J_b(l)\). Both are
defined by local Jacobians \cite[Definition~3.1]{Fujino}.
No global meromorphic volume form is needed.

\begin{lemma}[Canonical comparison]\label{lem:jac}
\auxbookmark{3}{Lemma}{Canonical comparison}
Suppose both total spaces are normal and \(\Q\)-Gorenstein.
Then
\begin{assertions}
\item \(G=(J_b(l)-J_a(l))/l\) is independent of \(l\), with
\[
 a^*\omega_{\cV/U}^{[l]}
 \simeq b^*\omega_{\cV^+/U}^{[l]}\otimes\cO_W(lG).
\]
\item The comparison divisor on a higher resolution is the
pullback of \(G\). For a composition of bimeromorphic maps the
comparison divisors add on a common resolution.
\item If \(\cV\) is canonical, \(J_a(l)\) is effective and
supported on the \(a\)-exceptional locus.
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:jac}{Lemma}{4}
The common factor \(K_{W/U}^{\otimes l}\) cancels in the
comparison, since
\[
 a^*\omega_{\cV/U}^{[l]}
   =K_{W/U}^{\otimes l}(-J_a(l)),\qquad
 J_a(ml)=mJ_a(l)
\]
under the meromorphic identification, and likewise for \(b\).
For a higher resolution \(c\colon W'\to W\), the chain rule gives
\(J_{ac}(l)=c^*J_a(l)+lJ_c(1)\).
Taking the difference proves functoriality. Differences for
successive maps telescope. The coefficients of \(J_a(l)/l\)
are the discrepancies of \(\cV\) along the exceptional divisors
of \(a\), hence are nonnegative when \(\cV\) is canonical.
\label{endproof:lem:jac}
\end{proof}

For a prescribed step \(V_0\to S_0\leftarrow V_0^+\) over \(s\),
we construct both morphisms over a common deformation \(\cS\)
of \(S_0\). In this subsection the subscript \(0\) denotes the
fiber over \(s\). A relative canonical model of \(\cS\)
is a projective bimeromorphic morphism \(h^+\colon\cV^+\to\cS\)
from a canonical space with \(K_{\cV^+}\) relatively ample.

\begin{proposition}[The two morphisms over the target]\label{prop:twoarrows}
\auxbookmark{3}{Proposition}{The two morphisms over the target}
Suppose that
\begin{assumptions}
\item \(\cV\to U\) is proper and flat, \(\cV\) has canonical
singularities and \(K_{\cV/U}\) is \(\Q\)-Cartier,
\item \(V_0\) is the terminal fiber over \(s\),
\((\cV,V_0)\) is plt and \(K_{\cV/U}|_{V_0}=K_{V_0}\),
\item \(h_0\colon V_0\to S_0\) is the projective contraction
in \eqref{eq:steps}, with \((h_0)_*\cO_{V_0}=\cO_{S_0}\)
and \(-K_{V_0}\) relatively ample.
\end{assumptions}
Then, after shrinking \(U\),
\begin{assertions}
\item \(R^j(h_0)_*\cO_{V_0}=0\) for \(j>0\), and \(h_0\)
extends to a contraction \(h\colon\cV\to\cS\) with
\(h_*\cO_\cV=\cO_\cS\) and \(\cS\) normal and
flat over \(U\) with fiber \(S_0\),
\item \(h\) is projective and bimeromorphic, and \(-K_{\cV/U}\)
is \(h\)-ample,
\item there is a relative canonical model
\(h^+\colon\cV^+\to\cS\).
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:twoarrows}{Proposition}{4}
The extension theorem for contractions uses vanishing on \(V_0\).
The construction of the positive side will use only the normality
of the deformed target.

\proofstep{Deformation of the contraction}
The pair \((V_0,0)\) is terminal, \(h_0\) is projective and
\(0-K_{V_0}\) is \(h_0\)-ample. Relative vanishing
\cite[Theorem~5.2]{Fujino}, with integral divisor zero, gives
\(R^j(h_0)_*\cO_{V_0}=0\) for every \(j>0\).
In particular the proper surjection \(h_0\) of normal compact
complex spaces satisfies both direct image hypotheses of
\cite[Theorem~4.7]{HLR}. Applied to the given deformation of
\(V_0\), that theorem gives \(h\colon\cV\to\cS\) over \(U\)
extending \(h_0\), with \(h_*\cO_\cV=\cO_\cS\).
The target is proper over \(U\) by properness of \(\cV\to U\)
and surjectivity of \(h\). The direct image identity and
normality of \(\cV\) imply normality of \(\cS\), by factoring
\(h\) through the normalization. Flatness over the disk follows
from torsion freeness. The fiber of \(\cS\) over \(s\) is
\(S_0\) also as an analytic space. To check the fiber structure,
we apply \(Rh_*\) to the exact sequence for multiplication
by \(t-s\) on \(\cO_\cV\).
The vanishing of \(R^1(h_0)_*\cO_{V_0}\) makes \(t-s\) surjective
on \(R^1h_*\cO_\cV\) along the fiber. Nakayama's lemma gives
\[
 \cO_\cS/(t-s)\cO_\cS=(h_0)_*\cO_{V_0}=\cO_{S_0}.
\]

\proofstep{Relative ampleness}
Above the isomorphism locus of \(h_0\), the fibers of \(h\)
are single points. Upper semicontinuity of fiber dimension
and properness make \(h\) finite on a neighborhood of this
locus. The identity \(h_*\cO_\cV=\cO_\cS\) makes the finite map
an isomorphism, proving bimeromorphicity. For a common Cartier
multiple \(l>0\), the inverse of \(\omega_{\cV/U}^{[l]}\)
restricts to \(\cO_{V_0}(-lK_{V_0})\), which is ample on every
fiber of \(h_0\). Openness of relative ampleness in complex
analytic geometry \cite[\S1.1 and Theorems~3.2.7, 3.2.9]{Conrad}
gives an open neighborhood of \(S_0\) on which this line bundle
is \(h\)-ample.
Properness of \(\cS\to U\) permits a single shrinking of \(U\).
In particular \(h\) is projective.

\proofstep{The positive side}
Fujino's canonicalization theorem \cite[Theorem~1.16]{Fujino}
applied to \(\cS\) gives a projective bimeromorphic morphism
\(h^+\colon\cV^+\to\cS\) with canonical source and
\(h^+\)-ample \(K_{\cV^+}\). Subtracting the pullback of \(K_U\)
preserves relative ampleness. The identification of the
distinguished fiber is the content of
Proposition~\ref{prop:centralmodel}.
\label{endproof:prop:twoarrows}
\end{proof}

Before restricting \(h^+\) to the distinguished fiber, we use the
comparison divisor \(G\) of Lemma~\ref{lem:jac} to rule out
exceptional divisors of \(h^+\).

\begin{lemma}[Smallness of the canonical model]\label{lem:smallness}
\auxbookmark{3}{Lemma}{Smallness of the canonical model}
In the setting of Proposition~\ref{prop:twoarrows}, take a common projective
log resolution as in Lemma~\ref{lem:jac} and put
\(p=h\circ a=h^+\circ b\).
Then
\begin{assertions}
\item \(G\) is \(p\)-exceptional, \(-G\) is \(p\)-nef and
\(G\ge0\). If \(p(C)\) is a point and \(b(C)\) is a curve,
then \(G\cdot C<0\).
\item The morphism \(h^+\) is small, \(b_*G=0\), and \(h^+\)
is an isomorphism over the isomorphism locus of \(h\) in \(\cS\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:smallness}{Lemma}{4}
The sign of \(G\) is determined by relative ampleness.
An exceptional divisor of \(h^+\) would supply a contracted
curve on which this sign is impossible.

\proofstep{The comparison on a fiber of \(p\)}
Both models agree over a general point of each prime divisor
of the normal space \(\cS\), so \(G\) is \(p\)-exceptional.
For an irreducible curve \(C\) contracted by \(p\),
\[
 -G\cdot C=K_{\cV^+/U}\cdot b_*C
              +(-K_{\cV/U})\cdot a_*C\ge0 ,
\]
with strict inequality if \(\dim b(C)=1\).
The negativity lemma for the projective map \(p\)
\cite[\S11]{Fujino} gives \(G\ge0\).

\proofstep{A curve outside the support}
An \(h^+\)-exceptional prime divisor \(A\) would have strict
transform \(A'\subset W\) with \(\operatorname{ord}_{A'}J_b(l)=0\),
whereas \(J_a(l)\ge0\) by Lemma~\ref{lem:jac}.
Hence \(\operatorname{ord}_{A'}G=0\).
At a general \(x\in A'\setminus\supp G\) the map \(b\) is a
local isomorphism and the fiber of \(p|_{A'}\) through \(x\)
has positive dimension. Hyperplane sections of this projective
fiber give an irreducible curve \(C\) through \(x\).
Then \(G\cdot C\ge0\) but \(\dim b(C)=1\), a contradiction.
Thus \(h^+\) is small and \(b_*G=0\).

On the open set \(S^\circ\subset\cS\) where \(h\) is an
isomorphism, \(K_{S^\circ/U}\) is \(\Q\)-Cartier.
Smallness gives \(K_{\cV^+/U}=(h^+)^*K_{S^\circ/U}\) over
\(S^\circ\). Relative ampleness rules out positive-dimensional
fibers, so normality gives the claimed isomorphism.
\label{endproof:lem:smallness}
\end{proof}

Smallness controls divisors on the total space. To iterate the
construction we must also identify the scheme-theoretic fiber
of \(\cV^+\) over \(s\) and verify adjunction on it.

\begin{proposition}[Identification of the distinguished fiber]\label{prop:centralmodel}
\auxbookmark{3}{Proposition}{Identification of the distinguished fiber}
In the situation of Proposition~\ref{prop:twoarrows}, suppose
\(V_0^+\to S_0\) is the prescribed positive side. Put
\(T=\operatorname{div}_{\cV^+}(t-s)\).
Then, after shrinking \(U\),
\begin{assertions}
\item \(\cV^+\to U\) is flat, \(T\) is reduced, irreducible
and normal, and \((\cV^+,T)\) is plt,
\item \(T\simeq V_0^+\) over \(S_0\), and
\(K_{\cV^+/U}|_T=K_T\),
\item for a divisorial step \(h^+\) is an isomorphism, and for
a flip both \(h\) and \(h^+\) are small.
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:centralmodel}{Proposition}{4}
To identify \(T\) with \(V_0^+\) over \(S_0\), we compare
the pullbacks of their canonical divisors. The essential
issue is whether the restriction of \(G\) to the strict
transform of \(V_0\) is exceptional over \(T\).

\proofstep{The scheme fiber}
Adjunction on \(T\) requires control of the scheme fiber of
\(\cV^+\to U\). Flatness follows from torsion freeness over
the local rings of \(U\). By Lemma~\ref{lem:smallness},
\(h^+\) is small and is an isomorphism over the isomorphism
locus of \(h\) in \(\cS\). Thus the strict transform of \(S_0\)
is the only prime component of \(T\) and has multiplicity one.
Normality of \(\cV^+\) excludes embedded components of the
Cartier divisor \(T\). On the common resolution
\(a^*V_0=b^*T\), so
\[
 a^*(K_{\cV/U}+V_0)=b^*(K_{\cV^+/U}+T)+G .
\]
A divisorial valuation \(E\) exceptional over \(\cV^+\) is
either exceptional over \(\cV\) or represented on \(\cV\) by
a prime divisor other than \(V_0\). In either case
\(A(E,\cV,V_0)>0\). The displayed identity gives
\[
 A(E,\cV^+,T)=A(E,\cV,V_0)+\operatorname{ord}_E G>0 .
\]
Hence \((\cV^+,T)\) is plt and \(T\) is normal.

\proofstep{Adjunction and exceptionality}
We can now test exceptionality by discrepancies on the fiber.
Let \(D\) be the smooth strict transform of \(V_0\), with
\(a_0\colon D\to V_0\) and \(b_0\colon D\to T\).
Adjunction gives
\[
 a_0^*K_{V_0}=b_0^*(K_T+\Gamma)+G_0,\qquad
            G_0=G|_D\ge0 ,
\]
where \(\Gamma\) is the different on \(T\). If a prime
component \(Q\) of \(G_0\) maps to a divisor of \(T\), then
\[
 A(Q,V_0,0)=1-\operatorname{ord}_{b_0(Q)}\Gamma
                     -\operatorname{ord}_Q G_0<1 .
\]
Terminality of \(V_0\) gives \(A(Q,V_0,0)\ge1\), a contradiction.
Thus \((b_0)_*G_0=0\).
The normal divisor \(T\) is smooth in codimension one.
Since \(T\) is Cartier, \(\cV^+\) is smooth along \(T_{\rm reg}\).
Consequently \(\Gamma=0\) and \(K_{\cV^+/U}|_T=K_T\).

\proofstep{Comparison over \(S_0\)}
The prescribed model \(V_0^+\) gives a second comparison
divisor. On a higher resolution of \(D\) we have a morphism
\(b_0^+\colon D\to V_0^+\), where we retain the notation
\(D,a_0,b_0,G_0\) after pullback. The prescribed step gives
\(
 a_0^*K_{V_0}=(b_0^+)^*K_{V_0^+}+G^+
\)
with \(G^+\ge0\) exceptional over \(V_0^+\). It follows that
\[
 G_0-G^+=(b_0^+)^*K_{V_0^+}-b_0^*K_T
\]
is \(b_0\)-nef and \((b_0)_*(G_0-G^+)\le0\). Likewise,
\(G^+-G_0\) is \(b_0^+\)-nef and
\((b_0^+)_*(G^+-G_0)\le0\). The negativity lemma
\cite[\S11]{Fujino} gives \(G_0=G^+\). Thus a common
divisible multiple of \(K_T\) and \(K_{V_0^+}\) has the same
pullback to \(D\). The projection formula identifies the
relative section algebras. Since both canonical divisors
are relatively ample, relative Proj gives \(T\simeq V_0^+\)
over \(S_0\).

\proofstep{The type of the contraction}
The identification of \(h^+|_T\) determines the type of the
step near \(S_0\). In the divisorial case \(h^+|_T\) is the
identity over \(S_0\). Properness gives finiteness of \(h^+\)
near \(S_0\), hence an isomorphism by normality of \(\cS\).
For a flip, \(h^+\) is small by Lemma~\ref{lem:smallness}.
A horizontal exceptional divisor of \(h\) would meet \(V_0\)
in pure dimension \(n-1\), and its image would meet \(S_0\)
in dimension at most \(n-2\), contrary to smallness of \(h_0\).
The only vertical prime divisor meeting \(V_0\) is \(V_0\),
which dominates \(S_0\). Local finiteness and compactness
exclude the other vertical exceptional divisors after
shrinking \(U\).
\label{endproof:prop:centralmodel}
\end{proof}

The comparison divisors of the successive steps can now be
added on one resolution. Their restrictions to the nearby fibers
will enter the volume calculation.

\begin{corollary}[A common resolution over the punctured disk]\label{cor:punctured}
\auxbookmark{3}{Corollary}{A common resolution over the punctured disk}
Consider a finite sequence of steps as in
Proposition~\ref{prop:centralmodel}.
Then there is a resolution \eqref{eq:resolution} dominating
the main component of the product of the successive graphs
with the following properties.
\begin{assertions}
\item Over a neighborhood of a dense open subset of the
distinguished fiber all the maps are isomorphisms. Each step
contributes an effective comparison divisor on \(\cZ\).
Their sum is \(F\) in \eqref{eq:comparison-divisor}, and
each is exceptional over the final model.
\item After shrinking \(U\), over \(U\setminus\{s\}\) the blowup
centers are smooth over the base and the union of the comparison
and exceptional divisors has relative simple normal crossings.
\item For \(t\in U\setminus\{s\}\),
\((r_t)_*\cO_{Z_t}=\cO_{Y_t}\) and
\(R^j(r_t)_*\cO_{Z_t}=0\) for \(j>0\).
\end{assertions}
\end{corollary}

\begin{proof}
\proofanchor{cor:punctured}{Corollary}{4}
We need a resolution that dominates every step and whose
exceptional divisors are exceptional also on the moving fibers.

\proofstep{The graphs and their divisors}
Each graph is the component of
\(\cX^{(i)}\times_{\cS_i}\cX^{(i+1)}\) dominating the two
factors. Its projections are projective by base change and
closed immersion. The component \(\mathcal G\) of the iterated
product of these graphs containing the common isomorphism
locus is projective over both end spaces. This locus meets
\(X_s\) in a dense open set. Indeed the finitely many central
steps are bimeromorphic, and each arrow is an isomorphism near
the points of its central isomorphism locus by properness
and normality.

By elimination of indeterminacies on the smooth \(\cX_U\)
and principalization of ideals in the complex analytic category,
a sequence of blowups with smooth centers dominates \(\mathcal G\)
after shrinking about the compact fiber. More explicitly, a
relatively ample line bundle on \(\mathcal G\) over \(\cX_U\)
gives a relatively generated, relatively very ample power
near \(X_s\). Its direct image has rank one and is torsion free.
Its inclusion in its double dual, a line bundle on \(\cX_U\),
exhibits it as an ideal times a line bundle. Principalization
makes the pullback modulo torsion invertible. The corresponding
quotient defines the desired map to \(\mathcal G\), since the
map lands in its closed relative embedding on a dense open set.
Further smooth blowups resolve the union of the relevant divisors.
All centers can be kept away from a common dense open subset of
\(X_s\). The resulting map \(\cZ\to\mathcal G\) is projective
by its closed graph in \(\cZ\times_{\cX_U}\mathcal G\).
Consequently \(r\) is projective as well.

Lemma~\ref{lem:jac} adds the pullbacks of the comparison divisors,
each effective and exceptional over its positive side by
Lemma~\ref{lem:smallness}. Each prime divisor of the final space
has a strict transform of codimension one on every preceding
space, since none of the steps extracts a divisor.
Thus each comparison divisor and each \(\mu\)-exceptional
divisor is \(r\)-exceptional.

\proofstep{Restriction over the punctured disk}
The distinguished fiber \(Y_s\) is terminal, hence normal with
rational singularities, and K\"ahler. Openness of normality for
proper flat families and \cite[Proposition~5]{Nam} give normal
K\"ahler fibers after shrinking. For the resolution, its blowup
centers and all the smooth closed intersections
of components of the resolved divisor, the critical value sets
are discrete by properness and generic smoothness. Vertical
components add only discrete sets of values. Shrinking \(U\)
makes \(s\) the only possible exceptional value. Each \(Z_t\)
for \(t\ne s\) is then a sequence of smooth blowups of \(X_t\)
and is compact K\"ahler. The common isomorphism locus meets
each nearby fiber, so both projections are modifications.
For any horizontal exceptional prime \(A\), its image under \(r\)
has dimension at most \(n-1\) and dominates \(U\).
Each fiber of that image has dimension at most \(n-2\), since
a base parameter cuts a Cartier divisor on the irreducible
image. This proves the asserted fiberwise exceptionality.

\proofstep{The direct images on a fiber}
The canonical singularities of \(\cY\) are rational, so
\(r_*\cO_\cZ=\cO_\cY\) and \(R^j r_*\cO_\cZ=0\) for \(j>0\).
For \(t_0\ne s\) the exact sequence
\[
 0\longrightarrow\cO_\cZ\xrightarrow{\,t-t_0\,}\cO_\cZ
      \longrightarrow\cO_{Z_{t_0}}\longrightarrow0
\]
gives \textup{(iii)} upon applying \(Rr_*\). In particular
\(Y_{t_0}\) has rational singularities.
\label{endproof:cor:punctured}
\end{proof}

\subsection{Transport and the choice of a ray}

We return to \(X^{(0)}=X_s\) to choose the contractions by
scaling. To transport classes by \eqref{eq:transport}, we first
determine which classes on a resolution descend to the target.
We work on the full second cohomology group so that the resulting
linear maps can be compared under the marking.

Let \(W\) be a common resolution of the first \(j\) steps, with maps
\(p_i\colon W\to X^{(i)}\), \(0\le i\le j\), where
\(\mu=p_0\) is a sequence of blowups with smooth centers.
Use \(F_i=p_i^*K_{X^{(i)}}-p_{i+1}^*K_{X^{(i+1)}}\) in the
sense of Lemma~\ref{lem:jac}. The Hodge type of a class on
\(X^{(i)}\) can be checked after pullback by \(p_i\).

\begin{lemma}[Descent in degree two]\label{lem:degree-two}
\auxbookmark{3}{Lemma}{Descent in degree two}
For the contraction \(h_i\colon X^{(i)}\to S_i\) in
\eqref{eq:steps}, let \(C_i\) span the contracted ray.
Then
\begin{assertions}
\item \(h_i^*\colon H^2(S_i,\R)\to H^2(X^{(i)},\R)\)
is injective with image
\(\{u:u\cdot C_i=0\}\). The pullback from
\(H^{1,1}_{\BC}(S_i,\R)\) identifies it with the subspace of
\(H^{1,1}_{\BC}(X^{(i)},\R)\) annihilating \(C_i\).
\item The maps in \eqref{eq:transport} exist over \(\Q\) and
are unique. One has \(T_i k=k_i\), and \(T_i\) preserves types.
In particular \((c_i)_\C(F_s^2)=0\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:degree-two}{Lemma}{4}
For descent in degree two we need to test a single curve
even when the class has a nonzero \((2,0)\) component.

\proofstep{The vertical curves}
The fibers of \(h_i\) are connected. Terminal singularities
are rational, and relative vanishing for the \(K\)-negative
contraction gives \(R^jh_{i*}\cO_{X^{(i)}}=0\) for \(j>0\).
The target is normal and has rational singularities by
composition with a resolution. Since \(X^{(i)}\) is compact
K\"ahler, \cite[Lemma~2.37]{HX} gives injectivity for both
pullbacks and identifies the images by vanishing on all
contracted curves.

To reduce to \(C_i\), we pull a real class back to a K\"ahler
resolution. Its \((2,0)+(0,2)\) part descends by
\cite[proof of Proposition~5]{Nam} and pairs trivially
with every curve. The remaining class lies in
\(\ker[H^2(X^{(i)},\R)\to H^2(X^{(i)},\cO_{X^{(i)}})]\),
the real Bott--Chern subspace. Indeed, the sequence of real
constants, holomorphic functions and pluriharmonic functions
identifies this kernel with the image of \(H^1\) of the
pluriharmonic sheaf. Injectivity follows from the surjection
\(H^1(X^{(i)},\R)\to H^1(X^{(i)},\cO_{X^{(i)}})\), obtained
on a resolution by rationality and Hodge decomposition.
On the Bott--Chern subspace all contracted curves act by
positive multiples of evaluation on \(C_i\).

\proofstep{Rationality and Hodge types}
Since \(k_i\cdot C_i<0\), the formula for \(c_i(a)\)
in \eqref{eq:transport} gives
\((T_i a-c_i(a)k_i)\cdot C_i=0\).
Thus \(\gamma_i(a)\) exists uniquely. For rational \(a\) the
equation has rational coefficients, so its unique solution
is rational. Induction in \eqref{eq:transport} gives
\(c_i(k)=1,\ \gamma_i(k)=0,\ T_{i+1}k=k_{i+1}\).

For \(a\) of type \((1,1)\), descent in Bott--Chern cohomology
preserves the type. For \(a\) of type \((2,0)\) or \((0,2)\)
the induction hypothesis gives \(c_i(a)=0\).
On a common resolution the pullbacks of \(T_i a\) and
\(T_{i+1}a\) then agree, proving preservation of type and the
vanishing on \(F_s^2\).
\label{endproof:lem:degree-two}
\end{proof}

On a common resolution the two pullbacks from \(S_i\) agree.
Thus only the canonical terms in \eqref{eq:transport} contribute
to the difference between the pullbacks from successive models.

\begin{proposition}[Transport on a common resolution]\label{prop:transport}
\auxbookmark{3}{Proposition}{Transport on a common resolution}
Use a common resolution \(W\) of the first \(j\) steps,
\(0\le j\le N_0\).
Then the following hold.
\begin{assertions}
\item For each \(i<j\), \(F_i\) is effective and \(p_j\)-exceptional.
For \(a\in V\),
\begin{equation}\label{eq:fixed-transfer}
    \mu^*a-p_j^*T_ja=\sum_{i<j}c_i(a)\cl(F_i).
\end{equation}
\item The map
\(T_j\colon E_s\to H^{1,1}_{\BC}(X^{(j)},\R)\)
is onto. On \(E_s\) it agrees with the pushforward of
\(\mu^*a\) by \(p_j\).
\item For the steps of the scaling program the threshold
class on either side has the same pullback to \(W\).
The coefficient identities \eqref{eq:normal-coeffs} hold
for every step performed.
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:transport}{Proposition}{4}
The comparison of canonical divisors controls the transport
of every degree-two class. For surjectivity we must also account
for the classes added by the blowups of \(X_s\).

\proofstep{Comparison on the graph}
The projections of \(W\) to the successive models can be taken
projective by the graph construction of
Corollary~\ref{cor:punctured} on the fixed fiber. All divisor
comparisons are preserved on higher resolutions.
For \(d_i=h_i p_i=h_i^+p_{i+1}\), the models agree near a
general point of each prime divisor on the positive side, since
\(h_i^+\) is small or an isomorphism. Thus \(F_i\) is
\(p_{i+1}\)-exceptional. For every \(d_i\)-contracted curve \(C\),
\[
 -F_i\cdot C=(-k_i)\cdot(p_i)_*C+
                     k_{i+1}\cdot(p_{i+1})_*C\ge0.
\]
The negativity lemma \cite[\S11]{Fujino} gives \(F_i\ge0\).
No later step extracts a divisor, so \(F_i\) is \(p_j\)-exceptional.
The two pullbacks of \(\gamma_i(a)\) in \eqref{eq:transport}
are both \(d_i^*\gamma_i(a)\). Hence
\[
 p_i^*T_i a-p_{i+1}^*T_{i+1}a=c_i(a)\cl(F_i).
\]
Summing gives \eqref{eq:fixed-transfer}. For \(a\in E_s\)
the identity holds in Bott--Chern cohomology on \(W\).
On pushing forward currents by \(p_j\), each \([F_i]\)
vanishes and the pullback of a form representing \(T_j a\)
pushes forward to the original form. This gives the claimed
description of \(T_j\).

\proofstep{Surjectivity}
For \(u\in H^{1,1}_{\BC}(X^{(j)},\R)\), the degree-two
decomposition for successive smooth blowups gives
\[
 p_j^*u=\mu^*a+\sum_A d_A\cl(A),\qquad a\in E_s,
\]
where the \(A\) are \(\mu\)-exceptional prime divisors.
Each \(A\) is also \(p_j\)-exceptional. By \eqref{eq:fixed-transfer}
the class \(p_j^*(u-T_j a)\) is represented by a
\(p_j\)-exceptional real divisor. Both signs of this divisor
are \(p_j\)-nef. Negativity with both signs makes the divisor
zero, and injectivity of \(p_j^*\) \cite[Lemma~2.37]{HX}
gives \(u=T_j a\).

\proofstep{The threshold}
For a step at \(\lambda_i>0\), the equality
\((k_i+\lambda_i T_i \kappa_*)\cdot C_i=0\) gives
\(1+\lambda_i c_i(\kappa_*)=0\). Lemma~\ref{lem:degree-two}
gives \(c_i(k)=1\), proving \eqref{eq:normal-coeffs}.
The one-step comparison for \(a=k+\lambda_i \kappa_*\) now
has zero right hand side.
\label{endproof:prop:transport}
\end{proof}

To locate the next extremal ray we apply the cone theorem to a
generalized pair. We put \(\kappa_i=T_i \kappa_*\) and \(D_i(u)=k_i+u \kappa_i\).
The nef part of the generalized pair is specified on
the original smooth model by \(u \kappa_*\). On \(W\) it is
\(u\mu^*\kappa_*\). Its trace on \(X^{(i)}\) is \(u \kappa_i\).
The generalized boundary on \(W\) is the divisor \(B_W(u)\)
in the pullback formula for \(D_i(u)\), with canonical term
\(K_W\) and this nef part. Generalized klt means that the
coefficients of the generalized boundary on every sufficiently
high resolution are less than one. We write
\(\overline{\mathrm{NA}}(X^{(i)})\) for the closed cone of
numerical classes of positive closed currents of bidimension
\((1,1)\).

\begin{lemma}[The nef part on the original model]\label{lem:nef-part}
\auxbookmark{3}{Lemma}{The nef part on the original model}
Suppose that
\begin{assumptions}
\item \(k\) is pseudoeffective on \(X_s\),
\item the first \(i\) thresholds are positive and
\(0<u\le\lambda_{i-1}\), with the initial convention
\(\lambda_{-1}=M_0\).
\end{assumptions}
Then
\begin{assertions}
\item \(k_i\) is pseudoeffective, and \(\kappa_i,D_i(u)\) are big,
\item the generalized boundary is given by
\[
 B_W(u)=-(K_W-\mu^*K_{X_s})
              -\sum_{a<i}(1-u/\lambda_a)F_a\le0 ,
\]
also on every higher resolution. The resulting pair is
generalized klt.
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:nef-part}{Lemma}{4}
The nef part is specified on \(X_s\). Its trace \(u \kappa_i\)
on \(X^{(i)}\) need not be nef, so the discrepancies must
be computed on \(W\).

\proofstep{Positivity of the traces}
Proposition~\ref{prop:transport} identifies \(k_i,\kappa_i\) with
the pushforwards by \(p_i\) of \(\mu^*k,\mu^*\kappa_*\).
The first class admits a positive current. The second admits
a K\"ahler current, since \(\mu\) is a composition of blowups
and \(\kappa_*\) is K\"ahler. Pushforward preserves these properties
for the Bott--Chern traces
\cite[Definition~2.8 and Remark~2.9]{HX}. Hence \(k_i\) is
pseudoeffective, \(\kappa_i\) is big, and so is \(k_i+u \kappa_i\).

\proofstep{From classes to coefficients}
The identities \eqref{eq:fixed-transfer} and
\eqref{eq:normal-coeffs} give
\[
 \mu^*(k+u \kappa_*)-p_i^*D_i(u)
       =\sum_{a<i}(1-u/\lambda_a)\cl(F_a).
\]
Subtracting the canonical term on \(W\) and \(u\mu^*\kappa_*\)
gives the class of the asserted boundary. All divisors in
the formula are \(p_i\)-exceptional since no step extracts
a divisor. An exceptional real divisor with zero class
vanishes by the negativity lemma applied with both signs.
Thus the equality holds coefficient by coefficient.
Since \(K_W-\mu^*K_{X_s}\ge0\) and
\(\lambda_a\ge\lambda_{i-1}\ge u\) for \(a<i\),
all coefficients are nonpositive. The same calculation applies
on every higher resolution, proving the generalized klt assertion.
\label{endproof:lem:nef-part}
\end{proof}

For \(0<u<\lambda_i\), the cone theorem gives a finite set of
\(D_i(u)\)-negative rays. At least one of these rays must have
degree zero for the threshold class \(D_i(\lambda_i)\).

\begin{lemma}[Finitely many rays below the threshold]\label{lem:threshold-cone}
\auxbookmark{3}{Lemma}{Finitely many rays below the threshold}
Write
\(\mathscr C=\overline{\mathrm{NA}}(X^{(i)})\) and
\(\mathscr C_u=\{z\in\mathscr C:D_i(u)\cdot z\ge0\}\).
In the setting of Lemma~\ref{lem:nef-part}, suppose that
\begin{assumptions}
\item \(D_i(\lambda_{i-1})\) is nef,
\item \(0<u<\lambda_i\le\lambda_{i-1}\).
\end{assumptions}
Then
\begin{assertions}
\item there are finitely many \(D_i(u)\)-negative extremal
rays \(R_1,\ldots,R_h\), each spanned by a rational curve, with
\(\mathscr C=\mathscr C_u+\sum_{\alpha=1}^h R_\alpha\),
\item \(D_i(v)\) is nonnegative on \(\mathscr C_u\) for
\(u\le v\le\lambda_{i-1}\), and
\(D_i(\lambda_i)\cdot R_\alpha=0\) for at least one \(\alpha\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:threshold-cone}{Lemma}{4}
The point of choosing \(u<\lambda_i\) is that the nef
threshold can be tested on a finite set.
Lemma~\ref{lem:nef-part} gives a generalized klt pair with
big trace \(u \kappa_i\). The cone theorem \cite[Theorem~1.3]{HX}
writes \(\mathscr C\) as the sum of \(\mathscr C_u\) and
finitely many rays of rational curves. For a K\"ahler class
\(\omega_i\), the slice \(\mathscr C\cap\{\omega_i\cdot z=1\}\)
is compact by strict positivity on \(\mathscr C\setminus\{0\}\).
It is the convex hull of the corresponding slice of \(\mathscr C_u\)
and the normalized curve classes. Every extreme point outside
\(\mathscr C_u\) is one of those classes. The extreme points
generate the slice by convex hull, proving \textup{(i)}.

For \(L=\lambda_{i-1}\) and \(z\in\mathscr C_u\),
\[
 D_i(v)\cdot z=
 \frac{L-v}{L-u}D_i(u)\cdot z+
 \frac{v-u}{L-u}D_i(L)\cdot z\ge0\qquad(u\le v\le L).
\]
If \(D_i(\lambda_i)\) were positive on every \(R_\alpha\),
finiteness would give the same positivity at some
\(v\in(u,\lambda_i)\). Then \(D_i(v)\) would be nef by
\textup{(i)} and nef cone duality, contradicting minimality.
\label{endproof:lem:threshold-cone}
\end{proof}

The sign of \(D_i(u)\) on such a ray determines the sign of
the canonical class. To continue the scaling program, we also
need the threshold class to remain nef after the step.

\begin{proposition}[A ray at a positive threshold]\label{prop:threshold}
\auxbookmark{3}{Proposition}{A ray at a positive threshold}
Assume that
\begin{assumptions}
\item \(k\) is pseudoeffective and \(D_i(\lambda_{i-1})\)
is nef,
\item \(0<u<\lambda_i\le\lambda_{i-1}\).
\end{assumptions}
Then
\begin{assertions}
\item There is a rational curve spanning an extremal ray
\(R\subset\overline{\mathrm{NA}}(X^{(i)})\) with
\[
  D_i(u)\cdot R<0,\qquad D_i(\lambda_i)\cdot R=0,\qquad
              \kappa_i\cdot R>0,\qquad k_i\cdot R<0 .
\]
\item The contraction of \(R\) is bimeromorphic and projective,
with \(-K_{X^{(i)}}\) relatively ample. The next model is
terminal, strongly \(\Q\)-factorial and compact K\"ahler.
\item \(D_i(\lambda_i)\) descends to a nef class on \(S_i\)
whose pullback by \(h_i^+\) is \(D_{i+1}(\lambda_i)\).
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:threshold}{Proposition}{4}
The auxiliary generalized pair locates a ray. The contraction
itself belongs to the ordinary program for \(K_{X^{(i)}}\).

\proofstep{The sign of the canonical class}
By Lemma~\ref{lem:threshold-cone} some rational curve \(C_i\)
spans a \(D_i(u)\)-negative extremal ray \(R\) on which
\(D_i(\lambda_i)\) vanishes. Thus
\[
 \kappa_i\cdot C_i=\frac{-D_i(u)\cdot C_i}{\lambda_i-u}>0,
 \qquad k_i\cdot C_i=-\lambda_i \kappa_i\cdot C_i<0 .
\]
The argument allows \(\lambda_i=\lambda_{i-1}\).

\proofstep{Projectivity and the dimension of the target}
The space \(X^{(i)}\) is compact K\"ahler, terminal and strongly
\(\Q\)-factorial. For the ordinary pair \((X^{(i)},0)\),
the proof of \cite[Proposition~4.3]{HX} gives a nef supporting
class \(k_i+\omega_i\) for \(R\), with \(\omega_i\) K\"ahler.
With \(\omega_i\) as nef part, the generalized pair is klt
and its nef part is big. Thus \cite[Theorem~1.4 and
Proposition~4.3]{HX} give a strongly Moishezon contraction
\(h_i\) onto a normal
compact K\"ahler space \(S_i\) with rational singularities.
On every contracted curve, \(-k_i\) and \(\omega_i\) have
the same degree. Hence \cite[Lemma~2.39]{HX} gives relative
ampleness of \(-K_{X^{(i)}}\) and projectivity of \(h_i\).

By Lemma~\ref{lem:nef-part} the class \(k_i\) contains a
positive current. If \(\dim S_i<n\), the local potentials
of this current restrict to a resolution \(H\) of a general
positive-dimensional fiber component. Indeed one can choose
a component meeting the submersion locus at a point of finite
potential, since the polar set has measure zero. Its pullback
class \(\xi\) on \(H\) is then pseudoeffective. The class
\(-\xi\) pulls back from an ample class on the fiber
component, so it has a smooth semipositive representative
with positive top integral. For \(d=\dim H>0\) this gives
\[
        0\le \xi\cdot(-\xi)^{d-1}=-(-\xi)^d<0 .
\]
Connected fibers and normality of \(S_i\) now give
bimeromorphicity.

\proofstep{The next model}
For a divisorial contraction \(X^{(i+1)}=S_i\). In the small
case \cite[Theorem~1.14]{Fujino} gives the projective flip
with \(K_{X^{(i+1)}}\) relatively ample. In both cases the
next model is strongly \(\Q\)-factorial by
\cite[Proposition~4.3]{HX} and compact K\"ahler by
projectivity over \(S_i\).

On a common resolution the negativity argument of
Proposition~\ref{prop:transport} uses only relative ampleness
and the absence of extracted divisors, so \(F_i\ge0\) before
we check terminality. If \(A\) is the strict transform of a
prime divisor contracted by \(h_i\), then
\(\operatorname{ord}_A F_i>0\). Otherwise a general point of
\(A\) lies outside \(\supp F_i\) in the isomorphism locus of
\(p_i\). Cutting the projective fiber of \(h_i p_i|_A\)
through this point gives a curve \(C\) with \(\dim p_i(C)=1\)
and \(F_i\cdot C\ge0\), contrary to relative ampleness.
For every prime \(E\) exceptional over \(X^{(i+1)}\),
on a resolution containing \(E\) we have
\[
 A(E,X^{(i+1)},0)=A(E,X^{(i)},0)+\operatorname{ord}_E F_i .
\]
The first term exceeds one if \(E\) is exceptional over
\(X^{(i)}\). Otherwise it equals one and the second term is
strictly positive. This proves terminality.

\proofstep{Descent at the threshold}
By Lemma~\ref{lem:degree-two}, \(D_i(\lambda_i)=h_i^*\delta\)
for a Bott--Chern class \(\delta\) on \(S_i\). Nefness descends
under \(h_i\) \cite[discussion following Definition~2.12]{HX}.
Since \(c_i(k+\lambda_i \kappa_*)=0\), \eqref{eq:transport} gives
\(D_{i+1}(\lambda_i)=(h_i^+)^*\delta\), which is nef.
\label{endproof:prop:threshold}
\end{proof}

On a fixed fiber, the models for \(k\) and \(k+\eps_* \kappa_*\)
arise by stopping the same program at different values of the
scaling parameter.

\begin{corollary}[Two stopping rules]\label{cor:stopping}
\auxbookmark{3}{Corollary}{Two stopping rules}
Suppose that
\begin{assumptions}
\item \(k\) is pseudoeffective on \(X_s\),
\item \(\kappa_*\) is K\"ahler and \(M_0>0\) is chosen so that
\(k+M_0 \kappa_*\) is K\"ahler.
\end{assumptions}
Then
\begin{assertions}
\item Running the program to the first zero threshold gives a
finite sequence with nef canonical class on the last model.
\item For \(0<\eps_*<M_0\), let \(N_0\) be the number of steps with
\(\lambda_i>\eps_*\). The class \(D_{N_0}(\eps_*)\) is nef and big,
and \(c_i(k+\eps_*\kappa_*)>0\) for \(i<N_0\). Equality of the next
threshold with \(\eps_*\) requires no additional step.
\end{assertions}
\end{corollary}

\begin{proof}
\proofanchor{cor:stopping}{Corollary}{4}
The initial scaling class is \(M_0\kappa_*\). At each positive
threshold Proposition~\ref{prop:threshold} gives a further
\(K\)-negative step with \(D_{i+1}(\lambda_i)\) nef.
Proposition~\ref{prop:transport} identifies the transformed
scaling class with \(M_0 \kappa_{i+1}\). This is the ordinary
program with scaling, with parameters \(\lambda_i/M_0\).
The initial space is smooth compact K\"ahler and strongly
\(\Q\)-factorial, the pair with zero rational boundary is klt,
and \(k+M_0 \kappa_*\) is K\"ahler. Termination
\cite[Theorem~1.1]{HW} excludes an infinite sequence. Since
every positive threshold admits a bimeromorphic step, a zero
threshold must occur. At this index \(k_i\) is nef.

For \(0<\eps_*<M_0\), the first index \(N_0\) with
\(\lambda_{N_0}\le\eps_*\) satisfies
\[
 \lambda_{N_0}\le\eps_*<\lambda_{N_0-1}.
\]
Both endpoint classes are nef on \(X^{(N_0)}\), so convexity
gives nefness at \(\eps_*\), including equality at the lower
endpoint. Bigness follows from Lemma~\ref{lem:nef-part}, and
\eqref{eq:normal-coeffs} gives
\(c_i(k+\eps_* \kappa_*)=1-\eps_*/\lambda_i>0\) for \(i<N_0\).
The convention \(\lambda_{-1}=M_0\) includes \(N_0=0\).
\label{endproof:cor:stopping}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite}]
\proofanchor{thm:finite}{Theorem}{3}
We first deform the given finite sequence. The choice of a
sequence ending in a nef model can be made entirely on \(X_s\).

\proofstep{Induction at the distinguished fiber}
Since the total space \(\cX\) is smooth and \(X_s\) is a smooth
Cartier divisor, the pair \((\cX,X_s)\) is plt. Adjunction gives
\(K_{\cX/\Delta}|_{X_s}=K_{X_s}\).
Suppose the first \(i\) steps have been deformed, with
canonical total space \(\cX^{(i)}\), plt pair
\((\cX^{(i)},X^{(i)})\) and
\(K_{\cX^{(i)}/U}|_{X^{(i)}}=K_{X^{(i)}}\).
The prescribed contraction \(h_i\) is projective and
\(-K_{X^{(i)}}\) is relatively ample by the supporting class
argument in Proposition~\ref{prop:threshold}, which uses only
negativity of the extremal ray. Normality of the target and
bimeromorphicity give \((h_i)_*\cO_{X^{(i)}}=\cO_{S_i}\).

Proposition~\ref{prop:twoarrows} gives the two relative maps
with canonical positive side. Lemma~\ref{lem:smallness} and
Proposition~\ref{prop:centralmodel} identify the new fiber over
\(s\) with the prescribed \(X^{(i+1)}\) over \(S_i\).
They give flatness, the plt condition and adjunction for the
next step. Since the sequence is finite, one disk suffices.

\proofstep{Comparison of the ends}
Corollary~\ref{cor:punctured} gives the resolution with the
required projective projections, exceptionality and fiber
properties. Its comparison divisors sum to \(F\) by
Lemma~\ref{lem:jac}, giving \eqref{eq:comparison-divisor}.
For the empty sequence both projections are identities and
\(F=0\).

Finally, if \(k\) is pseudoeffective on \(X_s\),
Corollary~\ref{cor:stopping}\textup{(i)} supplies a finite
sequence with \(K_{X^{(N_0)}}\) nef. The deformation just
constructed has \(Y_s=X^{(N_0)}\), proving \textup{(v)}.
\label{endproof:thm:finite}
\end{proof}

\subsection{The rational hyperplanes and the varying target}

If the nef and big class on the last model fails to be K\"ahler,
a curve of degree zero gives a rational functional. For its
kernel to be a wall as in \eqref{eq:wall}, the functional must
annihilate \(F_t^2\) for every \(t\) in the disk.

For \(\ell\in V_\Q^\vee\setminus\{0\}\) let
\(Z(\ell)=\{t\in\Delta:\ell_\C|_{F_t^2}=0\}\) and put
\[
      \Sigma_0=\bigcup_{\ell\notin\mathscr R,\ \ell\ne0}Z(\ell),
                \qquad \ell\in V_\Q^\vee .
\]

\begin{proposition}[A null curve and its functional]\label{prop:nullcurve}
\auxbookmark{3}{Proposition}{A null curve and its functional}
Assume that
\begin{assumptions}
\item \(s\notin\Sigma_0\) and \(k\) is pseudoeffective on \(X_s\),
\item the program for \(\alpha=k+\eps_*\kappa_*\) stops at \(X^{(N_0)}\)
as in Corollary~\ref{cor:stopping}\textup{(ii)}.
\end{assumptions}
Then
\begin{assertions}
\item All \(c_i\), \(i<N_0\), belong to \(\mathscr R\).
The set \(\Sigma_0\) is at most countable and is independent
of \(\kappa_*,\eps_*\).
\item If \(T_{N_0}\alpha\) is not K\"ahler, there exists a rational
curve \(C\subset X^{(N_0)}\) such that
\[
  \ell_C\colon V_\Q\to\Q,\qquad
       a\longmapsto T_{N_0} a\cdot C,\qquad
  \ell_C\in\mathscr R,\qquad\ell_C(\alpha)=0 .
\]
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:nullcurve}{Proposition}{4}
The period map detects which rational functionals can occur
on an arbitrary fiber outside a single countable set.

\proofstep{A simultaneous exceptional set}
A rational functional \(\ell\ne0\) restricts to a holomorphic
section of \((F^2)^\vee\) on the disk, since \(F^2\) is a
holomorphic subbundle of the flat bundle in the marking.
Its zero set is discrete unless the section vanishes identically.
In the latter case reality gives vanishing also on
\(\overline{F^2}\), so \(\ell\in\mathscr R\).
The space \(V_\Q^\vee\) is countable. Thus \(\Sigma_0\) is
countable and depends only on the marked variation in degree two.
In particular every nonzero rational functional annihilating
\(F_s^2\) belongs to \(\mathscr R\) when \(s\notin\Sigma_0\).
Lemma~\ref{lem:degree-two} applies this observation to each
\(c_i\), since \(c_i(k)=1\).

\proofstep{A functional from the last model}
The class \(T_{N_0}\alpha=D_{N_0}(\eps_*)\) is nef and big
by Corollary~\ref{cor:stopping}. Lemma~\ref{lem:nef-part}
gives the generalized klt pair with nef part determined by
\(\eps_* \kappa_*\) on the original model. Its trace is big.
Consequently \cite[Theorem~1.7]{HX} implies that failure of
the K\"ahler property gives a rational curve \(C\) of degree
zero for \(T_{N_0}\alpha\). The functional
\(a\mapsto T_{N_0}a\cdot C\) is rational and annihilates
\(F_s^2\) by Lemma~\ref{lem:degree-two}. To prove it is nonzero,
take a K\"ahler class \(\omega\) on \(X^{(N_0)}\).
Proposition~\ref{prop:transport} gives \(a\in E_s\) with
\(T_{N_0}a=\omega\), hence \(\ell_C(a)=\omega\cdot C>0\).
The first part of the proof gives \(\ell_C\in\mathscr R\).
\label{endproof:prop:nullcurve}
\end{proof}

We next lift the cohomological identity \eqref{eq:fixed-transfer}
from the distinguished fiber to the total space \(\cZ\) of the
resolution.

\begin{lemma}[Extension of the cohomological identities]\label{lem:classlift}
\auxbookmark{3}{Lemma}{Extension of the cohomological identities}
Let \eqref{eq:resolution} be the common resolution of the
successive graphs in Corollary~\ref{cor:punctured} for the
sequence of Theorem~\ref{thm:finite} stopped at \(X^{(N_0)}\).
Write \(F_i\) for the relative comparison divisor of step \(i\).
Then, after shrinking the disk \(U\) about \(s\),
\begin{assertions}
\item the maps \(T_i,\gamma_i\) admit rational linear lifts to
\(H^2(\cX^{(i)},\Q)\), \(H^2(\cS_i,\Q)\) satisfying
\eqref{eq:transport} with the original \(c_i\) and the relative
canonical classes,
\item with \(\widetilde T\colon V\to H^2(\cY,\R)\)
the real extension of the lift of \(T_{N_0}\) and \(\widetilde a\)
the flat lift of \(a\) on \(\cX_U\), one has
\[
 \mu^*\widetilde a=r^*\widetilde T a+
           \sum_{i<N_0}c_i(a)\cl(F_i)\quad\text{in }H^2(\cZ,\R).
\]
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:classlift}{Lemma}{4}
The coefficients \(c_i\) are computed on \(X_s\).
To keep them fixed over \(U\) we lift the linear identities
on cohomology without deforming the curves \(C_i\).

\proofstep{A single disk for all the relations}
For each structure morphism \(\pi\colon\cV\to U\) in the diagram,
proper base change gives
\[
 \varinjlim_{s\in U'\subset U}H^2(\pi^{-1}U',\Q)
       =(R^2\pi_*\Q)_s=H^2(V_s,\Q).
\]
A choice of lifts of rational bases gives linear sections
of restriction on all models and targets. For each canonical
class, the relative Chern class and its chosen lift agree
after shrinking, by adjunction and the same direct limit.
The class on \(\cX_U\) is the flat
lift. For each basis vector of \(V_\Q\), the differences in
the two pullback identities of \eqref{eq:transport} have zero
germ. Finitely many differences vanish on a single smaller
disk. This proves \textup{(i)} with each lift factoring through
the chosen linear section of restriction on the target space.

\proofstep{Cancellation of the target classes}
On a common resolution dominating the successive graphs
write \(p_i\) for its map to \(\cX^{(i)}\), and \(F_i\) for
the relative comparison divisor of step \(i\).
Both pullbacks of the lift of \(\gamma_i(a)\) coincide.
Consequently
\[
 p_i^*\widetilde T_i a-p_{i+1}^*\widetilde T_{i+1}a
       =c_i(a)\cl(F_i).
\]
Summation and real linearity give \textup{(ii)}.
The identity is preserved by further pullback by
Lemma~\ref{lem:jac}.
\label{endproof:lem:classlift}
\end{proof}

The next question is whether the lifted classes admit local
potentials on the fibers of the target. We choose the lift
\(\widetilde T\) in Lemma~\ref{lem:classlift}
to factor as \(\iota\circ T_{N_0}\), with
\(\iota\colon V_Y=H^2(Y_s,\R)\to H^2(\cY,\R)\).
The section \(\iota\) of restriction is obtained by lifting a
basis of \(V_Y\) in the proof of Lemma~\ref{lem:classlift}.
Let
\[
 \Lambda_t\colon (V_Y)_\C\longrightarrow H^2(Y_t,\cO_{Y_t})
\]
be the composite of \(\iota_\C\), restriction to \(Y_t\) and
the natural map from constant to holomorphic coefficients.

\begin{lemma}[The kernel on the target]\label{lem:targetkernel}
\auxbookmark{3}{Lemma}{The kernel on the target}
Let \(g\colon\cY=\cX^{(N_0)}\to U\) be as in
Lemma~\ref{lem:classlift}. Then, after shrinking \(U\),
\begin{assertions}
\item for every \(j\), \(R^j g_*\cO_\cY\simeq
(R^j f_*\cO_\cX)|_U\) is locally free, with fiber
\(H^j(Y_t,\cO_{Y_t})\) at \(t\),
\item the maps \(\Lambda_t\) form a holomorphic bundle map
\((V_Y)_\C\otimes\cO_U\to R^2g_*\cO_\cY\).
Their restrictions to \(V_Y\) are real-linearly surjective,
\item \(T_{N_0}(E_t)\subset V_Y\cap\ker\Lambda_t\) for every \(t\in U\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:targetkernel}{Lemma}{4}
The resolution \(\cZ\) may have a reducible fiber at \(s\).
We obtain base change from the direct images on \(U\), so
that no smoothness of \(Z_s\) is required.

\proofstep{The direct images}
Rationality of the singularities of the two total spaces gives
\(R\mu_*\cO_\cZ=\cO_{\cX_U}\) and \(Rr_*\cO_\cZ=\cO_\cY\).
The Leray spectral sequence identifies both direct images in
\textup{(i)} with \(R^j q_*\cO_\cZ\). The direct images for \(f\) are locally free
by constancy of the Hodge numbers and Grauert's theorem.
For \(t\in U\) put \(M^j=(R^jg_*\cO_\cY)_t\) and let \(z\)
be a coordinate vanishing at \(t\). By flatness, multiplication
by \(z\) on \(\cO_\cY\) is injective near \(Y_t\). The direct
image sequence gives
\[
 0\longrightarrow M^j/zM^j\longrightarrow H^j(Y_t,\cO_{Y_t})
   \longrightarrow\ker(z\colon M^{j+1}\to M^{j+1})\longrightarrow0 .
\]
The kernel vanishes by local freeness.

\proofstep{The real kernel}
Each lifted class gives a holomorphic section of
\(R^2g_*\cO_\cY\) by the coefficient map \(\C\to\cO_\cY\).
At \(s\) the real map is surjective by
\cite[proof of Proposition~5]{Nam}, since \(Y_s\) is compact
K\"ahler with rational singularities. Surjectivity is open
over \(\R\).

For \(a\in E_t\) and \(t\ne s\), restriction of
Lemma~\ref{lem:classlift}\textup{(ii)} to \(Z_t\) and passage to
\(H^2(Z_t,\cO_{Z_t})\) give \(r_t^*\Lambda_t(T_{N_0}a)=0\).
Both \(\mu_t^*a\) and the divisor classes have type \((1,1)\).
The map \(r_t^*\) is injective by rationality of \(Y_t\).
At \(t=s\) the assertion follows from type preservation in
Lemma~\ref{lem:degree-two}.
\label{endproof:lem:targetkernel}
\end{proof}

The vanishing of \(\Lambda_t\) on a class is a cohomological
condition on a single fiber. We need local potentials that vary
smoothly with both \(t\) and the class, even near a singular
point of the target.

\begin{proposition}[Smooth potentials on the target]\label{prop:target}
\auxbookmark{3}{Proposition}{Smooth potentials on the target}
Let \(B\) be an open ball in a finite dimensional real vector
space. Suppose that
\begin{assumptions}
\item \(g\colon\cY\to U\) and \(\Lambda_t\) are as in
Lemma~\ref{lem:targetkernel},
\item \(\beta\colon U\times B\to V_Y\) is smooth and
\(\Lambda_t\beta(t,v)=0\) for every \((t,v)\).
\end{assumptions}
Then, locally about any \((s,v_0)\), the following hold.
\begin{assertions}
\item There are smooth real potentials \(p_i(t,v,\cdot)\) in
local ambient embeddings of \(\cY\). Their differences on
each \(Y_t\) are pluriharmonic and
\(\cl(\ddc_{Y_t}p_i)=\iota_t^*\iota(\beta(t,v))\).
\item If \(\beta(s,v_0)\) is K\"ahler, the potentials can
be chosen strictly plurisubharmonic on the fibers throughout
a neighborhood of \((s,v_0)\).
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:target}{Proposition}{4}
To obtain smoothly varying potentials even on singular fibers
\(Y_t\), we represent \(\beta(t,v)\) by a cocycle on \(\cY\).
When \(\beta(s,v_0)\) is K\"ahler, a single correction will
make all the potentials strictly plurisubharmonic along the fibers.

\proofstep{A real cocycle}
To obtain pluriharmonic transition functions on every \(Y_t\),
we use the holomorphic bundle \(\ker\Lambda\).
Let \(u_j\) be locally constant real \v Cech two-cocycles on
\(\cY\) representing the lifts by \(\iota\) of a real basis
of \(V_Y\). For a local holomorphic frame
\(a_l(t)=(a_{lj}(t))_j\) of \(\ker\Lambda\), each cocycle
\(\sum_j a_{lj}(t)u_j\) represents zero in
\(H^2(\cY,\cO_\cY)\) by Leray over the Stein disk and
Lemma~\ref{lem:targetkernel}. After refinement there are
holomorphic one-cochains \(v_l\) with
\(\delta v_l=\sum_j a_{lj}(t)u_j\), where \(\delta\) is the
\v Cech differential. Writing \(\beta(t,v)=\sum_l d_l(t,v)a_l(t)\)
with smooth complex coefficients, set \(w=\sum_l d_l v_l\).
Since \(\beta(t,v)\) is real, \(\delta w\) is real. Hence
\(\operatorname{Im}w\) is a smooth one-cocycle, pluriharmonic
on the fibers. A partition of unity gives smooth real functions
\(p_i\) satisfying
\[
 p_j-p_i=4\pi\operatorname{Im}w_{ij},\qquad
 d^c_{Y_t}(p_j-p_i)=-2\pi d_{Y_t}\operatorname{Re}w_{ij}.
\]
Thus the real cocycle of the curvature forms is
\(2\pi\delta\operatorname{Re}w\), as required by our normalization.

\proofstep{Strict potentials in local embeddings}
When \(\beta(s,v_0)\) is K\"ahler, strict positivity can be
imposed on \(Y_s\) by comparing \(p_i(s,v_0,\cdot)\) with
strictly plurisubharmonic potentials \(k_i\) for
\(\beta(s,v_0)\). Injectivity of the Bott--Chern map on \(Y_s\)
gives, after refinement,
\[
       p_i(s,v_0,\cdot)+u_0=k_i+\operatorname{Im}g_i
\]
with \(u_0\) smooth and real on \(Y_s\) and \(g_i\) holomorphic
on the corresponding chart of \(Y_s\). The \(g_i\) extend
locally to holomorphic functions \(G_i\) in ambient charts.
For a strictly plurisubharmonic extension \(K_i\) of \(k_i\),
choose ambient coordinates whose first entries give a minimal
embedding of the germ of \(Y_s\). On the germ each remaining
coordinate is a holomorphic function of the first entries.
Adding the squared moduli of the differences between the
remaining coordinates and these functions preserves \(k_i\)
on \(Y_s\) and gives strict positivity in the extra directions.

\proofstep{Gluing the corrections}
To preserve strict positivity we glue
\(u_i=K_i+\operatorname{Im}G_i-p_i\) by a regularized maximum.
All \(u_i\) restrict to \(u_0\) on \(Y_s\) at \(v=v_0\).
Choose finitely many charts \(U_i'\Subset U_i\) with
\(Y_s\subset\bigcup_i U_i'\) and smooth cutoffs \(0\le\rho_i\le1\)
vanishing on \(U_i'\) and equal to one near \(\partial U_i\).
For small \(a>0\), each \(K_i-a\rho_i\) retains half the Levi
lower bound of \(K_i\). Near \((s,v_0)\) the \(U_i'\) cover
\(Y_t\) and \(|u_i-u_j|<a/10\) on \(Y_t\cap U_i\cap U_j\).

Let \(u\) be the maximum of the \(u_i-a\rho_i\) regularized
in each argument by an even probability kernel supported in
\((-a/10,a/10)\). Near \(\partial U_i\) a term from an inner
chart exceeds \(u_i-a\rho_i\) by more than \(a/2\), so the
\(i\)-th term drops out and \(u\) is globally smooth.
By translation invariance, \(p_i+u\) on \(Y_t\cap U_i\) is the
regularized maximum of the strictly plurisubharmonic functions
\(K_j-a\rho_j+\operatorname{Im}G_j+(p_i-p_j)\).
Convexity and monotonicity preserve strict positivity.
The global correction \(u\) leaves the class unchanged.
\label{endproof:prop:target}
\end{proof}

Strict positivity of the potentials persists on open sets in
the full parameter space. A countable selection of these sets
will allow us to discard the exceptional base values for all
the selected resolutions at once.

\begin{corollary}[Countably many simultaneous resolutions]\label{cor:countable}
\auxbookmark{3}{Corollary}{Countably many simultaneous resolutions}
Let \(\cP^\circ\) consist of the triples
\((s,\eps,\kappa)\in\cP\) satisfying the following conditions.
\begin{assumptions}
\item \(s\notin\Sigma_0\).
\item The class \(k\) is pseudoeffective on \(X_s\).
\item The class \(k+\eps \kappa\) lies outside every hyperplane in
\eqref{eq:wall}.
\end{assumptions}
Then
\begin{assertions}
\item There is a countable cover of \(\cP^\circ\) by open
sets \(\mathcal N_*\subset\cP\), each containing a designated
\((t_*,\eps_*,\kappa_*)\in\cP^\circ\).
On \(\mathcal N_*\) the diagram obtained from \(X_{t_*}\)
admits the potentials of Proposition~\ref{prop:target} for
\(\beta=T_{N_0}(k+\eps \kappa)\).
\item On \(\mathcal N_*\) the classes \(\pi_t \kappa_*\) have smooth
K\"ahler representatives and
\(c_i(\pi_t \kappa_*)=-1/\lambda_i\) for \(0\le i<N_0\).
\item Let \(\Sigma\) be the union of \(\Sigma_0\), all the
points \(t_*\), and the discrete sets of critical values over
the disks of the selected resolutions, their blowup centers
and the closed intersections of components of the resolved
divisors. Then \(\Sigma\) is at most
countable. Each \((s,\eps,\kappa)\in\cP^\circ\) with \(s\notin\Sigma\)
has a neighborhood as in Theorem~\ref{thm:walls}.
\end{assertions}
\end{corollary}

\begin{proof}
\proofanchor{cor:countable}{Corollary}{4}
The order of the choices matters. We construct the potentials
on an open neighborhood of the original parameter, including
its base point. After choosing a countable subcover we remove
the exceptional base values for simultaneous resolution.

\proofstep{An open neighborhood of the original parameter}
Fix \((t_*,\eps_*,\kappa_*)\in\cP^\circ\). With \(M_0>\eps_*\)
large enough, Corollary~\ref{cor:stopping}\textup{(ii)}
gives a finite sequence on \(X_{t_*}\) for which
\[
 c_i(k+\eps_*\kappa_*)>0\quad(i<N_0),\qquad
          T_{N_0}(k+\eps_*\kappa_*)\ \text{is nef and big}.
\]
Proposition~\ref{prop:nullcurve} puts all \(c_i\) in
\(\mathscr R\). It also gives the K\"ahler property of the
last class, since a null curve would put \(k+\eps_*\kappa_*\)
on a hyperplane in \eqref{eq:wall}.

Theorem~\ref{thm:finite} deforms this sequence over a disk
\(U_*\) about \(t_*\). With the lifts of
Lemma~\ref{lem:classlift} and a smooth trivialization of
\(E|_{U_*}\), the map
\[
 (t,\eps,\kappa)\longmapsto\beta(t,\eps,\kappa)=T_{N_0}(k+\eps \kappa)
                  \in H^2(Y_{t_*},\R)
\]
is smooth. Since \(k+\eps \kappa\in E_t\),
Lemma~\ref{lem:targetkernel} gives \(\Lambda_t\beta(t,\eps,\kappa)=0\).
Proposition~\ref{prop:target} gives strictly plurisubharmonic
fiber potentials on an open neighborhood \(\mathcal N_*\)
in \(\cP\). We may shrink \(\mathcal N_*\) so that the finitely
many strict inequalities \(c_i(k+\eps \kappa)>0\) persist.
This uses no local finiteness of the hyperplanes.

\proofstep{The original scaling direction}
The smooth section \(t\mapsto\pi_t \kappa_*\) has smooth harmonic
representatives \(\chi_t\) as in Section~\ref{sec:periods}.
At \(t_*\) any K\"ahler representative of \(\kappa_*\) equals
\(\chi_{t_*}+\ddc_{X_{t_*}}v_*\) by the
\(\partial\bar\partial\)-lemma. A smooth extension \(v\)
of \(v_*\) to \(\cX_{U_*}\) gives the K\"ahler forms
\(\chi_t+\ddc_{X_t}(v|_{X_t})\) after shrinking \(U_*\),
by compactness and openness of strict positivity.
Membership in \(\mathscr R\) and \eqref{eq:normal-coeffs} give
\[
 c_i(\pi_t \kappa_*)=c_i(\kappa_*)=-1/\lambda_i \qquad(i<N_0).
\]

\proofstep{Countable selection}
Since \(\cP\) is second countable, its subspace \(\cP^\circ\)
is Lindel\"of. A countable subcollection of the open sets
\(\mathcal N_*\) covers \(\cP^\circ\). For each selected
diagram, Corollary~\ref{cor:punctured} leaves at most a discrete
set of exceptional base values. Their union with the selected
centers and \(\Sigma_0\) is at most countable. If \(s\notin\Sigma\),
a selected neighborhood containing \((s,\eps,\kappa)\) admits the
simultaneous resolution on a disk about \(s\), since only the
exceptional values of this one diagram must be avoided.
The cohomological and intersection formulas on this disk
follow by restriction as detailed below.
\label{endproof:cor:countable}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:walls}]
\proofanchor{thm:walls}{Theorem}{3}
For a triple satisfying the hypotheses, Corollary~\ref{cor:countable}
supplies a selected neighborhood \(\mathcal N_*\) and a disk
\(U\) about \(s\) over which the chosen resolution is
simultaneous. We take \(\cU=\mathcal N_*\cap\cP|_U\).

\proofstep{Restriction of the comparison}
The space \(\cW=\cZ|_U\) and the restricted morphisms satisfy
\textup{(i)} by Corollary~\ref{cor:punctured}. The relative
comparison divisors \(F_i\) are effective. Their supports and
the exceptional divisors of \(\mu\) have relative simple normal
crossings and restrict to \(r_t\)-exceptional divisors.
Proposition~\ref{prop:nullcurve} at \(t_*\) gives
\(c_i\in\mathscr R\), proving \textup{(ii)}.

The lift \(\widetilde T=\iota\circ T_{N_0}\) restricted to
\(\cY|_U\) is linear on all of \(V\).
Lemma~\ref{lem:classlift}\textup{(ii)} restricted to \(W_t\)
gives \eqref{eq:class-id} simultaneously for all \(a\in V\).
In particular we can substitute \(a=k+\eps'\kappa'\) separately
at each \((t,\eps',\kappa')\in\cU\).

\proofstep{The positive part}
The potentials on \(\mathcal N_*\) give K\"ahler forms of
class \(\iota_t^*\widetilde T(k+\eps'\kappa')\), with all
\(c_i(k+\eps'\kappa')>0\). This proves \textup{(iv)}, and
\eqref{eq:class-id} gives the decomposition in \textup{(v)}.
For an \(r_t\)-exceptional prime divisor \(A\) one has
\(\dim r_t(A)\le n-2\), hence \((r_t)_*[A]=0\).
The projection formula gives
\[
 \cl(A)\cdot\cl(P_{t,\alpha})^{n-1}
  =\frac{1}{(2\pi)^{n-1}}\int_A
                      r_t^*\omega_{Y,t,\alpha}^{\,n-1}=0 .
\]
For \(N_0=0\) the divisor sum is empty. Second countability
again gives a countable subcover by the resulting open
neighborhoods \(\cU\).
\label{endproof:thm:walls}
\end{proof}

\section{Volumes and fiberwise Monge--Amp\`ere potentials}\label{sec:volume}

The volume of the perturbed canonical class determines the
normalization of the fiberwise Monge--Amp\`ere potentials.
We shall estimate its order of vanishing uniformly on very
general fibers and then compare the normalized potentials
with the weight of any prescribed pluricanonical form on
the central fiber.

\subsection{The exponent in the volume estimate}

Throughout this section \(X=X_0\) and \(P_{m_0}(X)>0\) for
some \(m_0\geq1\). After shrinking the disk we fix the
diagram \eqref{eq:resolution} at \(s=0\) with \(K_{Y_0}\) nef.
The same diagram will serve for all \(\eps\) and \(w\).
For \(t\in\Delta^*=\Delta\setminus\{0\}\) we write
\begin{equation}\label{eq:fixed-nef}
 \zeta_t=r_t^*c_1(K_{\cY/\Delta}|_{Y_t})\in H^{1,1}(Z_t,\R),
 \qquad  \mu_t^* k=\zeta_t+\cl(F_t).
\end{equation}
Here \(F_t=F|_{Z_t}\). The Chern class of the relative canonical
bundle is computed in an invertible reflexive power and divided
by its exponent.

Let \(Z\) be a compact K\"ahler manifold of dimension \(n\)
and \(J\) any K\"ahler class on \(Z\). The numerical dimension
of a nef class \(\zeta\in H^{1,1}(Z,\R)\) is
\[
 \nu(\zeta)=\max\{j\in\{0,\ldots,n\}:
                          \textstyle\int_Z\zeta^j J^{n-j}>0\}.
\]

For a pseudoeffective class \(\beta\) on \(Z\), we use the
volume
\[
 \Vol_Z(\beta)=\sup_{T}\frac{1}{(2\pi)^n}\int_Z(T_{\mathrm{ac}})^n ,
\]
where \(T\) runs through the closed positive \((1,1)\)-currents
with \(\cl(T)=\beta\), and \(T_{\mathrm{ac}}\) is the
absolutely continuous part of \(T\). The normalization gives
\(\Vol_Z(\beta)=\int_Z\beta^n\) for \(\beta\) nef. The volume is
invariant under pullback by a modification
\cite[Propositions~4.1 and~4.3]{Bou}.

\begin{theorem}[Uniform volume estimate]\label{thm:volume}
\resultbookmark{3}{Uniform volume estimate}
Assume that
\begin{assumptions}
\item the submersion \(f\colon\cX\to\Delta\) and the forms
\(\omega_t,\eta(t,w)\) are as in Section~\ref{sec:periods}
and satisfy \eqref{eq:comparison},
\item \(P_{m_0}(X)>0\) for some integer \(m_0\geq 1\),
\item \(K_{Y_0}\) is nef for the model \(g\colon\cY\to\Delta\)
in \eqref{eq:resolution} with \(s=0\).
\end{assumptions}
Then, after shrinking the disk, there exist a set
\(T\subset\Delta^*\) with at most countable complement in
\(\Delta\), an integer \(\nu\in\{0,\ldots,n\}\) and constants
\(c,C>0\) with the following properties.
\begin{assertions}
\item For every \(t\in T\), the class \(\zeta_t\) is nef,
\(\nu(\zeta_t)=\nu\), and \(K_{X_t}\) is pseudoeffective.
\item For every \(t\in T\), \(0<\eps\le1\) and \(|w|\le R\),
\(\alpha_\eps(t,w)\) is big and
\begin{equation}\label{eq:volume}
  c\,\eps^{\,n-\nu}\ \le\
  \Vol_{X_t}\bigl(\alpha_\eps(t,w)\bigr)\
                  \le\ C\,\eps^{\,n-\nu}.
\end{equation}
\end{assertions}
\end{theorem}\nopagebreak

The proof is given \hyperref[proof:thm:volume]{in~\S\ref*{proof:thm:volume}}.

Intersection numbers on a smooth fiber \(Z_t\) determine the
integer \(\nu\) in \eqref{eq:volume}. To compare these numbers
over \(\Delta^*\), we use the projected connection associated
with the proper holomorphic submersion
\(q\colon q^{-1}(\Delta^*)\to\Delta^*\), as in
\cite[Theorem~5.1]{DP}. No identification of \(\nu\) with a
Kodaira dimension is required.

\subsection{Normalization of the potentials}

We normalize the potentials so that the exponential of each
normalized potential has integral bounded above and away from
zero, uniformly in the parameters.

For a smooth closed real \((1,1)\)-form \(\xi\) on a compact
K\"ahler manifold \(Z\) write \(\PSH(Z,\xi)\) for the functions
that become plurisubharmonic after addition of a local potential
of \(\xi\) and are not identically \(-\infty\).
For a big class \(\cl(\xi)\) its envelope with obstacle zero is
\begin{equation}\label{eq:envelope}
 V_\xi=\left(\sup\{v\in\PSH(Z,\xi):v\leq0\}\right)^* .
\end{equation}
The star denotes upper semicontinuous regularization. A potential
has minimal singularities if it differs from \(V_\xi\) by a bounded
term, in the sense of two pointwise inequalities. We use the
non-pluripolar product of \cite{BEGZ}. In our normalization full
Monge--Amp\`ere mass means
\[
 \int_Z\big\langle(\xi+\ddc v)^n\big\rangle
                           =(2\pi)^n\Vol_Z(\cl(\xi)).
\]

Fix a smooth Hermitian metric \(h_*\) on \(K_{\cX/\Delta}\)
and set \(\theta=\ii\Theta_{h_*}(K_{\cX/\Delta})\).
In the relative frame \(dz=dz^1\wedge\cdots\wedge dz^n\)
put \(p_*=-\log|dz|_{h_*}^2\) and define
\[
 dV_z=\ii^{n^2}dz\wedge\overline{dz},\qquad
 dV_t=e^{p_*}dV_z,\qquad
 \xi_{t,\eps,w}=\theta|_{X_t}+\eps\eta(t,w).
\]
Here \(dV_t\) is a globally defined volume form on \(X_t\).
Whenever \(\alpha_\eps(t,w)\) is big, let
\(\varphi_{t,\eps,w}\in\PSH(X_t,\xi_{t,\eps,w})\) be the unique
solution of full mass to
\begin{equation}\label{eq:ma}
 \big\langle(\xi_{t,\eps,w}+\ddc_{X_t}\varphi_{t,\eps,w})^n
                  \big\rangle=e^{\varphi_{t,\eps,w}}\,dV_t .
\end{equation}
Here \(\ddc_{X_t}\) is the complex Hessian along the fiber.
The solution has minimal singularities
\cite[Theorem~6.1]{BEGZ}. For \(t\in T\) and \(y\in X_t\) set
\begin{equation}\label{eq:normalized}
       u_\eps(y,w)=\varphi_{t,\eps,w}(y)-(n-\nu)\log\eps .
\end{equation}

\subsection{The weight of a prescribed section}

For the lower bound on \(X\) it suffices to approach \(X\)
along a single choice of K\"ahler forms, namely \(\omega_t\).
For any \(T'\subset T\) with \(T\setminus T'\) at most countable,
we define \(U_0\colon\cX\to[-\infty,+\infty]\) by
\begin{equation}\label{eq:upper-zero}
 U_0(x)=
 \limsup_{\substack{\eps\downarrow0,\ y\to x\\ f(y)\in T'}}
                       u_\eps(y,0).
\end{equation}
The freedom to discard further points of the disk will be used in
Section~\ref{sec:limit}.

\begin{theorem}[Uniform bounds and restriction to the central fiber]\label{thm:central}
\resultbookmark{3}{Uniform bounds and restriction to the central fiber}
Let \(f\colon\cX\to\Delta\), \(g\colon\cY\to\Delta\) and
\(T\subset\Delta^*\) be as in Theorem~\ref{thm:volume}.
Let \(T'\) and \(U_0\) be as in \eqref{eq:upper-zero}.
Then the following hold.
\begin{assertions}
\item There is a constant \(C>0\) independent of
\(t\in T\), \(0<\eps\leq1\) and \(|w|\leq R\) such that
\begin{equation}\label{eq:uniform-potential}
        V_{\xi_{t,\eps,w}}-C\leq u_\eps(\,\cdot\,,w)|_{X_t}
                                                  \leq C .
\end{equation}
\item For each \(m\geq1\) and each nonzero
\(\sigma\in H^0(X,K_X^{\otimes m})\) there is a constant
\(C_\sigma\) such that
\begin{equation}\label{eq:central}
            U_0|_X\geq\frac1m\log|\sigma|_{h_*^{\otimes m}}^2
                       -C_\sigma .
\end{equation}
\end{assertions}
\end{theorem}\nopagebreak

The proof is given \hyperref[proof:thm:central]{at the end of this section}.

The envelope estimate \eqref{eq:uniform-potential} uses the uniform estimates for
Monge--Amp\`ere equations of Di Nezza, Guedj and Guenancia
\cite[Theorem~1.9]{DGG}. In \eqref{eq:central} the constant
\(C_\sigma\) may depend on the individual section \(\sigma\) on \(X\).

\subsection{Specialization of cycles on the resolution}

To deduce nefness of \(\zeta_t\) from nefness of \(K_{Y_0}\),
we specialize cycles to \(Z_0\). A closed form bounding their
volumes will allow us to do so even when \(Z_0\) is reducible.

Let \(I\) denote the complex structure on \(\cZ\). A real
two-form \(\gamma\) tames \(I\) on a subspace \(L\) if
\(\gamma(v,Iv)>0\) for every \(0\ne v\in L\).
A differentiable trivialization of \(f\) extends \(\omega_0\)
to a closed real two-form \(\sigma\) on \(\cX\).
The form \(\sigma\) need not have type \((1,1)\).
Let \(\beta_t\) be the transport of \(\cl(\omega_0)\) by
\(\nabla^{1,1}\) along the radius from \(0\) to \(t\).

\begin{lemma}[A closed form controlling cycle volumes]\label{lem:taming}
\auxbookmark{3}{Lemma}{A closed form controlling cycle volumes}
Let \(\mu\colon\cZ\to\cX\) be the sequence of blowups in
Theorem~\ref{thm:finite}\textup{(ii)}.
Then, after shrinking the disk, there exist an effective
\(\mu\)-exceptional Cartier divisor \(E\), a metric of curvature
\(\Theta_E\) on \(\cO_\cZ(E)\), and \(a>0\) with the following
properties.
\begin{assertions}
\item \(-E\) is relatively ample for \(\mu\), and
\(\mu^*\omega_t-a\Theta_E\) is positive on \(\ker dq\),
including at points of \(Z_0\). If \(\mu\) is an isomorphism
one may take \(E=0\).
\item \(\widetilde\sigma=\mu^*\sigma-a\Theta_E\) tames \(I\)
on \(\ker dq\). On every vertical complex \(p\)-plane,
\(1\le p\le n\), \(\widetilde\sigma^p\) dominates a fixed
positive multiple of the volume form of a background Hermitian
metric.
\item \(J_t=\mu_t^*\beta_t-a\cl(E_t)\) is K\"ahler for \(t\ne0\),
where \(E_t=E|_{Z_t}\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:taming}{Lemma}{4}
The volume estimate must hold even when the fiber is singular.
At a critical point \(z\) of \(q\) we therefore require a closed
form that tames every complex plane in \(\ker dq_z\).

\proofstep{A uniform choice of \(a\)}
For a blowup \(b\) with exceptional divisor \(F\), \(-F\) is
\(b\)-ample. If \(-E'\) is relatively ample for the preceding
composition, \(-F-mb^*E'\) is relatively ample for the new
composition for \(m\gg1\). Induction gives \(E\).
Relative projective embeddings give a metric with
\(-\Theta_E>0\) on \(\ker d\mu\). Local weights can be patched
using a partition of unity pulled back from \(\cX\), since its
vertical derivatives for \(\mu\) vanish. For an isomorphism the
trivial divisor and a flat metric suffice.

Besides \(\omega_t\), we need representatives \(\omega'_t\)
of \(\beta_t\) with \(\cl(\omega'_t)=\beta_t\) and
\(\omega'_0=\omega_0\). The harmonic representatives for
\(\omega_t\) have these properties and are positive after
shrinking the disk. Also \(\sigma\) tames the fibers of \(f\)
by continuity from \(X\). For \(r>0\) sufficiently small, the set
\[
 \{(z,v):z\in q^{-1}(\overline\Delta_r),\ |v|=1,\ dq_z(v)=0\}
\]
is compact. On a neighborhood of the subset \(d\mu_z(v)=0\)
we have \(-\Theta_E(v,Iv)>0\).
On the compact complement the pullbacks of
\(\omega_t,\omega'_t,\sigma\) evaluated on \((v,Iv)\) have
a common positive lower bound. Thus subtracting \(a\Theta_E\)
works for all three forms for one small \(a>0\).
In particular \(\mu_t^*\omega'_t-a\Theta_E|_{Z_t}\) is K\"ahler
and has normalized class \(J_t\) for \(t\ne0\).

\proofstep{The sign on a complex plane}
On a vertical complex \(p\)-plane \(L\) write
\(\widetilde\sigma|_L=\alpha+\beta\) with \(\alpha\) of type
\((1,1)\) and \(\beta\) of type \((2,0)+(0,2)\).
For \(0\le u\le1\),
\((\alpha+u\beta)(v,Iv)=\alpha(v,Iv)>0\) for \(v\ne0\).
Thus \((\alpha+u\beta)^p\) never vanishes and has the sign
of \(\alpha^p\). Compactness of the closed set of vertical
planes in the Grassmann bundle makes the bound uniform.
\label{endproof:lem:taming}
\end{proof}

The integral of \(\widetilde\sigma^p\) is constant on each
connected family of \(p\)-cycles. We use this observation
to control the components of the relative cycle space.

Write \(\mathscr C_p(\cZ/\Delta)\) for the relative Barlet
space of pairs \((t,V)\) in which \(V\) is a nonzero compact
effective \(p\)-cycle supported in \(Z_t\).
For a cycle \(V\) write \(\int_V\) for the sum of integrals
with its multiplicities. Put
\(\zeta=r^*c_1(K_{\cY/\Delta})\) on the total resolution.

\begin{proposition}[Specialization of mixed intersections]\label{prop:specialize}
\auxbookmark{3}{Proposition}{Specialization of mixed intersections}
For each \(1\le p\le n\) consider the natural projection
\(\mathscr C_p(\cZ/\Delta)\to\Delta\).
Then
\begin{assertions}
\item every irreducible component is proper over the disk,
and its image is a point or the entire disk,
\item outside an at most countable set of parameters including
\(0\), every irreducible \(p\)-dimensional subvariety
\(V\subset Z_t\) belongs to a component dominating \(\Delta\),
\item if \((t,V)\) and \((0,V_0)\) lie in the same irreducible
component of \(\mathscr C_p(\cZ/\Delta)\) and \(t\ne0\), then
for \(0\le j\le p\)
\begin{equation}\label{eq:specialization}
 \int_V\zeta_t^j J_t^{p-j}
   =\int_{V_0}\zeta^j(\mu^*\cl(\sigma)-a\cl(E))^{p-j}\ge0 .
\end{equation}
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:specialize}{Proposition}{4}
To specialize the intersection numbers to the possibly
reducible fiber \(Z_0\), we need a cycle over \(0\) and a
way to compare integrals without choosing a smooth family
of cycles. We use the argument of \cite[\S5]{DP} on \(\cZ\).

\proofstep{Properness of a component}
Properness of an irreducible component \(\mathscr B\) of
\(\mathscr C_p(\cZ/\Delta)\) follows from a uniform bound
on cycle volumes. For a fixed closed \(2p\)-form on \(\cZ\),
integration over cycles defines a continuous
function on \(\mathscr B\) with countable image, since it
factors through \(H_{2p}(\cZ,\mathbb Z)\). Hence the integral
is constant on \(\mathscr B\). For \(\widetilde\sigma^p\)
the constant is positive and bounds the volumes of the cycles
by Lemma~\ref{lem:taming}. Over a compact set \(K\subset\Delta\)
all supports lie in the compact set \(q^{-1}(K)\).
Bishop compactness gives a convergent subsequence of any
sequence over \(K\). The limit lies in the closed component
\(\mathscr B\) and is nonzero by constancy of the integral.
Thus \(\mathscr B\to\Delta\) is proper. Remmert's theorem
gives \textup{(i)}. The cycle space has a countable base
and locally only finitely many irreducible branches.
The point images for \(1\le p\le n\), together with \(0\),
form the exceptional set in \textup{(ii)}.

\proofstep{A polynomial along a radius}
On a component \(\mathscr B\) dominating \(\Delta\),
the variation of the integral in \eqref{eq:specialization}
comes entirely from \(\beta_t\). Indeed, the differentiable
trivialization gives closed forms on \(\cX\) representing
a flat basis. Expansion in this basis expresses the integral
as a polynomial \(P_j(\beta_t)\), whose coefficients are
integrals of fixed closed forms on \(\cZ\), hence constant
on \(\mathscr B\).

For \(s=\tau t\), \(0<\tau\le1\), take any \((s,V_s)\in\mathscr B\).
The derivative of \(P_j(\beta_{\tau t})\) with respect to \(\tau\)
can be evaluated on \(V_s\). Each term contains one factor
\(\mu_s^*\nabla_{\partial_\tau}\beta_{\tau t}\) of type
\((2,0)+(0,2)\). The other factors have type \((1,1)\).
Integration on a resolution of each component of \(V_s\)
therefore gives zero. Thus \(P_j(\beta_{\tau t})\) is constant
for \(0<\tau\le1\).

\proofstep{The central intersection}
As \(\tau\to0\), \(\beta_{\tau t}\to\cl(\omega_0)\), so continuity
of \(P_j\) gives the equality in \eqref{eq:specialization}.
For the sign, let \(\pi_D\colon\widetilde D\to D\) resolve
an irreducible component \(D\) of \(V_0\).
On \(\widetilde D\) the class \(\pi_D^*(\zeta|_D)\)
is the pullback of \(c_1(K_{Y_0})\) by \(r|_D\circ\pi_D\).
The other class is represented by the pullback of
\((\mu^*\omega_0-a\Theta_E)/(2\pi)\) from \(D\), which is
semipositive by Lemma~\ref{lem:taming}. Approximating the
nef class \(c_1(K_{Y_0})\) by K\"ahler classes on \(Y_0\)
gives a nonnegative integral on each \(\widetilde D\).
\label{endproof:prop:specialize}
\end{proof}

For a fixed \(t\) outside the exceptional set, the same
K\"ahler class \(J_t\) occurs in \eqref{eq:specialization}
for every subvariety of \(Z_t\). This is precisely what is
needed for the numerical criterion for nefness.

\begin{corollary}[Nefness on very general fibers]\label{cor:nef}
\auxbookmark{3}{Corollary}{Nefness on very general fibers}
Let \(t\) be outside the countable set of
Proposition~\ref{prop:specialize}. Then
\begin{assertions}
\item \(\zeta_t\) is nef on \(Z_t\),
\item \(k\) is pseudoeffective on \(X_t\) and
\(k+\eps \kappa\) is big for every \(\eps>0\) and \(\kappa\in\cK_t\).
\end{assertions}
\end{corollary}

\begin{proof}
\proofanchor{cor:nef}{Corollary}{4}
For each irreducible \(p\)-dimensional \(V\subset Z_t\), \(p>0\),
Proposition~\ref{prop:specialize} gives a cycle \(V_0\) over \(0\)
in the same component. Thus
\[
             \int_V\zeta_t^jJ_t^{p-j}\ge0\qquad(1\le j\le p)
\]
by \eqref{eq:specialization}. The class \(J_t\) is K\"ahler by
Lemma~\ref{lem:taming} and is independent of \(V\). The criterion
of \cite[Corollary~0.2]{DP} gives \textup{(i)}.
By \eqref{eq:fixed-nef} and \(F_t\ge0\), the class
\(\mu_t^*k\) contains a positive current. Its pushforward represents
\(k\), since \(\mu_t\) has degree one. Adding \(\eps\) times
a K\"ahler representative of \(\kappa\) gives a K\"ahler current.
\label{endproof:cor:nef}
\end{proof}

\subsection{Two classes for the volume comparison}

We shall compare the volume with two intersection polynomials
on \(Z_t\). One uses a class pulled back from \(X_t\).
For the other we transport a class from the target of a
single modification so as to eliminate the contribution of \(F_t\).

Let \(T\) be the complement in \(\Delta^*\) of the exceptional
parameters of Proposition~\ref{prop:specialize} and of
\cite[Theorem~5.1]{DP} for \(q|_{q^{-1}(\Delta^*)}\).
Fix \(t_*\in T\), choose a K\"ahler class
\(h\) on \(Y_{t_*}\), and put \(H_*=r_{t_*}^*h\).
For \(t\in T\) choose a two-segment path in \(T\) from \(t_*\)
to \(t\) of length at most four times the radius of the disk.
The intermediate vertex can be chosen off countably many lines.
Let \(H_t,\beta'_t\) be the respective transports of \(H_*\) and
\(\beta_{t_*}\) by the projected connections of \(q\) and \(f\).
Write \(L_t=\mu_t^*\beta'_t\) and \(B_t=\zeta_t+\eps H_t\).
In the nef order \(x\le y\) means that \(y-x\) is nef.

\begin{lemma}[Parallel transport of the two classes]\label{lem:parallel}
\auxbookmark{3}{Lemma}{Parallel transport of the two classes}
For \(t\in T\) let \(H_t,\beta'_t\) be the transports along
the chosen path from \(t_*\) to \(t\), and let \(L_t=\mu_t^*\beta'_t\).
Then, on a sufficiently small disk,
\begin{assertions}
\item \(H_t,L_t\) are nef and big. There are uniform constants
\(c_1,C_1>0\) such that
\(c_1\beta'_t\le \cl(\eta(t,w))\le C_1\beta'_t\) in the nef order
on \(X_t\) for \(|w|\le R\).
\item Every mixed top intersection of
\(\zeta_t,\cl(F_t),H_t,L_t\) equals the corresponding number
at \(t_*\). In particular
\(\cl(F_t)\cdot B_t^{n-1}=0\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:parallel}{Lemma}{4}
The two transports play different roles. The class \(H_t\)
must keep the exceptional intersection zero, whereas
\(\beta'_t\) must stay uniformly comparable to \(\cl(\eta(t,w))\)
as \(t\) approaches \(0\).

\proofstep{Positivity along the paths}
The pullback \(H_*\) of a K\"ahler class by the modification
\(r_{t_*}\) is nef and has \(H_*^n>0\).
By \cite[Theorem~5.1]{DP}, parallel transport for the projected
connection of \(q\) along a path in \(T\) from \(t_*\) to \(t\)
maps the K\"ahler cone of \(Z_{t_*}\) onto that of \(Z_t\).
It also maps their closures onto one another, so \(H_t\) is nef.
For \(f\), the projected connection is smooth across \(0\).
In a disk of radius \(r\), the segment from \(0\) to
\(t_*\) followed by the two segments to \(t\) has length
at most \(5r\).
The transport equation in a smooth frame gives
\(\beta'_t=\cl(\omega_0)+O(r)\) in the marking, uniformly in
the paths under consideration. Smooth harmonic representatives
are therefore uniformly comparable to \(\omega_t\) for small
\(r\). By \eqref{eq:comparison} this gives the two nef
inequalities. The pullback \(L_t\) is nef and big.

\proofstep{Differentiation of top intersections}
The classes \(\zeta_t,\cl(F_t)\) are flat, and \(\mu_t^*\)
commutes with Gauss--Manin transport and preserves types.
Along each segment the flat derivative of \(H_t\) or \(L_t\)
therefore has type \((2,0)+(0,2)\). For any \(n\) factors
\(a_j\) from the four classes and path parameter \(u\),
\[
 \frac{d}{du}\int_{Z_t}a_1\cdots a_n
   =\sum_j\int_{Z_t}(\nabla_{\partial_u}a_j)
                 \prod_{k\ne j}a_k=0
\]
by bidegree. In particular \(H_t^n=H_*^n>0\), so \(H_t\)
is big by \cite[Theorem~0.4]{DP}.
At \(t_*\) the class \(B_{t_*}\) is pulled back from \(Y_{t_*}\),
and \(F_{t_*}\) is exceptional for \(r_{t_*}\).
The projection formula gives zero at \(t_*\), hence
\(\cl(F_t)B_t^{n-1}=0\) throughout \(T\).
\label{endproof:lem:parallel}
\end{proof}

The transported classes may depend on the paths. Constancy
of the mixed intersections suffices to compute the order of
both polynomials on \(Z_{t_*}\).

\begin{lemma}[The first nonzero coefficient]\label{lem:coefficient}
\auxbookmark{3}{Lemma}{The first nonzero coefficient}
Let \(\zeta'\) be a nef real \((1,1)\)-class on a compact
K\"ahler \(n\)-fold and put \(\nu=\nu(\zeta')\).
Then
\begin{assertions}
\item \((\zeta')^{\nu+1}=0\) in cohomology if \(\nu<n\),
\item for any nef and big \(H\),
\((\zeta')^\nu H^{n-\nu}>0\).
Consequently \((\zeta'+xH)^n\) has order \(n-\nu\) at \(x=0\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:coefficient}{Lemma}{4}
The vanishing of a single mass detects the cohomology class.
For \(\nu<n\), limits of positive powers of K\"ahler forms
in \(\zeta'+sJ\), \(s\downarrow0\), represent
\((\zeta')^{\nu+1}\) by a positive current of mass
\((\zeta')^{\nu+1}J^{n-\nu-1}=0\). Hence the class vanishes.
For \(H\) big, \(H-cJ\) is pseudoeffective for some \(c>0\).
Pairing with products of nef classes successively gives
\[
 (\zeta')^\nu H^{n-\nu}\ge
 c^{n-\nu}(\zeta')^\nu J^{n-\nu}>0 .
\]
The binomial formula now gives the asserted order.
\label{endproof:lem:coefficient}
\end{proof}

An upper bound for the volume of \(\mu_t^*\alpha_\eps(t,w)\)
must allow for the exceptional divisor in \eqref{eq:fixed-nef}.
Pairing with \(B_t^{n-1}\) removes its contribution.

\begin{lemma}[A mixed volume inequality]\label{lem:volineq}
\auxbookmark{3}{Lemma}{A mixed volume inequality}
For \(A,B\in H^{1,1}(Z,\R)\) on a compact K\"ahler
\(n\)-fold \(Z\), suppose that
\begin{assumptions}
\item \(A\) is big,
\item \(B\) is nef and big.
\end{assumptions}
Then
\begin{assertions}
\item for every \(\eta>0\) there exist a modification
\(\pi\colon Z'\to Z\), a K\"ahler class \(H\) and an effective
real divisor \(D\) with
\(\pi^*A=H+\cl(D)\) and \(H^n>\Vol_Z(A)-\eta\),
\item \(\Vol_Z(A)(B^n)^{n-1}\le(A\cdot B^{n-1})^n\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:volineq}{Lemma}{4}
To reduce to nef classes we use \cite[Proposition~1.19]{BEGZ}
with error \(\eta/2\), which gives \textup{(i)}.
For \(B'=\pi^*B\), nefness gives \(D\cdot(B')^{n-1}\ge0\).
The projection formula and the Khovanskii--Teissier inequality
yield
\[
 A\cdot B^{n-1}\ge H\cdot(B')^{n-1}
     \ge (H^n)^{1/n}(B^n)^{(n-1)/n}.
\]
The limit \(\eta\downarrow0\) gives \textup{(ii)}.
\label{endproof:lem:volineq}
\end{proof}

We now estimate the two intersection numbers that enter the
upper bound, together with the top self-intersection giving
the lower bound. For positive functions of the parameters we write
\(a\asymp b\) if \(C^{-1}b\le a\le Cb\) with a constant
independent of the varying parameters. The constants in
\(O(\cdot)\) have the same uniformity unless a dependence
is indicated.

\begin{proposition}[The order of the mixed intersections]\label{prop:mixedorder}
\auxbookmark{3}{Proposition}{The order of the mixed intersections}
Put \(\nu=\nu(\zeta_{t_*})\), \(d_0=n-\nu\) and
\(A_t=\mu_t^*\alpha_\eps(t,w)\). Then, for
\(t\in T\), \(0<\eps\le1\) and \(|w|\le R\), with comparison
constants independent of \(t,\eps,w\),
\begin{assertions}
\item \(\nu(\zeta_t)=\nu\), and for each fixed \(c>0\)
\[
       B_t^n\asymp\eps^{d_0},\qquad
       (\zeta_t+c\eps L_t)^n\asymp\eps^{d_0},
\]
\item \(A_t-(\zeta_t+c_1\eps L_t)\) is pseudoeffective and
\(A_t\cdot B_t^{n-1}\le C\eps^{d_0}\).
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:mixedorder}{Proposition}{4}
The two comparisons use different properties of \(F_t\).
Effectivity gives a lower bound for \(A_t\) in the
pseudoeffective order. For the upper bound, the choice of
\(B_t\) makes the contribution of \(F_t\) vanish.

\proofstep{Coefficients at one fiber}
The order in \(\eps\) can be computed on \(Z_{t_*}\), since
Lemma~\ref{lem:parallel} makes the coefficients of both
polynomials in \textup{(i)} independent of \(t\).
By Lemma~\ref{lem:coefficient} on \(Z_{t_*}\), the first
nonzero coefficient has degree \(d_0\) and is positive.
All higher coefficients are nonnegative. On \(Z_t\),
Lemma~\ref{lem:coefficient} identifies the order with
\(n-\nu(\zeta_t)\). This proves \textup{(i)} with constants
computed on \(Z_{t_*}\).

\proofstep{The exceptional term}
The lower bound for \(\cl(\eta(t,w))\) in Lemma~\ref{lem:parallel}
controls the second summand of
\[
 A_t-\zeta_t-c_1\eps L_t
  =\cl(F_t)+\eps\mu_t^*(\cl(\eta(t,w))-c_1\beta'_t).
\]
Both summands are pseudoeffective. For the upper bound,
\(\cl(F_{t_*})B_{t_*}^{n-1}=0\) by the projection formula,
since \(F_{t_*}\) is \(r_{t_*}\)-exceptional and \(B_{t_*}\)
is pulled back from \(Y_{t_*}\). Lemma~\ref{lem:parallel}
gives \(\cl(F_t)B_t^{n-1}=0\) and \(\cl(\eta(t,w))\le C_1\beta'_t\).
Consequently
\[
 A_t B_t^{n-1}\le(\zeta_t+C_1\eps L_t)
                         (\zeta_t+\eps H_t)^{n-1}.
\]
Every coefficient of degree less than \(d_0\) on the right
contains at least \(\nu+1\) factors \(\zeta_{t_*}\) when
evaluated on \(Z_{t_*}\). It vanishes by
Lemma~\ref{lem:coefficient}. The remaining fixed coefficients
give the asserted upper bound.
\label{endproof:prop:mixedorder}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:volume}]
\proofanchor{thm:volume}{Theorem}{3}
The two comparisons on \(Z_t\) give the same exponent. The
lower estimate uses the effective divisor \(F_t\), while the
upper estimate uses a class orthogonal to \(F_t\) in degree
\(n-1\).

\proofstep{A common exponent}
A nonzero section of \(K_X^{\otimes m_0}\) represents \(k\)
on \(X\) by its divisor divided by \(m_0\). Thus
Theorem~\ref{thm:finite}\textup{(v)} applies. For the fixed
model, the set \(T\) chosen before Lemma~\ref{lem:parallel}
omits at most countably many parameters. Corollary~\ref{cor:nef}
gives nefness of \(\zeta_t\), pseudoeffectivity of \(k\)
and bigness of \(\alpha_\eps(t,w)\) for \(t\in T\).
Proposition~\ref{prop:mixedorder}\textup{(i)} gives
\(\nu(\zeta_t)=\nu(\zeta_{t_*})=\nu\) throughout \(T\).

\proofstep{Two bounds for the volume}
By bimeromorphic invariance it suffices to estimate
\(\Vol_{Z_t}(A_t)\) with \(A_t=\mu_t^*\alpha_\eps(t,w)\).
Adding a closed positive current increases the absolutely
continuous part in the semipositive order almost everywhere.
Hence volume is monotone in the pseudoeffective order.
The nef class \(\zeta_t+c_1\eps L_t\) of
Proposition~\ref{prop:mixedorder} gives
\[
  \Vol_{Z_t}(A_t)\ge(\zeta_t+c_1\eps L_t)^n
                     \ge c\eps^{d_0},\qquad d_0=n-\nu .
\]
For the opposite bound \(B_t=\zeta_t+\eps H_t\) is nef
and big by Lemma~\ref{lem:parallel}. Lemma~\ref{lem:volineq}
and Proposition~\ref{prop:mixedorder} give
\[
  \Vol_{Z_t}(A_t)
  \le\frac{(A_t\cdot B_t^{n-1})^n}{(B_t^n)^{n-1}}
  \le C\eps^{nd_0-(n-1)d_0}=C\eps^{d_0}.
\]
Both constants are uniform for the entire range in
\eqref{eq:volume}, including the cases \(\nu=0,n\).
\label{endproof:thm:volume}
\end{proof}

In what follows \(d_0=n-\nu\) is fixed.

\subsection{Uniform estimates for a big class}

We first express the supremum of the solution in terms of
the volume and an integral with respect to the probability
measure \(d\nu_t=dV_t/\int_{X_t}dV_t\).
For a closed real form \(\xi\) on a fiber, let
\(\MA_\xi(p)=\langle(\xi+\ddc_{X_t}p)^n\rangle\).

\begin{proposition}[The full mass solution]\label{prop:fullmass}
\auxbookmark{3}{Proposition}{The full mass solution}
Let \(X_t\) be a compact K\"ahler fiber and \(\xi\) a smooth
closed real \((1,1)\)-form with big class. Then
\begin{assertions}
\item there is a unique full mass solution
\(\varphi\in\PSH(X_t,\xi)\) of \(\MA_\xi(\varphi)=e^\varphi dV_t\),
\item \(\varphi\) has minimal singularities, and for
\(p=\varphi-\sup_{X_t}\varphi\) one has
\[
 \sup_{X_t}\varphi=\log\frac{(2\pi)^n\Vol_{X_t}(\cl(\xi))}
             {\displaystyle\int_{X_t}dV_t\,\cdot
                        \displaystyle\int_{X_t}e^p\,d\nu_t}.
\]
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:fullmass}{Proposition}{4}
Since \(\cl(\xi)\) is big and \(dV_t\) is smooth and positive
on the compact K\"ahler manifold \(X_t\),
\cite[Theorem~6.1]{BEGZ} gives the unique full mass solution
with minimal singularities. A change of convention
\(\ddc\mapsto a\ddc\), \(a>0\), amounts to using \(a\xi\)
and \(a^n dV_t\) in the same equation. Integration gives
\[
 (2\pi)^n\Vol_{X_t}(\cl(\xi))
   =e^{\sup_{X_t}\varphi}
       \left(\int_{X_t}dV_t\right)\int_{X_t} e^p\,d\nu_t .
\]
Taking logarithms gives \textup{(ii)}.
\label{endproof:prop:fullmass}
\end{proof}

To bound \(\int_{X_t}e^p\,d\nu_t\) from below independently
of the volume, we estimate \(e^{-\alpha p}\) in relative
coordinate charts. The local estimate follows by restriction
to complex lines.

Write \(\mathbb B_r\) for the ball of radius \(r\) about
the origin in \(\C^n\), and normalize the Riesz measure of
a subharmonic function \(h\) on a disk to be
\((2\pi)^{-1}\Delta_{\R^2}h\).

\begin{lemma}[An exponential estimate on complex lines]\label{lem:jensen}
\auxbookmark{3}{Lemma}{An exponential estimate on complex lines}
Suppose that
\begin{assumptions}
\item \(v\le0\) is plurisubharmonic on \(\mathbb B_6\),
\item \(a\in\mathbb B_1\), \(M>0\) and \(v(a)\ge-M\).
\end{assumptions}
Then for \(\alpha>0\) with \(\alpha M<2\log(4/3)\),
\begin{assertions}
\item the Riesz measure of \(v_e(\zeta)=v(a+\zeta e)\)
on \(\Delta_3\) has mass at most \(M/\log(4/3)\) for each
unit \(e\in\C^n\),
\item for Euclidean area \(dA\) and volume \(dV\) one has
\[
 \sup_{|e|=1}\int_{\Delta_2}e^{-\alpha v_e}\,dA
       +\int_{\mathbb B_1}e^{-\alpha v}\,dV
                   \le C(n,M,\alpha).
\]
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:jensen}{Lemma}{4}
The exponent is determined by the largest possible Riesz mass
on a line through \(a\). We use the same radii for all directions.

\proofstep{Mass on \(\Delta_3\)}
For the Riesz measure \(\mu_e=(2\pi)^{-1}\Delta_{\R^2}v_e\)
and \(m_e=\mu_e(\Delta_3)\), Jensen's formula and \(v_e\le0\) give
\[
 m_e\log(4/3)
  \le\int_0^4\mu_e(\Delta_r)\,\frac{dr}{r}
  =\frac1{2\pi}\int_0^{2\pi}v_e(4e^{\ii u})\,du-v_e(0)\le M .
\]
For the estimates one may first smooth \(v\) by radial convolution
on \(\mathbb B_5\), which preserves \(v\le0\) and \(v(a)\ge-M\),
and then use weak convergence of the measures and Fatou's lemma.

\proofstep{Integration of the Green kernel}
The harmonic majorant in the Poisson--Jensen formula on
\(\Delta_3\) is nonpositive and at least \(-M\) at \(0\).
By Harnack's inequality it is at least \(-5M\) on \(\Delta_2\).
For \(|\zeta|\le2\) and \(|b|<3\),
\[
 \log\left|\frac{3(\zeta-b)}{9-\bar b\zeta}\right|
 \ge\log\frac{|\zeta-b|}{5}.
\]
If \(m_e>0\), Jensen's inequality for the probability
\(\mu_e|_{\Delta_3}/m_e\) thus gives
\[
 \int_{\Delta_2}e^{-\alpha v_e}\,dA
 \le e^{5\alpha M}\sup_{|b|<3}
      \int_{\Delta_2}(5/|\zeta-b|)^{\alpha m_e}\,dA(\zeta).
\]
The exponent is at most \(\alpha M/\log(4/3)<2\).
For \(m_e=0\) the harmonic estimate suffices.
Finally \(\mathbb B_1\subset a+\mathbb B_2\), and polar
integration over the complex lines through \(a\) introduces
only the bounded factor \(|\zeta|^{2n-2}\) and a dimensional
constant.
\label{endproof:lem:jensen}
\end{proof}

In a relative chart with fiber ball \(\mathbb B_6\),
we apply Lemma~\ref{lem:jensen} to \(v=p+A(|z|^2-36)\).
The uniform upper bound on the forms \(\xi\) in
Lemma~\ref{lem:exponential} permits one choice of \(A\).

\begin{lemma}[Uniform exponential integrability]\label{lem:exponential}
\auxbookmark{3}{Lemma}{Uniform exponential integrability}
Suppose that
\begin{assumptions}
\item the smooth fiberwise closed backgrounds \(\xi\) are
uniformly bounded in a finite family of relative charts over
a relatively compact disk,
\item \(p\in\PSH(X_t,\xi)\) and \(\sup_{X_t}p=0\).
\end{assumptions}
Then there are constants \(\alpha_0>0,A_0,C>0\), independent
of the volume of the class, such that
\begin{assertions}
\item \(\int_{X_t}\exp(-\alpha_0 p)\,d\nu_t\le A_0\),
\item \(\int_{X_t}p\,d\nu_t\ge-C\) and
\(e^{-C}\le\int_{X_t} e^p\,d\nu_t\le1\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:exponential}{Lemma}{4}
To use Lemma~\ref{lem:jensen} uniformly, we need one point
of controlled value in each inner ball. Normalization gives
a maximum in at least one ball.

\proofstep{Propagation of a lower bound}
Locally over the base we choose finitely many relative
\(\mathbb B_6\)-charts whose inner balls \(\mathbb B_1\)
cover a fiber. Connectedness gives a spanning tree in their
intersection graph. Smaller open sets in the overlaps along
the tree persist over a neighborhood of the parameter and
have \(\nu_t\)-volume at least \(c>0\). Properness preserves
the covering after shrinking. Finitely many such choices
suffice over the compact closure of the base disk.
The densities of \(\nu_t\) are uniformly comparable to
Euclidean volume on the smaller charts.

For one fixed \(A\), \(v=p+A(|z|^2-36)\) is plurisubharmonic
and nonpositive in every chart. At a maximum of \(p\) we
have \(v\ge-36A\). Whenever \(v(a)\ge-M\) in an inner ball,
the submean inequality gives
\[
 \int_{\mathbb B_1}(-p)\,d\nu_t
   \le C\int_{a+\mathbb B_2}(-v)\,dV\le C'M .
\]
Each adjacent overlap thus contains a point where
\(p\ge-2C'M/c\). In the adjacent chart this gives
\(v\ge-2C'M/c-36A\). The number of edges is bounded,
so one \(M_0>0\) works in all charts.

\proofstep{The common exponent}
For \(0<\alpha_0<2\log(4/3)/M_0\),
Lemma~\ref{lem:jensen} and \(v\le p\) give \textup{(i)}
by summation. Since \(\nu_t\) is a probability measure,
\[
 -\alpha_0\int p\,d\nu_t\le\log A_0,\qquad
 \exp\!\left(\int p\,d\nu_t\right)\le\int e^p\,d\nu_t\le1 .
\]
None of the constants uses the volume of \(\cl(\xi)\).
\label{endproof:lem:exponential}
\end{proof}

The lower bound for \(\int_{X_t}e^p\,d\nu_t\) controls
both the additive constant in the potential and the density
of the Monge--Amp\`ere measure after normalization to mass one.

\begin{corollary}[The normalized density and the envelope]\label{cor:density}
\auxbookmark{3}{Corollary}{The normalized density and the envelope}
For \(\xi=\xi_{t,\eps,w}\) and
\(p=\varphi_{t,\eps,w}-\sup_{X_t}\varphi_{t,\eps,w}\),
take \(t\in T\), \(0<\eps\le1\) and \(|w|\le R\).
Then, with uniform constants,
\begin{assertions}
\item \(\big|\sup_{X_t}\varphi_{t,\eps,w}-d_0\log\eps\big|\le C\),
\item \(\MA_\xi(p)/\int_{X_t}\MA_\xi(p)\) has density
\(e^p/\int_{X_t}e^p\,d\nu_t\le C\) with respect to \(\nu_t\),
\item \(V_\xi-C\le p\le V_\xi\le0\).
\end{assertions}
\end{corollary}

\begin{proof}
\proofanchor{cor:density}{Corollary}{4}
Smoothness and properness give \(\int_{X_t}dV_t\asymp1\)
on the smaller disk. By Lemma~\ref{lem:exponential},
\(\int_{X_t}e^p\,d\nu_t\asymp1\), since the backgrounds are
uniformly bounded. Proposition~\ref{prop:fullmass} and
\eqref{eq:volume} give \textup{(i)}. Equation~\eqref{eq:ma} yields
\[
 \frac{\MA_\xi(p)}{\int_{X_t}\MA_\xi(p)}
     =\frac{e^p}{\int_{X_t}e^p\,d\nu_t}\,d\nu_t
     \le C\,d\nu_t .
\]
For \cite[Theorem~1.9]{DGG}, Lemma~\ref{lem:exponential}
gives the exponential estimate for every normalized
\(\xi\)-plurisubharmonic function, and the displayed bound
gives the density estimate in \(L^2(\nu_t)\).
The solution \(p\) has minimal singularities and supremum zero,
so the theorem gives \(p\ge V_\xi-C\) with no dependence on
the volume of \(\cl(\xi)\). The opposite inequality follows
from \eqref{eq:envelope}.
\label{endproof:cor:density}
\end{proof}

To pass to the upper limit with \(w\) varying, we shall
compare the solution for each \(w\) with the one for \(w=0\)
at the larger parameter \(\Lambda\eps\).

\begin{lemma}[Comparison of backgrounds]\label{lem:backgrounds}
\auxbookmark{3}{Lemma}{Comparison of backgrounds}
On a fixed fiber \(X_t\) suppose that
\begin{assumptions}
\item \(\xi_1,\xi_2\) are smooth closed real \((1,1)\)-forms
in big classes and \(\xi_1\le\xi_2\),
\item \(\varphi_i\) are the full mass solutions of
\(\MA_{\xi_i}(\varphi_i)=e^{\varphi_i}dV_t\) for the same
volume form \(dV_t\).
\end{assumptions}
Then
\begin{assertions}
\item any \(v\in\PSH(X_t,\xi_2)\) with
\(\MA_{\xi_2}(v)\ge e^v dV_t\) satisfies \(v\le\varphi_2\),
without a mass assumption on \(v\),
\item \(\varphi_1\le\varphi_2\) pointwise,
\item for the backgrounds in \eqref{eq:comparison} one has
\[
 u_\eps(y,w)\le u_{\Lambda\eps}(y,0)+d_0\log\Lambda
 \quad (f(y)\in T,\ |w|\le R,\ \Lambda\eps\le1).
\]
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:backgrounds}{Lemma}{4}
The mass needed for comparison is that of \(\varphi_2\).
The subsolution \(v\) may have smaller mass.

\proofstep{Comparison in a fixed class}
For \(D=\{\varphi_2<v\}\), the generalized comparison principle
\cite[Corollary~2.3]{BEGZ} has zero mass defect for \(\varphi_2\).
Consequently
\[
 \int_D e^v\,dV_t
   \le\int_D\MA_{\xi_2}(v)
   \le\int_D\MA_{\xi_2}(\varphi_2)
   =\int_D e^{\varphi_2}\,dV_t .
\]
Thus \(D\) has measure zero. After adding a common local
potential of \(\xi_2\), the limits of ball averages of
plurisubharmonic functions give \(v\le\varphi_2\) at every point.

\proofstep{Change of background}
The smooth form \(\xi_2-\xi_1\) is semipositive. Positivity
and multilinearity of non-pluripolar products give
\[
 \MA_{\xi_2}(\varphi_1)\ge\MA_{\xi_1}(\varphi_1)
                       =e^{\varphi_1}dV_t .
\]
Part \textup{(i)} gives \textup{(ii)}. By \eqref{eq:comparison}
we have \(\xi_{t,\eps,w}\le\xi_{t,\Lambda\eps,0}\).
Subtracting \(d_0\log\eps\) from the resulting comparison
and using \eqref{eq:normalized} proves \textup{(iii)}.
\label{endproof:lem:backgrounds}
\end{proof}

\subsection{Approximation of one central weight}

The envelope bound reduces \eqref{eq:central} to the construction
of a competitor on nearby fibers. We begin on \(Y=Y_0\)
with the weight of a fixed \(0\ne\sigma\in H^0(X,K_X^{\otimes m})\)
and choose \(l\) divisible by \(m\) and by the indices in
\eqref{eq:comparison-divisor}. Equip
\(\omega_{\cY/\Delta}^{[l]}\) with a smooth metric \(h_Y^l\)
of curvature \(l\theta_Y\). Fix a K\"ahler form \(\omega_Y^+\)
on \(Y\) and a smooth ambient Hermitian form \(\rho\) on \(\cY\).

Let \(\max_{\rm reg}\) denote the convolution of
\((x,y)\mapsto\max(x,y)\) on \(\R^2\) with a product of
smooth even probability kernels supported in
\((-1/2,1/2)\). We set \(\max_{\rm reg}(x,-\infty)=x\).

\begin{lemma}[The section on the central model]\label{lem:centralweight}
\auxbookmark{3}{Lemma}{The section on the central model}
Let \(0\ne\sigma\in H^0(X,K_X^{\otimes m})\), and let \(l\)
be a common multiple of \(m\) and the indices in
\eqref{eq:comparison-divisor}. Suppose \(K_Y\) is nef. Then
\begin{assertions}
\item \(\sigma\) determines
\(\sigma_Y\in H^0(Y,\omega_Y^{[m]})\) by restriction to the
common isomorphism locus and reflexive extension. For a fixed
constant \(c_\sigma\) set
\[
 \phi_\sigma=l^{-1}\log
        |\sigma_Y^{\,l/m}|^2_{h_Y^l}-c_\sigma\le-2 .
\]
The power \(\sigma_Y^{\,l/m}\) is taken in the reflexive sense.
Off the zero locus of \(\sigma_Y^{\,l/m}\) we have
\(\theta_Y|_Y+\ddc_Y\phi_\sigma=0\).
\item For each sufficiently small \(\delta>0\) there is a smooth
\(p_\delta\le-2\) on \(Y\) with
\(\theta_Y|_Y+\delta\omega_Y^++\ddc_Y p_\delta>0\).
\item The function \(b_\delta=\max_{\rm reg}(p_\delta,\phi_\sigma)\)
is smooth, agrees with \(p_\delta\) near \(\{\sigma_Y^{\,l/m}=0\}\)
and satisfies
\[
 \phi_\sigma\le b_\delta\le-1,\qquad
            \theta_Y|_Y+\delta\omega_Y^++\ddc_Y b_\delta>0 .
\]
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:centralweight}{Lemma}{4}
To smooth the pole of \(\phi_\sigma\) we need a strictly
positive perturbation in the same background. No step extracts
a divisor, so the complement in \(Y\) of the common isomorphism locus has
codimension at least two. Reflexivity extends
\(\sigma_Y\) uniquely. Off its zero set a local weight \(h\)
of \(h_Y^l\) gives
\[
 \ddc_Y\phi_\sigma=l^{-1}\ddc_Y(\log|g|^2-h)
                 =-\theta_Y|_Y ,
\]
where \(g\) represents \(\sigma_Y^{l/m}\). Nefness gives
\(\theta_Y|_Y+\ddc_Yp_\delta\ge-(\delta/2)\omega_Y^+\),
and a constant makes \(p_\delta\le-2\).
Near the zero set \(\phi_\sigma<p_\delta-1\), so
\(b_\delta=p_\delta\). Elsewhere a common local potential of
\(\theta_Y|_Y+\delta\omega_Y^+\) passes through \(\max_{\rm reg}\)
by translation invariance. Convexity and monotonicity preserve
strict plurisubharmonicity. The even kernels give
\(\phi_\sigma\le\max(p_\delta,\phi_\sigma)\le b_\delta
 \le-2+1/2\).
\label{endproof:lem:centralweight}
\end{proof}

For the comparison on nearby fibers, a loss of order
\(\delta\) in the vertical curvature is admissible, provided
its coefficient is independent of the chosen section.
The neighborhood of \(Y\) may shrink with \(\delta\) and \(\sigma\).

\begin{proposition}[Extension of a smooth majorant]\label{prop:majorant}
\auxbookmark{3}{Proposition}{Extension of a smooth majorant}
Fix \(\theta_Y,\omega_Y^+,\rho\) and let \(b_\delta\) be as in
Lemma~\ref{lem:centralweight}. Then there is a constant
\(C_3>0\) independent of \(\delta,\sigma\) with the following
properties.
\begin{assertions}
\item There are an open neighborhood \(\cV_{\delta,\sigma}\)
of \(Y\) in \(\cY\) and a function
\(\widetilde p_\delta\in C^\infty(\cV_{\delta,\sigma},\R)\)
with \(\widetilde p_\delta\le0\) and
\(\widetilde p_\delta|_Y\ge\phi_\sigma-\delta\).
\item On the vertical tangent spaces of \(\cV_{\delta,\sigma}\)
in local embeddings,
\(\theta_Y+\ddc\widetilde p_\delta\ge-C_3 \delta\rho\).
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:majorant}{Proposition}{4}
The extensions of \(b_\delta\) may require finer charts
as \(\delta\) decreases. To keep \(C_3\) independent of
\(\delta\) and \(\sigma\), we bound the curvature error on
a fixed cover and allow a further loss of at most \(\delta\rho\)
when gluing.

\proofstep{A fixed family of potentials}
On a fixed finite cover by ambient charts we write
\(\theta_Y=\ddc h_i\) and \(\omega_Y^+=\ddc k_i|_Y\), with
\(k_i\) smooth in the ambient coordinates. On relatively
compact subcharts covering \(Y\) we have \(\ddc k_i\le C_4\rho\)
for a common \(C_4\). For fixed \(\delta\) the strict potentials
\(b_\delta+h_i|_Y+\delta k_i|_Y\) extend locally after refinement.
If an extension uses another embedding, pullback by a holomorphic
extension of the coordinate map preserves semipositivity of the
Levi form. Subtracting \(h_i+\delta k_i\) gives smooth functions
\(p_{\delta,i}\) on the refined charts, equal to \(b_\delta\)
on \(Y\), with
\[
               \theta_Y+\ddc p_{\delta,i}\ge-C_4 \delta\rho .
\]
In particular \(C_4\) is independent of the refinement.

\proofstep{The boundary of a refined chart}
Each local term must drop out of the maximum near the
boundary of its chart. Let \(U_i'\Subset U_i\) be the
inner and outer charts of a finite refinement, with
\(Y\subset\bigcup_i U_i'\) and each \(p_{\delta,i}\) defined
on a neighborhood of \(\overline U_i\). We use smooth cutoffs
\(-1\le\chi_i\le0\) equal to zero on \(U_i'\) and to
\(-1\) near \(\partial U_i\). For \(0<a_\delta\le\delta\)
sufficiently small, \(\ddc(a_\delta\chi_i)\ge-\delta\rho\)
for every \(i\). Since \(p_{\delta,i}|_Y=b_\delta\le-1\),
we may shrink the neighborhood of \(Y\) so that
\(p_{\delta,i}\le-1/2\) and
\(|p_{\delta,i}-p_{\delta,j}|<a_\delta/10\) on the overlaps.
Near \(\partial U_i\) a term from an inner chart then exceeds
\(p_{\delta,i}+a_\delta\chi_i\) by at least \(9a_\delta/10\).

\proofstep{A bound independent of the number of charts}
The maximum is \(1\)-Lipschitz in the sup norm, independently
of the number of variables. Thus convolution with a product
of even probability kernels of radii \(a_\delta/10\) changes
the maximum of the \(p_{\delta,i}+a_\delta\chi_i\) by at most
\(a_\delta/10\). The gap near \(\partial U_i\) allows the
\(i\)-th argument to be omitted, so the regularizations define
one smooth function \(\widetilde p_\delta\) near \(Y\).
Convexity and the fact that the first partial derivatives
are nonnegative with sum one give the curvature bound with
\(C_3=C_4+1\). The inner charts cover \(Y\), so
\(\widetilde p_\delta|_Y\ge b_\delta-\delta\).
For small \(\delta\), the bound \(p_{\delta,i}\le-1/2\)
gives \(\widetilde p_\delta\le0\) on \(\cV_{\delta,\sigma}\).
\label{endproof:prop:majorant}
\end{proof}

To transfer the majorant to \(\cX\), we pull it back to
\(\cZ\) and account for the discrepancy between the two
canonical bundles. On \(\cO_\cZ(lF)\) choose a metric \(h_{lF}\) of curvature
\(l\Theta_F\) and denote the divisor section by \(s_{lF}\).
With the isomorphism in \eqref{eq:comparison-divisor} define
\[
 q_0=l^{-1}\log\frac{\mu^*h_*^{\otimes l}}
              {r^*h_Y^l\otimes h_{lF}},\qquad
 \log|s_F|^2=l^{-1}\log|s_{lF}|_{h_{lF}}^2 .
\]
Use the metric of Lemma~\ref{lem:taming} for \(\log|s_E|^2\).
A zero divisor contributes zero to these logarithms. With our
sign convention \(\mu^*\theta+\ddc q_0=r^*\theta_Y+\Theta_F\).
By compactness, \(\mu^*\omega_t-a\Theta_E\ge c_2r^*\rho\)
on \(\ker dq\) for some \(c_2>0\). Take
\(\delta=c_2\eps/(2C_3)\) and set
\begin{equation}\label{eq:competitor}
  v_\eps=r^*\widetilde p_\delta+q_0+\log|s_F|^2+
                                       a\eps\log|s_E|^2 .
\end{equation}

\begin{proposition}[A lower bound for the fiberwise envelopes]\label{prop:competitor}
\auxbookmark{3}{Proposition}{A lower bound for the fiberwise envelopes}
Fix \(0\ne\sigma\in H^0(X,K_X^{\otimes m})\) and let \(\eps>0\)
be sufficiently small.
Then the following hold, with constants independent of \(\eps\).
\begin{assertions}
\item For \(t\in T'\) sufficiently close to \(0\), depending
on \(\eps,\sigma\), the restriction \(v_{\eps,t}=v_\eps|_{Z_t}\)
is bounded above by \(C\) and satisfies
\[
 \mu_t^*(\theta|_{X_t}+\eps\omega_t)+\ddc_{Z_t}v_{\eps,t}
                        \ge 2\pi[F_t]+2\pi a\eps[E_t].
\]
\item On the isomorphism locus of \(\mu_t\) we have
\(v_{\eps,t}-C\le V_{\xi_{t,\eps,0}}\circ\mu_t\).
\item For \(z\in Z_0\) in the common isomorphism locus of
\(\mu,r\) with \(z\notin\supp(E+F)\) and
\(\sigma(\mu(z))\ne0\), one has
\[
 \limsup_{\substack{t\to0,\ t\in T'\\ z_t\in Z_t,\ z_t\to z}}
 u_\eps(\mu_t(z_t),0)
 \ \ge\ \frac1m\log|\sigma(\mu(z))|^2_{h_*^{\otimes m}}
        +a\eps\log|s_E(z)|^2-\delta-C_\sigma .
\]
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:competitor}{Proposition}{4}
The curvature error incurred in extending the smooth weight
is of order \(\delta\). The perturbation by \(\eps\omega_t\)
absorbs this error on \(Z_t\) once we include the logarithm of
the exceptional divisor \(E_t\).

\proofstep{Positivity and descent}
For fixed \(\eps,\sigma\), properness of \(g\) gives
\(Y_t\subset\cV_{\delta,\sigma}\) for all sufficiently small
\(|t|\). On \(Z_t\), Poincar\'e--Lelong cancels the smooth
term \(\Theta_F\) in the curvature identity for \(q_0\).
With \(\delta=c_2\eps/(2C_3)\), Proposition~\ref{prop:majorant}
gives
\[
 \begin{aligned}
 &\mu_t^*\xi_{t,\eps,0}+\ddc_{Z_t}v_{\eps,t}
                     -2\pi[F_t]-2\pi a\eps[E_t]\\
 &\quad =r_t^*(\theta_Y+\ddc\widetilde p_\delta)
                     +\eps(\mu_t^*\omega_t-a\Theta_E|_{Z_t})\\
 &\quad \ge(\eps c_2-C_3\delta)r_t^*\rho
                   =\tfrac12\eps c_2r_t^*\rho\ge0 .
 \end{aligned}
\]
Since \(\widetilde p_\delta\le0\), the smooth \(q_0\)
and the upper bounds on the two fixed logarithms give
\(v_{\eps,t}\le C\) uniformly. On the isomorphism locus
of \(\mu_t\), the function induced by \(v_{\eps,t}-C\)
is nonpositive and \(\xi_{t,\eps,0}\)-plurisubharmonic.
After addition of a smooth local potential for \(\xi_{t,\eps,0}\),
the removable singularity theorem extends this function across
the exceptional image by upper limits. The resulting nonpositive
competitor in \eqref{eq:envelope} proves \textup{(ii)}.

\proofstep{The value of the prescribed weight}
Corollary~\ref{cor:density}\textup{(i),(iii)} and
\eqref{eq:normalized} give, on the isomorphism locus,
\[
 u_\eps(\mu_t(z_t),0)\ge
 V_{\xi_{t,\eps,0}}(\mu_t(z_t))-C'
                       \ge v_{\eps,t}(z_t)-C-C' .
\]
For \(z\) as in \textup{(iii)}, \(q\) is a submersion near \(z\).
We may therefore take \(z_t\to z\) in this locus with
\(t\to0\) in \(T'\). At fixed \(\eps\) every term of
\eqref{eq:competitor} is continuous near \(z\). On the central
fiber, \(\widetilde p_\delta\ge\phi_\sigma-\delta\).
The isomorphism \eqref{eq:comparison-divisor} identifies
\(\mu^*\sigma^{l/m}\) with \(r^*\sigma_Y^{l/m}\otimes s_{lF}\)
on the common open set. Hence
\[
 r^*\phi_\sigma(z)+q_0(z)+\log|s_F(z)|^2
      =\frac1m\log|\sigma(\mu(z))|^2_{h_*^{\otimes m}}-c_\sigma .
\]
Substitution gives \textup{(iii)} with a constant independent
of the size of \(\cV_{\delta,\sigma}\).
\label{endproof:prop:competitor}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:central}]
\proofanchor{thm:central}{Theorem}{3}
Only the comparison with a prescribed section will require
a choice of parameters depending on the section. The potentials
in \eqref{eq:normalized} are fixed throughout the argument.

\proofstep{Uniform normalization}
Writing \(\varphi=\varphi_{t,\eps,w}\) and
\(p=\varphi-\sup_{X_t}\varphi\), we have
\[
 u_\eps(\,\cdot\,,w)=p+\bigl(\sup_{X_t}\varphi-d_0\log\eps\bigr).
\]
Corollary~\ref{cor:density} bounds the second term uniformly
and gives \(V_{\xi_{t,\eps,w}}-C\le p\le0\).
This proves \eqref{eq:uniform-potential}.

\proofstep{A diagonal sequence for one section}
Fix \(m,\sigma\) as in \textup{(ii)}. By
Corollary~\ref{cor:punctured}\textup{(i)}, a dense open subset
of \(X\setminus\{\sigma=0\}\) consists of points \(x=\mu(z)\)
as in Proposition~\ref{prop:competitor}\textup{(iii)}.
For any such \(x\) and any sufficiently small
\(\eps_j\downarrow0\), that proposition gives \(z_j\to z\)
with \(t_j=q(z_j)\in T'\), \(t_j\to0\), and
\[
 u_{\eps_j}(\mu(z_j),0)\ge
 \frac1m\log|\sigma(x)|^2_{h_*^{\otimes m}}-C_\sigma
 +a\eps_j\log|s_E(z)|^2-\frac{c_2\eps_j}{2C_3}-\frac1j .
\]
The last three terms tend to zero since \(s_E(z)\ne0\).
The upper limit in \eqref{eq:upper-zero} therefore gives
\eqref{eq:central} on this dense open set.
The constant \(C_\sigma\) is independent of \(x\), so upper
semicontinuity of \(U_0\) extends the bound to
\(X\setminus\{\sigma=0\}\). At a zero of \(\sigma\) the
right hand side is \(-\infty\). The argument applies to
every prescribed \(T'\) because each punctured neighborhood
of \(0\) meets \(T'\).
\label{endproof:thm:central}
\end{proof}

\section{Horizontal positivity under positive perturbations}\label{sec:positivity}

We now prove the horizontal positivity of the fiberwise potentials
for a fixed perturbation. On the common resolution the vertical
form may vanish in directions contracted by the map to the
model. The first task is to control the mixed terms in these
directions. We then use the convergence theorem of
Appendix~\ref{sec:entropy} to establish the horizontal inequality
for the potentials on the fibers of \(f\).

\subsection{The form on a resolution}

For \(\eps>0\) fixed, we work on a chart on which one
birational model suffices. Let \(U\subset\Delta\) be a disk and
\(G_1\subset G_0\) open with
\[
  (t,\eps,\cl(\eta(t,w(M))))\in\cU \quad ((t,M)\in U\times G_1)
\]
for a neighborhood \(\cU\) of Theorem~\ref{thm:walls}.
In the diagram \eqref{eq:wall-model} over \(U\) the morphism
\(p\colon\cW\to U\) is a submersion.
Write \(\alpha=\alpha_\eps(t,w(M))\), \(P=P_{t,\alpha}\), and
\[
             T_{\cX}=\theta+\eps\Omega
                   \quad\text{on }\cX_U\times G_1 ,
\]
where \(\Omega\) is as in Theorem~\ref{thm:periods}.
Forms with a real parameter always act on complex tangent
vectors in the manifold variable. Use \eqref{eq:horizontal-hessian}
also on \(\cW\times G_1\), in coordinates relative to \(p\).

For each \(F_i\), choose a positive integer \(l_i\) making
\(l_iF_i\) integral and a smooth Hermitian metric \(h_{F_i}\) on
\(\cO_{\cW}(l_iF_i)\). Let \(s_i\) be its canonical divisor
section, and put
\[
 \Theta_i=\frac{\ii}{l_i}\Theta_{h_{F_i}},\qquad
 \rho_i=\frac{1}{l_i}\log|s_i|^2_{h_{F_i}},\qquad
                 \ddc\rho_i=2\pi[F_i]-\Theta_i .
\]
These metrics are independent of \(M\). For a smooth real
function \(v_0\) on \(\cW\times G_1\) set
\begin{equation}\label{eq:TP}
 T_P=\mu^*T_{\cX}-\sum_{i<N_0}c_i(\alpha)\Theta_i+\cH v_0 .
\end{equation}
The pullback by \(\mu\) is taken at fixed \(M\).
The potential \(v_0\) will be chosen so that the vertical block
of \(T_P\) is \(P\).

\begin{theorem}[Mixed terms along a contraction]\label{thm:mixed}
\resultbookmark{3}{Mixed terms along a contraction}
For the diagram \eqref{eq:wall-model} and the forms in \eqref{eq:TP}, fix
\begin{assumptions}
\item a smooth family of K\"ahler forms \(\omega_{W,t}\)
on \(W_t\) independent of \(M\),
\item a smooth lift \(e_0\in C^\infty(\cW,T^{1,0}\cW)\) of
\(\partial_t\) under \(dp\).
\end{assumptions}
Then, locally on \(U\times G_1\), the following assertions hold.
\begin{assertions}
\item One can choose \(v_0\in C^\infty(\cW\times G_1,\R)\)
so that \(T_P|_{W_t}=P\) and \(T_P\) satisfies
\eqref{eq:compatibility} in relative coordinates on \(\cW\).
\item For every \(y\in Y_t\) and every smooth complex submanifold
\(S\) of \(W_t\) contained in \(r_t^{-1}(y)\), one has
\[
             T_P(e_0,\bar v)=0\qquad(v\in T^{1,0}S).
\]
\item On each relatively compact smaller parameter domain there
are \(C>0\) and an integer \(a\geq1\) such that, for
\(0<\sigma<1/2\), there is a smooth real function
\(\psi_\sigma\leq0\) on the corresponding part of \(\cW\),
independent of \(M\), satisfying
\begin{equation}\label{eq:mixed-bound}
 \begin{aligned}
 \omega_{\sigma,t}&=\omega_{W,t}+\ddc_{W_t}\psi_\sigma
                         \ \geq\ \tfrac12\omega_{W,t},\\
 \norm{\psi_\sigma}_{C^2}&\leq C\sigma^{-a},\\
 |T_P(e_0,\bar v)|^2
       &\leq C\bigl(\sigma\,\omega_{\sigma,t}(v,\bar v)
                         +\sigma^{-a}P(v,\bar v)\bigr),
                         \qquad v\in T^{1,0}W_t .
 \end{aligned}
\end{equation}
The norm includes derivatives in the complex base direction.
\end{assertions}
\end{theorem}\nopagebreak

The proof is given \hyperref[proof:thm:mixed]{in~\S\ref*{proof:thm:mixed}}.

Part~\textup{(ii)} refers to the tangent spaces of smooth
submanifolds in the contracted fiber. No assertion about its
full Zariski tangent space is needed. The vertical form \(P\)
can be degenerate, and the theorem makes no assumption of
semipositivity of \(T_P\) in all directions.

\subsection{The horizontal inequality}

To estimate the horizontal Hessian as both \(t\) and the
K\"ahler class vary, we work on the pullback of the frame
bundle to \(\cX_U\). In the chosen trivialization the potential
is the function
\[
 \begin{aligned}
 \widehat\varphi_\eps\colon\cX_U\times G_1
      &\longrightarrow[-\infty,\infty),\\
 (x,M)&\longmapsto
     \varphi_{f(x),\eps,w(M)}(x).
 \end{aligned}
\]
The class \(\alpha_\eps(t,w(M))\) is big throughout
\(U\times G_1\). Indeed, \(P\) is semipositive and
strictly positive on the isomorphism locus of \(r_t\), so its
class is nef with positive top self-intersection. By
\cite[Theorem~0.4]{DP}, \(\cl(P)\) contains a K\"ahler current.
Adding \(2\pi[N_{t,\alpha}]\) and pushing forward by \(\mu_t\)
gives a K\"ahler current in \(\alpha\) by \eqref{eq:class-id}.
In fact, the current before pushforward dominates a positive
multiple of \(\mu_t^*\omega_t\), whose pushforward is \(\omega_t\).
Let \(\cX^\circ\subset\cX_U\) be a dense open set over which
\(\mu\) is an isomorphism and on whose inverse image \(r\)
is an isomorphism onto an open subset of \(\cY\).
We require \(\mu^{-1}(\cX^\circ)\) to avoid the supports of the
\(F_i\), and \(\cX_U\setminus\cX^\circ\) to be analytic and
proper in every fiber. To see that such an open set exists, put
\[
 C=\bigcup_{i<N_0}\supp F_i
   \ \cup\ \{\operatorname{rank}(d\mu|_{\ker dp})<n\}
   \ \cup\ \{\operatorname{rank}(dr|_{\ker dp})<n\}.
\]
The ranks can be computed in local embeddings of the targets.
The set \(C\) is analytic and proper in every fiber. A point
of full vertical rank is isolated in the corresponding inverse
image. The fibers of each modification are connected by normality
of the target, so this point is the entire inverse image.
Since \(p\) is a submersion, full vertical rank gives full
rank on the total space. Properness then excludes other branches
near the image of the local embedding. This argument applies to
both maps. Remmert's theorem now gives the required open set
\(\cX^\circ=\cX_U\setminus\mu(C)\).

On \(W_t\) put
\begin{equation}\label{eq:density}
 d\mu_0=\frac{1}{n!}\exp\!\left(v_0+\sum_{i<N_0}c_i(\alpha)\rho_i\right)
                                \mu_t^*dV_t .
\end{equation}
The subscript \(0\) in \(d\mu_0\) indicates that the density
has not been regularized. It depends on \((t,M)\). We use \(P\) for the form
\(P_{t,\alpha}\) in \eqref{eq:positive-part}.

For a locally integrable \(v\), formula
\eqref{eq:horizontal-hessian} defines a matrix of distributions by
differentiation in \((z,t,M)\). We write \(A+\cH v\ge0\)
when this matrix plus \(A\) pairs nonnegatively with every
compactly supported smooth positive semidefinite Hermitian
matrix density in each relative coordinate chart. The
pairing uses the trace of the matrix product. Derivatives in \(M\)
act on the coefficients. The matrix indices refer only to the
complex tangent directions on \(\cX_U\).

\begin{theorem}[Horizontal positivity at a fixed perturbation]\label{thm:horizontal}
\resultbookmark{3}{Horizontal positivity at a fixed perturbation}
Suppose that
\begin{assumptions}
\item \(U\times G_1\) lies over a single neighborhood of
Theorem~\ref{thm:walls} for the fixed \(\eps>0\),
\item \(T_{\cX}\), \(P\), \(T_P\) and \(v_0\) are as in
Theorem~\ref{thm:mixed}.
\end{assumptions}
Then, after shrinking \(U\times G_1\) and the common
isomorphism locus \(\cX^\circ\), the following hold.
\begin{assertions}
\item For each \((t,M)\) there is a bounded
\(v_{t,M}\in\PSH(W_t,P)\) satisfying the Bedford--Taylor equation
\begin{equation}\label{eq:resolved-equation}
 \frac{(P+\ddc_{W_t}v_{t,M})^n}{n!}=e^{v_{t,M}}\,d\mu_0 .
\end{equation}
The bounds on \(v_{t,M}\) are uniform on compact subsets of
the parameter domain.
\item On \(\mu_t^{-1}(X_t\cap\cX^\circ)\) the potentials satisfy
\begin{equation}\label{eq:resolution-potential}
 \mu_t^*\varphi_{t,\eps,w(M)}
       = v_{t,M}+v_0|_{W_t\times\{M\}}
                      +\sum_{i<N_0}c_i(\alpha)\rho_i|_{W_t}.
\end{equation}
\item The function \(\widehat\varphi_\eps\) is continuous on
\(\cX^\circ\times G_1\) jointly in the manifold and frame variables.
\item On \(\cX^\circ\times G_1\) one has
\begin{equation}\label{eq:matrix-positive}
                      \theta+\eps\Omega+\cH\widehat\varphi_\eps
                                      \ \geq\ 0
\end{equation}
as a matrix of distributions.
\end{assertions}
\end{theorem}\nopagebreak

The proof is given \hyperref[proof:thm:horizontal]{at the end of~\S\ref*{proof:thm:horizontal}}.

The operator in \eqref{eq:matrix-positive} is fixed by the
original period map and the frame in Section~\ref{sec:periods}.
The open set, the resolution and the constants in
\eqref{eq:mixed-bound} can depend on \(\eps\). The fiber
equations determine the candidate for \(\widehat\varphi_\eps\).
To prove \eqref{eq:matrix-positive} we will use a second sequence
of potentials whose full matrices are positive and identify its
limit by Theorem~\ref{thm:convergence}.

\subsection{Vanishing along a contracted fiber}

The first step in proving Theorem~\ref{thm:mixed} is to choose
the potential \(v_0\) so that the vertical block of \(T_P\)
is the pullback of the K\"ahler form on the model. We must
also check that the two identities in \eqref{eq:compatibility}
survive the change of representative. We work in coordinates
relative to \(p\colon\cW\to U\), with estimates uniform on
compact subsets of \(U\times G_1\).

\begin{lemma}[The potential on the resolution]\label{lem:vp}
\auxbookmark{3}{Lemma}{The potential on the resolution}
In \eqref{eq:TP} fix the metrics on the divisors. Then
\begin{assertions}
\item the equation
\[
 \ddc_{W_t}v_0=P-\mu_t^*(\theta|_{X_t}+\eps\eta(t,w(M)))
                   +\sum_i c_i(\alpha)\Theta_i|_{W_t}
\]
has a unique solution with
\(\int_{W_t}v_0\,\omega_{W,t}^n=0\).
This solution is smooth in all variables,
\item the two identities \eqref{eq:compatibility} hold for
\(\mu^*T_{\cX}\), for each \(c_i(\alpha)\Theta_i\), and for
\(T_P\). They are preserved by addition of a closed real
\((1,1)\)-form independent of \(M\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:vp}{Lemma}{4}
Equality of the vertical classes gives \(v_0\).
The point requiring care is the second identity in
\eqref{eq:compatibility} under a change of lift, since
\(T_{\cX}\) need not be closed.

\proofstep{Normalization on \(W_t\)}
By \eqref{eq:class-id} the right hand side of \textup{(i)}
is an exact real \((1,1)\)-form on \(W_t\).
The \(\partial\dbar\)-lemma gives the potential, unique up
to a constant. The mean-zero Green operator of
\(\omega_{W,t}\) applied to the trace gives the normalized
solution, smooth in \((t,M)\) by elliptic theory.

\proofstep{The horizontal coefficient}
Locally a smooth potential \(u\) for the closed vertical block
of \(T_{\cX}\) can be chosen smoothly in the parameters by
the local \(\partial\dbar\)-lemma with parameters.
Subtracting \(\cH u\) preserves both identities since vertical
derivatives commute with \(D,\bar D,\mathscr L\).
The residual block matrix has vertical block zero, mixed row
\(H'\) and horizontal coefficient \(h'\) with
\[
 \partial_i H'_{\bar j}=0,\qquad
 \partial_i\partial_{\bar j}h'=0 .
\]
For a relative holomorphic map \((t,z)\mapsto(t,F(t,z))\),
the pulled back row has coefficients
\(H'_{\bar j}(t,F,M)\overline{\partial_kF^j}\).
They are antiholomorphic in \(z\). The new horizontal coefficient
is
\[
 h'(t,F,M)+2\operatorname{Re}\!
       \left(\sum_j H'_{\bar j}(t,F,M)\overline{\partial_tF^j}\right),
\]
which is pluriharmonic in \(z\).
The chain rule along \eqref{eq:graph} gives
\(\mu^*\cH u=\cH(\mu^*u)\). This proves compatibility for
\(\mu^*T_{\cX}\), even where \(d\mu\) drops rank.

A closed form independent of \(M\) is locally \(\cH\) of an
\(M\)-independent potential. Furthermore \(c_i(\alpha)\)
is independent of \(z\) and is killed by \(D,\bar D,\mathscr L\)
by Theorem~\ref{thm:periods}. Thus multiplication of
\(\Theta_i\) by \(c_i(\alpha)\) preserves both identities.
Linearity in \eqref{eq:TP} proves \textup{(ii)}.
\label{endproof:lem:vp}
\end{proof}

Subtracting a local potential pulled back from the target
isolates the part of the mixed term that the vertical form
\(P\) does not directly control.
Let \(V_i\) be local ambient charts of \(\cY\), with smooth
strictly plurisubharmonic fiber potentials \(p_i\) for
\(\omega_{Y,t,\alpha}\). On \(r^{-1}(V_i)\) put
\[
       B_i=T_P-\cH(r^*p_i),\qquad
       h_i(\bar v)=B_i(e_0,\bar v),\quad v\in T^{1,0}W_t .
\]
Fix a nonnegative partition of unity \(\chi_i\) subordinate to
the charts, and use the same letters for its pullback.

\begin{lemma}[The residual one-forms]\label{lem:residual}
\auxbookmark{3}{Lemma}{The residual one-forms}
On \(r^{-1}(V_i)\) let \(h_i=B_i(e_0,\cdot)|_{T^{0,1}W_t}\).
Then
\begin{assertions}
\item \(B_i\) has zero vertical block. The form \(h_i\) is
independent of the lift \(e_0\) and is antiholomorphic on
\(W_t\cap r^{-1}(V_i)\).
\item The semipositive vertical form \(B\) defined by
\(B(v,\bar v)=\sum_i\chi_i|h_i(\bar v)|^2\) satisfies
\[
 |T_P(e_0,\bar v)|^2\le C\bigl(P(v,\bar v)+B(v,\bar v)\bigr).
\]
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:residual}{Lemma}{4}
Subtracting the local potential removes the vertical block,
since \(\ddc_{W_t}r_t^*p_i=P\). Thus changing \(e_0\) by a
vertical vector leaves \(h_i\) unchanged. With \(e_0=\partial_t\),
\eqref{eq:compatibility} gives
\[
 \partial_j(h_i)_{\bar k}
   =DP_{j\bar k}-D\partial_j\partial_{\bar k}(r^*p_i)=0 .
\]
Each term of \(\cH(r^*p_i)(e_0,\bar v)\) contains
\(\overline{dr_t(v)}\) by the chain rule. Strict positivity
of the ambient fiber potentials gives
\[
 |\cH(r^*p_i)(e_0,\bar v)|^2\le C|dr_t(v)|^2\le C'P(v,\bar v)
\]
on the compact sets in use. The inequality
\(|a+b|^2\le2(|a|^2+|b|^2)\), summed with weights \(\chi_i\),
gives \textup{(ii)}.
\label{endproof:lem:residual}
\end{proof}

The restriction of \(h_i\) to a contracted fiber can be
studied on a resolution of that fiber. The relevant fact
is the vanishing of the first cohomology of the entire
reduced inverse image, including the intersections of its
components.

\begin{lemma}[The reduced fiber over a point]\label{lem:reduced}
\auxbookmark{3}{Lemma}{The reduced fiber over a point}
Let \(y\in Y_t\) and choose a projective modification
\(\pi\colon\widehat W\to W_t\) by smooth blowups so that
\(D_y=((r_t\pi)^{-1}(y))_{\rm red}\) is a simple normal
crossing divisor. Then
\begin{assertions}
\item \(R^1(r_t\pi)_*\R_{\widehat W}=0\) and
\(H^1(D_y,\C)=0\),
\item a collection of antiholomorphic one-forms on the
irreducible components of \(D_y\) which agree on their
intersections vanishes on every component.
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:reduced}{Lemma}{4}
The relevant cohomology group belongs to the union \(D_y\).
Agreement on the intersections lets us use that group to
control the forms on the individual components.

\proofstep{The fiber of the resolution}
The space \(Y_t\) is normal with rational singularities by
Theorem~\ref{thm:walls}. Thus \(g_y=r_t\pi\) satisfies
\((g_y)_*\cO_{\widehat W}=\cO_{Y_t}\) and
\(R^1(g_y)_*\cO_{\widehat W}=0\). Units also descend.
The exponential sequence gives an exact sequence of sheaves
\[
 \cO_{Y_t}\xrightarrow{\ \exp(2\pi\ii\,\cdot)\ }
 \cO_{Y_t}^{*}\longrightarrow R^1(g_y)_*\mathbb Z_{\widehat W}
 \longrightarrow 0 .
\]
Each unit admits a local holomorphic logarithm, so the last
direct image vanishes. By proper base change every fiber has
zero first integral cohomology. The fibers are compact analytic
spaces and have the homotopy type of finite CW complexes.
The universal coefficient theorem and proper base change now
give \(R^1(g_y)_*\R_{\widehat W}=0\) and \(H^1(D_y,\C)=0\),
since reduction preserves the underlying topological space.

\proofstep{A class on the union}
On each irreducible component \(D_\lambda\) of \(D_y\),
the given antiholomorphic one-form \(\alpha_\lambda\) is
harmonic and closed because \(D_\lambda\) is compact K\"ahler.
The alternating complex of constant sheaves on the components,
double intersections and higher intersections resolves
\(\C_{D_y}\), as is seen on each stalk from the simplex of
components through the point. Resolving each term by smooth
de Rham forms thus computes \(H^*(D_y,\C)\).
In total degree one the pair
\(((\alpha_\lambda)_\lambda,0)\) is closed, since the restrictions
agree on all double intersections. Its class vanishes by
\textup{(i)}. Thus each \(\alpha_\lambda\) is exact, hence zero
by harmonicity.
\label{endproof:lem:reduced}
\end{proof}

We apply this vanishing to the restrictions of
\(\pi^*h_i\). To estimate the mixed term on \(W_t\), we need
the conclusion on every smooth submanifold of a contracted
fiber, including those contained in its singular locus.

\begin{proposition}[Restriction of the mixed term]\label{prop:contracted}
\auxbookmark{3}{Proposition}{Restriction of the mixed term}
Suppose that
\begin{assumptions}
\item \(y\in V_i\cap Y_t\),
\item \(S\) is a local smooth complex submanifold of \(W_t\)
contained in \(r_t^{-1}(y)\).
\end{assumptions}
Then
\begin{assertions}
\item \(h_i|_S=0\) and \(B|_S=0\),
\item \(T_P(e_0,\bar v)=0\) for \(v\in T^{1,0}S\).
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:contracted}{Proposition}{4}
The submanifold \(S\) may lie entirely in the singular locus
of \(r_t^{-1}(y)\). We prove vanishing first on the components
of \(D_y\), then descend along a component dominating \(S\).

\proofstep{On the normal crossing divisor}
The point of passing to \(D_y\) is to use the compatibility
of the restrictions even when \(r_t^{-1}(y)\) is singular.
On the modification of Lemma~\ref{lem:reduced}, each form
\((\pi^*h_i)|_D\) on a component \(D\) of \(D_y\) is
antiholomorphic by Lemma~\ref{lem:residual}.
The forms agree on double intersections because they are
restrictions of \(\pi^*h_i\). Lemma~\ref{lem:reduced}\textup{(ii)}
therefore gives \((\pi^*h_i)|_D=0\) for every \(D\).

\proofstep{Descent to \(S\)}
To descend the vanishing, fix \(x\in S\) and choose a chart
\(U_x\) in which \(S_x=S\cap U_x\) is closed and connected.
Let \(A\) be a component of \(\pi^{-1}(S_x)\) dominating
\(S_x\). Since \(A\subset D\) for some component \(D\) of
\(D_y\), the pullback of \(h_i\) to a resolution
\(\widetilde A\to A\) vanishes. The induced map
\(\widetilde A\to S_x\) is submersive over a dense open subset
of \(S_x\). Hence \(h_i|_{S_x}=0\) by continuity. As \(x\)
was arbitrary, \(h_i|_S=0\). The argument applies to every
\(V_i\) containing \(y\), so \(B|_S=0\).

For \(v\in T^{1,0}S\) we also have \(dr_t(v)=0\). Every term
in \(\cH(r^*p_i)(e_0,\bar v)\) contains a factor
\(\overline{dr_t(v)}\) in ambient coordinates. The definition
of \(h_i\) therefore gives \(T_P(e_0,\bar v)=0\).
\label{endproof:prop:contracted}
\end{proof}

\subsection{A quantitative estimate near the rank strata}

We next turn the vanishing in Proposition~\ref{prop:contracted}
into an estimate near the locus where the rank of \(dr\)
drops. On each stratum we use \(P\) to control tangential
directions detected by \(dr\). Regularized logarithms of
the defining ideals supply the missing normal directions.

Fix compact subsets \(K\Subset\cW\) and \(K_G\Subset G_1\).
In a neighborhood of \(K\) choose a filtration by reduced
closed analytic subsets
\[
      \cW=Z_0\supset Z_1\supset\cdots\supset Z_q=\varnothing
\]
such that \(S_i=Z_i\setminus Z_{i+1}\) is smooth and \(r|_{S_i}\)
has constant rank on each component. We include in \(Z_{i+1}\)
the singular loci of the components of \(Z_i\), their pairwise
intersections and the loci where the rank drops. Ranks are
computed in ambient charts of the target. We use
finitely many relatively compact coordinate charts covering
\(K\), each with the map and all chosen generators defined
on a neighborhood of its closure.

For \(0<i<q\) let \(f_{i,a}\) be local holomorphic generating
columns for the reduced ideal of \(Z_i\). Take a subordinate
smooth partition \((\chi_a)\) and, for \(0<h\le1\), put
\[
 p_i'=\sum_a\chi_a|f_{i,a}|^2,\qquad
 \rho_{i,h}=\log(h+p_i'),\qquad
 L_i=\ii\sum_{a,k}\chi_a\,df_{i,a,k}\wedge d\bar f_{i,a,k}.
\]
We set \(L_0=0\), and \(L_i\) in a vertical estimate denotes its
restriction to the fiber. We set
\(\operatorname{dist}(x,\varnothing)=+\infty\).

\begin{lemma}[Regularized logarithms of the strata]\label{lem:logstrata}
\auxbookmark{3}{Lemma}{Regularized logarithms of the strata}
Fix a Hermitian metric \(\omega_{\rm tot}\) on \(\cW\).
Then, on \(K\) and for \(0<i<q\),
\begin{assertions}
\item \(\ddc\rho_{i,h}\ge-C\omega_{\rm tot}\) and
\(\ddc\rho_{i,h}|_x=h^{-1}L_i|_x\) as ambient forms at \(x\in Z_i\),
\item \(\|\rho_{i,h}\|_\infty\le C(1+|\log h|)\) and
\(\|\rho_{i,h}\|_{C^3}\le C h^{-3}\), with \(C\) independent of \(h\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:logstrata}{Lemma}{4}
For a lower bound independent of \(h\), we write \(h+p_i'\)
as a squared norm. Near each \(x\in K\) some \(\chi_b\) is
bounded below by a positive constant. The generators active
near \(x\) satisfy \(f_{i,a}=A_af_{i,b}\) with \(A_a\)
holomorphic and \(A_b=I\). Thus
\[
 h+p_i'=\|(\sqrt h,f_{i,b})\|^2_{1\oplus H},\qquad
 H=\sum_a\chi_a A_a^*A_a\ge\chi_b I .
\]
In a normal frame the derivative terms in the Levi form of
the logarithm are nonnegative by Cauchy--Schwarz.
The curvature of \(1\oplus H\) is bounded on smaller charts.
A finite cover gives the first bound. On \(Z_i\),
\(p_i'=\partial p_i'=0\) and \(\ddc p_i'=L_i\).
Finally \(h\le h+p_i'\le C\), and differentiating the logarithm
\(k\) times gives \(O(h^{-k})\) for \(1\le k\le3\).
\label{endproof:lem:logstrata}
\end{proof}

Along \(S_i\) the common kernel of \(dr\) and the differentials
of the defining equations of \(Z_i\) is tangent to a contracted
fiber. A lower bound for the nonzero singular values of this joint
differential will control the error in estimating \(B\).

\begin{lemma}[An estimate on a rank stratum]\label{lem:rankstratum}
\auxbookmark{3}{Lemma}{An estimate on a rank stratum}
For \(i>0\) write \(A_{i,b}=(df_{i,b},dr)\) in the chosen
ambient coordinates and set \(A_{0,b}=dr\).
Fix \(a,c_0>0\). Suppose that
\begin{assumptions}
\item \(x\in S_i\cap K\), \(M\in K_G\), \(0<\sigma<1/2\) and
\(\operatorname{dist}(x,Z_{i+1})\ge\sigma^a/2\),
\item for \(i>0\) the chosen chart satisfies \(\chi_b(x)\ge c_0\).
\end{assumptions}
Then there are \(C,b_0>0\), independent of \(x,\sigma,M\), such that
\begin{assertions}
\item each nonzero singular value of \(A_{i,b}(x)\)
is at least \(C^{-1}\sigma^{b_0}\),
\item \(B\le C\sigma^{-2b_0}(P+L_i)\) on vertical vectors at \(x\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:rankstratum}{Lemma}{4}
The estimate for \(B\) depends on the smallest nonzero
singular value of the joint differential. Including the
ideal generators restricts its kernel to the tangent space
of the smooth stratum.

\proofstep{The minors}
On each component of \(Z_i\) meeting \(S_i\), let \(m\) be
the rank of \(A_{i,b}\) on the smooth constant-rank stratum.
For \(i>0\) this rank is the codimension of the component
plus the rank of \(r|_{S_i}\), since the ideal is reduced.
For \(i=0\) it is the rank of \(dr\). When \(m>0\), the common
zero set on the component of the \(m\)-rowed minors lies in
\(Z_{i+1}\). The analytic \L{}ojasiewicz inequality applied to
the minors and the equations of the component gives
\[
 \|\textstyle\bigwedge^m A_{i,b}(x)\|
   \ge c\min\{1,\operatorname{dist}(x,Z_{i+1})\}^{N}
   \ge c'\sigma^{aN}.
\]
On a chart with empty zero set one uses the positive minimum
on a smaller compact chart. The left side is the product of
the \(m\) positive singular values, each bounded above.
A finite cover gives \textup{(i)} with a common exponent.

\proofstep{The kernel}
At \(x\in S_i\), \(\ker A_{i,b}(x)\) is tangent to the smooth
local fiber of \(r|_{S_i}\) through \(x\) by the constant rank
theorem. It is vertical since \(p=g\circ r\). Proposition~\ref{prop:contracted}
annihilates this kernel for \(B\). If \(v=v_0+v_\perp\) is
the orthogonal decomposition of a vertical vector into the
kernel and its complement, both parts are vertical and
\[
 B(v,\bar v)=B(v_\perp,\bar v_\perp)
   \le C|v_\perp|^2\le C\sigma^{-2b_0}|A_{i,b}v|^2 .
\]
For \(m=0\) the left side vanishes. For \(i>0\) the bound
\(\chi_b(x)\ge c_0\) controls \(|df_{i,b}v|^2\) by \(C L_i(v,\bar v)\).
The ambient potential gives \(|dr(v)|^2\le C P(v,\bar v)\)
for all \(i\), proving \textup{(ii)}.
\label{endproof:lem:rankstratum}
\end{proof}

The preceding estimate is uniform away from the next stratum.
We combine the logarithms at successively chosen scales so that
the resulting bound holds on all of \(K\), with a single
potential for every frame in \(K_G\).

\begin{proposition}[A potential independent of the frame]\label{prop:stratified}
\auxbookmark{3}{Proposition}{A potential independent of the frame}
For \(B,P,\omega_{W,t}\) on \(K\times K_G\), let
\(0<\sigma<1/2\). Then one can choose a smooth real function
\(\psi_\sigma\) on \(\cW\), independent of \(M\), such that
for uniform constants \(C>0\), \(N\ge1\),
\begin{assertions}
\item \(\psi_\sigma\le0\),
\(\|\psi_\sigma\|_{C^2}\le C\sigma^{-N}\), and
\(\omega_{\sigma,t}=\omega_{W,t}+\ddc_{W_t}\psi_\sigma
\ge\tfrac12\omega_{W,t}\),
\item \(B\le\sigma\,\omega_{\sigma,t}+C\sigma^{-N}P\).
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:stratified}{Proposition}{4}
The estimate for \(B\) on \(S_i\) deteriorates as one
approaches \(Z_{i+1}\). We therefore work from the deepest
stratum outwards. Each logarithm must control the directions
normal to its stratum without spoiling the estimates already
obtained near the deeper strata.

\proofstep{A common lower bound}
Lemma~\ref{lem:logstrata} gives a lower bound independent
of the regularization parameter. With \(\omega=\omega_{W,t}\),
we can therefore fix \(c>0\) so small that
\[
 \omega+\sum_{0<i<q}c_i'\ddc_{W_t}\rho_{i,\lambda_i}
           \ge\tfrac34\omega
       \qquad(0\le c_i'\le c,\ 0<\lambda_i\le1).
\]
For \(\lambda_i=\sigma^{m_i}\) with \(m_i>0\) put
\(\psi_\sigma=\sum_{0<i<q}c\rho_{i,\lambda_i}-C_0\).
The functions \(p_i'\) are bounded on \(K\), so one \(C_0\)
makes \(\psi_\sigma\le0\) for all choices of the exponents.

\proofstep{Choice of \(m_i\)}
For a closed set \(Z\) let \(N_b(Z)\) denote its open
\(b\)-neighborhood in the fixed metric. Suppose we have
the estimate for \(B\) on \(N_{\sigma^a}(Z_{i+1})\) for
some \(a>0\). The induction starts with \(Z_q=\varnothing\).
On \(Z_i\setminus N_{\sigma^a/2}(Z_{i+1})\),
Lemma~\ref{lem:rankstratum} gives
\(B\le C\sigma^{-2b_0}(P+L_i)\). For \(i>0\) the identity
\(L_i=\sigma^{m_i}\ddc_{W_t}\rho_{i,\lambda_i}\) on vertical
vectors along \(Z_i\) allows us to absorb \(L_i\).
Indeed, \(m_i>2b_0+2\) gives, for small \(\sigma\),
\[
 B\le C\sigma^{-2b_0}P+
                    \tfrac{c\sigma}{2}\ddc_{W_t}\rho_{i,\lambda_i}.
\]
For \(i=0\) we have \(L_0=0\), so \(B\le C\sigma^{-2b_0}P\).

\proofstep{Passing to a tube}
To extend the estimate off \(Z_i\) we need only the first
derivatives of \(B,P\) and \(\ddc_{W_t}\rho_{i,\lambda_i}\).
They are bounded in smooth vertical frames by a fixed power
of \(\sigma^{-1}\) by Lemma~\ref{lem:logstrata}. We can
therefore choose \(a'>a\) so that variation over a distance
\(\sigma^{a'}\) costs at most \(\sigma\omega/4\) in the
inequality for \(B\). For
\(x\in N_{\sigma^{a'}}(Z_i)\setminus N_{\sigma^a}(Z_{i+1})\),
a nearest point \(z\in Z_i\) satisfies
\[
 \operatorname{dist}(z,Z_{i+1})\ge\sigma^a-\sigma^{a'}
 \ge\sigma^a/2 .
\]
We take nearest points in slightly enlarged charts, with the
estimates on a compact neighborhood of \(K\). The inequality
at \(z\) thus gives the required bound at \(x\) up to the
error \(\sigma\omega/4\).

\proofstep{The remaining logarithms}
The freedom to vary the coefficients \(c_j'\) in the common
lower bound gives, for \(i>0\),
\[
 \omega_{\sigma,t}-\tfrac c2\ddc_{W_t}\rho_{i,\lambda_i}
          \ge\tfrac34\omega .
\]
After multiplication by \(\sigma\), this absorbs the error
\(\sigma\omega/4\) for every choice of the remaining scales.
For \(i=0\) we use \(\omega_{\sigma,t}\ge3\omega/4\) directly.
Descending to \(Z_0=\cW\) covers \(K\). The finitely many
exponents give a common \(N\) for the coefficient of \(P\)
and the \(C^2\) norm of \(\psi_\sigma\), including its base
derivatives. For \(\sigma\) bounded away from zero, a fixed
smaller value of \(\sigma\) suffices after increasing \(C\).
\label{endproof:prop:stratified}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:mixed}]
\proofanchor{thm:mixed}{Theorem}{3}
The essential estimate separates directions detected by \(r_t\)
from directions along the contracted fibers. The latter enter
only through a potential independent of \(M\).

\proofstep{The residual row}
Lemma~\ref{lem:vp} supplies the normalized \(v_0\) and the two
identities in \eqref{eq:compatibility}, proving \textup{(i)}.
On each target chart, the mixed row of
\(\cH(r^*p_i)\) vanishes on \(\ker dr_t\).
Proposition~\ref{prop:contracted} gives the vanishing of the
remaining row \(h_i\) on the tangent space of every smooth
submanifold of a fiber of \(r_t\). This proves \textup{(ii)}.

\proofstep{One potential for all frames}
For \(U'\Subset U\) and \(G'\Subset G_1\) we use
\(K=p^{-1}(\overline{U'})\) and \(K_G=\overline{G'}\) in
Proposition~\ref{prop:stratified}. Properness of \(p\) makes
\(K\) compact. By Lemma~\ref{lem:residual} and the proposition,
\[
 |T_P(e_0,\bar v)|^2
 \le C(P+B)(v,\bar v)
 \le C'\bigl(\sigma\,\omega_{\sigma,t}
                   +(1+\sigma^{-N})P\bigr)(v,\bar v).
\]
The functions defining the strata on \(K\) depend only on \(r\).
The same \(\psi_\sigma\) thus works on \(U'\times G'\), and
the \(C^2\) bound in the proposition includes the base derivatives.
Any integer \(a\ge\max\{1,N\}\) gives \eqref{eq:mixed-bound}.
\label{endproof:thm:mixed}
\end{proof}

For a change of background in the frame variables, it is
useful to know how the mixed estimate behaves under convex
combinations. A uniformly positive vertical block controls its
own mixed term without any correction to the potential.

\begin{corollary}[A convex combination of backgrounds]\label{cor:convex}
\auxbookmark{3}{Corollary}{A convex combination of backgrounds}
In the fixed splitting let \(T_+\) be a smooth Hermitian form
with uniformly positive vertical block \(P_+\). Suppose that
\begin{assumptions}
\item \(\lambda\) is a smooth function of the real frame
variables with \(0\le\lambda\le1\),
\item the estimate of Proposition~\ref{prop:stratified}
holds on a neighborhood of \(\supp\lambda\) in the parameter
chart, with the same \(\psi_\sigma\).
\end{assumptions}
Put \(T_\lambda=\lambda T_P+(1-\lambda)T_+\) and
\(P_\lambda=\lambda P+(1-\lambda)P_+\). Then, for vertical
vectors \(v\),
\begin{assertions}
\item \(P_\lambda\ge0\) and
\[
 |T_\lambda(e_0,\bar v)|^2\le
 \lambda|T_P(e_0,\bar v)|^2+(1-\lambda)|T_+(e_0,\bar v)|^2,
\]
\item with constants independent of \(\lambda\) and \(\sigma\),
\[
 |T_\lambda(e_0,\bar v)|^2\le
 C\bigl(\sigma\,\omega_{\sigma,t}(v,\bar v)
                   +\sigma^{-N}P_\lambda(v,\bar v)\bigr).
\]
\end{assertions}
\end{corollary}

\begin{proof}
\proofanchor{cor:convex}{Corollary}{4}
Positivity of the vertical blocks gives \(P_\lambda\ge0\).
The difference between the right and left sides of the squared
norm inequality in \textup{(i)} is
\(\lambda(1-\lambda)|(T_P-T_+)(e_0,\bar v)|^2\).
On the compact sets in question,
\(|T_+(e_0,\bar v)|^2\le C P_+(v,\bar v)\) by uniform positivity.
Lemma~\ref{lem:residual} and Proposition~\ref{prop:stratified}
bound the first summand in \textup{(i)} by
\(C\lambda(\sigma\omega_{\sigma,t}+\sigma^{-N}P)(v,\bar v)\).
Since \(\lambda\le1\le\sigma^{-N}\), the sum gives \textup{(ii)}.
\label{endproof:cor:convex}
\end{proof}

Corollary~\ref{cor:convex} is a pointwise estimate.
We use \eqref{eq:compatibility} on the open set where
the original background \(T_P\) is unchanged.

\subsection{Identifying a limit on the resolution}

We first identify any bounded solution on the resolution
with the potential on the original fiber, up to the explicit
divisorial terms. This identification uses only the fiber
equation. It will also be used in Appendix~\ref{sec:entropy}
to identify the limit of the regularized potentials.

\begin{proposition}[Descent of a bounded solution]\label{prop:descend}
\auxbookmark{3}{Proposition}{Descent of a bounded solution}
In the decomposition \eqref{eq:positive-part} let
\(P=P_{t,\alpha}\). Suppose that
\begin{assumptions}
\item \(v\in\PSH(W_t,P)\) is bounded,
\item \(v\) solves \eqref{eq:resolved-equation}.
\end{assumptions}
Then
\begin{assertions}
\item \(\Vol_{X_t}(\alpha)=\int_{W_t}\cl(P)^n\),
\item the function
\(v+v_0+\sum_i c_i(\alpha)\rho_i\) has curvature current,
relative to \(\mu_t^*\xi_{t,\eps,w(M)}\), equal to
\[
         P+\ddc_{W_t}v+2\pi[N_{t,\alpha}],
\]
\item on \(\mu_t^{-1}(X_t\cap\cX^\circ)\) one has
\(v+v_0+\sum_i c_i(\alpha)\rho_i
=\varphi_{t,\eps,w(M)}\circ\mu_t\), with
\(\varphi_{t,\eps,w(M)}\) as in \eqref{eq:ma}.
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:descend}{Proposition}{4}
The equation on the common isomorphism locus determines the
potential on \(X_t\) once its Monge--Amp\`ere mass is known.
The orthogonality in Theorem~\ref{thm:walls} gives this mass
before any comparison of potentials.

\proofstep{The volume of the positive part}
Write \(A=\mu_t^*\alpha\), \(B_P=\cl(P)\) and
\(N=N_{t,\alpha}\). The positive current \(P+2\pi[N]\)
represents \(A\) in our normalization and has absolutely
continuous part \(P\). Thus \(\Vol_{W_t}(A)\ge B_P^n\).
Each component of \(N\) is \(r_t\)-exceptional, so
\(A\cdot B_P^{n-1}=B_P^n\). Since \(B_P\) is nef and big,
Lemma~\ref{lem:volineq} gives
\[
  \Vol_{W_t}(A)(B_P^n)^{n-1}
      \le (A\cdot B_P^{n-1})^n=(B_P^n)^n .
\]
Division by \((B_P^n)^{n-1}\) and invariance under modification
give \textup{(i)}.

\proofstep{The descended potential}
Set \(\xi=\xi_{t,\eps,w(M)}\) and
\(q=v+v_0+\sum_i c_i(\alpha)\rho_i\) on \(W_t\).
Equation~\eqref{eq:TP} and the divisor formula give
\[
  \mu_t^*\xi+\ddc_{W_t}q=P+\ddc_{W_t}v+2\pi[N],
\]
which proves \textup{(ii)}. Over \(X_t^\circ=X_t\cap\cX^\circ\)
let \(q_X=q\circ\mu_t^{-1}\). Since \(v\) is bounded and the
divisorial coefficients are positive, \(q\) is bounded above
on \(W_t\). After addition of a local potential for \(\xi\),
the plurisubharmonic extension theorem across
\(X_t\setminus X_t^\circ\) gives the upper semicontinuous
extension \(q_X\in\PSH(X_t,\xi)\).

\proofstep{Full mass and uniqueness}
On \(\mu_t^{-1}(X_t^\circ)\), equations \eqref{eq:resolved-equation}
and \eqref{eq:density} yield
\[
  \mu_t^*\MA_\xi(q_X)
       =(P+\ddc_{W_t}v)^n=n!\,e^v d\mu_0
       =e^q\mu_t^*dV_t .
\]
Both measures on \(X_t\) give zero mass to the analytic
complement of \(X_t^\circ\). The Bedford--Taylor measure on
\(W_t\) likewise gives zero mass to its inverse image, since
\(v\) is bounded. Hence the equation holds on \(X_t\), with
\[
  \int_{X_t}\MA_\xi(q_X)
   =\int_{W_t}(P+\ddc_{W_t}v)^n
   =\int_{W_t}P^n=(2\pi)^n\Vol_{X_t}(\alpha).
\]
The middle equality follows by Bedford--Taylor integration
by parts on the compact fiber. Proposition~\ref{prop:fullmass}
identifies \(q_X\) with \(\varphi_{t,\eps,w(M)}\), proving
\textup{(iii)}.
\label{endproof:prop:descend}
\end{proof}

For a sequence with positive regularized matrices, local
\(L^1\) convergence in all variables suffices to pass from
the fiberwise identity to the horizontal inequality.
Indeed, the operator \(\cH\) is linear and the term involving
\(\delta_j\) can be transferred to the test density.

\begin{lemma}[Passage to the matrix of distributions]\label{lem:matrixlimit}
\auxbookmark{3}{Lemma}{Passage to the matrix of distributions}
Let \(\mathcal O\subset\mu^{-1}(\cX^\circ)\times G_1\)
be open. Suppose that on \(\mathcal O\)
\begin{assumptions}
\item \(U_j\) are smooth functions converging to \(v\)
in \(L^1_{\rm loc}\), \(\delta_j,\kappa_j\to0\), and \(J\)
is a fixed smooth family of Hermitian forms,
\item \(T_P+\kappa_j J+\cH U_j+
\delta_j(\Delta_{\mathscr M}U_j)\ii\,dt\wedge d\bar t\ge0\),
where \(\Delta_{\mathscr M}=\sum_a W_{E_a}^2\)
for a Hilbert--Schmidt orthonormal basis \((E_a)\) of
\(\frgl_d(\R)\),
\item \(\mu^*\widehat\varphi_\eps=v+v_0+\sum_i c_i(\alpha)\rho_i\)
almost everywhere.
\end{assumptions}
Then on \(\mathcal O\)
\begin{assertions}
\item \(T_P+\cH v\ge0\) as a matrix of distributions,
\item \(\cH\bigl(\sum_i c_i(\alpha)\rho_i\bigr)=
-\sum_i c_i(\alpha)\Theta_i\) and
\(T_P+\cH v=\mu^*(T_{\cX}+\cH\widehat\varphi_\eps)\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:matrixlimit}{Lemma}{4}
The factor \(\delta_j\) suffices once both parameter derivatives
act on the test density. For a compactly supported smooth
density \(\phi\) on \(\mathcal O\),
\[
 \langle\delta_j\Delta_{\mathscr M}U_j,\phi\rangle
  =\delta_j\langle U_j,\Delta_{\mathscr M}^*\phi\rangle\to0,
 \qquad \cH U_j\to\cH v\quad\text{in distributions}.
\]
Testing on smooth vector fields with nonnegative compactly
supported densities proves \textup{(i)}. By
Theorem~\ref{thm:periods}, \(D,\bar D,\mathscr L\) kill
\(c_i(\alpha)\), which has no vertical derivatives. Thus
\[
 \cH(c_i(\alpha)\rho_i)=c_i(\alpha)\ddc\rho_i
                       =-c_i(\alpha)\Theta_i
 \quad\text{on }\mathcal O .
\]
On the isomorphism locus the chain rule for \(\mu\) commutes
with \(\cH\), also on distributions by approximation.
Substitution of \textup{(c)} into \eqref{eq:TP} proves
\textup{(ii)}.
\label{endproof:lem:matrixlimit}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:horizontal}]
\proofanchor{thm:horizontal}{Theorem}{3}
The fiberwise equations identify the limit uniquely. To retain
positivity in the horizontal direction, we need convergence of
the potentials on the product with the real frame chart. This
allows every derivative in \(\cH\) to act on the test density.

\proofstep{The bounded potentials on the resolution}
We work in the charts \(\Delta_{r_0}\times O\) of
Section~\ref{subsec:data}. The divisor \(E\) of
Proposition~\ref{prop:Emetric} is supported on the exceptional
divisors of \(\mu\) and the supports of the \(F_i\).
The common isomorphism locus avoids
\(\mu(\supp E)\), an analytic subset proper in every fiber.
Proposition~\ref{prop:extendeddata} gives the uniform bound for
the smooth fiberwise solutions \(u_{\kappa,\tau}\).
Propositions~\ref{prop:taulimit} and~\ref{prop:kappalimit}
first remove the regularization of the density and then the
positive perturbation of the vertical form. Their limit
\(v_{t,M}=u_0|_{W_t\times\{M\}}\) satisfies
\eqref{eq:resolved-equation} with the same bound on every
smaller compact parameter set. This proves \textup{(i)}.

\proofstep{Identification and continuity}
Proposition~\ref{prop:descend} gives
\eqref{eq:resolution-potential} on the common isomorphism
locus. In particular the limits from two overlapping charts
agree off a proper analytic subset of each fiber. Adding a
local potential of \(P\) gives two plurisubharmonic functions
equal almost everywhere, hence everywhere. The estimate
\(0\le u_\kappa-u_0\le C\kappa(1+R)\) in
Proposition~\ref{prop:kappalimit} gives uniform convergence
on compact sets off \(\supp E\), where \(R\) is the logarithmic
weight of \(E\). Each \(u_\kappa\) is jointly continuous.
The other terms in \eqref{eq:resolution-potential} are smooth
on the common isomorphism locus, proving \textup{(ii)} and
\textup{(iii)}.

\proofstep{The Schur complement in the smooth case}
The original equation suffices on a chart with \(E=0\).
Indeed \eqref{eq:Ecurv} gives \(P>0\), and \(d\mu_0\) is
smooth and strictly positive. The smooth fiber equation
and its invertible linearization \(\Delta_G-1\), as in
Proposition~\ref{prop:extendeddata}, give smooth dependence of
\(u=v_{t,M}\) on all parameters. Put
\[
 T=T_P+\cH u=\begin{pmatrix}h&H\\H^*&G\end{pmatrix},\qquad
 v=\partial_t-\sum_{i,j}G^{\bar j i}H_{\bar j}\partial_i,\qquad
 c=h-HG^{-1}H^*.
\]
Only \(G>0\) is needed in the next calculation.
In coordinates with \(G=I\), \(H=0\) at a prescribed
point \(x\), the terms \(\sum|DG_{i\bar j}|^2\) from
\(\mathscr L\log\det G\) cancel the terms
\(\sum|\partial_iH_{\bar j}|^2\) from \(\Delta_G c\)
by \eqref{eq:compatibility}. The calculation in the first two
steps of Proposition~\ref{prop:entropy-diff} with \(\delta=0\)
therefore gives
\[
 (\cH\log\det G)(v,\bar v)=\Delta_G c+|\dbar_Xv|_G^2 .
\]
The identity for \(\log F_0\) in the proof of
Lemma~\ref{lem:Q} and \eqref{eq:resolved-equation} give
\[
 (1-\Delta_G)c=|\dbar_X v|_G^2+\eps\mu^*\Omega(v,\bar v).
\]
At a minimum on the compact fiber, \(c\ge0\). This proves
\(T\ge0\), hence \textup{(iv)} by \eqref{eq:resolution-potential}.
For \(E\ne0\), vertical regularity off \(E\) alone does not
justify the two horizontal derivatives or the minimum argument.
We prove \textup{(iv)} in general by testing the entire matrix.

\proofstep{A positive matrix on the support of a test}
By a nonnegative partition of unity it suffices to consider
a smooth positive semidefinite matrix density with compact
support \(K\) in \(\mu^{-1}(\cX^\circ)\times O\) over one
chart. For \(\Pi(z,M)=(p(z),M)\) choose
\(\Pi(K)\subset B'\Subset\Delta_{r_0}\times O\) and choose
the outer cutoff \(\chi\) to vanish near \(\overline{B'}\).
Let \(\mathcal O\) be an open neighborhood of \(K\) with compact
closure in \(\Pi^{-1}(B')\cap(\mu^{-1}(\cX^\circ)\times O)\).
By \textup{(ii)}, the function \(v_{\rm fib}\) in
Theorem~\ref{thm:convergence} equals \(v_{t,M}\) on
\(\overline{\mathcal O}\). Thus \eqref{eq:l1-limit}
yields smooth solutions \(U_j\) with
\[
 \|U_j-v_{\rm fib}\|_{L^1(\overline{\mathcal O})}\to0,\quad
 \kappa_j\to0,\qquad\delta_j\to0 .
\]
Indeed, for each prescribed error one first chooses \(H_0\)
large, then \(\kappa,\tau,\lambda\) small, then \(N\) large
and finally \(\delta\) small, by the iterated upper limits in
\eqref{eq:order}. In this choice \(\kappa,\delta\) may both
be required to be below the prescribed error.

The background in \eqref{eq:problem-data} reduces to
\(T_P+\kappa_jJ\) on \(\mathcal O\), since \(\chi=0\).
Consequently \eqref{eq:dirichlet} gives
\[
 T_P+\kappa_jJ+\cH U_j+
       \delta_j(\Delta_{\mathscr M}U_j)\ii\,dt\wedge d\bar t>0
          \quad\text{on }\mathcal O.
\]
Lemma~\ref{lem:matrixlimit} gives positivity of
\(\mu^*(T_{\cX}+\cH\widehat\varphi_\eps)\) on \(\mathcal O\).
Since \(\mu\) is biholomorphic over \(\cX^\circ\), this
proves \eqref{eq:matrix-positive} for every such test and
hence proves \textup{(iv)}.
\label{endproof:thm:horizontal}
\end{proof}

\subsection{Estimates in the limiting fiber metric}

The complement of the exceptional divisor need not be complete
for the metric defined by \eqref{eq:resolved-equation}.
Orthogonality to the exceptional components will give a maximum
principle for functions with logarithmic growth. We use it to
estimate the pullback of the target metric, the gradient of the
potential and the alternating derivative of the mixed row.

The following estimates use only the fiber equations and
the geometry of the exceptional divisor. In particular they
are independent of the horizontal comparison in
Theorem~\ref{thm:horizontal}\textup{(iv)}.

We work over a compact subset of a parameter chart as in
Section~\ref{subsec:data}, with \(\eps>0\) fixed. Write
\[
 E_t=E|_{W_t},\qquad W_t^*=W_t\setminus\supp E_t,\qquad
 \omega=\omega_{W,t},\qquad r=R_E|_{W_t}\ge1,
\]
using the metrics of Proposition~\ref{prop:Emetric} and \(r=1\)
if \(E_t=0\). Here \(\partial,\dbar,\ddc\) act on the fiber.
In relative coordinates put
\[
 H^0=\sum_j(T_P)_{t\bar j}\,d\bar z^j,\qquad \cR_P=\dbar H^0 .
\]
Let \(\varrho\) be a smooth real function on \(W_t^*\) depending
smoothly on the parameters. We assume that the supports lie in
a fixed compact subset of the common isomorphism locus in
\(\cW\setminus\supp E\). For \(|s|\le s_0\) set
\[
 G_s=P+\ddc u_s,\qquad
 g_s=G_s^n/n!=e^{u_s+s\varrho}\,d\mu_0 .
\]
Here \(u_s\) is the bounded solution constructed below and \(g_s\)
denotes a measure. We take \(s_0>0\) so small that
\(\eps\mu_t^*\eta(t,w(M))-s\ddc\varrho\ge0\), which is possible
by strict positivity on the support of \(\varrho\).

\begin{proposition}[Estimates in the limiting fiber metric]\label{prop:vertical-intrinsic}
\auxbookmark{3}{Proposition}{Estimates in the limiting fiber metric}
For the data above write \(u=u_s\), \(G=G_s\), \(g=g_s\)
and \(\Delta=\tr_G\ddc\) on \(W_t^*\).
The following estimates are uniform on the compact parameter
set and for \(|s|\le s_0\).
\begin{assertions}
\item The smooth solutions for \(P+\kappa J_t\) and
\(e^{s\varrho}d\mu_\tau\) converge, first as \(\tau\downarrow0\)
and then as \(\kappa\downarrow0\), locally uniformly off
\(\supp E_t\) with all vertical derivatives. The limit \(u\)
is uniformly bounded on \(W_t\), and \(G\) is K\"ahler on
\(W_t^*\). For some uniform \(\gamma>0\) one has
\begin{equation}\label{eq:intrinsic-growth}
 \tr_\omega G\le Ce^{Cr},\qquad
 C^{-1}e^{-Cr}\le\frac{g}{\omega^n/n!}\le Ce^{-\gamma r}.
\end{equation}
\item One has
\begin{equation}\label{eq:intrinsic-energy}
 \int_{W_t^*}\bigl(r\tr_G\omega+|\partial r|_G^2\bigr)\,g\le C .
\end{equation}
If a smooth real function \(f\) on \(W_t^*\) satisfies
\(f^+\le C_f(1+r)\) and \(\Delta f\ge1\) on \(\{f>K\}\)
for some \(K\in\R\), then \(f\le K\).
\item The form \(\overline{\cR_P}\) is a global holomorphic two-form
on \(W_t\), and
\begin{equation}\label{eq:intrinsic-bounds}
                   \tr_G P+|\partial u|_G^2+|\cR_P|_G^2\le C
                              \qquad\text{on }W_t^* .
\end{equation}
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:vertical-intrinsic}{Proposition}{4}
We first obtain growth estimates from the smooth fiber equations.
The Ricci lower bound needed for the intrinsic estimates will
be used only after removal of the density regularization.

\proofstep{The smooth fiber equations}
Let \(U=u_{\kappa,\tau,s}\) solve
\[
 A=P_\kappa+\ddc U>0,\qquad A^n/n!=e^{U+s\varrho}d\mu_\tau .
\]
We use the proofs of Proposition~\ref{prop:extendeddata}\textup{(ii)},
Proposition~\ref{prop:taulimit} and parts~\textup{(i)}--\textup{(ii)}
of Proposition~\ref{prop:kappalimit} with the modified density.
Indeed \(e^{s\varrho}\) is
bounded above and below by positive constants, preserves
the ordering of the densities and multiplies their uniform
differences by at most a fixed constant. The comparison with
the logarithmic potential uses the same multiplier on both
sides. Thus \(|U|\le C\), and the successive limits give
a bounded solution \(u_s\) with locally uniform convergence
on \(W_t^*\). At \(s=0\) this is the solution of
\eqref{eq:resolved-equation}.

For \(T=\tr_\omega A\) we claim
\[
 \Delta_A\log T\ge
 \frac{\Delta_\omega\log(A^n/\omega^n)}{T}
                 -C\tr_A\omega\ge-C'\tr_A\omega .
\]
In \(\omega\)-normal coordinates with \(A_{i\bar j}=\lambda_i
\delta_{ij}\), differentiation of \(T\) and \(\log\det A\)
gives
\[
 \Delta_A T\ge\Delta_\omega\log(A^n/\omega^n)
       +\sum_{i,k,l}\frac{|\partial_i A_{k\bar l}|^2}{\lambda_k\lambda_l}
       -C T\tr_A\omega .
\]
Here closedness gives
\(\partial_k\partial_{\bar k}A_{i\bar i}
  =\partial_i\partial_{\bar i}A_{k\bar k}\).
The second derivatives of \(\omega^{-1}\) and \(\log\det\omega\)
cost at most \(C(T\tr_A\omega+1)\).
By Cauchy--Schwarz and
\(\partial_k A_{i\bar i}=\partial_i A_{k\bar i}\), the sum
dominates \(|\partial T|_A^2/T\).
By Lemma~\ref{lem:Q},
\(\ddc\log(d\mu_\tau/\omega^n)\ge-C\omega\), so the equation
gives \(\Delta_\omega\log(A^n/\omega^n)\ge T-C\).
Since \(T\tr_A\omega\ge n^2\), the claim follows.

For fixed \(0<l\le l_0\), \eqref{eq:Ecurv} gives
\(P_\kappa-l\ddc r\ge c\omega\) on \(W_t^*\).
Consequently
\[
 \Delta_A\{\log T-B(U+lr)\}
       \ge (Bc-C')\tr_A\omega-Bn .
\]
For \(Bc>C'\) the maximum lies off \(E_t\), since the smooth
\(T,U\) are bounded for fixed \(\kappa,\tau\) and \(r\to\infty\)
at \(E_t\). At the maximum the inverse trace is bounded.
The upper bound on \(A^n/\omega^n\) then bounds \(T\) at the
maximum, giving \(T\le Ce^{Cr}\) everywhere on \(W_t^*\).

\proofstep{Vertical regularity}
The support of \(E\) consists precisely of the \(D_j\)
in \eqref{eq:smoothing}, since each exceptional divisor of
\(\mu\) lies in its Jacobian divisor. In the logarithm
of the limiting density the coefficients \(d_j\) are bounded
above and away from zero by Lemma~\ref{lem:Q}. Comparison
with the positive multiplicities of \(E\) gives the two density
bounds in \eqref{eq:intrinsic-growth}. For \(E_t\ne0\) any
\(0<\gamma<\min_j\inf d_j/m_j\) suffices, where \(m_j\) is
the coefficient of \(D_j\) in \(E\). The lower bound also
holds for \(A^n/\omega^n\), since \(d\mu_\tau\ge d\mu_0\).

On compact subsets of \(W_t^*\) the eigenvalues of \(A\)
now lie in a fixed interval \([a,b]\subset(0,\infty)\).
In fiber coordinates the Euclidean Laplacian of \(U\) is
bounded, so interior Poisson estimates give a uniform
\(C^{1,\alpha}\) bound on smaller balls for \(0<\alpha<1\).
The equation for \(\log\det A\) thus has a uniformly
H\"older right hand side. The infimum of the tangent planes
to \(\log\det\) at matrices between \(aI\) and \(bI\) agrees
with \(\log\det\) on this range. Applied to \(P_\kappa\)
plus the complex Hessian, it is concave and uniformly elliptic
on real Hessians, since the slopes lie between \(b^{-1}I\)
and \(a^{-1}I\) and the complex Hessian projection preserves
positivity and trace up to a fixed factor.
The spatial dependence comes from the uniformly smooth
\(P_\kappa\). The interior estimate
\cite[Theorem~3.4]{TWWY} gives a uniform \(C^{2,\alpha'}\)
bound for some \(\alpha'>0\). Differentiation of the original
equation and interior Schauder estimates bound all higher
vertical derivatives. Interpolation with the uniform convergence
on smaller balls proves \textup{(i)}.

\proofstep{The logarithmic energy}
Write \(\Xi_A=A^{n-1}/(n-1)!\) and
\(\Theta=\Theta_E|_{W_t}\), so \(\ddc r=\Theta\) on \(W_t^*\).
Lemma~\ref{lem:bounded-log} gives
\(\int r\,\omega\wedge\Xi_A\le C\).
For \(L>1\) take a smooth convex \(b_L\) on \([1,\infty)\)
with \(0\le b_L''\le1\), \(b_L''=1\) on \([1,L]\) and
\(b_L'=0\) on \([2L,\infty)\). Since \(b_L(r)\) is constant
near \(E_t\), Stokes' formula on \(W_t\) gives
\[
 \begin{aligned}
 \int_{W_t^*} b_L''(r)\ii\partial r\wedge\dbar r\wedge\Xi_A
 &=-\int_{W_t^*}(b_L'(r)-b_L'(1))\Theta\wedge\Xi_A
             -b_L'(1)\int_{W_t}\Theta\wedge\Xi_A\\
 &\le C\int_{W_t} r\,\omega\wedge\Xi_A+C L\kappa .
 \end{aligned}
\]
Indeed \(|b_L'(r)-b_L'(1)|\le r\), \(|b_L'(1)|\le2L\), and
\(\int\Theta\wedge\Xi_A=2\pi\int[E_t]\wedge
P_\kappa^{n-1}/(n-1)!=O(\kappa)\) by
Proposition~\ref{prop:Emetric}\textup{(iii)}.
For fixed \(L\), passage to the successive limits on
\(\{r\le L\}\) removes the last term. Exhaustion by these
sets proves \eqref{eq:intrinsic-energy}.

\proofstep{A maximum principle on the complement}
A smooth convex approximation to the positive part gives
\(\Delta(f-K)^+\ge\mathbf1_{\{f>K\}}\) in distributions,
using approximants with derivative zero on the negative
half-line. Let \(0\le\chi\le1\) be smooth, equal to one on
\([0,1]\) and zero on \([2,\infty)\). For \(\chi_L=\chi(r/L)\),
the identity \(\ddc r=\Theta\) and the growth of \(f^+\) give
\[
 \begin{aligned}
 \int_{\{f>K\}}\chi_L\,g
 &\le\int_{W_t^*}(f-K)^+\Delta\chi_L\,g\\
 &\le C_{f,K}\int_{\{L\le r\le2L\}}
       \bigl(\tr_G\omega+L^{-1}|\partial r|_G^2\bigr)\,g .
 \end{aligned}
\]
The last integral tends to zero by \eqref{eq:intrinsic-energy}.
Since \(g>0\) on \(W_t^*\), the open set \(\{f>K\}\) is empty.

\proofstep{The pullback metric}
The vertical block of the identity for \(\log F_0\) in
Lemma~\ref{lem:Q} and the limiting equation give
\[
 \operatorname{Ric}(G)=-G+\eps\mu_t^*\eta(t,w(M))-s\ddc\varrho
                     \ge-G .
\]
On an ambient chart of the target in \eqref{eq:positive-part},
\(P=\Phi^*h\) for the composite \(\Phi\) of \(r_t\) with the
embedding. The strictly plurisubharmonic ambient potentials give
K\"ahler metrics \(h\) of uniformly bounded bisectional curvature
on finitely many smaller charts. In normal coordinates for
\(G,h\), with \(\Phi_i=d\Phi(\partial_i)\), differentiation
of \(S=\tr_G P=|d\Phi|^2\) gives
\[
 \begin{aligned}
 \Delta S&=|\nabla d\Phi|^2+
  \sum_{i,j}\operatorname{Ric}(G)_{i\bar j}
                  h(\Phi_j,\overline{\Phi_i})
 -\sum_{i,j}R^h(\Phi_i,\overline{\Phi_i},\Phi_j,\overline{\Phi_j})\\
 &\ge|\nabla d\Phi|^2-S-C_1 S^2,\qquad
 |\partial S|_G^2\le S|\nabla d\Phi|^2 .
 \end{aligned}
\]
The curvature terms come from \(G^{-1}\) and \(h\), respectively,
and holomorphicity leaves only the square of \(\nabla d\Phi\)
from the derivatives of \(d\Phi\). Since \(\Delta u=n-S\),
\[
 \Delta\{\log(1+S)-Bu\}\ge(B-C_1)S-1-Bn .
\]
By \eqref{eq:intrinsic-growth}, \(G^{-1}\le Ce^{Cr}\omega^{-1}\).
Thus \(\log(1+S)\le C(1+r)\). For fixed \(B>C_1\), boundedness
of \(u\) gives a uniform threshold above which the displayed
right hand side is at least one. Part~\textup{(ii)} yields
\(S\le C\), and the preceding calculation now gives
\(\Delta S\ge c|\partial S|_G^2-C\).

\proofstep{The gradient}
Let \(Z=|\partial u|_G^2\), \(A_2=\nabla^{1,0}\partial u\)
and \(B_2=\partial\dbar u\), with norms taken in \(G\).
Since \(\ii B_2=G-P\), the bound for \(S\) gives \(|B_2|\le C\).
The K\"ahler Bochner formula, with
\(\partial\Delta u=-\partial S\), gives
\[
 \Delta Z\ge |A_2|^2+|B_2|^2-Z-2\sqrt Z\,|\partial S|_G .
\]
To retain the entire coefficient of \(|A_2|^2\) we use
\[
 \frac{|\partial Z|_G^2}{1+Z}
 \le\frac{Z(|A_2|+|B_2|)^2}{1+Z}
 \le |A_2|^2+Z|B_2|^2 .
\]
The last inequality is equivalent to \((|A_2|-Z|B_2|)^2\ge0\).
Consequently \(\Delta\log(1+Z)\ge-C-|\partial S|_G\), and
\(\Delta u^2=2Z+2u(n-S)\) yields
\[
             \Delta\{\log(1+Z)+S+u^2\}\ge 2Z-C .
\]
For the growth condition in \textup{(ii)}, the relative
normal crossings expression \(r=O(1)-\sum m_j\log|z_j|^2\)
gives a coordinate ball of radius \(a_x=c e^{-C_2r(x)}\)
about each \(x\in W_t^*\) on which \(|r-r(x)|\le C\).
Indeed the radius can be taken smaller than half the modulus
of each divisor coordinate at \(x\). By \eqref{eq:intrinsic-growth}
and the interior gradient estimate for the Euclidean Laplacian,
\[
 |\partial u(x)|_\omega\le C\bigl(a_x^{-1}\|u\|_\infty+
       a_x\|\Delta_{\rm eucl}u\|_{L^\infty(B(x,a_x))}\bigr)
                    \le Ce^{Cr(x)} .
\]
The bound on \(G^{-1}\) gives \(\log(1+Z)\le C(1+r)\).
Part~\textup{(ii)} now bounds \(Z\) since \(S+u^2\) is bounded.

\proofstep{The alternating derivative}
A change of coordinate lift by a holomorphic vertical vector
field \(b\) changes \(H^0\) by \(P_{i\bar j}b^i\,d\bar z^j\),
which is \(\dbar\)-closed. Thus \(\cR_P\) is global. Moreover
\[
 \partial_i (\cR_P)_{\bar j\bar k}
   =D(\partial_{\bar j}P_{i\bar k}-\partial_{\bar k}P_{i\bar j})=0
\]
by \eqref{eq:compatibility}. Hence \(\overline{\cR_P}\) is holomorphic.
For \(Y=|\cR_P|_G^2\), the Bochner formula in a unitary frame
diagonalizing \(\operatorname{Ric}(G)\) gives
\[
 \Delta Y=|\nabla^{1,0}\overline{\cR_P}|^2+
       \sum_{i<j}(\operatorname{Ric}_{i\bar i}
                  +\operatorname{Ric}_{j\bar j})|(\cR_P)_{\bar i\bar j}|^2
        \ge|\nabla^{1,0}\overline{\cR_P}|^2-2Y .
\]
Since \(|\partial Y|_G^2\le Y|\nabla^{1,0}\overline{\cR_P}|^2\),
we have \(\Delta\log(1+Y)\ge-2\). To obtain a strict lower
bound near \(E_t\), we combine \eqref{eq:Ecurv} with the bound for \(S\). Thus
\[
 \Delta(r^{-1})=-r^{-2}\Delta r+2r^{-3}|\partial r|_G^2
       \ge r^{-2}(c\tr_G\omega-C)
       \ge r^{-2}(c'e^{\gamma r/n}-C).
\]
The last inequality follows from \eqref{eq:intrinsic-growth}
by the arithmetic-geometric mean inequality.
Thus \(\Delta\{\log(1+Y)+r^{-1}\}\ge1\) for \(r\) sufficiently
large. Smoothness of \(\cR_P\) and the bound on \(G^{-1}\) give
\(\log(1+Y)\le C(1+r)\), hence a uniform bound where \(r\)
is bounded. Part~\textup{(ii)} gives \(Y\le C\), completing
\eqref{eq:intrinsic-bounds}.
\label{endproof:prop:vertical-intrinsic}
\end{proof}

\subsection{The second variation of the fiber density}

The mass of the fiber equation does not change when the
density is multiplied by \(e^{s\varrho}\) and the potential
is adjusted accordingly. We use this fact to control the
second derivative of the potential up to the exceptional divisor.

\begin{proposition}[Second variation of the density]\label{prop:density-variation}
\auxbookmark{3}{Proposition}{Second variation of the density}
In Proposition~\ref{prop:vertical-intrinsic} fix the fiber,
the frame and \(\varrho\). For \(s\in I=(-s_0,s_0)\) put
\[
 \Delta_s=\tr_{G_s}\ddc,\quad
 K_s=\sup_{W_t^*}|\partial\varrho|_{G_s},\quad
 \mathcal B_s=\eps\mu_t^*\eta(t,w(M))-s\ddc\varrho\ge0 .
\]
Then the following assertions hold.
\begin{assertions}
\item The map \(s\mapsto u_s\) is \(C^2\) with values in
\(C^\infty_{\rm loc}(W_t^*)\). For
\(\psi_s=-\partial_su_s\) and \(h_s=-\partial_s^2u_s\),
\[
 (1-\Delta_s)\psi_s=\varrho,\qquad
 (1-\Delta_s)h_s=|\partial\dbar\psi_s|_{G_s}^2 .
\]
\item Omitting the subscript \(s\), we have
\[
 0\le h\le h+|\partial\psi|_G^2\le4K^2,\qquad
 \int_{W_t^*}h\,g
 =\int_{W_t^*}|\partial\dbar\psi|_G^2g
 =\int_{W_t^*}(\psi-\varrho)^2g .
\]
\item For \(q\in C_c^\infty(W_t^*,\R)\) and
\(X_\psi=\nabla^{1,0}_G\psi\), all integrals being over \(W_t^*\),
\[
 \begin{aligned}
 &\int q^2\bigl(|\partial\dbar\psi|_G^2+
       |\nabla^{1,0}\partial\psi|_G^2+
       \mathcal B_s(X_\psi,\overline{X_\psi})\bigr)g\\
 &\hspace{5em}\le 4K^2\int(q^2+|\partial q|_G^2)g .
 \end{aligned}
\]
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:density-variation}{Proposition}{4}
The first linearized equation has a unique bounded solution.
For the second one, compactness initially gives only a
nonnegative solution with an integral bound. The Bochner
formula gives a bounded supersolution, and a mass comparison
will show that the limit lies below it.

\proofstep{Linearization before passage to the limit}
By Proposition~\ref{prop:vertical-intrinsic}\textup{(i)}
we can choose a diagonal sequence of smooth fiber solutions
\(u_{\kappa_j,\tau_j,s}\) converging to \(u_s\) on compact
subsets of \(I\times W_t^*\) with all vertical derivatives.
The implicit function argument in
Proposition~\ref{prop:extendeddata} gives smooth dependence
of these solutions on \(s\). At any sequence \(s_j\to s\)
in \(I\) let \(G_j,g_j\) be
the corresponding metrics and volume measures, and let
\(\psi_j,h_j\) be the negatives of the first and second
derivatives of the potentials at \(s_j\).
Twice differentiating the logarithm of the determinant gives
\[
 (1-\Delta_j)\psi_j=\varrho,\qquad
 (1-\Delta_j)h_j=|\partial\dbar\psi_j|_{G_j}^2,\qquad
 \Delta_j=\tr_{G_j}\ddc_{W_t}.
\]
Thus \(|\psi_j|\le\|\varrho\|_\infty\) and \(h_j\ge0\).
The integral of \((\ddc\psi_j)^2\wedge G_j^{n-2}\) vanishes
for \(n\ge2\). In dimension one the squared norm of the
complex Hessian equals the squared trace pointwise. In either case
\[
 \int h_jg_j=\int|\partial\dbar\psi_j|_{G_j}^2g_j
       =\int(\psi_j-\varrho)^2g_j .
\]
The first equation also bounds \(\int|\partial\psi_j|_{G_j}^2g_j\)
by testing against \(\psi_j\).

The metrics converge smoothly on compact subsets of \(W_t^*\)
to \(G=G_s\). Interior estimates first give local smooth
compactness of \(\psi_j\). For \(h_j\), the interior Schauder
estimate on nested balls bounds the \(C^{2,\alpha}\) norm by
the supremum and the \(C^\alpha\) norm of the source.
Interpolation of the supremum between \(L^1\) and \(C^{2,\alpha}\),
followed by absorption on nested balls, replaces the supremum
by the local \(L^1\) norm. The uniform mass bound and smooth
interior bounds for the source then give smooth compactness
of \(h_j\) on smaller balls.
For any limits \(\psi,h\) both linearized equations hold,
\(h\ge0\), and, writing \(Y=|\partial\psi|_G^2\),
\(B=\partial\dbar\psi\), we have
\begin{equation}\label{eq:density-fatou}
 \int Yg<\infty,\qquad
 \max\left\{\int hg,\int |B|_G^2g\right\}
       \le\int(\psi-\varrho)^2g .
\end{equation}
Indeed \(g_j\) are bounded above by a fixed smooth volume
form, so the last integral on the compact approximations
converges by dominated convergence.

\proofstep{The gradient on the open fiber}
Let \(\chi_L=\chi(r/L)\), where \(0\le\chi\le1\) is smooth,
equal to one on \([0,1]\) and zero on \([2,\infty)\).
By \eqref{eq:intrinsic-energy},
\[
 \int (|\Delta\chi_L|+|\partial\chi_L|_G^2)g=o(L^{-1}).
\]
In fact the first derivatives cost \(L^{-1}|\partial r|_G\)
and \(|\Delta r|\le C\tr_G\omega\) on the shell \(L\le r\le2L\).
A bounded real solution of \((1-\Delta)a=0\) satisfies
\(\Delta a^2\ge2a^2\). Integration against \(\chi_L\)
and passage to the limit give \(a=0\), proving uniqueness
of the bounded \(\psi\).

For \(A=\nabla^{1,0}\partial\psi\) and
\(F=|A|_G^2+|B|_G^2+\mathcal B_s(X_\psi,\overline{X_\psi})\),
the Bochner formula with \(\operatorname{Ric}G=-G+\mathcal B_s\)
and \(\Delta\psi=\psi-\varrho\) yields
\[
 \Delta Y=F+Y-2\operatorname{Re}
                    \langle\partial\varrho,\partial\psi\rangle_G .
\]
For \(N\ge1\) put \(f_N(y)=N\log(1+y/N)\).
The inequality
\(
 |\partial Y|_G^2/(N+Y)\le
 Y(|A|_G+|B|_G)^2/(N+Y)\le |A|_G^2+(Y/N)|B|_G^2
\)
gives
\[
 \Delta f_N(Y)\ge
 \frac{N}{N+Y}(Y-2K\sqrt Y)-\frac{Y}{N+Y}|B|_G^2 .
\]
For \(a_N=(f_N(Y)-f_N(4K^2))_+\), convex approximation
gives the same lower bound multiplied by
\(\mathbf 1_{\{Y>4K^2\}}\).

For fixed \(N\), \(\int a_N|\Delta\chi_L|g\to0\).
Indeed \eqref{eq:intrinsic-growth} and the normal crossings
expression for \(r\) give \(|\Delta\chi_L|\le Ce^{cL}\)
on the shell. For \(Y\le e^{3cL}\), \(a_N\le C_N(1+L)\).
For \(Y>e^{3cL}\), \(a_N\le C_N\sqrt Y\le C_N e^{-3cL/2}Y\),
so \eqref{eq:density-fatou} suffices. Integration against
\(\chi_L\), first letting \(L\to\infty\) and then \(N\to\infty\),
gives
\[
 \int_{\{Y>4K^2\}}(Y-2K\sqrt Y)g\le0
\]
by dominated convergence for the \(|B|_G^2\) term.
Thus \(Y\le4K^2\).

\proofstep{No loss of mass at the divisor}
For \(n\ge2\), integration by parts gives
\[
 \begin{aligned}
 \left|\int\chi_L\big((\Delta\psi)^2-|B|_G^2\big)g\right|
 &=\left|\int\chi_L(\ddc\psi)^2\wedge\frac{G^{n-2}}{(n-2)!}\right|\\
 &\le C_n K\|\partial\chi_L\|_2\|B\|_2\longrightarrow0 ,
 \end{aligned}
\]
where the norms use \(G,g\). Thus in every dimension
\(\int|B|_G^2g=\int(\psi-\varrho)^2g\).
The Bochner identity now gives
\[
 D_\psi=4K^2-Y\ge0,\qquad (1-\Delta)D_\psi
 \ge F+4K^2-2K\sqrt Y\ge F .
\]
In particular \(b=\min(h,D_\psi)\) is a bounded nonnegative
supersolution of \((1-\Delta)b\ge |B|_G^2\).
This follows by writing the minimum as
\((h+D_\psi-|h-D_\psi|)/2\) and using the distributional
inequality \(\Delta|a|\ge\operatorname{sgn}(a)\Delta a\)
for \(a=h-D_\psi\).
Testing against \(\chi_L\) and using boundedness of \(b\)
gives
\[
 \int|B|_G^2g\le\int bg\le\int hg
                  \le\int(\psi-\varrho)^2g=\int|B|_G^2g .
\]
Hence \(h=b\le D_\psi\). Uniqueness for the bounded homogeneous
equation identifies every limit \(h\).

Since the limits are the same for every sequence \(s_j\to s\),
the limits depend continuously on \(s\). Indeed, for a
sequence of limiting values at \(s_j\), a further diagonal
choice of approximants within \(1/j\) in the first \(j\)
local smooth seminorms gives convergence at \(s\).
Compactness of closed subintervals then gives locally uniform
convergence of the potentials and their first two derivatives
in \(s\) with all vertical derivatives. Integration in \(s\) identifies the two limits
with \(-\partial_su_s,-\partial_s^2u_s\), proving \textup{(i)}
and \textup{(ii)}.

\proofstep{The weighted inequality}
For \(\delta>0\), testing the inequality for \(D_\psi\) against
\(q^2/(D_\psi+\delta)\) and completing the square gives
\[
 \int\frac{q^2F}{D_\psi+\delta}g
 \le\int\left(q^2+|\partial q|_G^2-
             |\partial q-q\partial\log(D_\psi+\delta)|_G^2\right)g .
\]
Since \(D_\psi+\delta\le4K^2+\delta\), passage to the limit
\(\delta\downarrow0\) proves \textup{(iii)}.
\label{endproof:prop:density-variation}
\end{proof}

In particular, a fixed integrable coefficient can be retained
when differentiating the density twice. For \(a\in L^1(g_0)\),
\[
 \frac{d^2}{ds^2}\int_{W_t^*}a\,g_s
   =\int_{W_t^*}a\bigl((\varrho-\psi_s)^2-h_s\bigr)g_s .
\]
Indeed \(g_s/g_0=e^{u_s-u_0+s\varrho}\) is uniformly bounded,
\(|\psi_s|\le\|\varrho\|_\infty\), and \(K_s\) is bounded by
\eqref{eq:intrinsic-growth} on the support of \(\varrho\).
Thus both derivatives are dominated by a constant times
\(|a|g_0\). Both the fiber and the frame are fixed in this calculation.
The horizontal lift in the proof of Theorem~\ref{thm:horizontal}
depends on mixed derivatives of the potential. A change of
frame therefore changes the coefficient to be integrated,
and the fixed-coefficient estimate alone gives no control of
the resulting boundary integral near \(E_t\).

\section{Passage across the walls}\label{sec:limit}

The horizontal inequality of Theorem~\ref{thm:horizontal}
holds on charts that depend on the perturbed class.
To obtain a plurisubharmonic weight on \(K_{\cX/\Delta}\),
we allow the K\"ahler class to vary at the points of contact
with an upper test.

With \(T\) as in Theorem~\ref{thm:volume}, we take
\[
                        T'=T\setminus\Sigma ,
\]
where \(\Sigma\) is the set in Theorem~\ref{thm:walls}.
The upper limit \(U_0\) in \eqref{eq:upper-zero} is taken over
this choice of \(T'\).
In the coordinates \((t,w)\) the walls are the zero sets of
\[
 (t,w)\longmapsto\ell\bigl(\alpha_\eps(t,w)\bigr),
               \qquad \ell\in\mathscr R .
\]
They depend on \(\eps\). At each fixed \(t\), the variable
\(w\) ranges over a full-dimensional ball in \(\R^d\).
Along the graph \eqref{eq:graph} each
\(\ell(\alpha_\eps(t,w(M(t))))\) is constant.

For \(B>0\) define the upper semicontinuous function
\begin{equation}\label{eq:limit}
 U_B(x)=
 \limsup_{\substack{\eps\downarrow0,\ y\to x\\
                    f(y)\in T',\ |w|\le R}}
       \bigl(u_\eps(y,w)-B|w|^2\bigr),
                   \qquad x\in\cX .
\end{equation}
The limit superior allows \(w\) to vary without prescribing a
limiting value. More explicitly, it is the decreasing limit as
\(\rho\downarrow0\) of the suprema for
\(0<\eps<\rho\) and \(\operatorname{dist}(x,y)<\rho\)
with the constraints in \eqref{eq:limit}. Any smooth auxiliary
Riemannian metric on \(\cX\) may be used for the distance. Every \(w\) in
the closed ball is admitted, including values on the walls.

\begin{theorem}[The limiting weight]\label{thm:limit}
\resultbookmark{2}{The limiting weight}
Suppose that
\begin{assumptions}
\item the submersion \(f\colon\cX\to\Delta\), the forms
\(\omega_t,\eta(t,w)\), the set \(T\) and the integer \(\nu\)
are as in Theorem~\ref{thm:volume},
\item \(T'=T\setminus\Sigma\) with \(\Sigma\) as in
Theorem~\ref{thm:walls},
\item the constants \(R,\Lambda\) in \eqref{eq:comparison}
and the constant \(B>0\) in \eqref{eq:limit} satisfy
\[
                       BR^2/4>(n-\nu)\log\Lambda+1 .
\]
\end{assumptions}
Then, after shrinking the disk, the following assertions hold.
\begin{assertions}
\item The two upper limits satisfy
\(U_0\leq U_B\leq U_0+(n-\nu)\log\Lambda\).
\item For \(x\in\cX\) with \(U_B(x)>-\infty\), any sequence
\((\eps_j,y_j,w_j)\) realizing \eqref{eq:limit} at \(x\)
satisfies \(|w_j|<R/2\) for all sufficiently large \(j\).
\item There is a constant \(C\geq0\) such that, in every local
holomorphic frame of \(K_{\cX/\Delta}\), the function
\begin{equation}\label{eq:limiting-psh}
              p_*+U_B+C|f|^2
\end{equation}
is plurisubharmonic on the entire coordinate domain, including
the fibers over \(\Delta\setminus T'\).
\item For every \(m\geq1\) and nonzero
\(\sigma\in H^0(X,K_X^{\otimes m})\) one has
\[
 U_B|_X\geq m^{-1}\log|\sigma|_{h_*^{\otimes m}}^2-C_\sigma
\]
for a constant \(C_\sigma\).
\end{assertions}
\end{theorem}\nopagebreak

The proof is given \hyperref[proof:thm:limit]{at the end of~\S\ref*{proof:thm:limit}}.

For fixed \(\eps\), the horizontal inequality
\eqref{eq:matrix-positive} holds on \(\cX^\circ\times G_1\)
in a single frame chart. The constant \(C\) in
\eqref{eq:limiting-psh} must work on the whole inverse image
of a smaller disk, independently of the chart. This uniformity
will allow us to construct the metric in
Section~\ref{sec:main-proof}.

\subsection{The choice of contact points}

An upper test for \(U_B\) must be compared with potentials
at positive \(\eps\). To obtain actual maxima at fixed
\(\eps\), we first regularize in both \(y\) and \(w\).

For \(t\in T'\), \eqref{eq:comparison} and Corollary~\ref{cor:nef}
give bigness of \(\alpha_\eps(t,w)\) for \(|w|<R_1\).
Thus \eqref{eq:normalized} makes sense on this larger ball.
For fixed \(\eps>0\) we use the upper semicontinuous
regularization
\[
 u_\eps^*(y,w)=\limsup_{\substack{(y',w')\to(y,w)\\
                   f(y')\in T',\ |w'|<R_1}} u_\eps(y',w')
              \qquad (|w|<R_1).
\]
We work with \(w\) in compact subsets of \(\{|w|<R\}\).
A \(C^2\) upper test for an upper semicontinuous function \(u\)
at a point \(x\) with \(u(x)\) finite is a real \(C^2\) function
\(\chi\) such that \(u-\chi\) has a local maximum zero at \(x\).
The test is strict if \(x\) is a strict local maximum of \(u-\chi\).

\begin{lemma}[Regularization at a fixed perturbation]\label{lem:reglimit}
\auxbookmark{3}{Lemma}{Regularization at a fixed perturbation}
Let \(T'\) and \(B\) be as in Theorem~\ref{thm:limit}. Suppose that
\begin{assumptions}
\item \(\eps_j\downarrow0\), \(y_j\to x\) and \(w_j\to w\)
with \(|w|<R\),
\item \(u_{\eps_j}^*(y_j,w_j)\) is finite.
\end{assumptions}
Then
\begin{assertions}
\item there are \(y_j',w_j'\) with \(f(y_j')\in T'\),
\(\operatorname{dist}(y_j',y_j)+|w_j'-w_j|\to0\) and
\[
 u_{\eps_j}(y_j',w_j')-u_{\eps_j}^*(y_j,w_j)\longrightarrow0,
\]
\item \(\displaystyle
 \limsup_j\bigl(u_{\eps_j}^*(y_j,w_j)-B|w_j|^2\bigr)\le U_B(x)\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:reglimit}{Lemma}{4}
Finiteness of the regularized value gives a point
\((y'_j,w'_j)\) over \(T'\) with
\[
 \operatorname{dist}(y'_j,y_j)+|w'_j-w_j|<1/j,\qquad
 \big|u_{\eps_j}(y'_j,w'_j)-u_{\eps_j}^*(y_j,w_j)\big|<1/j .
\]
Since \(w'_j\to w\) and \(|w|<R\), the new sequence is
admissible in \eqref{eq:limit} for large \(j\).
The change in \(B|w_j|^2\) is \(o(1)\), which proves \textup{(ii)}.
\label{endproof:lem:reglimit}
\end{proof}

The term \(-B|w|^2\) confines the parameters of a realizing
sequence to the interior of the ball. We can then vary the
class in a positive direction to avoid the countably many walls.

\begin{lemma}[Interior parameters off the hyperplanes]\label{lem:interior}
\auxbookmark{3}{Lemma}{Interior parameters off the hyperplanes}
Assume the inequality for \(B\) in Theorem~\ref{thm:limit}.
Then
\begin{assertions}
\item for every \(x\in\cX\) the upper limit in \eqref{eq:limit}
restricted to \(R/2\le|w|\le R\) is at most
\(U_0(x)+d_0\log\Lambda-BR^2/4\),
\item at a finite value \(U_B(x)\) one can choose a realizing
sequence \((\eps_j,y_j',w_j')\) with \(|w_j'|<R/2\) and
\(\ell(\alpha_{\eps_j}(f(y_j'),w_j'))\ne0\) for all
\(\ell\in\mathscr R\).
One may keep the base points of any realizing sequence after
discarding finitely many terms.
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:interior}{Lemma}{4}
The perturbation of \(w\) must preserve the limiting value
even when the potential is discontinuous in the parameters.

\proofstep{The gap on the annulus}
For \(R/2\le |w|\le R\) and \(\Lambda\eps\le1\),
Lemma~\ref{lem:backgrounds}\textup{(iii)} gives
\[
 u_\eps(y,w)-B|w|^2
 \le u_{\Lambda\eps}(y,0)+d_0\log\Lambda-BR^2/4 .
\]
The upper limit gives \textup{(i)}. The choice \(w=0\) gives
\(U_0\le U_B\). Thus if \(U_B(x)\) is finite, the upper limit
on the annulus is at most \(U_B(x)-1\). Every realizing sequence
\((\eps_j,y'_j,w_j)\) eventually satisfies \(|w_j|<R/2\).

\proofstep{A one-sided perturbation}
For \(t=f(y'_j)\) the open set
\[
 \{w': |w'|<R/2,\ |w'-w_j|<1/j,\ 
                       \eta(t,w')-\eta(t,w_j)>0\}
\]
contains \(w_j+s\mathbf e_1\) for sufficiently small \(s>0\),
since \(\eta_1(t)=\omega_t\). Each wall cuts out a proper
affine hyperplane in \(w'\), since \(\ell\pi_t=\ell\ne0\)
implies \(\ell e(t)\ne0\). Their countable union has measure
zero. For \(w'_j\) in the open set outside this union,
Lemma~\ref{lem:backgrounds}\textup{(ii)} gives
\[
 u_{\eps_j}(y'_j,w'_j)-B|w'_j|^2
 \ge u_{\eps_j}(y'_j,w_j)-B|w_j|^2-BR/j .
\]
The reverse bound on the upper limit follows from
\eqref{eq:limit}, with \(y'_j\) unchanged.
\label{endproof:lem:interior}
\end{proof}

To ensure that the maxima themselves avoid the walls and
the discarded fibers, we introduce two logarithmic terms.

We enumerate \(\Delta\setminus T'\) as \((s_b)\) and
\(\mathscr R\) as \((\ell_a)\), using finite lists when appropriate.
On a fixed relatively compact disk choose \(D_0,D_{ja}>0\)
large enough that both logarithms in \eqref{eq:logwalls} are nonpositive for
\(|w|\le R\). Set
\begin{equation}\label{eq:logwalls}
 \begin{aligned}
 H_j(t)&=\sum_b p_{jb}\log\frac{|t-s_b|}{D_0},\\
 J_j(t,w)&=\sum_a q_{ja}
  \log\frac{|\ell_a(\alpha_{\eps_j}(t,w))|}{D_{ja}} .
 \end{aligned}
\end{equation}
Empty sums are zero. In \eqref{eq:logwalls},
\(\alpha_{\eps_j}(t,w)=k+\eps_j\cl(\eta(t,w))\) and
\(k=c_1(K_{X_t})\) is independent of \(t\) in the marking.

\begin{lemma}[Logarithmic terms in the maximum argument]\label{lem:walllogs}
\auxbookmark{3}{Lemma}{Logarithmic terms in the maximum argument}
For a sequence from Lemma~\ref{lem:interior}\textup{(ii)}
write \(t_j'=f(y_j')\).
Then positive coefficients in \eqref{eq:logwalls} can be chosen
so that
\begin{assertions}
\item \(H_j(t_j')+J_j(t_j',w_j')\ge-2/j\),
\item \(H_j\) is subharmonic and equals \(-\infty\) on
\(\Delta\setminus T'\) in the fixed disk. The function \(J_j\)
is upper semicontinuous and equals \(-\infty\) on every
wall for \(\eps_j\),
\item for every section \eqref{eq:graph} over \(U\) the
function \(t\mapsto J_j(t,w(M(t)))\) is constant on \(U\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:walllogs}{Lemma}{4}
At \((t_j',w_j')\) the two ratios in \eqref{eq:logwalls} are positive.
We denote them by
\[
 d_{jb}=\frac{|t_j'-s_b|}{D_0},\qquad
 e_{ja}=\frac{|\ell_a(\alpha_{\eps_j}(t_j',w_j'))|}{D_{ja}} .
\]
For indices starting at \(1\), the choice
\[
 p_{jb}=\frac{2^{-b}}{j(1+|\log d_{jb}|)},\qquad
 q_{ja}=\frac{2^{-a}}{j(1+|\log e_{ja}|)}
\]
bounds the two losses by \(1/j\) each. The partial sums
decrease, and each vanishing argument forces its sum to
equal \(-\infty\). Hence \(H_j\) is subharmonic since
\(H_j(t'_j)>-\infty\), and \(J_j\) is upper semicontinuous.
No continuity of \(J_j\) off the walls is needed.
Along \eqref{eq:graph} each argument in \(J_j\) is constant
by Theorem~\ref{thm:periods}\textup{(iii)}.
\label{endproof:lem:walllogs}
\end{proof}

With these choices \(H_j(t_j')+J_j(t_j',w_j')\) tends to zero
along the realizing sequence. Thus a strict upper test
localizes the new maxima near the original point of contact.

\begin{proposition}[Contact away from the walls]\label{prop:contact}
\auxbookmark{3}{Proposition}{Contact away from the walls}
Suppose that
\begin{assumptions}
\item \(\chi\) is a strict upper test for \(U_B\) at \(x\),
and \(K_x\) is a closed coordinate ball centered at \(x\)
with \(U_B-\chi<0\) on \(K_x\setminus\{x\}\),
\item \((\eps_j,y_j',w_j')\) realizes \(U_B(x)\) as in
Lemma~\ref{lem:interior}\textup{(ii)}, and \(H_j,J_j\)
satisfy Lemma~\ref{lem:walllogs} for \((\eps_j,y_j',w_j')\).
\end{assumptions}
Then the function
\begin{equation}\label{eq:contact}
 u_{\eps_j}^*(y,w)-B|w|^2-\chi(y)+H_j(f(y))+J_j(f(y),w)
\end{equation}
on \(K_x\times\{|w|\le3R/4\}\) has the following properties.
\begin{assertions}
\item For large \(j\) its maximum is finite. Any maximizing
points \((y_j,w_j)\) satisfy \(y_j\to x\) and eventually
\(|w_j|<R/2\).
\item For sufficiently large \(j\), \(f(y_j)\in T'\) and
\((f(y_j),\eps_j,\cl(\eta(f(y_j),w_j)))\) lies off every wall and
has a neighborhood to which Theorem~\ref{thm:walls} applies.
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:contact}{Proposition}{4}
By Lemma~\ref{lem:walllogs}, the sum of the logarithmic terms
is at least \(-2/j\) along the prescribed sequence. At the
maximizers we use only their sign and the location of their poles.

\proofstep{Localization in \(\cX\)}
Let \(m_j\) be the maximum of \eqref{eq:contact} on the
specified compact set. Upper semicontinuity and the uniform
upper bound in \eqref{eq:uniform-potential} give attainment
and a uniform upper bound for large \(j\). The pair
\((y_j',w_j')\) belongs to the compact set for large \(j\).
Since \(u_{\eps_j}^*\ge u_{\eps_j}\) over \(T'\),
Lemma~\ref{lem:walllogs} gives
\[
 m_j\ge u_{\eps_j}(y_j',w_j')-B|w_j'|^2-\chi(y_j')-2/j
                  \longrightarrow U_B(x)-\chi(x)=0 .
\]
In particular \(m_j\) is finite. For any subsequence of
maximizers converging to \((y_*,w_*)\), the functions \(H_j,J_j\) are nonpositive and \(|w_*|\le3R/4<R\). Along this subsequence,
Lemma~\ref{lem:reglimit} gives
\[
       0\le\liminf_j m_j\le\limsup_j m_j
                      \le U_B(y_*)-\chi(y_*)\le0 .
\]
Strictness forces \(y_*=x\), so \(y_j\to x\).

\proofstep{Localization in the parameter ball}
To exclude \(|w_*|=R/2\) as well as larger radii, we retain
the term \(-B|w|^2\) when comparing the background forms.
Lemma~\ref{lem:reglimit}\textup{(i)} approximates the regularized
values by values over \(T'\) with parameters tending to \(w_*\).
Lemma~\ref{lem:backgrounds}\textup{(iii)} on this sequence yields
\[
 0\le U_0(x)+d_0\log\Lambda-B|w_*|^2-\chi(x).
\]
Since \(U_0(x)\le U_B(x)=\chi(x)\), the choice of \(B\)
forces \(|w_*|<R/2\). Compactness gives the claimed eventual
bound on \(|w_j|\).

Finiteness of the maximum excludes every pole of \(H_j,J_j\).
Consequently \(f(y_j)\in T'\) and the class avoids every wall.
By Theorem~\ref{thm:volume} the canonical class of \(X_{f(y_j)}\)
is pseudoeffective. Theorem~\ref{thm:walls} now supplies the
required neighborhood.
\label{endproof:prop:contact}
\end{proof}

\subsection{The analytic exceptional set and smoothing}

Avoiding the walls gives a simultaneous resolution near each
maximizing parameter. The maximizing point on the fiber
may still lie in the exceptional image, so we need to
recover its value from the common isomorphism locus.

On a fixed simultaneous resolution chart write
\(A=\cX_U\setminus\cX^\circ\), enlarging \(A\) by the image
of the exceptional divisor used in Appendix~\ref{sec:entropy}.
Each \(A\cap X_t\) is a proper analytic subset of \(X_t\).

\begin{lemma}[Values on the exceptional image]\label{lem:analyticvalues}
\auxbookmark{3}{Lemma}{Values on the exceptional image}
For fixed \(\eps>0\), let \(U\times G_1\) be a chart as in
Theorem~\ref{thm:horizontal} and \(A\subset\cX_U\) the exceptional
image. The parameters \(w\) vary in the open set where
\(M(w)\in G_1\). Then
\begin{assertions}
\item at every admissible \((y,w)\) over \(T'\),
\(u_\eps^*(y,w)=u_\eps(y,w)\), and the value at \(y\in A\)
is the upper limit of the values on \(X_{f(y)}\setminus A\)
with the same \(w\),
\item for \(y\in\cX_U\setminus A\), \(u_\eps^*(y,w)\)
agrees with the continuous function
\(\varphi_{f(y),\eps,w}(y)-d_0\log\eps\), including when
\(f(y)\in U\setminus T'\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:analyticvalues}{Lemma}{4}
For \(y\in A\) we recover \(u_\eps(y,w)\) by vertical averages.
Joint continuity is only needed off \(A\).

\proofstep{A common upper bound}
In relative coordinates \(y=(t,z)\) write
\(F_{t,w}(z)=u_\eps((t,z),w)+C|z|^2\).
On a smaller polydisk and a compact parameter neighborhood,
\(C\) can be chosen so that every \(F_{t,w}\) is plurisubharmonic
in \(z\). On the complement of \(A\), \eqref{eq:resolution-potential}
gives a uniform upper bound. Indeed, \(v_{t,M}\) is uniformly bounded,
\(v_0\) is smooth, and the logarithms \(\rho_i\) are bounded above
with nonnegative, locally bounded coefficients.
Each \(A\cap X_t\) has measure zero. The submean inequality and
upper semicontinuity thus give the same bound on \(A\) and
\[
 F_{t,w}(z)=\limsup_{\substack{z'\to z\\(t,z')\notin A}}F_{t,w}(z').
\]

\proofstep{Moving the center of the average}
For \((t_l,z_l,w_l)\to(t,z,w)\) with \(t_l,t\in T'\), the
integrands \(F_{t_l,w_l}(z_l+\zeta)\) converge to
\(F_{t,w}(z+\zeta)\) whenever \((t,z+\zeta)\notin A\), by
Theorem~\ref{thm:horizontal}\textup{(iii)}. For each small ball
\(B_r\) centered at \(0\), the reverse Fatou inequality gives
\[
 \limsup_l F_{t_l,w_l}(z_l)
 \le \frac1{|B_r|}\int_{B_r} F_{t,w}(z+\zeta)\,d\zeta
 \ \longrightarrow\ F_{t,w}(z)\qquad(r\downarrow0).
\]
The limit also holds at value \(-\infty\). The constant
sequence gives the opposite inequality for the regularization.
Off \(A\), joint continuity and density of \(T'\) give
\textup{(ii)} even for \(t\notin T'\).
\label{endproof:lem:analyticvalues}
\end{proof}

On the complement of \(A\), the potential is continuous
and the horizontal inequality holds in distributions.
For the second derivative test we need smooth approximations
whose error in this inequality tends to zero.

\begin{proposition}[Smoothing the horizontal inequality]\label{prop:smoothing}
\auxbookmark{3}{Proposition}{Smoothing the horizontal inequality}
Let \(\mathcal O\) be the product of a relative coordinate
chart and a frame chart. Suppose that on \(\mathcal O\)
\begin{assumptions}
\item \(v\) is real and continuous, and \(T\) is a smooth
family of Hermitian forms,
\item \(T+\cH v\ge0\) in the sense of matrix distributions.
\end{assumptions}
Then for each compact \(K\subset\mathcal O\) there are smooth
functions \(v_j\) on a neighborhood of \(K\) such that
\begin{assertions}
\item \(v_j\to v\) uniformly on \(K\),
\item \(T+\cH v_j\ge-\eta_j I\) on \(K\) for some
\(\eta_j\downarrow0\), where \(I\) is the coordinate Hermitian form.
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:smoothing}{Proposition}{4}
The main difficulty is to preserve positivity when the
coefficients of \(\cH\) vary. Right translation in \(G\)
commutes with \(\cH\). Smoothing first in \(G\) reduces the
error from the remaining convolution to commutators of
order at most one in the manifold coordinates.

\proofstep{Right multiplication}
Right multiplication gives a smoothing that preserves the
matrix inequality on any open \(\mathcal O'\) with
\(K\subset\mathcal O'\Subset\mathcal O\). For a smooth
nonnegative approximate identity \(\rho_a\) on \(G\)
and Haar measure \(dA\), put
\[
 v^a(z,t,M)=\int_G v(z,t,MA)\rho_a(A)\,dA
                    \qquad ((z,t,M)\in\mathcal O').
\]
For small \(a\) the integrand uses only values on \(\mathcal O\).
Let \(T^a\) be the corresponding average of \(T\).
Right multiplication commutes with every \(W_B\), hence
with \(D,\bar D,\mathscr L\). It follows that
\(T^a+\cH v^a\ge0\) on \(\mathcal O'\).
Both averages converge uniformly on \(\mathcal O'\), and
for fixed \(a\) all frame derivatives of \(v^a\) are continuous
in \((z,t,M)\).

\proofstep{The commutator in the complex coordinates}
The terms of order two in the real coordinates \(x\) of
\((z,t)\) have constant coefficients, so they commute with
a mollifier \(k_r\) in \(x\). For the first-order terms
it suffices to estimate
\(b\,\partial_j(h*k_r)-(b\,\partial_j h)*k_r\), where \(b\)
is smooth and \(h\) is a continuous frame derivative of \(v^a\).
Integration by parts gives the difference as
\[
 \begin{aligned}
 &\int (b(x)-b(y))\,\partial_j k_r(x-y)(h(y)-h(x))\,dy\\
 &\qquad+\int (\partial_j b)(y)k_r(x-y)(h(y)-h(x))\,dy .
 \end{aligned}
\]
The two contributions from the constant \(h(x)\) cancel.
The absolute value of the commutator is at most
\(C\|b\|_{C^1}\osc_{B_r(x)}h\), which tends uniformly to zero
on \(K\) at fixed \(a\). Terms with no \(x\)-derivatives
converge uniformly by continuity.

\proofstep{Choice of the two radii}
The modulus of continuity of \(h\) may depend on \(a\), so
we first choose \(a=a_j\) to make the errors in \(T^a,v^a\)
less than \(1/j\) on \(\mathcal O'\). With \(a_j\) fixed,
we choose \(r_j\) so that the convolution errors for
\(T^{a_j},v^{a_j}\) and all commutators are less than \(1/j\)
on \(K\). Since convolution with \(k_{r_j}\) preserves
positivity of the matrix distribution \(T^{a_j}+\cH v^{a_j}\),
the functions \(v_j=v^{a_j}*k_{r_j}\) satisfy both assertions
with \(\eta_j=C/j\).
\label{endproof:prop:smoothing}
\end{proof}

\subsection{Upper tests on the total space}

We lift the maximum problem to the frame bundle so that
the function \(J_j\) is constant along the sections used to
compute the horizontal Hessian.

In relative coordinates put \(\xi_v=(1,v)\in\C\times\C^n\).
For a maximizing pair \((y_j,w_j)\) in
Proposition~\ref{prop:contact}, let
\[
 M_j=M(w_j),\qquad p_j=(y_j,M_j),\qquad
 \widehat u_j(y,M)=u_{\eps_j}^*(y,w(M)).
\]
The lift of \eqref{eq:contact} near \(p_j\) is
\[
 \mathcal F_j(y,M)=\widehat u_j(y,M)-B|w(M)|^2-\chi(y)
                     +H_j(f(y))+J_j(f(y),w(M)).
\]
Write \(p=(y,M)\) and \(Q_a(p)=|p-a|^4\) in the product
coordinates. On a neighborhood of \(y_j\) let
\(L_A=\log\sum_l|g_l|^2\le0\), where the \(g_l\) are scaled
local defining functions of \(A\). We take \(L_A=0\) if the
neighborhood misses \(A\). In functions of \(p\) we understand
\(L_A\) to be pulled back from the \(y\)-coordinates.

\begin{lemma}[Moving the contact off the analytic set]\label{lem:strictcontact}
\auxbookmark{3}{Lemma}{Moving the contact off the analytic set}
Fix \(j\) sufficiently large in Proposition~\ref{prop:contact}
and an interior maximizer \((y_j,w_j)\) of \eqref{eq:contact}.
Let \(A\) be the exceptional image on a chart of
Theorem~\ref{thm:horizontal} about \((f(y_j),M_j)\).
Then
\begin{assertions}
\item For all sufficiently small \(\gamma>0\), the function
\(\mathcal F_{j,\gamma}=\mathcal F_j-Q_{p_j}+\gamma L_A\)
has a local maximum at \(p_{j,\gamma}=(y_{j,\gamma},M_{j,\gamma})\)
with \(y_{j,\gamma}\notin A\) and \(p_{j,\gamma}\to p_j\)
as \(\gamma\downarrow0\).
\item For fixed \(\gamma\), let \(u_{j,\gamma,k}\) be the
approximants of Proposition~\ref{prop:smoothing} to
\(\widehat u_j=\widehat\varphi_{\eps_j}-d_0\log\eps_j\)
near \(p_{j,\gamma}\), retaining the constant \(-d_0\log\eps_j\).
The function
\[
 \mathcal F_{j,\gamma}-Q_{p_{j,\gamma}}
                  +u_{j,\gamma,k}-\widehat u_j
\]
has local maxima at \(p_{j,\gamma,k}\) with
\(p_{j,\gamma,k}\to p_{j,\gamma}\) as \(k\to\infty\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:strictcontact}{Lemma}{4}
The obstacle to moving \(p_j\) is the possible discontinuity
of both logarithmic series. They are constant when \(f(y)\)
and \(M\) are fixed.

\proofstep{Removal of the analytic set}
Since \(M_j=M(w_j)\), a sufficiently small closed ball \(K\)
centered at \(p_j\) has both \(M\) and \(M(w(M))\) in \(G_1\)
for every \((y,M)\in K\). This permits the use of
Lemma~\ref{lem:analyticvalues}\textup{(ii)} throughout \(K\).
Let
\(m=\mathcal F_j(p_j)=\max_K\mathcal F_j\).
Lemma~\ref{lem:analyticvalues} gives points \(q_l=(z_l,M_j)\to p_j\)
with \(z_l\in X_{f(y_j)}\setminus A\) and
\(\mathcal F_j(q_l)\to m\). For fixed \(l\) we have
\[
 m\ge\max_K\mathcal F_{j,\gamma}
 \ge\mathcal F_j(q_l)-Q_{p_j}(q_l)+\gamma L_A(z_l).
\]
First \(\gamma\downarrow0\) and then \(l\to\infty\) give
\(\max_K\mathcal F_{j,\gamma}\to m\). Every maximizer
\(p_{j,\gamma}\) has finite value and hence lies off the pullback
of \(A\). Moreover,
\[
 |p_{j,\gamma}-p_j|^4\le m-\max_K\mathcal F_{j,\gamma}\to0 ,
\]
so the maxima are interior for small \(\gamma\).

\proofstep{Stability under smoothing}
For fixed \(\gamma\), a closed ball \(K_\gamma\) centered at
\(p_{j,\gamma}\) can be taken inside \(K\) and off the pullback of
\(A\). On \(K_\gamma\) the error
\(\eta_k=\|u_{j,\gamma,k}-\widehat u_j\|_\infty\) tends to zero.
Comparison of the perturbed maximum with its value at
\(p_{j,\gamma}\) gives
\[
 |p_{j,\gamma,k}-p_{j,\gamma}|^4\le2\eta_k .
\]
Thus the maximizers lie in the interior of \(K_\gamma\) for
large \(k\).
\label{endproof:lem:strictcontact}
\end{proof}

We can now estimate the complex Hessian of the original
test function. The estimate must be uniform in the choice
of resolution, since the chart may change with \(j\).

\begin{proposition}[The Hessian at a point of contact]\label{prop:test}
\auxbookmark{3}{Proposition}{The Hessian at a point of contact}
Suppose that
\begin{assumptions}
\item \(\chi\) is a strict upper test for \(U_B\) at \(x\),
and \((y_j,w_j)\) are the maximizing points in
Proposition~\ref{prop:contact},
\item for every sufficiently large \(j\), \eqref{eq:matrix-positive}
holds on the common isomorphism locus of the chart for
\((f(y_j),\eps_j,\cl(\eta(f(y_j),w_j)))\).
\end{assumptions}
Then
\begin{assertions}
\item for all sufficiently large \(j\) and every \(v\in\C^n\),
\begin{equation}\label{eq:contact-hessian}
 (\theta+\ddc\chi)_{y_j}(\xi_v,\bar\xi_v)
              \ge-C-C'\eps_j(1+|v|^2)
\end{equation}
with \(C,C'\) independent of \(v,j\) and of the resolution,
\item \((\theta+\ddc\chi+C\ii\,dt\wedge d\bar t)_x\ge0\).
The inequality at \(x\) also holds for non-strict upper tests.
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:test}{Proposition}{4}
To estimate \(\ddc\chi\) at \(y_j\), we must remove the
logarithmic terms \(H_j,J_j\) without differentiating their series.
At each maximum \(p_{j,\gamma,k}\) of
Lemma~\ref{lem:strictcontact}\textup{(ii)}, the section
\eqref{eq:graph} keeps \(J_j\) constant. The submean inequality
for \(H_j\) and \(\gamma L_A\) then leaves only the \(C^2\)
terms to be differentiated.

\proofstep{An average at fixed \(j\)}
The averaging disk must keep \(J_j\) constant.
For fixed \(j,\gamma,k\), write \(p_{j,\gamma,k}=(t_*,z_*,M_*)\)
in relative coordinates. The section \(t\mapsto(t,M(t))\)
of \eqref{eq:graph} with \(M(t_*)=M_*\) gives, for \(v\in\C^n\),
the map
\[
 \tau\longmapsto(t_*+\tau,z_*+\tau v,M(t_*+\tau)).
\]
The projection \(\tau\mapsto(t_*+\tau,z_*+\tau v)\) is a
holomorphic disk in \(\cX\).
By Lemma~\ref{lem:walllogs}, \(J_j\) is constant on the
lifted disk. The pullbacks of \(H_j\) and \(\gamma L_A\)
are subharmonic and finite at \(\tau=0\).
The maximum inequality at \(p_{j,\gamma,k}\) and the submean
inequality imply that the average of
\[
 u_{j,\gamma,k}-B|w(M)|^2-\chi-Q_{p_j}-Q_{p_{j,\gamma}}
\]
on every sufficiently small circle \(|\tau|=r\) is at most
its value at \(\tau=0\).

\proofstep{The smooth terms}
The coefficient of \(r^2\) in the mean increment is
nonpositive. By \eqref{eq:realize} and
Lemma~\ref{lem:graph}\textup{(iii)}, the contribution of
\(u_{j,\gamma,k}\) is its horizontal Hessian on \(\xi_v\)
at \(p_{j,\gamma,k}\). Proposition~\ref{prop:smoothing}
therefore gives
\[
 \begin{aligned}
 &\bigl(\theta+\ddc\chi+\eps_j\Omega+
     \cH(B|w(M)|^2+Q_{p_j}+Q_{p_{j,\gamma}})\bigr)_{p_{j,\gamma,k}}
        (\xi_v,\bar\xi_v)\\
 &\hspace{30mm}\ge-\eta_{j,\gamma,k}(1+|v|^2),
 \end{aligned}
\]
where \(\eta_{j,\gamma,k}\to0\) for fixed \(j,\gamma\).

As \(k\to\infty\), \(p_{j,\gamma,k}\to p_{j,\gamma}\) and
\(\cH Q_{p_{j,\gamma}}(p_{j,\gamma})=0\).
As \(\gamma\downarrow0\), \(p_{j,\gamma}\to p_j\) and
\(\cH Q_{p_j}(p_j)=0\). Thus at \(p_j\) we have
\[
 \bigl(\theta+\ddc\chi+\eps_j\Omega+
         \cH(B|w(M)|^2)\bigr)_{p_j}(\xi_v,\bar\xi_v)\ge0 .
\]
Neither passage to the limit requires estimates uniform in \(j\).

\proofstep{Uniformity and the vertical directions}
The bound must now be uniform in \(j\). For large \(j\),
\(p_j\) belongs to the fixed compact set
\(K_x^G=K_x\times\{M(w):|w|\le R/2\}\).
The only possibly nonzero entry of \(\cH(B|w(M)|^2)\) is
the base entry. Its absolute value and the norm of \(\Omega\)
are bounded on \(K_x^G\) by \(C\) and \(C'\), respectively.
This gives \eqref{eq:contact-hessian} independently of the
resolution.

For fixed \(v\), letting \(j\to\infty\) gives
\((\theta+\ddc\chi)_x(\xi_v,\bar\xi_v)\ge-C\).
Homogeneity gives \textup{(ii)} on vectors with nonzero
base component, and continuity gives it on vertical vectors.
For a non-strict upper test, replacing \(\chi(y)\) by
\(\chi(y)+|y-x|^4\) makes the test strict without changing
\(\ddc\chi(x)\).
\label{endproof:prop:test}
\end{proof}

After a quadratic correction in the base variable, the Hessian
inequality holds for every upper test at a finite value of
the corrected weight. The following criterion also allows
the weight to take the value \(-\infty\).

\begin{lemma}[Restriction to complex lines]\label{lem:lines}
\auxbookmark{3}{Lemma}{Restriction to complex lines}
Let \(D\subset\C^{n+1}\) be open and suppose that
\begin{assumptions}
\item \(V\colon D\to[-\infty,\infty)\) is upper semicontinuous
and locally bounded above,
\item for each \(x\in D\) with \(V(x)>-\infty\), every upper
test \(\chi\) for \(V\) at \(x\) satisfies \(\ddc\chi(x)\ge0\).
\end{assumptions}
Then
\begin{assertions}
\item for each affine complex line \(L\), the restriction
of \(V\) to each connected component of \(L\cap D\)
is subharmonic or identically \(-\infty\),
\item if \(D'\) is a connected component of \(D\) and
\(V|_{D'}\not\equiv-\infty\), then \(V|_{D'}\) is plurisubharmonic.
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:lines}{Lemma}{4}
Harmonic comparison on \(L=\{z_\perp=0\}\) suffices.
For a closed disk in \(L\cap D\) centered at the origin
in affine coordinates, let \(h\) be harmonic inside and
continuous up to the boundary. If \(V(\zeta,0)\le h(\zeta)\)
on \(|\zeta|=r\) but the inequality fails inside, then for
small \(\eta>0\)
\[
 q=h+\eta(r^2-|\zeta|^2),\qquad
 \max_{|\zeta|\le r}\big(V(\zeta,0)-q(\zeta)\big)=m>0 .
\]
On a closed cylinder about the disk contained in \(D\),
the maxima of \(V-q-k|z_\perp|^2\) are at least \(m\).
Boundedness above forces \(z_\perp\to0\) at the maximizers.
By upper semicontinuity every cluster point lies over
\(|\zeta|<r\). For large \(k\), addition of the maximum value
to \(q+k|z_\perp|^2\) gives an interior upper test with
\(\partial_\zeta\partial_{\bar\zeta}q=-\eta\), a contradiction.
The line characterization of plurisubharmonic functions gives
\textup{(ii)}.
\label{endproof:lem:lines}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:limit}]
\proofanchor{thm:limit}{Theorem}{3}
The resolution used to test the weight can vary with the
contact point. The term that survives passage to the limit
is the horizontal derivative \(\mathscr L(B|w(M)|^2)\) on
the original frame bundle. This gives one correction on the whole disk.

\proofstep{Size of the upper limit}
The choice \(w=0\) and Lemma~\ref{lem:backgrounds}\textup{(iii)}
give
\[
                 U_0\le U_B\le U_0+d_0\log\Lambda ,
\]
since \(\Lambda\eps\to0\) with \(\eps\).
By Lemma~\ref{lem:interior}\textup{(i)}, the upper limit for
\(|w|\ge R/2\) is strictly smaller than \(U_B(x)\) at every
finite value. This proves \textup{(i),(ii)}.
The lower bound \textup{(iv)} follows from
Theorem~\ref{thm:central}\textup{(ii)}.

\proofstep{One correction for all upper tests}
Fix \(x\) with \(U_B(x)>-\infty\) and a strict upper test
\(\chi\) at \(x\). Lemmas~\ref{lem:interior} and
\ref{lem:walllogs} give the data of Proposition~\ref{prop:contact}.
The resulting maximizers satisfy \(y_j\to x\) and lie in
the interior for large \(j\). At each such index the map
\((t,M)\mapsto(t,\eps_j,\cl(\eta(t,w(M))))\) takes a neighborhood
of \((f(y_j),M(w_j))\) into the neighborhood supplied by
Theorem~\ref{thm:walls}. Theorem~\ref{thm:horizontal}\textup{(iv)}
gives \eqref{eq:matrix-positive} on the corresponding
isomorphism locus. Proposition~\ref{prop:test} gives
\[
           (\theta+\ddc\chi+C\ii\,dt\wedge d\bar t)_x\ge0 .
\]
For a smaller disk \(\Delta'\Subset\Delta\) we can take
\[
 C=\sup_{\substack{t\in\overline{\Delta'}\\ |w|\le R/2}}
   \left|\mathscr L\bigl(B|w(M)|^2\bigr)(t,M(w))\right| .
\]
Indeed, the term \(C'\eps_j(1+|v|^2)\) in
\eqref{eq:contact-hessian} tends to zero for each fixed \(v\).
The displayed supremum is finite by smoothness of the coefficients
in \eqref{eq:drift}. The same \(C\) works for non-strict tests
by Proposition~\ref{prop:test}\textup{(ii)}.

\proofstep{Plurisubharmonicity across all fibers}
In a local frame let \(V=p_*+U_B+C|t|^2\). By
\eqref{eq:uniform-potential} and \eqref{eq:limit}, \(V\) is
upper semicontinuous and locally bounded above. If \(\psi\) is
an upper test at a finite value of \(V\), then
\(\psi-p_*-C|t|^2\) is an upper test for \(U_B\).
Since \(\ddc p_*=\theta\), the preceding inequality reads
\(\ddc\psi\ge0\) at the contact point.
Lemma~\ref{lem:lines} makes \(V\) plurisubharmonic or identically
\(-\infty\) on each coordinate ball, including balls centered
over the discarded parameters.

By \textup{(iv)} and \(P_{m_0}(X)>0\), \(V\) is finite at some
point of \(X\). The total space over \(\Delta'\) is connected,
since \(f\) is open with connected fibers. Local weights differ
by pluriharmonic functions on overlaps. A plurisubharmonic
weight finite at one point cannot equal \(-\infty\) on a
nonempty open set. Along a chain of overlapping balls starting
at a finite value, each successive ball thus contains a finite
value. This proves \textup{(iii)}.
\label{endproof:thm:limit}
\end{proof}

\subsection{A proper holomorphic submersion without a common K\"ahler class}

Even when all the plurigenera are positive, the K\"ahler cones
of the fibers may have empty intersection under the Gauss--Manin
identification. Let \(\pi\colon\mathscr S\to\Delta\) be the
restriction of the twistor family of a hyperk\"ahler K3 surface
to a disk \(\Delta\subset\mathbf P^1\). For a smooth projective
curve \(C\) of genus \(g\ge2\), set
\[
 \cX=\mathscr S\times C,\qquad
 f=\pi\circ\operatorname{pr}_1\colon\cX\longrightarrow\Delta,
 \qquad X_t=\mathscr S_t\times C.
\]

\begin{proposition}[A twistor family times a curve]\label{prop:twistor}
\auxbookmark{3}{Proposition}{A twistor family times a curve}
For every nonempty open disk \(U\subset\Delta\), the following hold.
\begin{assertions}
\item Each \(X_t\) is K\"ahler. No flat section \(\alpha\) of
\((R^2f_*\R)|_U\) satisfies \(\alpha_t\in\cK_t\) for all \(t\in U\).
In particular, \(\cX_U\) admits no K\"ahler form.
\item \(P_m(X_t)=h^0(C,K_C^{\otimes m})\) for every \(m\ge1\)
and \(t\in U\).
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:twistor}{Proposition}{4}
Each \(X_t\) is a product of K\"ahler manifolds. If a flat
section \(\alpha\) satisfied \(\alpha_t\in\cK_t\) for all \(t\in U\),
the restrictions of \(\alpha_t\) to \(\mathscr S_t\times\{c\}\)
for fixed \(c\in C\) would give a single class \(\beta\) on the
underlying differentiable K3 surface, K\"ahler for every
complex structure parametrized by \(U\). Let
\(\omega_I,\omega_J,\omega_K\) be the three K\"ahler forms
of the hyperk\"ahler metric and put
\(\omega_u=u_1\omega_I+u_2\omega_J+u_3\omega_K\).
At \(u\in U\subset S^2\), for any positively oriented
orthonormal triple \((u,v,w)\), the form \(\omega_u\) is
K\"ahler and \(\omega_v+\ii\omega_w\) is holomorphic symplectic.
Since \(\beta\) is of type \((1,1)\) on \(\mathscr S_u\),
\[
                   \beta\cdot[\omega_v]=\beta\cdot[\omega_w]=0.
\]
For two nonparallel vectors \(u,u'\in U\), the planes
\(u^\perp\) and \((u')^\perp\) span \(\R^3\). Hence
\(\beta\cdot[\omega_u]=0\) for every \(u\in U\), contradicting
the positivity of the intersection of two K\"ahler classes.
A K\"ahler form \(\Omega\) on \(\cX_U\) would give precisely
such a flat section \(t\mapsto[\Omega|_{X_t}]\), since \(d\Omega=0\).

For \textup{(ii)}, the K\"unneth formula gives
\[
 H^0(X_t,K_{X_t}^{\otimes m})\simeq
 H^0(\mathscr S_t,K_{\mathscr S_t}^{\otimes m})\otimes
 H^0(C,K_C^{\otimes m}).
\]
The first factor is one-dimensional since \(K_{\mathscr S_t}\)
is trivial.
\label{endproof:prop:twistor}
\end{proof}

\section{Proof of the main theorem}\label{sec:main-proof}

We first prove Theorem~\ref{thm:metric} over a disk. Two properties
of the limiting weight are needed for extension. Its restriction
to the central fiber must satisfy \eqref{eq:local-weight} for every
pluricanonical form, and its curvature must be semipositive in
all directions on the total space. The first property comes from
a comparison on one fixed model. For the second, the model may
vary with the point at which we test the weight.

\subsection{The metric on the relative canonical bundle}\label{subsec:proof-b}

\begin{proof}[Proof of Theorem~\ref{thm:metric}]
\proofanchor{thm:metric}{Theorem}{3}
Let \(f\colon\cX\to\Delta\) and \(h_*\) be as in the statement,
and put \(X=X_0\). We choose the forms \(\eta(t,w)\) and the
constants \(R,R_1,\Lambda\) of
\eqref{eq:perturbation}--\eqref{eq:comparison}. Thus
\(\eta(t,0)=\omega_t\), and the classes under consideration are
\[
 \alpha_\eps(t,w)=c_1(K_{X_t})+\eps\cl(\eta(t,w)),
                  \qquad 0<\eps\le1,\quad |w|\le R .
\]

\proofstep{The order of the volume}
Choose \(0\ne\sigma_0\in H^0(X,K_X^{\otimes m_0})\).
The effective divisor \(m_0^{-1}\operatorname{div}(\sigma_0)\)
represents \(c_1(K_X)\), so \(K_X\) is pseudoeffective.
Theorem~\ref{thm:finite}\textup{(v)} gives a finite sequence on
\(X\) ending in a model \(Y_0\) with \(K_{Y_0}\) nef. By
parts~\textup{(i)}--\textup{(iv)} of the same theorem, after
shrinking the disk we have the common resolution
\[
 \cX\xleftarrow{\ \mu\ }\cZ\xrightarrow{\ r\ }\cY,
 \qquad f\circ\mu=g\circ r,\qquad g\colon\cY\to\Delta .
\]
By \eqref{eq:comparison-divisor},
\(\mu^*K_{\cX/\Delta}=r^*K_{\cY/\Delta}+F\)
with \(F\) effective and \(r\)-exceptional. We keep this diagram
fixed as \(\eps\) and \(w\) vary.

Theorem~\ref{thm:volume} gives a set \(T\subset\Delta^*\) with
at most countable complement in \(\Delta\). For \(t\in T\),
\(K_{X_t}\) is pseudoeffective and the nef class \(\zeta_t\)
of \eqref{eq:fixed-nef} has numerical dimension \(\nu\)
independent of \(t\). Put \(d_0=n-\nu\). The mixed intersections
in Proposition~\ref{prop:mixedorder} give the same order
\(\eps^{d_0}\) in both bounds of \eqref{eq:volume}. The class
\(\alpha_\eps(t,w)\) is big, so \eqref{eq:ma} has a unique
solution of full mass. Integration gives
\[
 \int_{X_t}\exp\!\bigl(\varphi_{t,\eps,w}-d_0\log\eps\bigr)\,dV_t
   =(2\pi)^n\eps^{-d_0}\Vol_{X_t}\bigl(\alpha_\eps(t,w)\bigr)
   \asymp 1 .
\]
The constants are uniform in \(t,\eps,w\). Thus the single
normalization \(u_\eps=\varphi_{t,\eps,w}-d_0\log\eps\) of
\eqref{eq:normalized} works for every \(t\in T\) and \(|w|\le R\).

\proofstep{Comparison with all pluricanonical forms}
Let \(\Sigma\) be the countable exceptional set of
Theorem~\ref{thm:walls} and put \(T'=T\setminus\Sigma\).
We first use only the reference forms \(\eta(t,0)=\omega_t\).
Since \(T\setminus T'\) is at most countable,
Theorem~\ref{thm:central} applies to
\[
 U_0(x)=\limsup_{\substack{\eps\downarrow0,\ y\to x\\ f(y)\in T'}}
                          u_\eps(y,0).
\]
For any \(m\ge1\) and any \(0\ne\sigma\in H^0(X,K_X^{\otimes m})\)
it gives
\begin{equation}\label{eq:main-comparison}
 U_0|_X\ge \frac1m\log|\sigma|_{h_*^{\otimes m}}^2-C_\sigma .
\end{equation}
To see why the same \(U_0\) works for all sections, recall the
comparison in Proposition~\ref{prop:competitor}\textup{(iii)}.
For \(x\) in a dense open subset of \(X\setminus\{\sigma=0\}\)
and \(\eps_j\downarrow0\), the comparison gives points
\(y_j\to x\) over \(T'\) such that
\[
 u_{\eps_j}(y_j,0)
 \ge \frac1m\log|\sigma(x)|_{h_*^{\otimes m}}^2-C_\sigma-o(1).
\]
The sequence \(y_j\) may depend on \(\sigma\), but the functions
\(u_\eps\) and the set \(T'\) were fixed before choosing
\(\sigma\). Taking the upper limit and using upper semicontinuity
of \(U_0\) gives \eqref{eq:main-comparison} on \(X\), without
extending \(\sigma\) to a nearby fiber.

\proofstep{Horizontal positivity on a single chart}
For \(t\in T'\) and \(\alpha=\alpha_\eps(t,w)\) off the walls
\eqref{eq:wall}, Theorem~\ref{thm:walls} applies because
\(K_{X_t}\) is pseudoeffective. Its resolution
\eqref{eq:wall-model} is adapted to a neighborhood of the
perturbed class. On this resolution
\[
 \mu_t^*\alpha=\cl(P_{t,\alpha})+
                     \sum_{i<N_0}c_i(\alpha)\cl(F_{i,t}),
                  \qquad c_i\in\mathscr R .
\]
Let \(s\mapsto(s,M_s)\) be the section \eqref{eq:graph}
through \((t,M(w))\). It satisfies
\[
 c_i\bigl(\alpha_\eps(s,w(M_s))\bigr)
             =c_i\bigl(\alpha_\eps(t,w)\bigr)
\]
by Theorem~\ref{thm:periods}\textup{(iii)}. Thus horizontal
differentiation introduces no derivatives of the coefficients
of the logarithmic terms in \eqref{eq:resolution-potential}.

Part~\textup{(iv)} of Theorem~\ref{thm:periods} supplies the form
\(\Omega\) satisfying \eqref{eq:compatibility}.
Theorem~\ref{thm:mixed} gives a form \(T_P\) on the resolution
with vertical block \(P_{t,\alpha}\) and controls its mixed
terms by \eqref{eq:mixed-bound}. On the common isomorphism
locus, Theorem~\ref{thm:periods}\textup{(i)} gives
\[
 \cH\bigl(c_i(\alpha)\rho_i\bigr)
          =c_i(\alpha)\ddc\rho_i=-c_i(\alpha)\Theta_i .
\]
Thus the logarithmic terms in \eqref{eq:resolution-potential}
account exactly for the curvature terms in \eqref{eq:TP}.
For \(p\colon\cW\to U\) as in \eqref{eq:wall-model}, put
\(v_{\rm fib}(z,M)=v_{p(z),M}(z)\), where \(v_{t,M}\) solves
\eqref{eq:resolved-equation}. On this locus we obtain
\[
 \mu^*\bigl(\theta+\eps\Omega+\cH\widehat\varphi_\eps\bigr)
                         =T_P+\cH v_{\rm fib} .
\]

Theorem~\ref{thm:horizontal}\textup{(iv)} establishes positivity
of the right-hand side without taking pointwise horizontal
derivatives of \(v_{\rm fib}\). For fixed \(\eps\),
Theorem~\ref{thm:dirichlet} in Appendix~\ref{sec:dirichlet}
gives smooth solutions with positive matrices. For a test
density compactly supported in one such chart,
Theorem~\ref{thm:convergence}\textup{(iii)} in
Appendix~\ref{sec:entropy} gives a sequence \(U_j\to v_{\rm fib}\)
in \(L^1\) near its support with \(\kappa_j,\delta_j\to0\). The term
\(\delta_j\Delta_{\mathscr M}U_j\) tends to zero in distributions
because both derivatives act on the test density. Hence
Lemma~\ref{lem:matrixlimit} gives \(T_P+\cH v_{\rm fib}\ge0\), or equivalently
\[
       \theta+\eps\Omega+\cH\widehat\varphi_\eps\ge0
                 \quad\text{on }\cX^\circ\times G_1
\]
in the sense of distributions.
Subtracting \(d_0\log\eps\) leaves the matrix unchanged.

\proofstep{A single curvature bound across the walls}
The estimate \eqref{eq:main-comparison} uses \(w=0\), which
may lie on a wall. To use the preceding inequality we allow
\(w\) to vary and choose \(B>0\) so that
\[
             BR^2/4>d_0\log\Lambda+1 .
\]
Let \(U_B\) be the upper limit of \(u_\eps(y,w)-B|w|^2\)
in \eqref{eq:limit}. Taking \(w=0\) gives \(U_B\ge U_0\).
On the other hand, Lemma~\ref{lem:backgrounds}\textup{(iii)}
gives, for \(\Lambda\eps\le1\) and \(R/2\le|w|\le R\),
\[
 u_\eps(y,w)-B|w|^2
 \le u_{\Lambda\eps}(y,0)+d_0\log\Lambda-BR^2/4
 \le u_{\Lambda\eps}(y,0)-1 .
\]
The upper limit on the annulus is at most \(U_0(x)-1\).
At every point where \(U_B(x)\) is finite this is strictly
less than \(U_B(x)\).

Let \(\chi\) be a strict upper test for \(U_B\) at such a point
\(x\). Lemma~\ref{lem:interior} gives a sequence realizing
\(U_B(x)\) off the walls. To keep the maxima off the walls as
well, Lemma~\ref{lem:walllogs} adds the logarithmic terms
\(H_j(f(y))\) and \(J_j(f(y),w)\) in \eqref{eq:contact}.
Their sum tends to zero along this sequence. Their poles force
the maximizers \((y_j,w_j)\) to satisfy \(f(y_j)\in T'\) and
\(\ell(\alpha_{\eps_j}(f(y_j),w_j))\ne0\) for all
\(\ell\in\mathscr R\). Proposition~\ref{prop:contact} gives
\(y_j\to x\) and \(|w_j|<R/2\) for large \(j\).

The horizontal inequality is available on the common isomorphism
locus of the resulting chart. Lemma~\ref{lem:strictcontact}
moves the contact into this locus, where
Proposition~\ref{prop:smoothing} permits the use of smooth
approximations. Along the sections of \eqref{eq:graph}, \(J_j\)
is constant and \(H_j\) satisfies the submean inequality.
Thus neither logarithmic series needs to be differentiated.
By Theorem~\ref{thm:periods}\textup{(ii)}, the mixed second
derivative along the lifted disk with tangent \((1,v)\) in
\(\cX\) evaluates the horizontal Hessian on this vector.
In Proposition~\ref{prop:test} we first pass to the limit in
the smooth approximations and then let the contact points
approach \((y_j,M(w_j))\). This gives
\[
 (\theta+\ddc\chi)_{y_j}(\xi_v,\bar\xi_v)
            \ge -C-C'\eps_j(1+|v|^2),\qquad \xi_v=(1,v).
\]
Although the resolution may change with \(j\), the constants
are independent of it. In fact, \(C\) bounds
\(\bigl|\mathscr L(B|w(M)|^2)\bigr|\) on the original frame
bundle at \(M=M(w)\), \(|w|\le R/2\), over a relatively compact
disk. Passing to the limit for each fixed \(v\in\C^n\), then
using homogeneity and continuity in the tangent vector, gives
\[
          (\theta+\ddc\chi+C\ii\,dt\wedge d\bar t)_x\ge0 .
\]
This is the upper test criterion of Lemma~\ref{lem:lines} for
\(p_*+U_B+C|f|^2\), since \(\ddc p_*=\theta\).
Theorem~\ref{thm:limit}\textup{(iii)} therefore gives
plurisubharmonicity in every local frame over some
\(\Delta_{r_0}\), \(0<r_0<1\), including at points over
\(\Delta_{r_0}\setminus T'\).

\proofstep{The metric and its restriction}
On \(\cX_{\Delta_{r_0}}\) set
\begin{equation}\label{eq:final-metric}
        \Psi=U_B+C|f|^2,\qquad h=h_*e^{-\Psi}.
\end{equation}
Since \(\Psi\) is a globally defined upper semicontinuous
function, \(p_*+\Psi\) transforms as a weight of
\(K_{\cX/\Delta}\). Its plurisubharmonicity gives
\(\ii\Theta_h=\theta+\ddc\Psi\ge0\). On \(X\) the correction
\(C|f|^2\) vanishes, and hence
\[
 \Psi|_X=U_B|_X\ge U_0|_X
      \ge \frac1m\log|\sigma|_{h_*^{\otimes m}}^2-C_\sigma .
\]
In particular \(\Psi|_X\) is finite wherever \(\sigma_0\ne0\).
This proves all three assertions with the same \(r_0\) and \(h\)
for every \(m\) and \(\sigma\).
\label{endproof:thm:metric}
\end{proof}

\subsection{Extension from the central fiber}\label{subsec:prescribed}

For a prescribed form it suffices to have the lower bound
\eqref{eq:local-weight} for that form alone. We spell out its
relation to the connecting homomorphism of Section~\ref{sec:adjoint}.

\begin{corollary}[Extension of a prescribed pluricanonical form]\label{cor:prescribed}
\auxbookmark{3}{Corollary}{Extension of a prescribed pluricanonical form}
Let \(f\colon\cX\to\Delta\) be as in
Theorem~\ref{thm:metric}\textup{(a)}, and put \(X=X_0\).
Suppose that
\begin{assumptions}
\item \(m\ge1\) and \(0\ne\sigma\in H^0(X,K_X^{\otimes m})\),
\item \(K_{\cX/\Delta}\) carries a singular Hermitian metric
\(h\) with plurisubharmonic local weights on a neighborhood of \(X\),
\item in local frames \(e\) of \(K_{\cX/\Delta}\) the weights
\(\Phi_e=-\log|e|_h^2\) satisfy \eqref{eq:local-weight} for
\(\sigma=g(e|_X)^{\otimes m}\).
\end{assumptions}
Then
\begin{assertions}
\item almost everywhere on \(X\) in each such frame,
\[
 |g|^2 e^{-(m-1)\Phi_e|_X}
                  \le e^{(m-1)C_\sigma}|g|^{2/m},
\]
\item \(\sigma\in\im\res_{0,m}\) in \eqref{eq:fiber-map}.
\end{assertions}
\end{corollary}

\begin{proof}
\proofanchor{cor:prescribed}{Corollary}{4}
By properness we may shrink the disk so that \(h\) is defined
on its inverse image. To regard \(\sigma\) as an adjoint form,
take
\[
 L=K_{\cX/\Delta}^{\otimes(m-1)},\qquad
 h_L=h^{\otimes(m-1)},\qquad
 K_X\otimes L|_X=K_X^{\otimes m}.
\]
For \(m=1\) we give \(\cO_{\cX}\) the constant metric.
For \(m>1\), \eqref{eq:local-weight} implies that \(h_L|_X\)
is defined, since \(\Phi_e|_X\) is finite wherever \(g\ne0\).
On this open set multiplication of \eqref{eq:local-weight}
by \(-(m-1)\) and exponentiation give
\[
 |g|^2e^{-(m-1)\Phi_e|_X}
 \le e^{(m-1)C_\sigma}|g|^{2-2(m-1)/m}.
\]
This proves \textup{(i)} since the zero divisor has measure
zero. In relative coordinates with \(e=dz^1\wedge\cdots\wedge dz^n\),
the left-hand side is the density of \(|\sigma|^2_{h_L|_X}\)
relative to \(\ii^{n^2}e|_X\wedge\overline{e|_X}\).
The right-hand side is locally integrable, and \(X\) is compact.
Thus \eqref{eq:multiplier} gives
\[
 \sigma\in H^0\bigl(X,\cO_X(K_X^{\otimes m})\otimes
                              \cI(h_L|_X)\bigr).
\]
This is precisely the integrability hypothesis used in
Theorem~\ref{thm:adjoint}\textup{(i)} to prove
\(\partial_L\sigma=0\). Indeed, if this class were nonzero,
the dual pairing of Lemma~\ref{lem:pairing} and the variation
estimate of Proposition~\ref{prop:variation} would give a lower
bound for the squared quotient norm \eqref{eq:quotient}.
Together with the cutoff estimate of Lemma~\ref{lem:tubecut}
we would have
\[
       c_A e^{-C_0/A}j^{-C_0/A}\le F_j(j)\le Cj^{-b},
       \qquad b>0,\quad c_A>0 .
\]
Since \(b\) and \(C_0\) are independent of \(A\), fixing
\(A>C_0/b\) gives a contradiction as \(j\to\infty\).
Under the identification
\(K_{\cX/\Delta}\otimes L=K_{\cX/\Delta}^{\otimes m}\),
exactness of \eqref{eq:connecting} now gives
\(\sigma\in\im\res_L=\im\res_{0,m}\).
\label{endproof:cor:prescribed}
\end{proof}

\subsection{From disks to the direct image}\label{subsec:disk-test}

We return to \(f\colon\cX\to S\) as in
Theorem~\ref{thm:invariance}. For a holomorphic disk
\(a\colon\Delta\to S\), let
\[
 \cX_a=\cX\times_{S,a}\Delta,\qquad
 p_a\colon\cX_a\to\cX,\qquad f_a\colon\cX_a\to\Delta
\]
be the fiber product and its two projections. The map \(f_a\)
is a proper holomorphic submersion. The map \(p_a\) identifies
\(f_a^{-1}(t)\) with \(X_{a(t)}\), and the base change isomorphism
for relative differentials gives
\[
 \Omega^1_{\cX_a/\Delta}\simeq p_a^*\Omega^1_{\cX/S},\qquad
 K_{\cX_a/\Delta}\simeq p_a^*K_{\cX/S}.
\]
For every \(m\ge1\) we consider the restriction map
\begin{equation}\label{eq:disk-restriction}
 \res^a_{0,m}\colon
 \bigl((f_a)_*\cO_{\cX_a}(K_{\cX_a/\Delta}^{\otimes m})\bigr)_0
                 \longrightarrow H^0(X_{a(0)},K_{X_{a(0)}}^{\otimes m}).
\end{equation}
We work directly with the sheaf on the disk. At this stage we
do not know that formation of \(\cF_m\) commutes with base change.

\begin{lemma}[Independence on nearby fibers]\label{lem:evaluation}
\auxbookmark{3}{Lemma}{Independence on nearby fibers}
Fix \(m\ge1\), put \(X'=X_{a(0)}\) and let \(r=P_m(X')\).
Suppose that
\begin{assumptions}
\item \(r>0\) and \(\sigma_1,\ldots,\sigma_r\) form a basis of
\(H^0(X',K_{X'}^{\otimes m})\),
\item \(\sigma_i\in\im\res^a_{0,m}\) for \(1\le i\le r\).
\end{assumptions}
Then, for some \(0<\rho<1\),
\begin{assertions}
\item there are holomorphic sections \(x_j\colon\Delta_\rho\to\cX_a\)
of \(f_a\), \(1\le j\le r\), for which the evaluation maps
\[
 \begin{aligned}
 \operatorname{ev}_t\colon H^0(X_{a(t)},K_{X_{a(t)}}^{\otimes m})
    &\longrightarrow
      \bigoplus_{j=1}^r K_{X_{a(t)}}^{\otimes m}\big|_{p_a(x_j(t))},\\
 \tau&\longmapsto\bigl(\tau(p_a(x_j(t)))\bigr)_{j=1}^r
 \end{aligned}
\]
are isomorphisms for all \(t\in\Delta_\rho\),
\item any fixed choice of lifts of the \(\sigma_i\) restricts
to a basis on every fiber after possibly decreasing \(\rho\).
In particular \(P_m(X_{a(t)})=r\) for \(t\) near \(0\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:evaluation}{Lemma}{4}
Point evaluations in local frames span the dual of
\(H^0(X',K_{X'}^{\otimes m})\), since a section vanishing at
every point is zero. We choose \(r\) evaluations forming a basis
of this dual space. By the holomorphic submersion theorem, their
points lift to local sections \(x_j\) of \(f_a\) through the
corresponding points of \(f_a^{-1}(0)\).

For each \(i\), choose a germ \(\widetilde\sigma_i\) mapping
to \(\sigma_i\) under \eqref{eq:disk-restriction}. Since the
basis is finite, the lifts and the sections \(x_j\) admit
representatives over a common disk \(\Delta_\rho\).
In holomorphic frames along the \(x_j\), the determinant
\[
 d(t)=\det\bigl(\widetilde\sigma_i(x_j(t))\bigr)_{i,j=1}^r
\]
is holomorphic and \(d(0)\ne0\). After decreasing \(\rho\) we
have \(d(t)\ne0\) on \(\Delta_\rho\). The restrictions of the
lifts are therefore independent and \(P_m(X_{a(t)})\ge r\).
Upper semicontinuity gives the reverse inequality near \(0\).
Thus the restrictions form a basis and \(\operatorname{ev}_t\)
is an isomorphism. The same determinant argument applies to
any other choice of lifts.
\label{endproof:lem:evaluation}
\end{proof}

The lemma applies at the center of any disk along which a basis
extends. We next pass from this assertion on disks to the
restriction and base change maps on \(S\).

\begin{proposition}[Testing extension on disks]\label{prop:disks}
\auxbookmark{3}{Proposition}{Testing extension on disks}
Suppose that
\begin{assumptions}
\item \(f\) satisfies the hypotheses of Theorem~\ref{thm:invariance},
\item for a fixed \(m\ge1\), the map \(\res_{0,m}^a\) is
surjective for every holomorphic disk \(a\colon\Delta\to S\)
such that \(P_m(X_{a(0)})>0\) and \(a(\Delta)\) lies in a
complex line in a coordinate ball of \(S\).
\end{assumptions}
Then
\begin{assertions}
\item \(s\mapsto P_m(X_s)\) is constant on every coordinate
ball in \(S\),
\item \(\cF_m\) is locally free on \(S\), and for each \(s\)
the map \(\rho_{s,m}\) is an isomorphism and
\(\res_{s,m}\) is surjective.
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:disks}{Proposition}{4}
Let \(B\) be a coordinate ball in \(S\) and \(L\) a complex
line meeting \(B\). For \(s\in L\cap B\) with \(P_m(X_s)>0\),
we apply \textup{(b)} and Lemma~\ref{lem:evaluation} to a disk
in \(L\cap B\) centered at \(s\). Thus \(P_m\) is locally constant
along \(L\cap B\) at \(s\). If \(P_m(X_s)=0\), the same conclusion
follows from upper semicontinuity. Since \(L\cap B\) is connected
and any two distinct points of \(B\) lie on such a line, \(P_m\)
is constant on \(B\).

The sheaf \(\cO_{\cX}(K_{\cX/S}^{\otimes m})\) is flat over \(S\)
because \(f\) is a submersion. Constancy of \(P_m\) on \(B\)
allows us to apply Grauert's theorem
\cite{Grauert} to \(f\) over \(B\). It gives local freeness
of \(\cF_m\) and the isomorphism \(\rho_{s,m}\) of
\eqref{eq:fiber-map}. For each \(s\in B\) the restriction
on germs factors as
\[
 (\cF_m)_s \longrightarrow
 \frac{(\cF_m)_s}{\mathfrak m_s(\cF_m)_s}
 \xrightarrow[\ \sim\ ]{\ \rho_{s,m}\ }
 H^0(X_s,K_{X_s}^{\otimes m}).
\]
The first arrow is the quotient map. Thus \(\res_{s,m}\)
is surjective.
\label{endproof:prop:disks}
\end{proof}

\subsection{Invariance and base change}\label{subsec:proof-a}

\begin{proof}[Proof of Theorem~\ref{thm:invariance}]
\proofanchor{thm:invariance}{Theorem}{3}
If the relative dimension is zero, the connected fibers are
points and \(f\) is an isomorphism. All four assertions follow
with \(P_m=1\). Suppose that \(n\ge1\) and fix \(m\ge1\).

\proofstep{Extension on the pullback}
Let \(a\colon\Delta\to S\) be a disk as in
Proposition~\ref{prop:disks}\textup{(b)}. Put \(X'=X_{a(0)}\).
Since \(P_m(X')>0\), Theorem~\ref{thm:metric} applies to
\(f_a\colon\cX_a\to\Delta\) with \(m_0=m\). For any smooth
reference metric \(h_*\) on \(K_{\cX_a/\Delta}\) we obtain
\(h=h_*e^{-\Psi}\) over a smaller disk.

For \(0\ne\sigma\in H^0(X',K_{X'}^{\otimes m})\), write
\(\sigma=g(e|_{X'})^{\otimes m}\) in a local relative frame
\(e\) and put \(p_*=-\log|e|_{h_*}^2\). Then
\[
 \frac1m\log|\sigma|_{h_*^{\otimes m}}^2
              =\frac1m\log|g|^2-p_*|_{X'} .
\]
By \eqref{eq:metric-lower}, the weight \(\Phi_e=p_*+\Psi\) of
\(h\) satisfies
\[
       \Phi_e|_{X'}\ge\frac1m\log|g|^2-C_\sigma .
\]
Corollary~\ref{cor:prescribed} now gives
\(\sigma\in\im\res^a_{0,m}\). This proves surjectivity in
\eqref{eq:disk-restriction} for every disk required in
Proposition~\ref{prop:disks}.

\proofstep{Constancy on the base}
By Proposition~\ref{prop:disks}\textup{(i)}, \(P_m\) is constant
on every coordinate ball, including those on which it vanishes.
Connectedness of \(S\) gives \textup{(i)}. Part~\textup{(ii)}
of the proposition gives \textup{(ii)} and \textup{(iii)} of
the theorem, with rank \(P_m(X_s)\) by \eqref{eq:fiber-map}.

\proofstep{A common neighborhood for the restriction map}
Fix \(s\in S\). By surjectivity of \(\res_{s,m}\), a basis
of \(H^0(X_s,K_{X_s}^{\otimes m})\) lifts to germs of
\(\cF_m\) at \(s\). Representatives of these finitely many
germs are defined on a common neighborhood \(U\) of \(s\).
Their linear combinations give the surjection
\[
 H^0(\cX_U,K_{\cX/S}^{\otimes m})\longrightarrow
 H^0(X_s,K_{X_s}^{\otimes m}).
\]
If \(P_m(X_s)=0\) the map is surjective for every \(U\).
This proves \textup{(iv)} and completes the proof.
\label{endproof:thm:invariance}
\end{proof}

\appendix
\section{The Dirichlet problem with real parameters}\label{sec:dirichlet}

To approximate the horizontal inequality \eqref{eq:matrix-positive},
we solve a Dirichlet problem on \(Z(r_0)\times\mathscr M\), where
\(Z(r_0)\) is the inverse image of a disk and \(\mathscr M\) is
a compact quotient of the frame group. A diffusion term in the
base entry of the Hermitian matrix supplies ellipticity in the
frame variables. The continuity method requires a bound for
the full real Hessian at fixed positive diffusion. The estimates
that remain uniform as the diffusion tends to zero are collected
in \eqref{eq:uniform-dirichlet}.

\subsection{The domain and the operator}

The compact quotient allows us to apply the maximum principle
without imposing boundary conditions in the frame variables.
Let \(p\colon Z\to\Delta_{r_*}\) be a proper holomorphic submersion
with connected fibers \(Z_t=p^{-1}(t)\) of dimension \(n\ge1\).
Let \(\omega_t\) be a smooth family of K\"ahler forms on \(Z_t\).
For \(0<r_0<r_*\) put
\[
  Z(r_0)=p^{-1}(\Delta_{r_0}),\qquad
  \overline{Z(r_0)}=p^{-1}(\overline\Delta_{r_0}),\qquad
  \partial Z(r_0)=p^{-1}(\partial\Delta_{r_0}).
\]
For an integer \(d\geq1\), let \(G=\GL_d^+(\R)\) and fix a compact quotient
\(\mathscr M=G/\Gamma_{\rm lat}\) by a discrete subgroup acting
on the right. For \(d\ge2\) one can use a cocompact lattice
in \(\mathrm{SL}_d(\R)\) \cite[Theorem~18.7.1]{Morris} and a
lattice in the logarithm of the positive scalar factor. For
\(d=1\) the quotient uses only the scalar lattice. The fields \(W_A\)
descend to \(\mathscr M\).
The fields \(Y_A\) are used on local lifts to \(G\). Under a
change \(M\mapsto M\gamma\) of lift, the index \(A\) of \(Y_A\)
changes to \(\gamma^{-1}A\gamma\). Set
\[
        b_A(M)=\norm{MAM^{-1}}_{\rm HS}^2,\qquad
        \Delta_{\mathscr M}=\sum_{j=1}^{d^2} W_{E_j}^2 ,
\]
where \(\norm{\cdot}_{\rm HS}\) is the Hilbert--Schmidt norm and
\((E_j)\) is a real orthonormal basis of \(\frgl_d(\R)\)
for its inner product.

We use \(D,\bar D,\mathscr L\) from Section~\ref{sec:periods},
allowing the coefficient matrices
\(\Gamma\colon\Delta_{r_*}\to\frgl_d(\C)\) and
\(A_0\colon\Delta_{r_*}\to\frgl_d(\R)\) to be arbitrary
smooth functions of \(t\).
For \(0<\delta\le1\) set
\begin{equation}\label{eq:diffusion}
 \mathscr L_\delta=\mathscr L+\delta\Delta_{\mathscr M},\qquad
 \cH_\delta v=
 \begin{pmatrix}
 \mathscr L_\delta v & D\partial_{\bar j}v\\
 \bar D\partial_i v & \partial_i\partial_{\bar j}v
 \end{pmatrix}.
\end{equation}
This is a real linear differential operator from smooth real
functions on \(Z(r_0)\times\mathscr M\) to smooth families of
Hermitian forms on \(T^{1,0}Z(r_0)\), parametrized by \(\mathscr M\).
We set \(\cH_0=\cH\).

\subsection{The boundary value problem}

We prescribe the determinant of the full matrix and estimate
the trace of its vertical block. Let \(T^0\) be a smooth family of Hermitian forms on
\(T^{1,0}Z(r_0)\) parametrized by \(\mathscr M\). Denote its
vertical block by \(P^0\). For a real function
\(v\) define
\[
     T_\delta[v]=T^0+\cH_\delta v,\qquad
     \mathsf G[v]=P^0+\ddc_{Z_t}v .
\]
In matrix formulas \(\ddc_{Z_t}v\) denotes
\((\partial_i\partial_{\bar j}v)\). For a smooth positive
fiberwise volume form \(d\mu\) write \(d\mu=F\,dV_z\)
in relative coordinates. The determinant of the full matrix
is taken relative to \(\ii\,dt\wedge d\bar t\wedge dV_z\).
Thus the densities of \(\mathsf G[v]^n/n!\) and
\(T_\delta[v]^{n+1}/(n+1)!\) in their respective coordinates
are \(\det \mathsf G[v]\) and \(\det T_\delta[v]\).

Given a smooth real function \(u\) on
\(\overline{Z(r_0)}\times\mathscr M\), a constant \(\lambda>0\)
and a smooth function \(\beta\colon\R\to\R\), consider
\begin{equation}\label{eq:dirichlet}
 \begin{aligned}
 T_\delta[U]&>0 &&\text{on }Z(r_0)\times\mathscr M,\\
 \det T_\delta[U]&=\lambda F\exp\!\big(\beta(U-u)\big)
                                      &&\text{on }Z(r_0)\times\mathscr M,\\
 U&=u &&\text{on }\partial Z(r_0)\times\mathscr M .
 \end{aligned}
\end{equation}

We call \(\beta\) the penalty function in \eqref{eq:dirichlet}.
In Appendix~\ref{sec:entropy} we choose \(\beta\) to vanish for
\(U-u\le0\) and to grow rapidly for \(U-u>0\).

\begin{theorem}[Positive diffusion]\label{thm:dirichlet}
\resultbookmark{3}{Positive diffusion}
Assume that
\begin{assumptions}
\item the data \(T^0,u,d\mu\) are smooth up to the boundary,
\(T^0>0\) and \(d\mu>0\),
\item \(P^0\) is closed on each fiber and \(\mathsf G[u]>0\) up to
the boundary,
\item \(\beta\) belongs to a family \(\mathscr B\) of smooth
convex nondecreasing functions on \(\R\) with
\[
      \sup_{\beta\in\mathscr B}\ \sup_{-a\le s\le0}
                                     |\beta(s)|<\infty
                                  \qquad(a>0).
\]
\end{assumptions}
Then for all sufficiently small \(r_0>0\) the following hold.
\begin{assertions}
\item For each \(\beta\in\mathscr B\) there exists
\(\delta_0(\beta)>0\) such that, whenever
\(0<\delta\le\delta_0(\beta)\), the problem \eqref{eq:dirichlet}
has a unique solution
\(U\in C^\infty(\overline{Z(r_0)}\times\mathscr M,\R)\).
\item There is a constant \(C\) independent of \(\beta\) and
of \(0<\delta\le\delta_0(\beta)\) such that
\begin{equation}\label{eq:uniform-dirichlet}
 \begin{aligned}
 |U|+\tr_{\omega_t}\mathsf G[U]&\le C,\\
 |Y_AU|&\le C\sqrt{b_A(M)},&
                   Y_A^2U&\le C b_A(M)
                        \qquad(A\in\frgl_d(\R)).
 \end{aligned}
\end{equation}
\end{assertions}
\end{theorem}\nopagebreak

The proof is given \hyperref[proof:thm:dirichlet]{at the end of~\S\ref*{proof:thm:dirichlet}}.

The upper bound for the radius depends on the parameter fields
and the quotient. The constant in \eqref{eq:uniform-dirichlet}
can depend on the fixed smooth data, their positivity bounds,
\(\lambda\), the radius, and the bounds in hypothesis~\textup{(c)}.
The estimate of \(Y_A^2U\) is one-sided. For fixed positive
diffusion the regularity inputs are the interior estimate of
\cite[Theorem~3.4]{TWWY} and the boundary estimate of
\cite[Theorem~1.2]{SS}. The identities \eqref{eq:compatibility}
are needed only in a lifted chart for the comparison in
Appendix~\ref{sec:entropy}.

\subsection{The continuity path and the parameter derivatives}

Adding a multiple of the defining function of the disk to the
boundary datum changes only the base entry of the matrix. This
gives both an initial solution and a lower barrier along the
continuity path. With \(N_1=n+1\), \(\rho=|t|^2-r_0^2\) and
\(u_0=u+C_0\rho\), the path is given for \(0\le s\le1\) by
\begin{equation}\label{eq:path}
 \begin{aligned}
 T&=T_\delta[U]>0,\qquad U|_{\partial Z(r_0)\times\mathscr M}=u,\\
 \log\det T&=F_s+s\beta(U-u),\\
 F_s&=(1-s)\log\det T_\delta[u_0]+s\log(\lambda F).
 \end{aligned}
\end{equation}
The logarithms use the density convention of
\eqref{eq:dirichlet}. In this appendix write \(G_U=\mathsf G[U]\)
and \(c=\det T/\det G_U\), the Schur complement of \(G_U\).
Let \(W_a=W_{E_a}\), \(\partial_{D,z}=(D,\partial_1,\ldots,\partial_n)\),
and fix a smooth positive Hermitian form \(\Xi\) on the total
space. The linearized second order operator and its quadratic
form on real differentials are
\begin{equation}\label{eq:linear}
 \begin{aligned}
 \cL h&=\tr_T\cH_\delta h,\qquad \cR=1+\tr_T\Xi,\qquad
                 (T^{-1})^{\bar0 0}=c^{-1},\\
 \cA(dh,dh)&=\tfrac12\cL(h^2)-h\cL h
        =|\partial_{D,z}h|_T^2+\frac{\delta}{c}\sum_a|W_a h|^2.
 \end{aligned}
\end{equation}
Here \(\tr_T H=\tr(T^{-1}H)\) and the norm of a covector
uses \(T^{-1}\). We use \(\cA\) by polarization.
It is positive definite for \(\delta>0\).

\begin{lemma}[Barriers along the path]\label{lem:path}
\auxbookmark{3}{Lemma}{Barriers along the path}
Assume the hypotheses of Theorem~\ref{thm:dirichlet}.
Then, uniformly for \(0<\delta\le1\), \(\beta\in\mathscr B\)
and \(0\le s\le1\), there are constants with the following
properties.
\begin{assertions}
\item \(C_0>0\) can be chosen with \(T_\delta[u_0]>0\) and
\(\det T_\delta[u_0]\ge2\lambda F e^{\beta(0)}\).
The function \(u_0\) solves the equation at \(s=0\).
\item Every smooth solution satisfies
\[
 u_0\le U\le u-C_1\rho,\qquad
 |dU|_{\partial Z(r_0)\times\mathscr M}\le C,\qquad
                 0<c_0\le\det T\le C_2 .
\]
For each \(s\) the solution, if it exists, is unique.
\item With \(C_3\ge C_0\) sufficiently large and
\(\underline u=u+C_3\rho\), the difference \(V=U-\underline u\)
satisfies
\begin{equation}\label{eq:strictbarrier}
     0\le V\le C,\qquad
     \cL V=N_1-\tr_T T_\delta[\underline u]\le-b\cR
\end{equation}
for some \(b>0\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:path}{Lemma}{4}
Uniformity in \(\beta\) requires an upper bound on
\(s\beta(U-u)\) without a bound on \(\beta\) on the positive
half-line.

\proofstep{Comparison along the path}
Adding \(a\rho\) to \(u\) adds \(a\) to the horizontal diagonal
entry and changes the determinant by \(a\det\mathsf G[u]\).
The vertical block is uniformly positive, so the Schur
complement criterion and the bound on \(\beta(0)\) give
\textup{(i)}. Since \(C_0\rho\le0\),
\[
 \log\det T_\delta[u_0]-F_s-s\beta(C_0\rho)\ge s\log 2 .
\]
The segment between two positive matrices is positive.
Linearization along the segment gives an elliptic operator
with nonpositive zeroth order coefficient. The maximum
principle gives \(U\ge u_0\) and uniqueness, including at
\(s=0\). For large \(C_1\) the horizontal entry of
\(T_\delta[u-C_1\rho]\) is negative. If \(U-u+C_1\rho\) had a positive maximum at \(x_1\), then
\(x_1\) would be interior and
\(0<T(x_1)\le T_\delta[u-C_1\rho](x_1)\).
Both barriers equal \(u\) on the boundary and hence bound
the normal derivative.

\proofstep{The determinant and the strict barrier}
If \(\max(U-u)>0\), a maximizer \(x_b\) lies in the interior
and \(0<T(x_b)\le T_\delta[u](x_b)\). Monotonicity gives
\[
 s\beta(U-u)\le\log\det T_\delta[u](x_b)-F_s(x_b)\le C .
\]
For \(U-u\le0\) the interval \([-C_0r_0^2,0]\) suffices.
These bounds and monotonicity give \textup{(ii)} by
\eqref{eq:path}. For \(C_3\ge C_0\) we have
\(T_\delta[\underline u]\ge T_\delta[u_0]\ge a\Xi\)
for some \(a>0\). Its determinant grows uniformly with \(C_3\),
so we may arrange
\[
 \tfrac12\tr_T T_\delta[\underline u]
 \ge \tfrac{N_1}{2}
 \left(\frac{\det T_\delta[\underline u]}{\det T}\right)^{1/N_1}
 \ge N_1+1 .
\]
The other half of the trace is at least
\((a/2)\tr_T\Xi\), which proves \eqref{eq:strictbarrier}.
\label{endproof:lem:path}
\end{proof}

To estimate derivatives in the frame variables we use the
fields \(Y_A\) on a local lift. In the twice differentiated
equation the convexity of the penalty gives a term of favorable
sign, even when its second derivative is large.

\begin{lemma}[Differentiation by right multiplication]\label{lem:Ya}
\auxbookmark{3}{Lemma}{Differentiation by right multiplication}
Fix a local lift, a constant nonzero \(A\in\frgl_d(\R)\),
and \(l\in\{1,2\}\). Set \(J_l=Y_A^l U\) and \(b_l=b_A^{l/2}\).
Then
\begin{assertions}
\item on the lift one has
\[
 \cL J_l=Y_A^l F_s-\tr_T(Y_A^l T^0)
       +s\beta'(U-u)(J_l-Y_A^l u)+E_l ,
\]
where \(E_1=0\) and
\[
 E_2=\|T^{-1/2}(Y_AT)T^{-1/2}\|_{\rm HS}^2
                 +s\beta''(U-u)|Y_A(U-u)|^2\ge0 ,
\]
\item \(\cL J_l\ge-C b_l\cR\) wherever \(J_l\ge C b_l\), and
\[
      |\cL b_l|\le C b_l/c,\qquad
                \cA(db_l,db_l)\le C b_l^2/c .
\]
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:Ya}{Lemma}{4}
Left and right multiplication commute, so
\([Y_A,\cH_\delta]=0\) on the lift. For \(Y=Y_A\),
\[
 Y\log\det T=\tr_T(YT),\qquad
 Y^2\log\det T=\tr_T(Y^2T)
              -\|T^{-1/2}(YT)T^{-1/2}\|_{\rm HS}^2 .
\]
Differentiation of \eqref{eq:path} gives \textup{(i)}, with
\(E_2\ge0\) by convexity. Put \(B=MAM^{-1}\). On the curve
\(M\exp(sA)=\exp(sB)M\), the first two derivatives of the
smooth data are bounded by \(C|B|^l=C b_l\) in order \(l\).
Thus \(J_l\ge C b_l\) makes the \(\beta'\) term nonnegative.
Finally \(W_E B=[E,B]\) implies
\[
 |W_E b_l|+|W_EW_{E'}b_l|\le C b_l\qquad(|E|,|E'|\le1)
\]
by homogeneity. Only the horizontal diagonal contributes
to \(\cL b_l\), and \eqref{eq:linear} gives both bounds
in \textup{(ii)}.
\label{endproof:lem:Ya}
\end{proof}

In the comparison of \(J_l\) with a multiple of \(b_l\), the
strict barrier controls the errors involving \(\cR\), while a
quadratic function of \(t\) accounts for the factor \(c^{-1}\).

\begin{proposition}[One-sided estimates in the frame variables]\label{prop:rightbound}
\auxbookmark{3}{Proposition}{One-sided estimates in the frame variables}
Let \(U\) be a smooth solution of \eqref{eq:path} under the
hypotheses of Theorem~\ref{thm:dirichlet}, with \(J_l,b_l\)
as in Lemma~\ref{lem:Ya}. Then, for \(r_0\) sufficiently small,
\begin{assertions}
\item for every nonzero \(A\) and \(l=1,2\),
\[
       J_l\le b_l\{M_0(1-K|t|^2)-A_1e^{-V}\}
\]
with positive constants independent of \(A,s,\beta,\delta\),
\item \(|Y_AU|\le C\sqrt{b_A}\), \(Y_A^2 U\le C b_A\)
and \(\sum_a W_a^2U\le C\).
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:rightbound}{Proposition}{4}
To bound \(Y_A^lU\) by the maximum principle we need a
comparison that descends to \(\mathscr M\). The field \(Y_A\)
for a fixed matrix \(A\) depends on a lift to \(G\).
The ratio \(J_l/b_l\) allows us to compare all unit tangent
directions on the quotient at once.

\proofstep{The two terms in the barrier}
The barrier has to dominate errors of orders \(b_l/c\) and
\(b_l\cR\). For the first error we use the factor
\(1-K|t|^2\). Since
\(\cL |t|^2=1/c\) and \(\cA(d|t|^2,d|t|^2)=|t|^2/c\),
the product rule and Lemma~\ref{lem:Ya} give
\[
 \cL\bigl(b_l(1-K|t|^2)\bigr)
       \le \frac{b_l}{c}\bigl(C-K+CKr_0\bigr)
       \le-\frac{K b_l}{2c}.
\]
The bound \(C-K+CKr_0\le-K/2\) holds for \(K\) sufficiently
large and then \(r_0\) sufficiently small, with \(Kr_0^2<1/2\).
The constant \(C\) depends only on the bounds for the
parameter fields on the compact quotient. For the term
of order \(b_l\cR\), \eqref{eq:strictbarrier} and the bound
on \(\cA(db_l,db_l)\) give
\[
 \cL(-A_1 b_le^{-V})
 \le -A_1 b_l e^{-V}
        \bigl(b\cR+\tfrac12\cA(dV,dV)\bigr)+C A_1 b_l/c .
\]
Since \(V\) is uniformly bounded, we can fix \(A_1\) so that
\(A_1 b e^{-V}\) exceeds the constant in the lower bound
for \(\cL J_l\). For \(m\ge M_0\) write
\[
 \Phi_m=b_l\{m(1-K|t|^2)-A_1e^{-V}\}.
\]
Choosing \(M_0\) large absorbs \(CA_1b_l/c\), makes
\(\Phi_m>J_l\) on \(\partial Z(r_0)\times\mathscr M\),
and ensures that \(\Phi_m\) exceeds the threshold \(C b_l\)
in Lemma~\ref{lem:Ya}.

\proofstep{Contact on the unit tangent bundle}
To locate a first contact it suffices to impose \(b_A(M)=1\).
Indeed, \(J_l\) and \(\Phi_m\) are homogeneous of degree \(l\)
under positive rescaling of \(A\), and both are invariant
under \((M,A)\mapsto(M\gamma,\gamma^{-1}A\gamma)\) for
\(\gamma\in\Gamma_{\rm lat}\). The normalization describes
the compact unit tangent bundle of \(\mathscr M\) for the
metric making the \(W_a\) orthonormal.

If \(J_l\le\Phi_{M_0}\) failed, the least \(m_*>M_0\)
with \(J_l\le\Phi_{m_*}\) in all directions would give
equality at some \(x_*=(z_*,[M_*])\in Z(r_0)\times\mathscr M\)
in a direction represented by \(A_*\) with \(b_{A_*}(M_*)=1\).
Holding \(A_*\) fixed in a local lift, we still have
\(J_l\le\Phi_{m_*}\) by homogeneity. Hence
\(\cL(J_l-\Phi_{m_*})(x_*)\le0\).
Since \(J_l(x_*)=\Phi_{m_*}(x_*)>C b_l(x_*)\), the two
barrier estimates and Lemma~\ref{lem:Ya} give
\(\cL(J_l-\Phi_{m_*})(x_*)>0\), a contradiction.

\proofstep{The trace of the real diffusion}
The estimates for \(A\) and \(-A\) give the absolute bound
for \(Y_AU\). To recover the derivatives along \(W_a\) at
\(x=(z,[M])\), take \(A=M^{-1}E_aM\) and keep \(A\) fixed
along the path. Then \(M\exp(sA)=\exp(sE_a)M\) and
\(b_A(M)=1\), so \(W_a^2U(x)=Y_A^2U(x)\le C\).
Summation over \(a\) proves \textup{(ii)}.
\label{endproof:prop:rightbound}
\end{proof}

\subsection{The vertical trace}

The vertical trace \(S=\tr_{\omega_t}G_U\) controls
\(\det G_U\) from above. In the estimate for \(\log S\)
we keep the contribution of the frame derivatives separate
so that the preceding bounds apply.
At \(x\in Z(r_0)\times\mathscr M\)
choose normal coordinates for \(\omega_t\) on the fiber
such that \(G_U(x)\) is diagonal with entries
\(g_k=(G_U)_{k\bar k}(x)\). Extend the coordinate change
independently of \(M\). Write \(E_0'=D\), \(E_i'=\partial_i\)
and set
\[
 \Gamma_{Ik}^l=\sum_q\omega_t^{\bar q l}E_I'(\omega_t)_{k\bar q},
 \qquad
 B_{I,k\bar l}=\partial_kT_{I\bar l}
                    -\sum_p\Gamma_{Ik}^p(G_U)_{p\bar l}.
\]
Here \(0\le I\le n\), and lower case indices are vertical.
These \(\Gamma_{Ik}^l\) refer to the fiber metric.

\begin{proposition}[The logarithmic trace inequality]\label{prop:logtrace}
\auxbookmark{3}{Proposition}{The logarithmic trace inequality}
Let \(U\) solve \eqref{eq:path} and suppose
\(S(x)\ge1+(\tr_{\omega_t}\mathsf G[u])(x)\) at
\(x\in Z(r_0)\times\mathscr M\). Then at \(x\)
\begin{assertions}
\item one has the estimates
\[
 \begin{aligned}
 \cL S&\ge\sum_{k,l}\frac{|B_{\cdot,k\bar l}|_T^2}{g_l}-CS\cR,\\
 \big|\partial_{D,z} S-\sum_k B_{\cdot,k\bar k}\big|_T
                                              &\le C/\sqrt c ,
 \end{aligned}
\]
\item the full logarithmic inequality is
\begin{equation}\label{eq:logtrace}
 \cL\log S\ge-C\cR-\frac C{S\sqrt c}|\partial_{D,z}\log S|_T
                          -\frac\delta c\sum_a |W_a\log S|^2 .
\end{equation}
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:logtrace}{Proposition}{4}
The logarithm contributes the negative square
\(-|\partial_{D,z}S|_T^2/S^2\). To control it with the
positive term from the determinant, we must retain the
first derivatives of \(\omega_t^{-1}\) in the column
squares. We compute in the normal coordinates at \(x\).

\proofstep{Twice differentiating the equation}
We first isolate the positive quadratic term in
\(\sum_k\cL(G_U)_{k\bar k}\). Since vertical differentiation
commutes with \(\cH_\delta\), the difference
\(\cH_\delta (G_U)_{k\bar k}-\partial_k\partial_{\bar k}T\)
contains only derivatives of the data. At \(x\) the
differentiated penalty contributes
\[
 s\beta'(U-u)(S-\tr_{\omega_t}\mathsf G[u])
             +s\beta''(U-u)|\partial_{Z_t}(U-u)|_{\omega_t}^2
 \ge0.
\]
The second derivative of the log determinant gives
\[
 \sum_k\cL (G_U)_{k\bar k}\ge
      \sum_k\|T^{-1/2}(\partial_kT)T^{-1/2}\|_{\rm HS}^2-C\cR .
\]
The terms containing second derivatives of \(\omega_t^{-1}\)
are bounded by \(CS\cR\). Among the first derivatives of
\(\omega_t^{-1}\) only the base derivatives survive at \(x\).

\proofstep{Completing the column squares}
The column squares must account for the cross terms from
the base derivatives of \(\omega_t^{-1}\).
For \(v_{kl}=(\partial_k T_{I\bar l})_I\) and
\(\gamma_{kl}=(\Gamma_{Ik}^l)_I\), the identity
\(
 E_I'(G_U)_{k\bar l}=\partial_k T_{I\bar l}+A_{Ik\bar l}
\)
has a bounded error supported in \(I=0\), because \(P^0\)
is closed vertically. The inequality
\(T^{-1}\ge\diag(0,G_U^{-1})\) on the column index gives a
lower bound \(\sum_{k,l}|v_{kl}|_T^2/g_l\) for the positive sum.
In the product rule for \(\cL S\), terms involving \(A_{Ik\bar l}\)
are \(O(1/c)\). The cross term with \(\gamma_{kl}\) combines
with the column norm by
\[
 \frac{|v_{kl}|_T^2}{g_l}
       -2\operatorname{Re}\langle v_{kl},\gamma_{kl}\rangle_T
   =\frac{|v_{kl}-g_l\gamma_{kl}|_T^2}{g_l}
                                       -g_l|\gamma_{kl}|_T^2 .
\]
At \(x\) each \(\gamma_{kl}\) has only a base component,
so the negative terms sum to \(O(S/c)\).
Substitution of \(v_{kl}-g_l\gamma_{kl}=B_{\cdot,k\bar l}\)
gives the lower bound for \(\cL S\) in \textup{(i)}.
In the trace formula for \(\partial_{D,z}S\) the error from
\(A_{Ik\bar k}\) occurs only in the base component,
which gives the gradient bound in \textup{(i)}.

\proofstep{Taking the logarithm}
To compare the column sum with the gradient term, put
\(v=\sum_k B_{\cdot,k\bar k}\). Cauchy--Schwarz bounds the
sum below by \(|v|_T^2/S\). In \(\cL\log S\), the second
estimate of \textup{(i)} now gives
\[
  \frac{|v|_T^2-|\partial_{D,z} S|_T^2}{S^2}
       \ge-\frac{C}{S\sqrt c}|\partial_{D,z}\log S|_T .
\]
The real diffusion in \eqref{eq:linear} contributes
\(-(\delta/c)\sum_a|W_a\log S|^2\), which remains in
\eqref{eq:logtrace}.
\label{endproof:prop:logtrace}
\end{proof}

At an interior maximum of \(\log S+A_2e^{-V}\), the first
derivatives of \(\log S\) can be expressed in terms of those
of the barrier. On the boundary \(S\) is already prescribed
by \(u\).

\begin{corollary}[The vertical block and the Schur complement]\label{cor:trace}
\auxbookmark{3}{Corollary}{The vertical block and the Schur complement}
Under the assumptions of Theorem~\ref{thm:dirichlet}, choose
\(A_2\) sufficiently large in the test function
\(\log S+A_2e^{-V}\). Then for all sufficiently small
\(\delta>0\), uniformly in \(s,\beta\),
\begin{assertions}
\item \(\sup S\le C\),
\item \(c^{-1}=\det G_U/\det T\le C\).
\end{assertions}
\end{corollary}

\begin{proof}
\proofanchor{cor:trace}{Corollary}{4}
The last term of \eqref{eq:logtrace} can be absorbed using
the first derivatives in the parameter directions. This is the
first estimate for which the diffusion coefficient has to be small.

\proofstep{Absorption at the maximum}
Let \(x_S\) maximize \(\log S+P_2\), where \(P_2=A_2e^{-V}\).
Suppose \(x_S\) is interior and
\(S(x_S)\ge 1+\tr_{\omega_t}\mathsf G[u](x_S)\).
At \(x_S\), \(d\log S=P_2\,dV\), and
\eqref{eq:strictbarrier} gives
\[
 \cL P_2\ge P_2\bigl(b\cR+\cA(dV,dV)\bigr).
\]
By Proposition~\ref{prop:rightbound} the derivatives \(W_aV\)
are uniformly bounded. Young's inequality applied to the
middle term of \eqref{eq:logtrace} therefore yields at \(x_S\)
\[
 0\ge (bP_2-C)\cR+\tfrac12 P_2\cA(dV,dV)
           -\frac{C P_2}{S^2c}-\frac{C\delta P_2^2}{c}.
\]
Since \(0\le V\le C\), a fixed \(A_2\) makes \(bP_2\ge4C\)
on the whole domain. By \eqref{eq:linear}, \(c^{-1}\le C'\cR\).
For \(S(x_S)\) sufficiently large and \(\delta A_2\)
sufficiently small the last two terms together cost at most
\(bP_2\cR/2\), a contradiction.

\proofstep{The global bound}
The remaining possibilities give a bound for \(S(x_S)\)
from \(\mathsf G[u]\), since \(G_U=\mathsf G[u]\) on the
boundary. The oscillation of \(P_2\) is at most \(A_2\), so
\(S\le e^{A_2} S(x_S)\). The arithmetic--geometric mean
inequality gives \(\det G_U\le(S/n)^n\det\omega_t\).
Lemma~\ref{lem:path}\textup{(ii)} now gives the bound for \(c^{-1}\).
\label{endproof:cor:trace}
\end{proof}

\subsection{The gradient and the boundary Hessian}

With the penalty \(\beta\) fixed, we estimate the gradient
uniformly for small positive diffusion. The estimates for
second derivatives at the boundary will be used only at
fixed diffusion. Let
\((Z_\alpha)\) consist of finitely many smooth real fields
spanning the vertical tangent bundle together with the fields
\(W_a\). Take lifts \(X\) of the two real coordinate fields of
the disk and put
\[
       I=\sum_\alpha\cA(d(Z_\alpha U),d(Z_\alpha U)).
\]
The lifts are projectable to the indicated constant base fields.

\begin{proposition}[A gradient bound independent of diffusion]\label{prop:gradient}
\auxbookmark{3}{Proposition}{A gradient bound independent of diffusion}
Under the assumptions of Corollary~\ref{cor:trace} fix \(\beta\).
Then, uniformly in \(s\) and sufficiently small \(\delta>0\),
\begin{assertions}
\item \(\max_\alpha|Z_\alpha U|\le C\), and for \(X'=Z_\alpha\)
or \(X'=X\) one has for every \(\epsilon>0\)
\[
 |(\cL-s\beta'(U-u))X'U|\le\epsilon I+C_\epsilon\cR,
 \qquad \cL\sum_\alpha|Z_\alpha U|^2\ge I-C\cR ,
\]
\item \(\sup |dU|\le C\), with a constant allowed to depend on
the fixed penalty.
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:gradient}{Proposition}{4}
The base derivatives can be estimated with constants independent
of \(\delta\) because every commutator in their equations
projects to zero on the disk. The sum of squares of the derivatives
in the remaining directions supplies the positive term \(I\).

\proofstep{Derivatives along the fibers and the frame variables}
Corollary~\ref{cor:trace} bounds
\[
 \big|\Delta_{\omega_t}U\big|
    =\big|S-\tr_{\omega_t}P^0\big|\le C.
\]
The fiber metric is K\"ahler, so this is a bound for a fixed
multiple of the Riemannian Laplacian. In fiber charts multiplication
by the volume density puts the equation in divergence form.
On a finite cover by smaller charts the coefficients are uniformly
elliptic with bounded \(C^{1/2}\) norms, and the right side
is bounded in \(L^{4n}\). The interior estimate of
\cite[Theorem~2.28]{FR} in real dimension \(2n\), with
\(\|U\|_\infty\le C\), bounds \(d_{Z_t}U\).
Proposition~\ref{prop:rightbound} bounds \(W_aU\).

\proofstep{The commutator}
In a relative chart let \(e_p\) run over the real fiber coordinate
fields, the two real directions of \(D\), and the fields \(W_a\).
Write \(A^{pq}\) for the matrix of \(\cA\) in this frame.
It is positive with \(\sum_p A^{pp}\le C\cR\).
The second order terms of \(\cH_\delta\) are constant linear
combinations of symmetrized products of these fields, with
first order remainders tangent to the parameter space.
For \(X'\) as in the statement,
\[
 [e_p,X']=\sum_\alpha b_p^\alpha Z_\alpha
\]
with bounded smooth coefficients on smaller charts, since the
projections of both fields are constant. A smooth right inverse
for the spanning family \((Z_\alpha)\) gives the coefficients.
Differentiating \eqref{eq:path} before commuting \(X'\)
past the fields gives
\[
 (\cL-s\beta'(U-u))X'U
    =2\sum_{p,q,\alpha} A^{pq} b_p^\alpha e_q(Z_\alpha U)+O(\cR).
\]
Indeed, reordering \(Z_\alpha e_q\) introduces only derivatives
with zero projection on the disk. The derivatives of the background
cost \(O(\cR)\), and \(X'F_s-s\beta'(U-u)X'u\) is bounded
for the fixed penalty. No derivatives of \(A^{pq}\) occur.
Cauchy--Schwarz bounds the sum by \(C\sqrt{\cR I}\), giving
the first differential inequality in \textup{(i)}.
For \(X'=Z_\alpha\) the zeroth order term is bounded.
Thus, for \(\epsilon\) sufficiently small, the product rule gives
\[
 \cL\sum_\alpha |Z_\alpha U|^2
    =2I+2\sum_\alpha(Z_\alpha U)\cL(Z_\alpha U)\ge I-C\cR .
\]

\proofstep{The two base directions}
For either sign, set \(Q_\pm=\pm XU+\sum_\alpha |Z_\alpha U|^2-C_4V\).
The boundary values are bounded by Lemma~\ref{lem:path}.
If \(\max Q_\pm\) exceeds a fixed bound, its maximum point
\(x_\pm\) is interior and \(\pm XU(x_\pm)>|Xu(x_\pm)|\), since
\(V\ge0\). At \(x_\pm\) the term
\(\pm s\beta'(U-u)X(U-u)\) is nonnegative. The preceding
inequalities, with \(\epsilon=1/2\) for \(X\), yield
\[
 0\ge \cL Q_\pm(x_\pm)\ge
     \tfrac12 I(x_\pm)+(C_4 b-C')\cR(x_\pm)>0
\]
for fixed \(C_4>C'/b\). The bound on \(V\) gives
\(|XU|\le C\) for each of the two lifts. Together with
\textup{(i)} this proves \textup{(ii)}.
\label{endproof:prop:gradient}
\end{proof}

For the boundary estimate we differentiate \(U-u\) tangentially.
Commuting a tangential field with the linearization can introduce
a normal derivative, so we first estimate the normal column of
the Hessian in the norm of the principal symbol.

Let \(\mathcal N\) be a collar of \(\partial Z(r_0)\times\mathscr M\).
On \(\mathcal N\) choose real fields \(X_b\) spanning the tangent spaces of the level
hypersurfaces of \(|t|\), consisting of lifts of the circular
direction, vertical fields and parameter fields. Set \(w=U-u\)
and \(I_\partial=\sum_b\cA(d(X_b w),d(X_b w))\).
In an adapted real frame with unit normal \(n_0\) let \(A\)
denote the matrix of \(\cA\) and \(H\) the real coordinate
Hessian of \(U\). We identify the normal covector with its
coordinate column \(n_0\), put \(\alpha=n_0^t A n_0\) and
write \(|v|_A^2=v^t A v\).

\begin{lemma}[The normal component of the commutator]\label{lem:normal}
\auxbookmark{3}{Lemma}{The normal component of the commutator}
Fix \(x\in\mathcal N\), and let \(n_0\) at \(x\) lie in the
real base plane of the adapted frame. Then at \(x\)
\begin{assertions}
\item \(\alpha\asymp c^{-1}\) and
\[
 \sqrt\alpha\,|Hn_0|_A\le C\sqrt{\cR(I_\partial+\cR)},
\]
\item for every \(\epsilon>0\) one has
\(\big|\cL(X_b w)\big|\le\epsilon I_\partial+C_\epsilon\cR\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:normal}{Lemma}{4}
The quantity \(I_\partial\) controls the tangential columns
of \(H\). To estimate \(\cL(X_bw)\) we also need the normal
column, since the commutator with a lift of a base direction
can have a normal component. We recover the missing estimate
from \(\tr(AH)\) at \(x\).

\proofstep{The tangential quadratic form}
To isolate the normal contribution to \(\tr(AH)\), we use
\(\alpha\asymp c^{-1}\) from \eqref{eq:linear} and set
\[
 Z_*=\alpha^{-1}A n_0,\qquad A'=A-\alpha Z_*Z_*^t .
\]
Cauchy--Schwarz gives \(A'\ge0\) and \(A'n_0=0\).
The vector \(Z_*-n_0\) is tangential with norm at most
\(C\sqrt{\cR/\alpha}\). By the gradient bound and
\(\cL U=N_1-\tr_T T^0\),
\[
 |\tr(AH)|\le C\cR,\qquad
 \sum_{j\ {\rm tangent}}|H e_j|_A^2\le C(I_\partial+\cR)
\]
for an orthonormal tangential basis \((e_j)\).
Since \(0\le A'\le A\) and \(A'n_0=0\), Cauchy--Schwarz
on the tangent space gives
\[
 |\tr(A'H)|\le C\sqrt{\cR(I_\partial+\cR)} .
\]
The identity \(\alpha H(Z_*,Z_*)=\tr(AH)-\tr(A'H)\)
then gives \(\alpha|H(Z_*,Z_*)|\le C\sqrt{\cR(I_\partial+\cR)}\).

\proofstep{The normal column}
The estimate for \(Hn_0\) follows by writing
\(Hn_0=HZ_*-H(Z_*-n_0)\). For each tangential unit
vector \(e_j\), \(\alpha|H(e_j,Z_*)|^2\le|He_j|_A^2\).
Diagonalizing \(A'\) tangentially and using
\(\tr A'\le C\cR\) gives
\[
 \alpha|HZ_*|_A^2
   =\alpha|HZ_*|_{A'}^2+\alpha^2|H(Z_*,Z_*)|^2
   \le C\cR(I_\partial+\cR).
\]
The vector \(Z_*-n_0\) is tangential, so the bound for
\(\sum_j|He_j|_A^2\) and
\(|Z_*-n_0|\le C\sqrt{\cR/\alpha}\) give \textup{(i)}.

\proofstep{Commutation}
Only the two lifted base fields can contribute a normal
component to \([e_p,X_b]\). If \(d_p\) denotes its normal
coefficient, then \(d_p=0\) for vertical and parameter
fields. The two base coefficients are bounded, so
\(|d|_A^2\le C\alpha\). By \textup{(i)},
\(
 |d^t A H n_0|\le C\sqrt{\cR(I_\partial+\cR)}
\).
Cauchy--Schwarz applied to \(I_\partial\) bounds the tangential
commutators by \(C\sqrt{\cR(I_\partial+\cR)}\).
After one differentiation of \eqref{eq:path} the remaining
terms are \(O(\cR)\), by the gradient bound and the fixed
choice of \(\beta\). Young's inequality gives \textup{(ii)}.
\label{endproof:lem:normal}
\end{proof}

A barrier for the tangential derivatives of \(U-u\) now gives
control of the mixed normal derivatives. The determinant
equation then determines the pure normal derivative of order two.

\begin{proposition}[The real Hessian at the boundary]\label{prop:boundary}
\auxbookmark{3}{Proposition}{The real Hessian at the boundary}
Fix \(\beta\) and \(0<\delta\) in the range of
Corollary~\ref{cor:trace}. Then along \eqref{eq:path}
\begin{assertions}
\item for constants \(C_5,C_6>0\) one has
\(\pm X_b w+\sum_l |X_l w|^2-C_5V+C_6\rho\le0\)
on a smaller collar in \(\mathcal N\), for both signs,
\item all tangential, mixed normal and pure normal derivatives
of order two are bounded on \(\partial Z(r_0)\times\mathscr M\)
uniformly in \(s\).
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:boundary}{Proposition}{4}
Since \(w=0\) on the boundary, the tangential Hessian is bounded
by the first derivative bound and the second fundamental form.
The determinant recovers the remaining pure normal entry once
we have estimated the mixed derivatives.

\proofstep{Comparison in a collar}
By Proposition~\ref{prop:gradient}, the functions \(X_lw\) are
bounded. Lemma~\ref{lem:normal}\textup{(ii)} and the product rule
give
\[
 \cL\sum_l|X_lw|^2
   =2 I_\partial+2\sum_l(X_lw)\cL(X_lw)
   \ge I_\partial-C\cR .
\]
Fix a closed collar \(r_1\le |t|\le r_0\) in \(\mathcal N\).
For \(Q_\pm=\pm X_bw+\sum_l|X_lw|^2-C_5V+C_6\rho\)
one has \(Q_\pm=0\) on \(|t|=r_0\). Since \(V\ge0\),
a fixed \(C_6\) makes \(Q_\pm\le0\) on \(|t|=r_1\)
for all \(C_5\ge0\). By \eqref{eq:strictbarrier} and
Lemma~\ref{lem:normal} with \(\epsilon=1/2\),
\[
 \cL Q_\pm\ge\tfrac12 I_\partial+(C_5 b-C')\cR+C_6/c>0
\]
for \(C_5>C'/b\). The maximum principle gives \textup{(i)}.

\proofstep{The normal derivatives}
At any \(x\) on the outer boundary, let \(N\) be the inward
unit normal. Since \(X_lw(x)=0\) for all \(l\), the inequalities
\(NQ_\pm(x)\le0\) give
\[
 |N(X_bw)(x)|\le C_5 NV(x)-C_6 N\rho(x)\le C.
\]
Derivatives of the fields contribute only bounded first derivatives
of \(w\). This bounds the mixed normal derivatives. In the
block decomposition \(T=\left(\begin{smallmatrix} h&H\\ H^*&G_U
 \end{smallmatrix}\right)\), all entries of \(H\) involve at
least one tangential differentiation or only derivatives of
order at most one. Since \(G_U(x)=\mathsf G[u](x)\ge c' I\)
in a fixed chart, the identity
\[
 h(x)=\frac{\det T(x)}{\det G_U(x)}+(HG_U^{-1}H^*)(x)
\]
and Lemma~\ref{lem:path} bound \(h(x)\).
In a collar chart with radial coordinate \(|t|\), the coefficient
of \(\partial_{|t|}^2U\) in \(h\) is \(1/4\), from
\(\partial_t\partial_{\bar t}\). Every other term is bounded,
which proves \textup{(ii)}.
\label{endproof:prop:boundary}
\end{proof}

\subsection{The largest real eigenvalue}

To bound the real Hessian of \(U\) we estimate its largest
eigenvalue in a metric that gives extra weight to the frame
directions. Write the real tangent bundle of
\(Z(r_0)\times\mathscr M\) as \(\mathscr D\oplus\mathscr P\),
where \(\mathscr D^{1,0}\) is spanned by \(D,\partial_i\) and
\(\mathscr P\) by the fields \(W_a\). Let \(J\) be the complex
structure on \(\mathscr D\). We equip \(\mathscr D\) with
a Hermitian metric for which a fixed lift of the base direction
has unit length and is orthogonal to the vertical tangent
space. We use the normalization
\(X^{1,0}=(X-\ii JX)/\sqrt2\).
For \(\ell\ge1\) let \(g_\ell\) be the orthogonal sum of the
metric on \(\mathscr D\) and the metric on \(\mathscr P\)
for which the fields \(\ell^{-1}W_a\) are orthonormal.

Fix a real connection \(\nabla\) preserving the splitting,
unitary on the vertical tangent bundle and making the base
lifts and the \(W_a\) parallel. Let \(\mathscr H\) be the
symmetric part of \(\nabla dU\) and let \(\Lambda\) be the
largest eigenvalue of \(g_\ell^{-1}\mathscr H\).
At \(x\in Z(r_0)\times\mathscr M\), choose an adapted local
\(g_1\)-orthonormal frame \((e_p)\) with \(\nabla e_p(x)=0\).
The connection and the unscaled frame are chosen independently
of \(\ell\) and \(\delta\). On smaller coordinate charts we may
take the frame fields to have constant projections to the base
and uniformly bounded coefficients and derivatives through order three.
Rescaling the \(W_a\) by \(\ell^{-1}\) gives the corresponding
\(g_\ell\)-orthonormal frame. Write a \(g_\ell\)-unit eigenvector
for \(\Lambda(x)\) as \(Y=P_*+Q_*\), with
\(P_*\in\mathscr D_x\), \(Q_*\in\mathscr P_x\), and put
\(q=|Q_*|_{g_\ell}\). Denote the base diagonal entry of \(T\)
in the chosen splitting by \(h\) and set
\[
 K=|dU|_{g_1}^2,\qquad
 I_1=\sum_p\cA(d(e_pU),d(e_pU))
\]
in the unscaled frame. For fixed \(\beta\), constants denoted
by \(C_\ell\) may depend on \(\ell,\delta\). Unsubscripted
constants are independent of \(\ell,\delta,s\).

\begin{lemma}[The scaled metric and the gradient square]\label{lem:scaled}
\auxbookmark{3}{Lemma}{The scaled metric and the gradient square}
Let \(U\) solve \eqref{eq:path} for fixed \(\beta\), with
\(\delta>0\) sufficiently small as in Corollary~\ref{cor:trace}
and Proposition~\ref{prop:gradient}. Suppose that
\(\Lambda(x)\ge1\). Then the following estimates hold at \(x\).
\begin{assertions}
\item \(|\mathscr H|_{g_\ell}\le C_\ell\Lambda\),
\(|\mathscr H|_{\mathscr D\times\mathscr D}\le C\Lambda\)
and \(\|T\|+\cR\le C(1+h)\le C'\Lambda\),
\item the least eigenvalue of \(\cA\) in the unscaled frame is
at least \(c_\delta/(1+h)\), and
\[
 \cL K\ge I_1-C\cR,\qquad
 I_1\ge c_\delta\frac{\Lambda^2}{1+h}-C\cR ,
\]
\item one has the additional bound
\begin{equation}\label{eq:q-control}
 I_1\ge c_2\,\frac{\ell^2q^2\Lambda^2}{1+h}-C\cR
\end{equation}
with \(c_2>0\) independent of \(\ell,\delta\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:scaled}{Lemma}{4}
The parameter part of the symbol degenerates with \(\delta\).
The factor \(\ell^2\) in \eqref{eq:q-control} must therefore
come from differentiating in \(\mathscr D\).

\proofstep{The two blocks of the symbol}
Proposition~\ref{prop:rightbound} and the gradient bound give
\(\mathscr H(W,W)\le C\) for each \(g_1\)-unit \(W\in\mathscr P_x\).
In the adapted unitary frame,
\[
 \tr T=\tfrac12\tr_{\mathscr D}\mathscr H
           +\delta\tr_{\mathscr P,g_1}\mathscr H+O(1).
\]
Thus \(\tr_{\mathscr D}\mathscr H\ge-C\). The upper bound
\(\mathscr H\le\Lambda g_\ell\) now gives
\(|\mathscr H|_{\mathscr D\times\mathscr D}\le C\Lambda\)
and \(h\le C\Lambda\). Conversely \(h>0\) gives
\(\delta\tr_{\mathscr P,g_1}\mathscr H\ge-C\Lambda\).
The upper bound on each parameter direction controls the whole
parameter block for fixed \(\delta\). Cauchy--Schwarz for
\(\Lambda g_\ell-\mathscr H\) bounds the mixed block.
By Corollary~\ref{cor:trace}, \(G_U\le C I\), so the mixed
entries of \(T\) are \(O(\sqrt h)\) and its cofactors are
\(O(1+h)\). Lemma~\ref{lem:path} gives
\(\|T\|+\cR\le C(1+h)\).
Since \(c\le h\), formula \eqref{eq:linear} yields
\[
 \cA(\xi,\xi)\ge
 \frac{c'}{1+h}\bigl(|\xi_{\mathscr D}|^2+
                    \delta|\xi_{\mathscr P}|_{g_1}^2\bigr).
\]

\proofstep{The column in the parameter direction}
In the unscaled frame \(I\le C(I_1+\cR)\), by expanding
\(Z_\alpha\) in the \(e_p\) and using the gradient bound.
Proposition~\ref{prop:gradient}\textup{(i)} applied to the
projectable frame fields gives
\[
 \cL K=2 I_1+2\sum_p(e_pU)\cL(e_pU)\ge I_1-C\cR
\]
after absorption with small \(\epsilon\). At \(x\),
\(d(e_pU)(e_b)=\mathscr H(e_b,e_p)+O(1)\).
Since \(|Y|_{g_1}\le1\) and \(\mathscr H(Y,Y)=\Lambda\),
the full symbol bound gives \textup{(ii)}.

For \(q>0\) the vector \(W=\ell Q_*/q\) has \(g_1\)-length one.
Its constant-coefficient extension in the \(W_a\) satisfies
\[
 \mathscr H(P_*,W)=\ell q\Lambda-\frac q\ell\mathscr H(W,W)
                  \ge\ell q\Lambda-C .
\]
The contribution of \(d(WU)|_{\mathscr D}\) to \(I_1\) alone
is at least \(c'|d(WU)(P_*)|^2/(1+h)\), since
\(|P_*|\le1\). This gives \eqref{eq:q-control} with a constant
independent of \(\delta,\ell\). For \(q=0\) the bound is immediate.
\label{endproof:lem:scaled}
\end{proof}

The estimate \eqref{eq:q-control} will be used when
\(q^2\ge\sigma\) in Proposition~\ref{prop:hessian}.

For \(C_*\ge\sup V\) and \(B>1\), consider the test function
\(\mathcal Q\) given by
\[
 \Psi=e^{B(C_*-V)},\qquad
 \chi(\tau)=-\tfrac18\log(1+\sup K-\tau),\qquad
 \mathcal Q=\log\Lambda+\chi(K)+\Psi
\]
on \(\{\Lambda>0\}\). We have \(\chi'\ge c_*>0\) on the range
of \(K\) and \(\chi''=8(\chi')^2\).

Let \(x_0\in Z(r_0)\times\mathscr M\) be an interior maximum
point of \(\mathcal Q\). If \(\Lambda(x_0)\) is multiple,
\(\Lambda\) need not be differentiable at \(x_0\). For the
maximum principle it suffices to find a smooth lower support
for \(\Lambda\) at \(x_0\).
Choose a \(g_\ell\)-orthonormal eigenbasis \(V_1=Y,V_2,\ldots\)
of \(g_\ell^{-1}\mathscr H(x_0)\) with eigenvalues
\(\Lambda_1\ge\Lambda_2\ge\cdots\). We extend the \(V_a\) with constant
coefficients in the scaled frame at \(x_0\) and write
\[
 \mathscr H_{ab}=\mathscr H(V_a,V_b),\qquad
 d_a=\Lambda(x_0)-\Lambda_a+1 .
\]
For \(x\) in the frame domain let
\[
 \Lambda'(x)=\lambda_{\max}\!\left(
       (\mathscr H_{ab}(x))-\diag(0,1,\ldots,1)\right).
\]
The eigenvalue \(\Lambda'(x_0)\) is simple. We put
\begin{equation}\label{eq:three-squares}
 \begin{aligned}
 E_1&=\frac2\Lambda\sum_{a>1}
           \frac{\cA(d\mathscr H_{1a},d\mathscr H_{1a})}{d_a},\\
 E_2&=\frac1\Lambda\|T^{-1/2}(YT)T^{-1/2}\|_{\rm HS}^2,\qquad
 E_3=\frac1{\Lambda^2}\cA(d\Lambda',d\Lambda').
 \end{aligned}
\end{equation}
All quantities on the right of \eqref{eq:three-squares}
are evaluated at \(x_0\).
For \(YT\) we first differentiate the entries of
\(T\) in relative coordinates and then change basis by a
constant matrix at \(x_0\).
\begin{lemma}[Perturbing a multiple eigenvalue]\label{lem:simple}
\auxbookmark{3}{Lemma}{Perturbing a multiple eigenvalue}
Suppose that \(\mathcal Q\) attains an interior maximum at
\(x_0\) and that \(\Lambda(x_0)\ge1\). Then
\begin{assertions}
\item On an open neighborhood \(\cU_0\) of \(x_0\),
\(\Lambda'\) is smooth and \(0<\Lambda'\le\Lambda\).
\item \(\Lambda'(x_0)=\Lambda(x_0)\) and
\(d\Lambda'(x_0)=d\mathscr H_{11}(x_0)\).
\item At \(x_0\) one has
\[
 \begin{aligned}
 d\log\Lambda'&=-\chi'(K)\,dK+B\Psi\,dV,\\
 \cL\log\Lambda'&=E_1-E_3+\Lambda^{-1}\cL\mathscr H_{11}.
 \end{aligned}
\]
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:simple}{Lemma}{4}
The maximum principle requires a smooth function touching
\(\Lambda\) from below at \(x_0\). The perturbation leaves
the direction \(V_1\) fixed.

\proofstep{Contact at \(x_0\)}
For \(S=(\mathscr H_{ab})-\diag(0,1,\ldots,1)\), the Rayleigh
quotient gives \(\lambda_{\max}(S)\le\Lambda\), with equality
at \(x_0\) on the first coordinate vector. The gaps between
\(\Lambda'(x_0)\) and the other eigenvalues of \(S(x_0)\)
are \(d_a\ge1\). On a neighborhood \(\cU_0\) of \(x_0\),
the eigenvalue \(\Lambda'\) is positive and smooth and admits
a smooth unit eigenvector \(v\) with \(v(x_0)=(1,0,\ldots,0)^t\).
The function \(\log\Lambda'+\chi(K)+\Psi\) has a
local maximum at \(x_0\). Its differential at \(x_0\) gives
the first identity in \textup{(iii)}.

\proofstep{The positive square}
Differentiation of \(Sv=\Lambda'v\) and \(v^tv=1\) at \(x_0\)
gives
\[
 d\Lambda'=d\mathscr H_{11},\qquad dv_1=0,\qquad
 dv_a=\frac{d\mathscr H_{1a}}{d_a}\quad(a>1).
\]
Since \(d(\Lambda'-\mathscr H_{11})(x_0)=0\), the Hessian
of this difference at \(x_0\) is intrinsic. Differentiation
of \(d\Lambda'=v^t(dS)v\) gives at \(x_0\)
\[
 \operatorname{Hess}(\Lambda'-\mathscr H_{11})
    =2\sum_{a>1}\frac{d\mathscr H_{1a}\otimes d\mathscr H_{1a}}{d_a}.
\]
Contraction with \(\cA\) yields
\(\cL(\Lambda'-\mathscr H_{11})=\Lambda E_1\) at \(x_0\).
The logarithmic chain rule at \(x_0\) now gives
\[
 \cL\log\Lambda'=\Lambda^{-1}\cL\mathscr H_{11}+E_1-E_3 .
 \qedhere
\]
\label{endproof:lem:simple}
\end{proof}

To estimate \(\cL\mathscr H_{11}\) we differentiate the
equation twice along \(Y\). The third derivatives in the
commutator must be paired with the squares in
\eqref{eq:three-squares}.
For this calculation let \(e_i\) range over the real
fiber coordinate fields, the two real directions of \(D\), and
the fields \(W_b\). Write \(A^{ij}\) for the principal
coefficients of \(\cL\) in these fields and
\(B_i=[e_i,Y]=\sum_a b_i^a V_a\). In contractions with a
commutator we use the values \(A^{ij}(x_0)\), without
differentiating the coefficients.

\begin{lemma}[The third derivatives in the commutator]\label{lem:commuteH}
\auxbookmark{3}{Lemma}{The third derivatives in the commutator}
Let \(x_0\) satisfy the hypotheses of Lemma~\ref{lem:simple}
and fix \(0<\sigma<1/10\). Then at \(x_0\)
\begin{assertions}
\item the commutator of the principal terms satisfies
\[
 \begin{aligned}
 A^{ij}[e_i e_j,Y^2]=A^{ij}\big(&4e_jYB_i+e_i[B_j,Y]
              +[B_i,Y]e_j\\
              &-2B_jB_i+2Y[B_i,e_j]\big),
 \end{aligned}
\]
and \(A^{ij}[e_i e_j,Y^2]U\) equals
\(4A^{ij}\sum_a b_i^a e_j\mathscr H_{1a}\) modulo terms of
order at most two in \(U\),
\item
\[
 \left|\frac4\Lambda A^{ij}\sum_a b_i^a e_j\mathscr H_{1a}\right|
 \le\sigma(E_1+E_3)+C\sigma^{-1}\cR+C_\ell\sigma^{-1},
\]
\item \(\cL\log\Lambda'\ge(1-\sigma)E_1+E_2
       -(1+\sigma)E_3-C\sigma^{-1}\cR-C_\ell\sigma^{-1}\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:commuteH}{Lemma}{4}
To bound \(\cL\log\Lambda'\) from below we need the positive
term \(E_2\) obtained by differentiating \(\log\det T\) twice
along \(Y\). We therefore compare \(\cL\mathscr H_{11}\) with
\(\tr_T(Y^2T)\) at \(x_0\). In estimating the commutator we
must keep the coefficient of \(\cR\) independent of \(\ell\).

\proofstep{Terms of order three}
The third derivatives of \(U\) come from the first-order
brackets \([e_i,Y]\). To collect them, we use
\(B_jY=YB_j+[B_j,Y]\) and
\(YB_i e_j=e_jYB_i-B_jB_i+Y[B_i,e_j]\).
Symmetry of \(A^{ij}\) gives the identity in \textup{(i)}.
For the connection used to define \(\mathscr H\),
\[
 YB_iU=\sum_a b_i^a\mathscr H_{1a}+R_iU,\qquad
 R_i=\tfrac12(\nabla_YB_i+\nabla_{B_i}Y+[Y,B_i]).
\]
Since \(\mathscr H_{1a}(x_0)=\Lambda\delta_{1a}\), differentiation
at \(x_0\) gives
\[
 e_jYB_iU=\sum_a b_i^a e_j\mathscr H_{1a}
              +\Lambda e_j b_i^1+e_j(R_iU).
\]
Also \(\mathscr H_{11}=Y^2U-(\nabla_Y Y)U\).
Since \(\nabla_Y Y\) is vertical and \((\nabla_Y Y)(x_0)=0\),
applying \(\cL\) to \((\nabla_Y Y)U\) produces no third
derivative of \(U\) at \(x_0\).

\proofstep{Dependence on the metric}
Only the vertical derivatives can have total weight comparable
to \(\cR\) as \(\ell\) increases.
For vertical \(e_i,e_j\) the brackets \(B_i,[B_i,Y]\)
and \([B_i,e_j]\) are vertical. The base projection of
\(Y\) is constant and its parameter component is independent
of the fiber coordinates. The field \(R_i\) is also vertical.
Two vertical derivatives cost at most \(C\Lambda\) by
Lemma~\ref{lem:scaled}.
For \(Z\) vertical, the identity
\(\mathscr H(Y,Z)=\Lambda g_\ell(Y,Z)\) at \(x_0\) controls
the terms with inputs \(Y,Z\). Since \(B_i\) is vertical,
\(b_i^1=g_\ell(B_i,Y)=g_1(B_i,Y)\), so
\(\Lambda e_j b_i^1=O(\Lambda)\).
Derivatives of \(\nabla_Y Y\) are also bounded by \(C\Lambda\).
For the other inputs the bound \(C_\ell\Lambda\) suffices.
Let \(\mathcal V\) be the set of fiber indices. By \eqref{eq:linear}
and \(|A^{ij}|^2\le A^{ii}A^{jj}\), the sums of \(|A^{ij}|\) over
\(\mathcal V\times\mathcal V\), \(\mathcal V\times\mathcal V^c\)
and \(\mathcal V^c\times\mathcal V^c\) are bounded by
\(C\cR\), \(C\sqrt{\cR/c}\) and \(C/c\), respectively.
After division by \(\Lambda\),
the terms with a nonvertical input and the drift commutator
are bounded by
\[
        C_\ell(c^{-1}+\sqrt{\cR/c})\le C\cR+C'_\ell
\]
by Corollary~\ref{cor:trace}.

\proofstep{Weighted Cauchy inequalities}
The weights \(d_a\) allow the derivatives
\(d\mathscr H_{1a}\), \(a>1\), to be estimated by \(E_1\).
The spectral decomposition at \(x_0\) gives
\[
 \sum_{a>1}d_a|b_i^a|^2
   =(\Lambda+1)|B_i|_{g_\ell}^2-\mathscr H(B_i,B_i)-|b_i^1|^2 .
\]
The sum is bounded by \(C\Lambda\) for vertical \(e_i\)
and by \(C_\ell\Lambda\) for the other \(e_i\). Splitting the two groups of
inputs in the \(\cA\)-norm and contracting therefore costs
at most \(C\Lambda\cR+C_\ell\Lambda/c\).
Cauchy--Schwarz with weights \(d_a\), followed by Young's
inequality, gives the term \(\sigma E_1\) and the two errors
in \textup{(ii)}. For \(a=1\), the bound
\(A^{ij} b_i^1 b_j^1\le C\cR+C_\ell/c\) and the identity
\(d\mathscr H_{11}(x_0)=d\Lambda'(x_0)\) give \(\sigma E_3\).

\proofstep{Differentiating the determinant}
The term \(\Lambda E_2\) comes from differentiating
\(T^{-1}\) in \(\tr_T(YT)\). By \eqref{eq:path}, at \(x_0\)
we have
\[
 \tr_T(Y^2T)=Y^2F_s+s\beta'Y^2(U-u)
             +s\beta''|Y(U-u)|^2+\Lambda E_2 .
\]
Since \(Y^2U(x_0)=\Lambda(x_0)\) and \(\beta',\beta''\ge0\),
the terms containing \(\beta'Y^2U\) and
\(\beta''|Y(U-u)|^2\) have favorable signs. After subtraction
of the differentiated background, the commutator bound in
\textup{(ii)} gives a lower bound for
\(\Lambda^{-1}\cL\mathscr H_{11}\).
The identity for \(\cL\log\Lambda'\) in
Lemma~\ref{lem:simple}\textup{(iii)} now gives the claimed
lower bound at \(x_0\).
\label{endproof:lem:commuteH}
\end{proof}

\subsection{The negative square in the eigenvalue estimate}

The difficulty in estimating \(E_3\) comes from the large
eigenvalues of \(T^{-1}\). In those directions we express
derivatives of \(\mathscr H_{11}\) in terms of derivatives
of \(T\) and the off-diagonal entries of the real Hessian.

At the maximum point \(x_0\) of \(\mathcal Q\) let
\((\mathcal E_i)\) be a unitary basis of
\(\mathscr D^{1,0}_{x_0}\) diagonalizing \(T(x_0)\), with
eigenvalues \(\tau_i\). Set
\[
 \begin{aligned}
 \mathcal I&=\{i:\tau_i\le1\},\quad
 E_3^{\rm hi}=\Lambda^{-2}\sum_{i\in\mathcal I}
                   \tau_i^{-1}|\mathcal E_i\mathscr H_{11}|^2,
 &E_3^{\rm lo}&=E_3-E_3^{\rm hi},\\
 P_*^{1,0}&=\sum_j z_j\mathcal E_j,\quad
 p^2=|P_*|^2=1-q^2,
 &\zeta&=(P_*^{1,0})^t .
 \end{aligned}
\]
The superscript \(t\) denotes the base component.
By Lemma~\ref{lem:simple}\textup{(ii)}, \(d\Lambda'(x_0)
=d\mathscr H_{11}(x_0)\). Hence \(E_3^{\rm lo}\) includes
the entire parameter contribution to \(E_3\).
Write \(q_a,j_a,w_{ba}\) for the \(g_\ell\)-inner products of
\(Q_*,JP_*,W_b\), respectively, with \(V_a\). Thus
\(q_1=q^2,\ j_1=0\).

\begin{lemma}[Separating the parameter trace]\label{lem:split-trace}
\auxbookmark{3}{Lemma}{Separating the parameter trace}
Let \(x_0\) satisfy the hypotheses of Lemma~\ref{lem:simple}
and put \(L_b=\sum_a w_{ba}W_b\mathscr H_{1a}\).
Then the following identities and estimates hold at \(x_0\).
\begin{assertions}
\item \(Y\sum_b W_b^2U=\sum_b L_b+O_{\ell,\delta}(\Lambda)\),
\item for scalar remainders \(r_i\) one has
\begin{equation}\label{eq:p2}
 \begin{aligned}
 p^2\mathcal E_i\mathscr H_{11}
 &=\sqrt2\sum_j\bar z_j(YT)_{i\bar j}
     +\sum_{a>1}(q_a-\ii j_a)\mathcal E_i\mathscr H_{1a}\\
 &\quad-\sqrt2\,\delta\mathcal E_i^t\bar\zeta\sum_b L_b+r_i,\\
 \sum_i\tau_i^{-1}|r_i|^2
 &\le C\Lambda^2\cR+C_\ell\Lambda^2/c+C_\ell I_1 .
 \end{aligned}
\end{equation}
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:split-trace}{Lemma}{4}
The negative term \(E_3^{\rm hi}\) involves derivatives of
\(\mathscr H_{11}\). To compare them with \(E_1,E_2\) we
need an identity for \(\mathcal E_i\mathscr H_{11}\) at \(x_0\).
The derivative of the diffusion in \(T\) has order three
and must be retained in the identity.

\proofstep{The base entry without diffusion}
To express \(p^2\mathcal E_i\mathscr H_{11}\) in terms of
\(Y T\), we first separate the entry containing real
parameter derivatives. Write
\[
 \widehat T=T-\delta\Bigl(\sum_b W_b^2U\Bigr)\,dt\,d\bar t .
\]
Let \(A_i,C_0\) be the extensions of \(\mathcal E_i\) and
\(P_*+\ii JP_*\) with constant coefficients in the relative
frame and its conjugate. Since
\(C_0=\sqrt2\sum_j\bar z_j\overline{\mathcal E_j}\) at \(x_0\),
the third order part of
\(\sqrt2\sum_j\bar z_j(Y\widehat T)_{i\bar j}\) is \(YA_iC_0U\).
Commuting \(Y\) past \(A_i\) reduces the calculation to
\[
 YC_0U=\mathscr H(Y,C_0)+
          \tfrac12(\nabla_Y C_0+\nabla_{C_0}Y+[Y,C_0])U .
\]
At \(x_0\) the coefficient of \(C_0\) along \(Y\) is
\(1-q^2=p^2\), and the coefficients along \(V_a\), \(a>1\),
are \(-q_a+\ii j_a\). Applying \(A_i\) gives the two sums
in the first row on the right of \eqref{eq:p2}, with
\(\widehat T\) in place of \(T\), up to derivatives of
order at most two.

\proofstep{Restoring the parameter trace}
To restore the contribution of \(T-\widehat T\), we need
the third derivatives in \(YW_b^2U\). The identity
\(YW_b^2U=W_b(YW_bU)+[Y,W_b]W_bU\)
and the expression for \(YW_bU\) in terms of \(\mathscr H\) give
\[
 YW_b^2U=\sum_a w_{ba}W_b\mathscr H_{1a}
                                      +O_{\ell,\delta}(\Lambda).
\]
Derivatives of the coefficients and the first order correction
are covered by Lemma~\ref{lem:scaled}\textup{(i)} and the
gradient bound. The difference between the two contractions
with \(Y\widehat T\) and \(YT\) is therefore
\[
 -\sqrt2\,\delta\mathcal E_i^t\bar\zeta
               \biggl(\sum_b L_b+O_{\ell,\delta}(\Lambda)\biggr).
\]
The sum \(\sum_b L_b\) includes the terms
\(w_{b1}W_b\mathscr H_{11}\).

\proofstep{The weighted remainder}
We separate the derivative of the first-order correction in
\(YC_0U\) from the other terms in \(r_i\). With the sign absorbed
into the coefficients \(b^p\) in the unscaled frame, we write
at \(x_0\)
\[
 r_i=A_i(b^p e_p U)+r'_i,\qquad
 |r'_i|\le C\Lambda+C_\ell\Lambda|\mathcal E_i^t|.
\]
To verify the bound for \(r'_i\), we distinguish vertical
inputs from base inputs. For a vertical input, \([Y,A_i]\) is
vertical, so both derivatives in \([Y,A_i]C_0U\) are in
\(\mathscr D\) and cost at most \(C\Lambda\) per unit input.
The extension of \(C_0\) in the moving frame differs from
the frozen one by a vertical field vanishing at \(x_0\).
Differentiating the difference costs at most \(C\Lambda\)
since \(\mathscr H(Y,Z)=\Lambda g_\ell(Y,Z)\) at \(x_0\).
A base input costs at most \(C_\ell\Lambda|\mathcal E_i^t|\),
including the correction from symmetrizing \(D,\bar D\) and
the error in \(Y(T-\widehat T)\). The relevant weights satisfy
\[
 \sum_i\tau_i^{-1}\le C\cR,\qquad
 \sum_i\tau_i^{-1}|\mathcal E_i^t|^2=1/c .
\]
Since the \(b^p\) and their first derivatives are uniformly
bounded, \eqref{eq:linear} gives
\[
 \sum_i\tau_i^{-1}|A_i(b^p e_p U)|^2\le C(I_1+\cR).
\]
Combining this estimate with the bound for \(r'_i\) gives
the remainder estimate in \eqref{eq:p2}.
\label{endproof:lem:split-trace}
\end{proof}

In applying Cauchy--Schwarz to \eqref{eq:p2}, the terms \(L_b\)
must retain their diffusion weights. These weights enter the
coefficient of \(E_1+E_2\) through the last sum in \(\mathcal D\)
below.

\begin{proposition}[Control of the negative square]\label{prop:negative-square}
\auxbookmark{3}{Proposition}{Control of the negative square}
At the maximum point \(x_0\) of \(\mathcal Q\), suppose that
\begin{assumptions}
\item \(p^2\ge1/2\) and \(0<\sigma<1/10\),
\item \(\Lambda(x_0)\ge C/\sigma^2\) and
\(\delta\ell^2\le\sigma^2\).
\end{assumptions}
Then the following bounds hold at \(x_0\).
\begin{assertions}
\item the quantity
\[
 \mathcal D=2T(P_*^{1,0},\overline{P_*^{1,0}})
       +\sum_{a>1}d_a(q_a^2+j_a^2)
       +2\delta|\zeta|^2\sum_{a>1,b}d_aw_{ba}^2
\]
is bounded above by \(2\Lambda p^2+C+C\delta \ell^2\Lambda\),
\item the large inverse eigenvalues contribute at most
\begin{equation}\label{eq:high}
 E_3^{\rm hi}\le\frac{1+C\sigma}{p^2}(E_1+E_2)
      +C\sigma E_3^{\rm lo}+\frac C\sigma\cR+\frac{C_\ell}\sigma
                      +\frac{C_\ell}{\sigma\Lambda^2}I_1 .
\end{equation}
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:negative-square}{Proposition}{4}
To prove \eqref{eq:high} we need an upper bound of
\((1+C\sigma)/p^2\) for the coefficient of \(E_1+E_2\).
At \(x_0\) the parameter Hessian cancels in \(\mathcal D\).
A second gain comes from Hermitian symmetry. One off-diagonal
block of \(T^{-1/2}(YT)T^{-1/2}\) accounts for at most half
the squared norm of the matrix.

\proofstep{The coefficient \(\mathcal D\)}
To see the cancellation we express the first term of
\(\mathcal D\) in the real frame. Our normalization gives
\[
 \begin{aligned}
 2T(P_*^{1,0},\overline{P_*^{1,0}})
   &=\mathscr H(P_*,P_*)+\mathscr H(JP_*,JP_*)\\
   &\quad+2\delta|\zeta|^2\sum_b W_b^2U+O(1).
 \end{aligned}
\]
For each \(b\), \(W_b^2U=\mathscr H(W_b,W_b)\) and
\[
 \sum_{a>1}d_aw_{ba}^2=(\Lambda+1)\ell^2-\mathscr H(W_b,W_b)-w_{b1}^2 .
\]
Thus the parameter second derivatives cancel between
\(2T(P_*^{1,0},\overline{P_*^{1,0}})\) and the sum involving
\(w_{ba}\). The remaining diffusion term is at most
\(2\delta|\zeta|^2 d^2(\Lambda+1)\ell^2\). The sum involving
\(q_a,j_a\) equals
\[
 (\Lambda+1)(q^2+p^2)-\mathscr H(Q_*,Q_*)
                           -\mathscr H(JP_*,JP_*)-q^4 .
\]
Since \(P_*=Y-Q_*\), we have
\(\mathscr H(P_*,P_*)-\mathscr H(Q_*,Q_*)=\Lambda(1-2q^2)\).
Combining these identities gives \textup{(i)}.

\proofstep{Two parts to be estimated separately}
Two terms in the rows \(i\in\mathcal I\) of \eqref{eq:p2}
carry small factors. We give row \(i\) weight
\(\tau_i^{-1/2}\) and divide squared norms by \(\Lambda^2\).
The contribution of \(j\in\mathcal I\) in the sum involving
\(YT\) has squared norm at most \(2E_2/\Lambda\), since
\(\sum_{j\in\mathcal I}\tau_j|z_j|^2\le1\).
For the terms \(a=1\) of \(L_b\), the corresponding bound is
\[
 C\delta \ell^2\,\frac{\delta}{c\Lambda^2}
                   \sum_b|W_b\mathscr H_{11}|^2
                    \le C\delta \ell^2 E_3^{\rm lo}
\]
by \(\sum_b w_{b1}^2=\ell^2q^2\) and
\(\sum_i\tau_i^{-1}|\mathcal E_i^t|^2=c^{-1}\).

\proofstep{The remaining rows}
The coefficient in the estimate for the remaining rows
comes from applying Cauchy--Schwarz once to the direct sum
of three arrays. For \(a>1\) the arrays are
\[
 \frac{(YT)_{i\bar j}}{\sqrt{\tau_i\tau_j}}
      \ (i\in\mathcal I,\ j\notin\mathcal I),\qquad
 \frac{\mathcal E_i\mathscr H_{1a}}{\sqrt{\tau_i d_a}}
      \ (i\in\mathcal I),\qquad
 \sqrt{\frac{\delta}{c d_a}}\,W_b\mathscr H_{1a}.
\]
The array formed from \(YT\) has squared norm at most
\(\Lambda E_2/2\), since the conjugate transpose block is
disjoint and has equal norm by Hermitian symmetry.
The arrays of derivatives of \(\mathscr H_{1a}\) together
have squared norm at most \(\Lambda E_1/2\).

The row maps from these arrays into the weighted rows of
\eqref{eq:p2} have squared operator norms bounded respectively by
\[
 2\sum_{j\notin\mathcal I}\tau_j|z_j|^2,\quad
 \sum_{a>1}d_a(q_a^2+j_a^2),\quad
 2\delta|\zeta|^2\sum_{a>1,b}d_aw_{ba}^2 .
\]
The map acting on the \(W_b\mathscr H_{1a}\) has image
in the span of
\((\sqrt{c/\tau_i}\,\mathcal E_i^t)_{i\in\mathcal I}\),
a vector of norm at most one. Thus the three squared
operator norms sum to at most \(\mathcal D\). The squared
norm of the combined output is bounded by
\(\mathcal D\,\Lambda(E_1+E_2)/2\).

\proofstep{The loss in the leading coefficient}
It remains to compare the leading coefficient with \(p^{-2}\).
After division by \(\Lambda^2\), the squared norm of the
weighted left side of \eqref{eq:p2} is \(p^4 E_3^{\rm hi}\).
Young's inequality assigns the factor \(1+O(\sigma)\) to
the combined output and \(O(\sigma^{-1})\) to the terms
\(j\in\mathcal I\) of \(YT\), the terms \(a=1\) of \(L_b\),
and the remainders \(r_i\). By \textup{(i)}, the coefficient
of \(E_1+E_2\) before division by \(p^4\) is at most
\[
 (1+C\sigma)(p^2+C/\Lambda+C\delta \ell^2)+C/(\sigma\Lambda).
\]
Since \(\Lambda(x_0)\ge C/\sigma^2\), \(\delta\ell^2\le\sigma^2\)
and \(p^2\ge1/2\), this coefficient is at most
\((1+C'\sigma)p^2\). The terms \(a=1\) cost at most
\(C\sigma E_3^{\rm lo}\). The estimate for \(r_i\) in
\eqref{eq:p2} and \(c^{-1}\le C\) now give \eqref{eq:high}
after division by \(p^4\).
\label{endproof:prop:negative-square}
\end{proof}

The remaining part \(E_3^{\rm lo}\) can be estimated directly
from the critical point equation. We record this bound together
with the second derivative inequality at \(x_0\).

\begin{lemma}[The maximum inequality]\label{lem:max-hessian}
\auxbookmark{3}{Lemma}{The maximum inequality}
Let \(x_0\) satisfy the hypotheses of Lemma~\ref{lem:simple}
and fix \(0<\sigma<1/10\). Then at \(x_0\)
\begin{assertions}
\item the second derivative test for
\(\log\Lambda'+\chi(K)+\Psi\) gives
\begin{equation}\label{eq:maxhess}
 \begin{aligned}
 0\ge{}&(1-\sigma)E_1+E_2-(1+\sigma)E_3+c_* I_1
                    +8(\chi')^2\cA(dK,dK)\\
       &+b B\Psi\cR+B^2\Psi\cA(dV,dV)
                    -C\sigma^{-1}\cR-C_\ell\sigma^{-1},
 \end{aligned}
\end{equation}
\item \(E_3^{\rm lo}\le2(\chi')^2\cA(dK,dK)+C_B\) and
\(E_3\le2(\chi')^2\cA(dK,dK)+2B^2\Psi^2\cA(dV,dV)\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:max-hessian}{Lemma}{4}
At \(x_0\) the lower support in Lemma~\ref{lem:simple} gives
\[
 \begin{aligned}
 0&\ge\cL\log\Lambda'+\chi'\cL K+8(\chi')^2\cA(dK,dK)\\
  &\hspace{3em}-B\Psi\cL V+B^2\Psi\cA(dV,dV).
 \end{aligned}
\]
Lemma~\ref{lem:commuteH}\textup{(iii)},
Lemma~\ref{lem:scaled}\textup{(ii)} and \eqref{eq:strictbarrier}
give \eqref{eq:maxhess}, since \(c_*\le\chi'\le1/8\).
The inequality \(|a+b|^2\le2|a|^2+2|b|^2\) applied to
\(d\log\Lambda'\) in Lemma~\ref{lem:simple}\textup{(iii)}
gives the bound for \(E_3\). For \(E_3^{\rm lo}\) the
contribution from \(dV\) is at most
\[
 2B^2\Psi^2\left(\sum_{\tau_i>1}|\mathcal E_i V|^2+
                    \frac\delta c\sum_a|W_aV|^2\right)\le C_B
\]
by Corollary~\ref{cor:trace} and Proposition~\ref{prop:gradient}.
\label{endproof:lem:max-hessian}
\end{proof}

The factor \(\ell^2\) in \eqref{eq:q-control} favors a large
choice of \(\ell\), whereas \eqref{eq:high} requires
\(\delta\ell^2\) to be small. We therefore choose the scale
before fixing the range of the diffusion parameter.

\begin{proposition}[Order of the choices in the Hessian bound]\label{prop:hessian}
\auxbookmark{3}{Proposition}{Order of the choices in the Hessian bound}
Fix the smooth data and the penalty \(\beta\).
Choose \(a_0>0\) sufficiently small and then \(B\) sufficiently
large. For each interior maximum point \(x_0\) of \(\mathcal Q\)
with \(\Lambda(x_0)\ge1\) set
\[
 \sigma=\frac{a_0}{\Psi(x_0)},\qquad
 \sigma_0=a_0e^{-BC_*}.
\]
Then
\begin{assertions}
\item one can fix \(\ell\) independently of \(\delta,s\) so that
if \(q^2\ge\sigma\), \eqref{eq:q-control} and \eqref{eq:maxhess}
imply \(\Lambda(x_0)\le C_{B,\ell,\delta}\),
\item with \(\ell\) fixed by \textup{(i)}, one can choose
\(\delta_0(\beta)>0\) with \(\delta_0\ell^2\le\sigma_0^2\)
such that for \(0<\delta\le\delta_0(\beta)\), \(q^2<\sigma\)
and \(\Lambda(x_0)\) above a threshold depending on
\(B,\ell,\delta\), one has at \(x_0\)
\[
       \tfrac12c_* I_1+\tfrac12 b B\Psi\cR\le C_{B,\ell,\delta},
\]
\item for each fixed \(0<\delta\le\delta_0(\beta)\) one has
\(\sup|\mathscr H|_{g_1}\le C_{\beta,\delta}\) on
\(\overline{Z(r_0)}\times\mathscr M\), uniformly in \(s\in[0,1]\).
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:hessian}{Proposition}{4}
The sign of the third derivative terms in \eqref{eq:maxhess}
depends on how much of the leading eigenvector lies in
\(\mathscr P\). A large component is controlled by the factor
\(\ell^2\) in \eqref{eq:q-control}. For a small component,
the coefficient of \(E_1+E_2\) in \eqref{eq:high} is close to one.

\proofstep{Choice of the test function}
All inequalities in this proof involving the \(E_i\) are evaluated
at \(x_0\). We take \(C_*\) to be the common upper bound for
\(V\) in Lemma~\ref{lem:path}\textup{(iii)}, independent of
\(s,\delta,\ell\). Write
\[
 L_K=(\chi')^2\cA(dK,dK),\qquad L_V=B^2\Psi\cA(dV,dV),\qquad
 D_*=(1-\sigma)E_1+E_2-(1+\sigma)E_3 .
\]
Lemma~\ref{lem:max-hessian} gives
\[
 E_3^{\rm lo}\le2L_K+C_B,\qquad E_3\le2L_K+2\Psi L_V.
\]
The inequality \eqref{eq:maxhess} holds for every constant
\(\sigma\in(0,1/10)\). We substitute \(\sigma=a_0/\Psi(x_0)\)
after differentiation, so \(\sigma_0\le\sigma\le a_0\).
In the estimates below let \(C_7\ge1\) dominate the absolute
coefficients of \(\sigma E_3\), \(\sigma E_3^{\rm lo}\)
and \(\sigma^{-1}\cR\) arising from \eqref{eq:maxhess} and
\eqref{eq:high}. These coefficients are independent of
\(B,\ell,\delta\). We take \(a_0<1/10\) with \(4C_7a_0<1\),
and then \(bB>4C_7/a_0\).

\proofstep{A large parameter component}
If \(q^2\ge\sigma\), dropping \(E_1,E_2\) costs at most
\((1+\sigma)(2L_K+2\Psi L_V)\) in the lower bound for \(D_*\).
The \(L_K\) term is absorbed by \(8L_K\).
By the gradient estimate and \eqref{eq:linear},
\(\Psi L_V\le C_B\cR\). Hence \eqref{eq:maxhess} implies
\[
 c_* I_1\le C_B\cR+C_{B,\ell,\delta}.
\]
On the other hand, \(1+h\le C\Lambda\),
\(\cR\le C'\Lambda\) and \eqref{eq:q-control} imply
\[
 I_1\ge c'\ell^2\sigma_0\Lambda-C\cR .
\]
The coefficient \(c'>0\) is independent of \(\ell,\delta\).
Thus we may fix \(\ell\) so that
\(c_*c'\ell^2\sigma_0>(C_B+c_*C)C'+1\).
This gives \textup{(i)} even though the resulting upper bound
for \(\Lambda\) may depend on \(\delta\).

\proofstep{A small parameter component}
With this \(\ell\) fixed, we reduce \(\delta_0(\beta)\)
so that \(\delta_0\ell^2\le\sigma_0^2\).
If \(q^2<\sigma\), then \(p^{-2}\le1+2\sigma\).
It suffices to consider \(\Lambda\ge C/\sigma_0^2\).
Writing
\[
 \mathcal E=C\sigma^{-1}\cR+C_\ell\sigma^{-1}
                    +C_\ell I_1/(\sigma\Lambda^2),
\]
we obtain from \eqref{eq:high}
\[
 E_1+E_2\ge
 \frac{p^2}{1+C\sigma}
       \bigl(E_3^{\rm hi}-C\sigma E_3^{\rm lo}-\mathcal E\bigr).
\]
Since \((1-\sigma)p^2/(1+C\sigma)\ge1-C'\sigma\), this gives
\[
 D_*\ge -C'\sigma E_3^{\rm hi}
             -(1+C'\sigma)E_3^{\rm lo}-\mathcal E .
\]
In particular the loss from \(L_V\) is at most
\(2C'\sigma\Psi L_V=2C'a_0 L_V\). By the choices of \(a_0,B\),
the terms \(8L_K+L_V\) absorb the two gradient losses, and
\(b B\Psi\cR/2\) absorbs the terms of order \(\sigma^{-1}\cR\).
For fixed \(\delta>0\), the additional restriction
\(\Lambda^2\ge 2C_\ell/(c_*\sigma_0)\) absorbs the last term
of \(\mathcal E\) into \(c_* I_1/2\).
Inequality \eqref{eq:maxhess} now proves \textup{(ii)}.
Since \(I_1\ge c_\delta\Lambda^2/(1+h)-C\cR\)
and \(1+h\le C\Lambda\), it also bounds \(\Lambda(x_0)\).

\proofstep{From a maximum to the full Hessian}
If \(\{\Lambda>0\}\) is nonempty, a maximum of
\(\mathcal Q\) exists on that set in the closed domain, since
\(\chi(K)+\Psi\) is bounded and \(\log\Lambda\) tends to
\(-\infty\) as \(\Lambda\) tends to zero. A boundary maximum is
covered by Proposition~\ref{prop:boundary}. The two preceding
cases and the fixed thresholds cover all interior maxima.
The bounded oscillation of \(\chi(K)+\Psi\) therefore bounds
\(\sup\Lambda\). In the block estimates of
Lemma~\ref{lem:scaled}\textup{(i)} one can replace \(\Lambda\)
by \(\max(1,\Lambda)\), since the argument uses only
\(\mathscr H\le\max(1,\Lambda)g_\ell\) and the trace bounds.
This also handles \(\Lambda\le0\) everywhere. Equivalence of
the two fixed metrics gives \textup{(iii)}.
\label{endproof:prop:hessian}
\end{proof}

\subsection{Ellipticity and regularity up to the boundary}

The Hessian bound and the lower bound for the determinant
give uniform ellipticity along the path at fixed positive
diffusion. Openness follows from the linear Dirichlet problem.
For closedness we need a H\"older estimate for the Hessian up
to the boundary.

Fix \(\beta,\delta\) in the range of
Proposition~\ref{prop:hessian} and put
\(\mathcal Z=\overline{Z(r_0)}\times\mathscr M\).
Let \(C^{2,\alpha}_0(\mathcal Z)\) denote the subspace of
functions with zero Dirichlet data, \(0<\alpha<1\).
The estimates in this subsection may depend on \(\beta,\delta\).

\begin{lemma}[Linear Dirichlet isomorphism]\label{lem:linear}
\auxbookmark{3}{Lemma}{Linear Dirichlet isomorphism}
At any smooth solution \(U\) of \eqref{eq:path} with parameter \(s\), put
\(\mathscr J_s=\cL-s\beta'(U-u)\).
Then
\begin{assertions}
\item \(\mathscr J_s\colon C^{2,\alpha}_0(\mathcal Z)
\to C^\alpha(\mathcal Z)\) is an isomorphism,
\item on the line segment of operators \(\mathscr J\) from
\(\Delta_{g_1}-1\) to \(\mathscr J_s\) there is a common estimate
\(\|v\|_{C^{2,\alpha}}\le C\|\mathscr Jv\|_{C^\alpha}\)
for \(v\in C^{2,\alpha}_0(\mathcal Z)\),
\item for \(s'\) in a neighborhood of \(s\) in \([0,1]\),
\eqref{eq:path} at \(s'\) admits a solution near \(U\)
in \(C^{2,\alpha}(\mathcal Z)\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:linear}{Lemma}{4}
Openness of the nonlinear path reduces to a uniform Dirichlet
estimate along a segment of linear operators. The base coordinate
provides a single barrier for the whole segment.

\proofstep{The a priori bound}
For fixed \(\delta>0\), \eqref{eq:linear} gives uniform
ellipticity on the operator segment. The zeroth order
coefficient is nonpositive. The function \(x=r_0+\operatorname{Re}t\) satisfies
\(0\le x\le2r_0\). The principal symbols on \(dx\ne0\) have
a common lower bound \(\lambda_*>0\). Thus for large fixed \(k\)
\[
 b=e^{2kr_0}-e^{kx}\ge0,\qquad
 \mathscr J b\le-e^{kx}(\lambda_* k^2-Ck)\le-1
\]
uniformly on the segment. Comparison of \(\pm v\) with
\(\|\mathscr Jv\|_\infty b\) and the Dirichlet Schauder
estimate give
\[
 \|v\|_{C^{2,\alpha}}\le
 C(\|\mathscr Jv\|_{C^\alpha}+\|v\|_\infty)
 \le C'\|\mathscr Jv\|_{C^\alpha}.
\]
For the first inequality we freeze the principal coefficients
in an interior or flattened boundary chart. A real linear
change of coordinates reduces the frozen operator to the
Laplacian and leaves the boundary flat. The localized
function vanishes on the boundary of a smooth bounded domain
whose flat patch contains the boundary support of the cutoff.
Thus \cite[Theorem~2.35]{FR} applies to the localized equation.
On balls of radius \(r\) the rescaled \(C^\alpha\) norm of
the coefficient error is \(O(r^\alpha)\). A finite covering
and absorption for small \(r\) give the first inequality,
with the lower derivatives controlled by interpolation.

\proofstep{Solvability and openness}
For \(1-\Delta_{g_1}\), the coercive form
\(\int_{\mathcal Z}(|dv|_{g_1}^2+v^2)\,dV_{g_1}\)
on \(H^1_0(\mathcal Z)\) gives a weak Dirichlet solution.
For smooth data the energy estimate for tangential difference
quotients in a flattened chart gives all second derivatives
with a tangential index in \(L^2\). The equation gives the
remaining normal derivative. Iteration and Sobolev embedding
give smoothness up to the boundary.
Smooth approximations of a \(C^\alpha\) datum can be taken
uniformly bounded in \(C^\alpha\) and convergent in \(C^0\).
The estimate gives a subsequence of solutions converging in
\(C^2\), with limit in \(C^{2,\alpha}\). The method of
continuity now gives \textup{(i)}.
On the open set \(T_\delta[U+v]>0\) in \(C^{2,\alpha}_0\),
the derivative in \(v\) of the residual of \eqref{eq:path}
at \((s,0)\) is \(\mathscr J_s\). The implicit function
theorem gives \textup{(iii)}.
\label{endproof:lem:linear}
\end{proof}

To apply the interior and boundary estimates for concave
equations, we extend the operator to all real symmetric matrices
while keeping its values on the Hessians of the solutions.
For a real coordinate chart of dimension \(D\), let
\(\mathscr P_x\colon\operatorname{Sym}_D(\R)\to
\operatorname{Herm}_{N_1}(\C)\) denote the second derivative
part of \(\cH_\delta\), and write \(T=S(x)+\mathscr P_x D^2U\).
Thus \(S\) includes the first derivatives of \(U\).

\begin{lemma}[A concave extension of the operator]\label{lem:concave}
\auxbookmark{3}{Lemma}{A concave extension of the operator}
Assume the bounds of Lemma~\ref{lem:path} and
Proposition~\ref{prop:hessian}. Then
\begin{assertions}
\item the spectrum of \(T\) is contained in a fixed interval
\([a,b]\Subset(0,\infty)\). There is a smooth concave function
\(l\colon\R\to\R\) with \(l=\log\) on \([a,b]\) and
\(0<c'\le l'\le C'\) on \(\R\),
\item \(\Phi(M,x)=\tr l(S(x)+\mathscr P_x M)\) is concave
and uniformly elliptic on all real symmetric matrices.
For \(\Phi_0(M,x)=\Phi(M,x)-\Phi(0,x)\) one has
\[
       |\Phi_0(M,x)-\Phi_0(M,y)|\le C |x-y|\,|M|,
\]
\item when \(D\) is odd, applying \(\Phi\) to the first \(D\)
rows and columns of a symmetric \((D+1)\)-matrix and adding
its last diagonal entry gives a uniformly elliptic concave
operator for the constant extension of \(U\) in one variable.
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:concave}{Lemma}{4}
A bound on the spectrum of the solution permits us to
extend the equation while retaining ellipticity for every
real Hessian.

\proofstep{The spectral function}
The real Hessian and gradient estimates give \(T\le b I\).
By Lemma~\ref{lem:path}, \(T\ge c_0 b^{1-N_1}I\).
For a closed interval \([a,b]\) containing the spectrum in
\((0,\infty)\), choose a smooth nondecreasing function \(g\)
equal to the identity on \([a,b]\) and constant near both
ends of \(\R\), with \(a/2\le g\le2b\). Then
\[
 l(s)=\log a+\int_a^s\frac{dr}{g(r)}
\]
has the required bounds. In an eigenbasis of a Hermitian
matrix with eigenvalues \(\mu_i\), the second differential
of \(\tr l\) in a Hermitian direction \(H\) is
\[
 \sum_{i,j}\frac{l'(\mu_i)-l'(\mu_j)}{\mu_i-\mu_j}
                    |H_{i\bar j}|^2\le0 ,
\]
where equal arguments give \(l''(\mu_i)\). For \(A\ge0\),
\(\mathscr P_x A\ge0\) and
\(\tr\mathscr P_x A\asymp_\delta\tr A\) by \eqref{eq:diffusion},
first for rank one and then by summation. Integration of
\(\tr(l'(S+\mathscr P_x(M+tA))\mathscr P_x A)\) over
\(0\le t\le1\) gives uniform ellipticity.

\proofstep{The spatial modulus at the zero matrix}
Both \(S\) and \(\mathscr P\) are uniformly Lipschitz since
\(dU\) is Lipschitz. The bound on \(l'\) gives an error
\(C|x-y|(1+|M|)\) for \(\Phi\), sufficient for \(\Phi_0\)
when \(|M|\ge1\). For \(|M|\le1\),
\[
 \Phi_0(M,x)=\int_0^1D_M\Phi(tM,x)[M]\,dt .
\]
Smoothness of the spectral function on bounded matrices
bounds the difference by \(C|x-y||M|\). In odd dimension,
the trace of a positive increment equals the trace of its
first \(D\) rows and columns plus its last diagonal entry.
The same ellipticity bounds, enlarged to include \(1\),
hold for the extension. The added term is linear and vanishes
on the constant extension of \(U\).
\label{endproof:lem:concave}
\end{proof}

A quadratic expansion at the nearest boundary point gives
the normalization for the interior estimate on a ball whose
radius is proportional to the distance to the boundary.

\begin{proposition}[Uniform estimates along the path]\label{prop:schauder}
\auxbookmark{3}{Proposition}{Uniform estimates along the path}
Let \(U\) be a smooth solution of \eqref{eq:path} and let
\(\Phi\) be the operator of Lemma~\ref{lem:concave}. Write
\(\Phi(D^2 U,x)=f_*(x)\) in each real coordinate chart.
Then there exist \(0<\alpha'\le\alpha<1\) independent of
\(s\) with the following properties.
\begin{assertions}
\item In a boundary chart \(V\), for \(x\in\partial\mathcal Z\cap V\)
there is a quadratic polynomial \(P_x\) with
\(\Phi(D^2P_x,x)=f_*(x)\) and
\[
 |U(z)-P_x(z)|\le C|z-x|^{2+\alpha},\qquad
             |D^2P_x-D^2P_{x'}|\le C|x-x'|^\alpha
\]
for \(z\in\mathcal Z\cap V\), \(x'\in\partial\mathcal Z\cap V\)
sufficiently close to \(x\).
\item If \(y\in\mathcal Z^\circ\cap V\) has distance \(d\)
to its nearest boundary point \(x\in V\), then on
\(B(y,d/4)\) in the chart
\[
 \|D^2U-D^2P_x\|_\infty\le C d^\alpha,\qquad
                 [D^2U]_{\alpha'}\le C d^{\alpha-\alpha'} .
\]
\item \(\|U\|_{C^{2,\alpha'}(\mathcal Z)}\le C_{\beta,\delta}\).
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:schauder}{Proposition}{4}
The boundary expansion determines a quadratic polynomial at
each boundary point. To compare the Hessians at two nearby
interior points we need the estimate for the remainder on
a ball of radius comparable to the distance to the boundary.

\proofstep{Boundary polynomials}
In a fixed chart, the functions \(f_*=F_s+s\beta(U-u)\)
and \(\Phi(0,\cdot)\) have bounded Lipschitz norms, uniformly
in \(s\), by Propositions~\ref{prop:gradient} and
\ref{prop:hessian}. The equation
\[
 \Phi_0(D^2U,z)=f_*(z)-\Phi(0,z)
\]
satisfies hypotheses \textup{(H1)} and \textup{(H2)}
of \cite{SS}. Indeed, Lemma~\ref{lem:concave} gives
uniform ellipticity, no gradient dependence for the operator
with \(S(z)\) fixed, and a spatial modulus bounded by
\(C|z-z'|\,|M|\). We may use any fixed H\"older exponent
strictly between zero and one in these hypotheses. The boundary
and the prescribed values on the boundary patch are smooth.
On a smaller patch \cite[Theorem~1.2]{SS} gives the polynomials
and the bounds in \textup{(i)}, after adding back \(\Phi(0,x)\)
in the equation at the boundary point \(x\).

\proofstep{The equation at the scale of the boundary distance}
Let \(H_x=D^2P_x\), \(z=y+d\xi\), and
\(v(\xi)=d^{-2-\alpha}(U-P_x)(z)\) for \(|\xi|<1/2\).
We take the boundary chart inside a larger one so that these
balls are contained in the larger chart. By \textup{(i)}
and \(|z-x|\le3d/2\), \(\|v\|_\infty\le C\).
The equation \(\Phi_d(D^2v,\xi)=f_d(\xi)\) has
\[
 \begin{aligned}
 \Phi_d(M,\xi)&=d^{-\alpha}
     \bigl(\Phi(H_x+d^\alpha M,z)-\Phi(H_x,z)\bigr),\\
 f_d(\xi)&=d^{-\alpha}\bigl(f_*(z)-\Phi(H_x,z)\bigr).
 \end{aligned}
\]
It has the same ellipticity constants and concavity as \(\Phi\).
The boundary equation gives
\(\|f_d\|_\infty+[f_d]_{\rm Lip}\le C d^{1-\alpha}\).
Since \(|H_x|\le C\), the spatial modulus in
Lemma~\ref{lem:concave} gives
\[
 |\Phi_d(M,\xi)-\Phi_d(M,\xi')|
     \le C\bigl(d^{1-\alpha}+d|M|\bigr)|\xi-\xi'| .
\]
Consequently the bounds of \cite[Definition~3.2]{TWWY}
are uniform under this change of scale, and \(\Phi_d(0,0)=0\).
For odd real dimension
we use the constant extension of Lemma~\ref{lem:concave}\textup{(iii)}.
The interior estimate \cite[Theorem~3.4]{TWWY} on the fixed ball
gives \(\|D^2v\|_{C^{\alpha'}(B(0,1/4))}\le C\), reducing
\(\alpha'\) to at most \(\alpha\) if necessary.
The identity \(D^2U(z)-H_x=d^\alpha D^2v(\xi)\)
gives \textup{(ii)}.

\proofstep{Pairs of points}
For two points \(y_1,y_2\) near the boundary, let
\(d_1\le d_2\) be their boundary distances and
\(a=|y_1-y_2|\). If \(a<d_1/4\), \textup{(ii)} gives the
required H\"older quotient. Otherwise \(d_2\le d_1+a\le5a\).
The nearest boundary points \(x_1,x_2\) then satisfy
\(|x_1-x_2|\le10a\). Parts \textup{(i)} and \textup{(ii)}
bound \(|D^2U(y_1)-D^2U(y_2)|\) by
\(C(d_1^\alpha+|x_1-x_2|^\alpha+d_2^\alpha)\), using
\(D^2U(x_i)=H_{x_i}\) for a boundary point.
On the complement of a boundary collar the same interior
estimate applies at a fixed scale. A finite covering and the
uniform \(C^2\) bound give \textup{(iii)}.
\label{endproof:prop:schauder}
\end{proof}

Compactness in \(C^2\) gives a solution at the limiting
parameter. To continue the path in the smooth category we
also need regularity up to the boundary for this limit and
for the solutions given by the implicit function theorem.

\begin{corollary}[Closedness and smooth regularity]\label{cor:closed}
\auxbookmark{3}{Corollary}{Closedness and smooth regularity}
For fixed \(\beta\in\mathscr B\) and
\(0<\delta\le\delta_0(\beta)\), let
\(s_j\to s_\infty\) with smooth solutions \(U_j\) of
\eqref{eq:path} at \(s_j\). Then
\begin{assertions}
\item a subsequence converges in \(C^2(\mathcal Z)\) to an
admissible \(C^{2,\alpha'}\) solution at \(s_\infty\),
\item each admissible \(C^{2,\theta}\) solution, \(0<\theta<1\),
is smooth up to the boundary. The set of parameters admitting
smooth solutions is both open and closed in \([0,1]\).
\end{assertions}
\end{corollary}

\begin{proof}
\proofanchor{cor:closed}{Corollary}{4}
The uniform estimates yield a limit with two H\"older continuous
derivatives. The same regularity improvement applies to the limit
and to the solutions supplied by the implicit function theorem.

\proofstep{Preservation of positivity}
By Proposition~\ref{prop:schauder}, a subsequence converges in
\(C^2\), and the H\"older bound on the second derivatives passes
to the limit. The lower spectral bound of Lemma~\ref{lem:concave}
ensures admissibility of the limit. Both the equation and the
boundary values pass to the limit in \eqref{eq:path}.

\proofstep{Regularity at a flattened boundary}
For an admissible \(C^{2,\theta}\) solution, subtraction of
a smooth extension of the boundary values in a flattened
chart gives an unknown \(w\) vanishing on the flat boundary.
Write the equation as \(\mathcal F(x,w,Dw,D^2w)=0\).
In a neighborhood of the compact set of solution jets,
\(\mathcal F\) is smooth and its derivative in the last
argument is uniformly positive definite by \eqref{eq:linear}.
For any tangential coordinate direction \(e\), the quotient
\[
 w_h(x)=\frac{w(x+he)-w(x)}{h}
\]
has zero boundary values on the flat patch and satisfies a
linear equation. Its coefficients are the averages of the
derivatives in the jet variables along the segments joining
the two jets. The right side is the negative average of
\(\partial_e^x\mathcal F\) along the corresponding segments,
including the change in \(x\). For small \(h\) the segments
lie in the chosen neighborhood. The coefficients and the right
side are uniformly \(C^\theta\), and ellipticity is uniform.
Localization produces only \(w_h,Dw_h\), already bounded in
\(C^\theta\) by the \(C^{2,\theta}\) norm of \(w\).
The linear estimate used in Lemma~\ref{lem:linear} gives a
uniform local \(C^{2,\theta}\) bound for \(w_h\).
Passing to the limit gives all third derivatives with a
tangential index. Uniform ellipticity allows the equation
to be solved for the pure normal second derivative as a smooth
function of the remaining jet variables. This yields the third
normal derivative with the same H\"older exponent.
Iteration gives all derivatives, first differentiating the
linear tangential equations and then solving for the remaining
normal derivatives. The interior argument permits difference
quotients in every direction.

Part \textup{(i)} and this regularity argument imply closedness.
Lemma~\ref{lem:linear}\textup{(iii)} followed by the same
argument implies openness.
\label{endproof:cor:closed}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dirichlet}]
\proofanchor{thm:dirichlet}{Theorem}{3}
The choice of the disk precedes the choice of the penalty.
Only the estimates used after the diffusion is removed need
to hold uniformly over the penalty family.

\proofstep{Estimates independent of the penalty}
The radius required by Proposition~\ref{prop:rightbound}
depends only on the parameter fields and the quotient.
For such a disk, Lemma~\ref{lem:path},
Proposition~\ref{prop:rightbound} and Corollary~\ref{cor:trace}
give \eqref{eq:uniform-dirichlet} for every smooth solution
along \eqref{eq:path} and every sufficiently small \(\delta>0\),
with the same constant for all \(\beta\in\mathscr B\).

\proofstep{Solvability for each fixed penalty}
For the chosen \(\beta\), Propositions~\ref{prop:gradient}
and \ref{prop:boundary} give the first derivative and boundary
estimates required in Proposition~\ref{prop:hessian}.
After its choice of \(\ell\), the resulting
\(\delta_0(\beta)>0\) can be decreased to respect the bound
from Corollary~\ref{cor:trace}. For each fixed
\(0<\delta\le\delta_0(\beta)\), the path starts at \(u_0\)
by Lemma~\ref{lem:path}\textup{(i)}. Corollary~\ref{cor:closed}
continues the smooth solutions to \(s=1\), which gives
\eqref{eq:dirichlet}. Uniqueness follows from
Lemma~\ref{lem:path}\textup{(ii)}. The restriction of the
diffusion interval does not change the constant in
\eqref{eq:uniform-dirichlet}.
\label{endproof:thm:dirichlet}
\end{proof}

\subsection{The limit of the real diffusion term}

The comparison in Appendix~\ref{sec:entropy} involves the
diffusion term both with and without the factor \(\det G_U\).
The bounds in \eqref{eq:uniform-dirichlet} give local \(L^1\)
convergence to zero in both cases.

\begin{proposition}[Local integrability of the parameter Hessian]\label{prop:paramL1}
\auxbookmark{3}{Proposition}{Local integrability of the parameter Hessian}
Let \(K'\) be compactly contained in a lifted chart and fix
a smooth positive density \(dV\). Assume that \(U\) is smooth
with \(G_U>0\) and satisfies \eqref{eq:uniform-dirichlet}. Then
\begin{assertions}
\item for \(\|A\|_{\rm HS}\le1\) and all \(a,b\),
\[
 \int_{K'} |Y_A^2U|\,dV\le C_{K'},\qquad
 \int_{K'} |W_a W_bU|\,dV\le C_{K'},
\]
\item both \(\delta\Delta_{\mathscr M}U\) and
\(\delta(\det G_U)\Delta_{\mathscr M}U\) tend to zero in
\(L^1(K',dV)\) as \(\delta\downarrow0\) with the other
data fixed.
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:paramL1}{Proposition}{4}
The upper bound for \(Y_A^2U\) controls its positive part.
For a nonnegative smooth cutoff \(\chi\) supported in the chart
and equal to one on \(K'\), integration by parts gives
\[
 \int\chi Y_A^2U\,dV
   =-\int (Y_A\chi+\chi\operatorname{div}_{dV}Y_A)Y_AU\,dV .
\]
The right side and \(\int\chi (Y_A^2U)_+\,dV\) are bounded
uniformly for \(\|A\|_{\rm HS}\le1\).
Since \(|a|=2a_+-a\), the first assertion follows.
Polarization bounds the symmetric products of the fields
\(Y_{E_a}\) in \(L^1(K',dV)\). Their commutators are
first order fields with bounded coefficients on \(K'\).
In the frame \(Y_{E_a}\), the \(W_b\) have smooth coefficients
with bounded first derivatives on \(K'\), proving the second
bound in \textup{(i)}. Finally
\[
 0<\det G_U\le\det\omega_t\,
              \bigl(\tr_{\omega_t}G_U/n\bigr)^n\le C_{K'} .
\]
Thus both norms in \textup{(ii)} are \(O_{K'}(\delta)\).
The estimate uses the volume factor only after the integration
by parts.
\label{endproof:prop:paramL1}
\end{proof}

The backgrounds used in Appendix~\ref{sec:entropy} initially
have a positive vertical block. A quadratic correction in the
base variable allows us to apply Theorem~\ref{thm:dirichlet}
without changing the matrix of the solution.

\begin{lemma}[A change of the base entry]\label{lem:baseshift}
\auxbookmark{3}{Lemma}{A change of the base entry}
Suppose that the hypotheses of Theorem~\ref{thm:dirichlet}
hold with \(P^0>0\) in place of \(T^0>0\). Then
\begin{assertions}
\item for a sufficiently large constant \(A\),
\(T^0+A\ii\,dt\wedge d\bar t\) is positive definite,
\item replacing \(U,u\) by \(U-A\rho,u-A\rho\) at the
same time preserves \(T_\delta[U]\), \(\mathsf G[u]\),
\(U-u\) and the boundary values.
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:baseshift}{Lemma}{4}
For horizontal entry \(h\) and mixed row \(H\) of \(T^0\),
the new Schur complement is
\[
 h-H(P^0)^{-1}H^*+A>0
\]
for large \(A\) by compactness. Since
\(\cH_\delta\rho=\ii\,dt\wedge d\bar t\),
\(\ddc_{Z_t}\rho=0\) and \(\rho|_{\partial Z(r_0)}=0\),
the two shifts cancel in the full matrix, the difference
\(U-u\) and the boundary data.
\label{endproof:lem:baseshift}
\end{proof}

\section{Entropy and horizontal comparison}\label{sec:entropy}

For the Dirichlet solutions \(U\) of Appendix~\ref{sec:dirichlet}
the matrices \(T_\delta[U]\) are positive definite. The passage
to the limit in Theorem~\ref{thm:horizontal} requires local
\(L^1\) convergence of \(U\) to the fiberwise potential on the
common isomorphism locus. We compare the two equations on whole
fibers by a truncated entropy inequality. The main difficulty
is to control the curvature introduced by regularizing the
density along the exceptional divisor.

\subsection{The measure and the horizontal lift}

The comparison involves integration by parts both on the fibers
and in the frame variables. For the operator \eqref{eq:diffusion}
on a lifted parameter chart \(O\subset G\), denote by
\[
  \Pi\colon Z(r_0)\times O\longrightarrow\Delta_{r_0}\times O,\qquad
                   (z,M)\longmapsto(p(z),M)
\]
the projection. Write \(dm\) for the measure on \(\Delta_{r_0}\times O\) and
\(\mathscr L^*\) for the formal adjoint of \(\mathscr L\) with
respect to this measure, given by
\begin{equation}\label{eq:haar}
 \begin{aligned}
 dm&=dA(t)\,|\det M|^{-d}\,dM,\\
 \mathscr L^*&=\tfrac12(D\bar D+\bar D D)+W_{A_0}.
 \end{aligned}
\end{equation}
Here \(dA\) and \(dM\) are Lebesgue measures on \(\C\) and on
the space of real \(d\times d\) matrices. We use the two-sided
Haar measure on \(G\). All integrals involving fiberwise
densities in \eqref{eq:entropy} are over \(Z(r_0)\times O\), with
\(dm\) on the base and parameter variables. A base test function
in such an integral denotes its pullback by \(\Pi\).

Let \(U\) be a smooth solution of the determinant equation in
\eqref{eq:dirichlet}. Write the full matrix and the vertical
volume form as
\[
 T=T_\delta[U]=
 \begin{pmatrix}h_{0\bar0}&H\\H^*&\mathsf G[U]\end{pmatrix},
 \qquad d\mu_U=\frac{\mathsf G[U]^n}{n!}=g_U\,dV_z .
\]
The \(T\)-orthogonal lift of \(\partial_t\) and the logarithmic
density ratio are
\begin{equation}\label{eq:lift}
  v=\partial_t-\sum_{i,j}\mathsf G[U]^{\bar j i}H_{\bar j}\partial_i,
  \qquad \mathcal E_U=\log\frac{d\mu_U}{e^U d\mu}
                     =\log(g_U/F)-U .
\end{equation}
The entries \(\mathsf G[U]^{\bar j i}\) are those of \(\mathsf G[U]^{-1}\).
This lift is in \(T^{1,0}Z(r_0)\). The derivatives \(D,\bar D\)
on the real frame bundle enter the construction of \(T\).

For a smooth family \(Q\) of Hermitian forms on \(T^{1,0}Z(r_0)\)
put
\begin{equation}\label{eq:curv}
             \mathcal B=T^0-\cH\log F+Q .
\end{equation}
The expression uses the coefficient \(F\) of \(d\mu\) in
relative coordinates. Changes of frame add to \(\log F\) a
pluriharmonic function independent of \(M\). The term
\(\cH\log F\) is therefore intrinsic.

\subsection{The penalized equation}

We penalize positive values of \(U-u\), where \(u\) solves
the fiber equation. A lower bound for the second derivative
of the penalty will control the terms involving its first
derivative in the entropy estimate.

Let \(N\geq1\) be an integer. The penalty \(\beta_N\) is a
smooth convex nondecreasing function on \(\R\), vanishes on
\((-\infty,0]\) and tends to \(+\infty\) at \(+\infty\).
For fixed \(a,b>0\) require
\begin{equation}\label{eq:penalty}
 \beta_N(s)\le b\quad\Longrightarrow\quad
      s\le a/N,\qquad
      \beta_N''(s)\ge N\bigl(\beta_N'(s)\bigr)^2 .
\end{equation}
Write \(x_+=\max\{x,0\}\).
Fix \(\lambda>0\), \(H_0\ge0\) and a nonnegative
\(\chi\in C^\infty(\Delta_{r_0}\times O)\).
The smooth data \(T^0,u,d\mu,Q\) are independent of \(N,\delta\).
In Theorem~\ref{thm:entropy} the positivity assumption
on \(T^0\) concerns only the vertical block \(P^0\).

\begin{theorem}[Truncated entropy inequality]\label{thm:entropy}
\resultbookmark{3}{Truncated entropy inequality}
Suppose that
\begin{assumptions}
\item \(P^0\) is positive and closed on every fiber,
\(T^0\) satisfies \eqref{eq:compatibility}, and
\(\mathcal B\geq H_0\chi\,\ii\,dt\wedge d\bar t\),
\item \(d\mu>0\), \(\mathsf G[u]>0\) and \(\mathsf G[u]^n/n!=e^u d\mu\),
\item for \(N\ge1\) and \(0<\delta\le\delta_0(N)\) there are
smooth functions \(U=U_{N,\delta}\) satisfying
\[
 T_\delta[U]>0,\qquad
 \det T_\delta[U]=\lambda F e^{\beta_N(U-u)},\qquad
                 \beta_N(U-u)\le b ,
\]
where the penalties satisfy \eqref{eq:penalty},
\item on compact subsets, \(|U|+\tr_{\omega_t}\mathsf G[U]\) is uniformly
bounded in \(N,\delta\), and for each fixed \(N\) the functions
\(Y_{E_j}^2 U\), \(1\le j\le d^2\), are bounded above
independently of \(\delta\).
\end{assumptions}
Then for \(0<s<1\) and every nonnegative
\(\psi\in C_c^\infty(\Delta_{r_0}\times O)\) the following hold.
\begin{assertions}
\item For each fixed \(N\) and sufficiently small \(\delta\),
\begin{equation}\label{eq:entropy}
 \begin{aligned}
 &\int (\mathcal E_U-s/2)_+\,\mathscr L^*\psi\,d\mu_U\,dm\\
 &\quad\geq H_0\int\psi\chi\,\mathbf1_{\{\mathcal E_U>s\}}\,
                         d\mu_U\,dm\\
 &\qquad -(n+1)\lambda\int\psi\,d\mu\,dm
            -\int\psi\,Q(v,\bar v)_+\,d\mu_U\,dm\\
 &\qquad - C_{s,\psi}/N-C_{s,\psi,N}\sqrt{\delta}.
 \end{aligned}
\end{equation}
Here \(C_{s,\psi}\) is independent of \(N,\delta\) and
\(C_{s,\psi,N}\) is independent of \(\delta\).
\item For \(0<e<s\), inequality \eqref{eq:entropy} holds
with \((\mathcal E_U-e)_+\) in place of
\((\mathcal E_U-s/2)_+\) on the left.
The constants and the upper bound for \(\delta\) may also
depend on \(e\).
\end{assertions}
\end{theorem}\nopagebreak

The proof is given \hyperref[proof:thm:entropy]{at the end of~\S\ref*{proof:thm:entropy}}.

For fixed \(s\) the order in \eqref{eq:entropy} is
\(\delta\downarrow0\), then \(N\to\infty\). The term with \(Q\)
accounts for regularization along the exceptional divisors.

\subsection{The logarithm of an exceptional divisor}

Our bound for \((\mathcal E_U)_+\) has a logarithmic pole along
the exceptional divisor. To integrate this bound we need a
tail estimate for a varying Monge--Amp\`ere measure.

Let \(E=\sum_{j=1}^k m_j D_j\) be an effective real divisor on
a compact K\"ahler manifold \((Z,\omega)\) of dimension \(n\ge1\).
Each \(D_j\) is prime and \(m_j>0\). For the canonical section
\(s_j\) of \(\cO_Z(D_j)\) and a smooth metric \(h_j\) put
\[
      R_E=C_0-\sum_{j=1}^k m_j\log |s_j|_{h_j}^2\geq1,\qquad
      \ddc R_E=\sum_{j=1}^k m_j\ii\Theta_{h_j}-2\pi[E].
\]
\begin{theorem}[Logarithmic integrals]\label{thm:log}
\resultbookmark{3}{Logarithmic integrals}
For \(0<\kappa\le1\) let \(P_\kappa\) be smooth closed real
\((1,1)\)-forms and \(U_\kappa\) smooth real functions on \(Z\).
Suppose that
\begin{assumptions}
\item \(0\le P_\kappa\le C\omega\) and
\(G_\kappa=P_\kappa+\ddc U_\kappa>0\),
\item \(\displaystyle\int_Z[E]\wedge P_\kappa^{n-1}\le C\kappa\),
\item for a fixed \(0\le\gamma\le1/2\) and numbers
\(A_\kappa\ge1\) with \(\kappa A_\kappa\to0\) one has
\[
             0\le -U_\kappa\le C\min\{A_\kappa,R_E^\gamma\}.
\]
\end{assumptions}
Then, uniformly for \(L\ge1\) and all sufficiently small
\(\kappa>0\), one has the following estimates.
\begin{assertions}
\item For \(0\le\gamma\le1/2\),
\[
         \int_{\{R_E>2L\}} R_E^{1/2}G_\kappa^n\le C' L^{-1/2}.
\]
\item For \(0\le\gamma<1/2\),
\begin{equation}\label{eq:log-tail}
         \int_{\{R_E>2L\}} R_E G_\kappa^n
               \le C_\gamma\bigl(\kappa A_\kappa+L^{2\gamma-1}\bigr).
\end{equation}
\end{assertions}
\end{theorem}\nopagebreak

The proof is given \hyperref[proof:thm:log]{at the end of~\S\ref*{proof:thm:log}}.

For the first moment in \eqref{eq:log-tail} we take
\(\gamma<1/2\) and let \(\kappa\downarrow0\) before \(L\to\infty\).

\subsection{The data on the resolution}\label{subsec:data}

On the resolution we regularize the zeros of the density
and perturb the vertical form separately. This allows us to
remove the regularization of the density while the vertical
background is still positive definite.

Fix \(\eps>0\) and a simultaneous resolution
\eqref{eq:wall-model} as in Theorem~\ref{thm:walls}.
With \(T_P,v_0\) as in Theorem~\ref{thm:mixed}, we restrict
\(p\colon\cW\to U\) to a small disk \(\Delta_{r_0}\) in a translated
base coordinate and fix a frame chart \(O\Subset G_1\).
We require the quotient map \(G\to\mathscr M\) to be injective
on a neighborhood of \(\overline O\).

Let \(D_j\) be the prime components of the union of the supports
of the \(F_i\) and the relative Jacobian divisor of \(\mu\).
Write \(s_{D_j}\) for the canonical section of \(\cO_{\cW}(D_j)\).
For a smooth metric \(h_j'\) on \(\cO_{\cW}(D_j)\) put
\(a_j=|s_{D_j}|_{h_j'}^2\) and \(\Theta_j'=\ii\Theta_{h_j'}\).
The exponents in \eqref{eq:density} are
\[
 d_j=\operatorname{ord}_{D_j}\operatorname{Jac}(\mu)
           +\sum_{i<N_0}c_i(\alpha)\operatorname{ord}_{D_j}(F_i).
\]
Here \(\operatorname{Jac}(\mu)\) is the relative Jacobian
section of \(K_{\cW/U}\otimes\mu^*K_{\cX_U/U}^{-1}\).
With \(d\mu_{\rm sm}\) a smooth positive fiberwise density we write
\begin{equation}\label{eq:smoothing}
 \begin{aligned}
 d\mu_0&=\prod_j a_j^{d_j}\,d\mu_{\rm sm},&
 d\mu_\tau&=\prod_j(a_j+\tau)^{d_j}\,d\mu_{\rm sm},\\
 Q_\tau&=\sum_jd_j\bigl(\Theta_j'+\ddc\log(a_j+\tau)\bigr),
                         &&\tau>0 .
 \end{aligned}
\end{equation}
The derivatives in \(Q_\tau\) are in all complex variables on
\(\cW\). The exponents \(d_j\) depend on the base point and the
frame. The operators \(D,\bar D,\mathscr L\) annihilate them.

Let \(E_\mu\) be an effective \(\mu\)-exceptional divisor,
with support the exceptional divisors of \(\mu\), such that
\(-E_\mu\) is relatively ample. Write \(\Theta_{E_\mu}\) for
its curvature form in a smooth metric. We use the choices
\[
 J=\mu^*\Omega-\rho\,\Theta_{E_\mu}+C\,\ii\,dt\wedge d\bar t,
 \qquad
 E=\rho E_\mu+\sum_{i<N_0}\lambda_i^{-1} F_i ,
\]
where \(\rho>0\) is small, \(C>0\) is large and the \(\lambda_i\)
are the thresholds in \eqref{eq:normal-coeffs}. Choose the metric
so that \(J\) is positive definite, and put \(J_t=J|_{W_t}\).
For the divisor \(E|_{W_t}\) in Theorem~\ref{thm:log}
we use \(A_\kappa=\kappa^{-1+\eta}\) for some
\(0<\eta<1\) and \(0<\gamma<1/2\).

Let \(B'\Subset\Delta_{r_0}\times O\) be open. Choose
\(0\le\zeta\le1\) smooth and compactly supported in
\(\Delta_{r_0}\times O\), equal to one near \(\overline{B'}\).
Choose \(0\le\chi\in C_c^\infty(\Delta_{r_0}\times O)\)
vanishing near \(\overline{B'}\) and at least one near
\(\supp d\zeta\). Its extension by zero is smooth on the
closed disk times the compact parameter manifold.
On \(\Delta_{r_0}\times O\) the data for Theorem~\ref{thm:entropy} are
\begin{equation}\label{eq:problem-data}
 \begin{aligned}
  T^0&=T_P+\kappa J+H_0\chi\,\ii\,dt\wedge d\bar t,&
                   P^0&=P_\kappa=P+\kappa J_t,\\
  d\mu&=d\mu_\tau,& Q&=Q_\tau,\\
  \mathcal B&=\eps\mu^*\Omega+\kappa J+
                 H_0\chi\,\ii\,dt\wedge d\bar t,& &\kappa>0.
 \end{aligned}
\end{equation}
The boundary value is the smooth fiberwise solution
\(u=u_{\kappa,\tau}\) of
\[
       (P_\kappa+\ddc_{W_t}u)^n/n!=e^u\,d\mu_\tau,\qquad
       P_\kappa+\ddc_{W_t}u>0 .
\]

For the Dirichlet problem the smooth data are extended in the
frame variable to \(\mathscr M\). To make the background positive
definite one may use
\[
 \bigl(T^0+A\,\ii\,dt\wedge d\bar t,\
       u-A(|t|^2-r_0^2),\ U-A(|t|^2-r_0^2)\bigr)
\]
in place of \((T^0,u,U)\) for \(A\) sufficiently large.
For \eqref{eq:entropy} we return to the original data, including
the original fiberwise equation for \(u\).

\subsection{Convergence on the resolution}

The entropy estimate gives control on the region where the
added horizontal term is large. A cutoff will transfer this
control to the smaller set \(B'\), where that term vanishes.
Since the diffusion estimates depend on the penalty, we
let \(\delta\) tend to zero with \(N\) fixed.

For a nonnegative quantity \(I=I(\delta,N,\lambda,\tau,\kappa,H_0)\),
write
\begin{equation}\label{eq:order}
 \mathscr I_{H_0}(I)=
 \limsup_{\kappa\downarrow0}\,
 \limsup_{\tau\downarrow0}\,
 \limsup_{\lambda\downarrow0}\,
 \limsup_{N\to\infty}\,
 \limsup_{\delta\downarrow0} I .
\end{equation}
The parameter \(\lambda\) in the determinant equation is independent
of the scaling thresholds \(\lambda_i\). In \eqref{eq:penalty}
the constants \(a,b\) may depend on \(H_0,\kappa,\tau,\lambda\).
The range of the innermost limit is
\(0<\delta\le\delta_0(\beta_N)\). The truncation level \(s\) in
\eqref{eq:entropy} stays fixed until after \(H_0\to\infty\).

In the notation of \eqref{eq:haar} and \eqref{eq:lift}, we use
\(\Pi(z,M)=(p(z),M)\) on \(p^{-1}(\Delta_{r_0})\times O\).
Let \(\cX^\circ\) be the common isomorphism locus specified
in Section~\ref{sec:positivity}. Set
\[
 \cW^\circ=\mu^{-1}(\cX^\circ),\qquad
 \mathscr D^\circ=\Pi^{-1}(B')\cap(\cW^\circ\times O).
\]
On \(\mathscr D^\circ\) define the function
\[
 v_{\rm fib}(z,M)=\varphi_{p(z),\eps,w(M)}(\mu(z))
          -v_0(z,M)-\sum_{i<N_0} c_i(\alpha)\rho_i(z),
 \qquad \alpha=\alpha_\eps(p(z),w(M)).
\]
This definition uses only the single-fiber equation \eqref{eq:ma}
and the potentials of \eqref{eq:TP}. The \(L^1\)-norm on a
compact subset is taken with respect to a fixed smooth positive
density.

\begin{theorem}[Convergence off the exceptional locus]\label{thm:convergence}
\resultbookmark{3}{Convergence off the exceptional locus}
Suppose that
\begin{assumptions}
\item the scaling diagram and the mixed terms are as in
Theorems~\ref{thm:walls} and~\ref{thm:mixed} for fixed \(\eps>0\),
\item the data are chosen as in Section~\ref{subsec:data} on a
sufficiently small chart \(\Delta_{r_0}\times O\).
\end{assumptions}
Then one can choose extensions to \(\mathscr M\) and penalties
\(\beta_N\) satisfying \eqref{eq:penalty} such that the solutions
\(U\) of \eqref{eq:dirichlet}, in the original variables, have
the following properties.
\begin{assertions}
\item For every fixed \(H_0\ge0\) and every nonnegative
\(\psi\in C_c^\infty(\Delta_{r_0}\times O)\),
\begin{equation}\label{eq:exceptional}
 \mathscr I_{H_0}\!\left(
       \int\psi\,Q_\tau(v,\bar v)_+\,d\mu_U\,dm\right)=0 .
\end{equation}
\item On the full inverse image \(\Pi^{-1}(B')\) one has
\begin{equation}\label{eq:entropy-zero}
 \limsup_{H_0\to\infty}\mathscr I_{H_0}\!\left(
     \int_{\Pi^{-1}(B')}(\mathcal E_U)_+\,d\mu_U\,dm\right)=0 .
\end{equation}
\item For every compact \(K'\subset\mathscr D^\circ\),
\begin{equation}\label{eq:l1-limit}
 \limsup_{H_0\to\infty}\mathscr I_{H_0}
          \bigl(\|U-v_{\rm fib}\|_{L^1(K')}\bigr)=0 .
\end{equation}
\end{assertions}
\end{theorem}\nopagebreak

The proof is given \hyperref[proof:thm:convergence]{at the end of this appendix}.

In \eqref{eq:exceptional}, \(v\) is the orthogonal lift in
\eqref{eq:lift}. The integral in \eqref{eq:entropy-zero} runs
over complete fibers. The limit in \eqref{eq:l1-limit} is
taken on compact subsets of \(\mathscr D^\circ\).

\subsection{The horizontal derivatives of the determinant}

The two determinant identities relate the horizontal
derivatives of \(\mathcal E_U\) to integration against
\(d\mu_U\). We write \(G=\mathsf G[U]\),
\(g=\det G\), \(h=h_{0\bar0}\), \(W_a=W_{E_a}\),
\(Y_a=Y_{E_a}\) and write \(X\) as a subscript for
fiber derivatives. We abbreviate
\(\int g\,b=\int b\,d\mu_U\,dm\) and
\(\int F b=\int b\,d\mu\,dm\). In a coordinate formula
for a density the measures \(dV_z\,dm\) are suppressed.
The tests are real functions
\(\psi\in C_c^\infty(\Delta_{r_0}\times O)\), pulled back by \(\Pi\).

For \(r=U-u\) put \(\beta=\beta_N(r)\), or set
\(\beta=0\) for the equation without a penalty. The symbols
\(\beta',\beta''\) denote scalar derivatives evaluated at \(r\).
Define
\begin{equation}\label{eq:entropy-linear}
 \begin{aligned}
 c&=T(v,\bar v)=\lambda F e^\beta/g,\qquad
 \widehat v=D-\sum_{i,j}G^{\bar j i} H_{\bar j}\partial_i,\\
 \Delta_G V&=\tr_G\ddc_X V,\qquad
 \mathscr P_\delta V=c\tr_T\cH_\delta V
              =(\cH_\delta V)(v,\bar v)+c\Delta_G V .
 \end{aligned}
\end{equation}
The vector \(\widehat v\) occurs only in first derivatives.
In particular \(\mathscr P_\delta\) does not differentiate the
coefficients of \(v\). For matrix norms let
\(|A|_G=\|G^{-1/2}AG^{-1/2}\|_{\rm HS}\), and use the analogous
notation for \(T\). Set
\[
 B_a=G^{-1}W_a G,\quad b'_a=\tr B_a,\quad
 q_a=(b'_a)^2-\tr(B_a^2),\quad E_W=\sum_a\tr(B_a^2).
\]

\begin{lemma}[Adjoints and the horizontal lift]\label{lem:haar}
\auxbookmark{3}{Lemma}{Adjoints and the horizontal lift}
On \(Z(r_0)\times O\) use the lifts of Appendix~\ref{sec:dirichlet}
and the measure \eqref{eq:haar}. Then
\begin{assertions}
\item \(W_a,Y_a\) have divergence zero,
\([W_a,Y_b]=0\), and the bilinear formal transposes of
\(D,\bar D\) are \(-D,-\bar D\). In particular
\(\mathscr L_\delta^*=\mathscr L^*+\delta\Delta_{\mathscr M}\),
\item \(c\tr_T A=A(v,\bar v)+c\tr_G A_X\) for each Hermitian
matrix \(A\) with vertical block \(A_X\),
\item \(b'_a=W_a\log g\), \((b'_a)^2\le n\tr(B_a^2)\) and
\(|q_a|\le(n+1)\tr(B_a^2)\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:haar}{Lemma}{4}
Both \(M\mapsto LM\) and \(M\mapsto ML\) have Jacobian
\(|\det L|^d\), canceled by the weight in \eqref{eq:haar}.
The flows commute and preserve the measure. Since \(\Gamma,A_0\)
depend only on \(t\), integration by parts gives the stated
transposes. In the basis \(v,\partial_1,\ldots,\partial_n\)
the matrix of \(T\) is \(\diag(c,G)\), giving \textup{(ii)}.
Jacobi's formula gives \(W_a\log g=\tr B_a\). The matrix
\(B_a\) is similar to the Hermitian matrix
\(G^{-1/2}(W_aG)G^{-1/2}\), so Cauchy--Schwarz on its eigenvalues
gives \((b'_a)^2\le n\tr(B_a^2)\) and the bound on \(q_a\).
\label{endproof:lem:haar}
\end{proof}

The splitting determined by \(v\) separates the horizontal
derivative of \(\log g\) from the vertical Laplacian of the
Schur complement. Their difference contains the square
\(|\dbar_X v|_G^2\).

\begin{proposition}[The horizontal logarithmic derivative]\label{prop:entropy-diff}
\auxbookmark{3}{Proposition}{The horizontal logarithmic derivative}
Suppose that
\begin{assumptions}
\item the vertical background \(P^0\) is closed on the fibers
and \(T^0\) satisfies \eqref{eq:compatibility},
\item \(T=T_\delta[U]>0\) and \(\det T=\lambda F e^\beta\).
\end{assumptions}
Then
\begin{assertions}
\item \(\partial_i H_{\bar j}=DG_{i\bar j}\) and
\(\partial_i\partial_{\bar j}h=
(\mathscr L_\delta G-\delta\Delta_{\mathscr M}P^0)_{i\bar j}\),
\item with \(\mathcal B\) from \eqref{eq:curv},
\begin{equation}\label{eq:pointentropy}
 \begin{aligned}
 \mathscr P_\delta\mathcal E_U
    ={}&c|\partial_X\log c|_G^2+|\dbar_X v|_G^2
                  +c\tr_G P^0+\cB(v,\bar v)\\
       &-(n+1)c-Q(v,\bar v)+c\Delta_G\beta\\
       &+\delta\bigl(\tr_G\Delta_{\mathscr M}P^0
                          -E_W-\Delta_{\mathscr M}\log F\bigr),
 \end{aligned}
\end{equation}
\item \(c\Delta_G\beta=c\beta'(n-\tr_G\mathsf G[u])
                      +c\beta''|\partial_X r|_G^2\).
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:entropy-diff}{Proposition}{4}
The two positive squares in \eqref{eq:pointentropy} arise
from different derivatives of \(c\). Comparing
\((\cH_\delta\log g)(v,\bar v)\) with \(\Delta_G c\)
gives \(|\dbar_Xv|_G^2\). Passing from \(c\) to \(\log c\)
then gives \(c|\partial_X\log c|_G^2\).

\proofstep{Coordinates adapted to the lift}
We need the compatibility identities in coordinates in
which \(v\) is a coordinate vector at a fixed point
\(x_0=(t_0,z_0,M_0)\in Z(r_0)\times O\).
By \eqref{eq:compatibility} for \(T^0\), adding \(\cH U\)
preserves both identities. The diffusion term
\(\delta\Delta_{\mathscr M}U\) in \(h\) contributes
\(\delta\Delta_{\mathscr M}(G-P^0)\) to the vertical Hessian
of \(h\). This proves \textup{(i)}.

A constant complex linear change of the vertical coordinates
and a shear \(\partial_t\mapsto\partial_t+\sum V^k\partial_k\)
give \(G(x_0)=I\) and \(H(x_0)=0\). Under the shear the
coefficient of \(\bar V^l\) in the difference of the two sides
of the second identity in \textup{(i)} vanishes by
\(\partial_{\bar j}(DG_{i\bar l}-\partial_iH_{\bar l})=0\).
The conjugate term vanishes as well. Vertical closedness of
\(G\) accounts for the quadratic term and preserves
\(\partial_iH_{\bar j}=DG_{i\bar j}\).

\proofstep{The common square}
The adapted coordinates give \(v(x_0)=\partial_t\).
For \(b=\log g\) and \(c=h-HG^{-1}H^*\), differentiation
at \(x_0\) yields
\[
 \begin{aligned}
 \mathscr L_\delta b
   &=\tr(\mathscr L_\delta G)-\sum_{i,j}|DG_{i\bar j}|^2-\delta E_W,\\
 \Delta_G c
   &=\sum_i\partial_i\partial_{\bar i}h
         -\sum_{i,j}\bigl(|\partial_iH_{\bar j}|^2+
                           |\partial_{\bar i}H_{\bar j}|^2\bigr).
 \end{aligned}
\]
The identity for \(\mathscr L_\delta b\) uses the symmetrized
product of \(D,\bar D\). By \textup{(i)}, the squares of
\(DG_{i\bar j}\) and \(\partial_i H_{\bar j}\) cancel in
\(\mathscr L_\delta b-\Delta_G c\), and at \(x_0\)
\(\sum_{i,j}|\partial_{\bar i}H_{\bar j}|^2=|\dbar_X v|_G^2\).
Since \(x_0\) was arbitrary, in the original coordinates we have
\[
 (\cH_\delta b)(v,\bar v)=
 \Delta_G c+|\dbar_X v|_G^2+
       \delta\bigl(\tr_G\Delta_{\mathscr M}P^0-E_W\bigr).
\]

\proofstep{The logarithm of the density ratio}
To pass to \(\mathcal E_U\), we use
\(\log c=\log\lambda+\beta-U-\mathcal E_U\). Thus
\[
 \Delta_G c+c\Delta_G\mathcal E_U
    =c|\partial_X\log c|_G^2+c\Delta_G\beta-c\Delta_G U.
\]
The remaining horizontal term is
\((\cH_\delta b-\cH_\delta(U+\log F))(v,\bar v)\).
Since \(\cH_\delta U=T-T^0\) and
\(\Delta_G U=n-\tr_G P^0\), the two contributions from \(U\)
contain \(-c\) and \(-nc\), respectively. Substitution of
\eqref{eq:curv} gives \eqref{eq:pointentropy}.
The chain rule for \(\beta_N(r)\) and
\(\Delta_G r=n-\tr_G\mathsf G[u]\) give \textup{(iii)}.
\label{endproof:prop:entropy-diff}
\end{proof}

\subsection{Integration by parts with the vertical volume form}

To integrate the pointwise inequality we must differentiate
the moving volume form. The divergence identities for the
minors of \(G\) reduce the contribution of the mixed row to
its alternating derivative.

The vertical determinant has polynomial derivatives
\[
 A^{i\bar j}=\frac{\partial g}{\partial G_{i\bar j}},
 \qquad A_2^{i\bar j,k\bar l}
     =\frac{\partial^2 g}{\partial G_{i\bar j}\partial G_{k\bar l}}.
\]
For the row \(H=(H_{\bar j})\) define
\[
 R_T=\dbar_X\Big(\sum_j H_{\bar j}d\bar z^j\Big),\qquad
 \cT_T=A_2^{i\bar j,k\bar l}
              (\partial_k\overline{H_{\bar i}})(\partial_{\bar l}H_{\bar j}).
\]
The coefficient \(\cT_T\) is integrated against \(dV_z\,dm\).

\begin{lemma}[The cofactor identities]\label{lem:cofactor}
\auxbookmark{3}{Lemma}{The cofactor identities}
Let \(T=T_\delta[U]\) and assume that
\begin{assumptions}
\item the restriction of \(P^0\) to each fiber is closed,
\item \(T^0\) satisfies \eqref{eq:compatibility}.
\end{assumptions}
Then
\begin{assertions}
\item \(A,A_2\) have zero vertical divergence in each free row
and column index,
\item \(R_T=R_{T^0}\), and for \(n\ge2\)
\[
 \cT_T\,dV_z=R_T\wedge\overline{R_T}\wedge\frac{G^{n-2}}{(n-2)!}.
\]
For \(G>0\) this is a nonnegative density. If \(n=1\) it is zero.
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:cofactor}{Lemma}{4}
The determinant differentiates the mixed row only through
its antisymmetric vertical derivative after integration by
parts. Its sign depends on the order of the indices in \(A_2\).

\proofstep{Divergence of the minors}
In the alternating expansion of a minor,
\(\partial_i G_{k\bar l}=\partial_k G_{i\bar l}\) by fiberwise
closedness. A derivative in the free row \(i\) thus pairs a
symmetric expression in \(i,k\) with an alternating coefficient.
This proves
\(\partial_i A^{i\bar j}=\partial_i A_2^{i\bar j,k\bar l}=0\)
with summation in \(i\). The other row and both columns follow
by permutation and conjugation.

\proofstep{Antisymmetrization of the mixed row}
The change of the row from \(T^0\) to \(T\) is
\(\dbar_X(DU)\), so \(R_T=R_{T^0}\).
At a point \(z_0\) with \(G(z_0)>0\), coordinates with
\(G(z_0)=I\) give
\[
 A_2^{i\bar j,k\bar l}=\delta_{ij}\delta_{kl}-\delta_{il}\delta_{kj},
 \qquad
 \cT_T=\sum_{j<l}|\partial_{\bar l}H_{\bar j}
                       -\partial_{\bar j}H_{\bar l}|^2 .
\]
For \(n\ge2\) the sum is exactly the coefficient of
\(R_T\wedge\overline{R_T}\wedge G^{n-2}/(n-2)!\) relative to
\(dV_z\). Both sides of the density identity are polynomial
in \(G\), so equality extends to every Hermitian \(G\).
For \(n=1\) the determinant is linear.
\label{endproof:lem:cofactor}
\end{proof}

For a test function pulled back from the base and frame
variables, all vertical derivatives of the test vanish.
The contribution of \(R_T\) then has a definite sign in
the integrated identity.

\begin{proposition}[Integration by parts]\label{prop:intparts}
\auxbookmark{3}{Proposition}{Integration by parts}
Let \(V\) be a smooth real function. Suppose that
\begin{assumptions}
\item \(T^0\) satisfies the hypotheses of Lemma~\ref{lem:cofactor},
\item \(T=T_\delta[U]\) is positive definite.
\end{assumptions}
Then
\begin{assertions}
\item the linearization in the direction \(V\) satisfies
\(g\mathscr P_\delta V=\det T\,\tr_T\cH_\delta V\),
\item for every test \(\psi\) one has
\begin{equation}\label{eq:parts}
 \begin{aligned}
 \int\psi g\mathscr P_\delta V
    ={}&\int g V\mathscr L_\delta^*\psi-\int\psi V\cT_T\\
       &-\delta\int\psi g\sum_a
       \bigl(2b_a'W_aV+Vq_a+V\tr_G W_a^2P^0\bigr).
 \end{aligned}
\end{equation}
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:intparts}{Proposition}{4}
To transfer \(\mathscr P_\delta\) from \(V\) to the test
function \(\psi\), we first integrate along the fibers.
The mixed derivatives then combine with \(\mathscr L V\)
to form the product rule for \(\mathscr L(gV)\).
The defect \(\cT_T\) comes from the two derivatives of
the mixed row \(H\).

\proofstep{The terms without diffusion}
The polynomial expression
\(\det T=hg-A^{i\bar j}\overline{H_{\bar i}}H_{\bar j}\)
separates the contributions of the base and mixed entries.
Write \(\widetilde h=h-\delta\Delta_{\mathscr M}U\) and
\(R^{k\bar l}=A_2^{i\bar j,k\bar l}\overline{H_{\bar i}}H_{\bar j}\).
The part of the linearization without the explicit diffusion
terms is
\[
 \begin{aligned}
 &g\mathscr L V
   -A^{i\bar j}\bigl(\overline{H_{\bar i}}\partial_{\bar j}DV
                       +H_{\bar j}\partial_i\bar D V\bigr)\\
 &\qquad+(\widetilde h A^{k\bar l}-R^{k\bar l})
                                      \partial_k\partial_{\bar l}V .
 \end{aligned}
\]
For \(V\) supported in a relative coordinate chart, vertical
integration by parts in the two mixed terms gives
\((\bar D g)DV+(Dg)\bar D V\), by
Lemma~\ref{lem:cofactor} and \(\partial_i H_{\bar j}=DG_{i\bar j}\).

\proofstep{The two column permutations}
To obtain the missing term \(V\mathscr L g\) in the product
rule we need the double divergence of
\(\widetilde h A^{k\bar l}-R^{k\bar l}\).
In \(R^{k\bar l}\), the terms with both derivatives on \(H\)
or both on \(\overline H\) vanish by antisymmetry of the
cofactors and vertical closedness. One cross term gives
\(\cT_T\). For the other cross term we have
\[
 (\partial_{\bar l}\overline{H_{\bar i}})(\partial_kH_{\bar j})
                  =(\bar D G_{i\bar l})(DG_{k\bar j}).
\]
Interchanging the two columns reverses the sign. Consequently
\[
 \begin{aligned}
 \partial_k\partial_{\bar l} R^{k\bar l}
      &=-A_2(DG,\bar D G)+\cT_T,\\
 \partial_k\partial_{\bar l}(\widetilde h A^{k\bar l})
      &=A^{k\bar l}\mathscr L G_{k\bar l}
        =\mathscr L g-A_2(DG,\bar D G).
 \end{aligned}
\]
Thus the expression after vertical integration is
\(\mathscr L(gV)-V\cT_T\). Taking the transpose against \(\psi\)
produces the terms without diffusion in \eqref{eq:parts}.

\proofstep{The two diffusion terms}
The diffusion contributes
\(\delta g(\Delta_{\mathscr M}V+
(\Delta_{\mathscr M}U)\Delta_G V)\).
To recover \(\Delta_{\mathscr M}(gV)\), we transfer
\(\Delta_G\) to \(W_a^2U\) in the vertical integral for each
\(a\). Differentiating \(g=\det G\) gives
\[
 g\Delta_G W_a^2U=W_a^2 g-gq_a-g\tr_G W_a^2P^0 .
\]
Now \(g W_a^2V+V W_a^2g=W_a^2(gV)-2(W_ag)(W_aV)\).
By invariance of Haar measure, \(W_a^2\) on \(gV\) transfers
to \(\psi\). In the product of first derivatives we have
\(W_a g=g b'_a\). Summation over \(a\) gives \eqref{eq:parts}
for \(V\) supported in one chart. A partition of unity near
\(\Pi^{-1}(\supp\psi)\) and linearity in \(V\) give the
global identity.
\label{endproof:prop:intparts}
\end{proof}

The comparison near an exceptional component involves
determinants with one curvature factor. For this purpose we
polarize the identity without diffusion.

For Hermitian forms \(S_i\) denote by \([S_0,\ldots,S_n]\)
the symmetric multilinear polarization of the full determinant,
and by \([S_1,\ldots,S_n]_X\) that of the vertical determinant.
They are densities with diagonal values \(\det S\) and
\(\det S_X\), respectively. A power in brackets denotes
repeated arguments. Write \(\cT(S_1,\ldots,S_n)\) for the
polarization of \(\cT_S\).

\begin{corollary}[Polarized integration by parts]\label{cor:polar}
\auxbookmark{3}{Corollary}{Polarized integration by parts}
Let \(S_1,\ldots,S_n\) be smooth Hermitian forms. Suppose that
\begin{assumptions}
\item their vertical blocks are closed on the fibers,
\item each \(S_i\) satisfies \eqref{eq:compatibility}.
\end{assumptions}
Then
\begin{assertions}
\item for smooth \(V\) and every base test \(\psi\),
\begin{equation}\label{eq:polar}
 \begin{aligned}
 (n+1)\int\psi[\cH V,S_1,\ldots,S_n]
      ={}&\int V[S_1,\ldots,S_n]_X\,\mathscr L^*\psi\\
         &-\int\psi V\cT(S_1,\ldots,S_n),
 \end{aligned}
\end{equation}
also when some \(S_i\) are indefinite,
\item for \(n\ge2\), each summand of
\(\cT(S_1,\ldots,S_n)\) involves \(R_{S_i},\overline{R_{S_j}}\)
from distinct factors and the vertical blocks of the remaining
\(n-2\) factors. For \(n=1\), \(\cT(S_1)=0\).
\end{assertions}
\end{corollary}

\begin{proof}
\proofanchor{cor:polar}{Corollary}{4}
For \(\delta=0\) the cofactor calculation in
Proposition~\ref{prop:intparts} uses only vertical closedness
and \eqref{eq:compatibility}. Before division by a determinant,
the linearization at \(S=\sum_i x_i S_i\) is the polynomial
\[
 \left.\frac{d}{dy}\det(S+y\cH V)\right|_{y=0}
                   =(n+1)[\cH V,S^n].
\]
The same calculation therefore applies to indefinite \(S\).
The coefficient of \(x_1\cdots x_n\) in the integrated identity,
divided by \(n!\), gives \eqref{eq:polar}. In the formula of
Lemma~\ref{lem:cofactor}\textup{(ii)}, the two factors
\(R_S,\overline{R_S}\) contribute distinct indices to this
coefficient. The second derivative of the vertical determinant
vanishes for \(n=1\).
\label{endproof:cor:polar}
\end{proof}

\subsection{A correction by right derivatives}

The term \(-\delta E_W\) in \eqref{eq:pointentropy} has
the wrong sign. Differentiation along the fields \(Y_a\)
produces a compensating square because these fields commute
with the horizontal derivatives.

Fix a compact \(K_0\subset\Delta_{r_0}\times O\) with
\(\supp\psi\subset K_0^\circ\) and set \(\cK=\Pi^{-1}(K_0)\).
Choose a smooth positive Hermitian form
\(\Upsilon\) on a neighborhood of \(\cK\), with vertical block
\(\omega\). We integrate scalar functions on \(\cK\) against
\(dm\) and a fixed smooth positive fiber density independent
of \(M\). Throughout this subsection the data and \(\lambda>0\)
are fixed. Constants with subscript \(N\) may also depend
on the penalty. Write
\[
 S_Y=\sum_a Y_a^2U,\qquad
 E_Y=\sum_a |Y_aG|_G^2,\qquad S_u=\sum_a Y_a^2u.
\]
The comparison of \(E_Y\) and \(E_W\) will only be needed
over \(K_0\).

\begin{proposition}[Right derivatives and cofactor mass]\label{prop:rightentropy}
\auxbookmark{3}{Proposition}{Right derivatives and cofactor mass}
Suppose that
\begin{assumptions}
\item the data satisfy the assumptions of
Theorem~\ref{thm:entropy}, or the corresponding assumptions
with \(\beta=0\),
\item the bounds on \(U,\mathsf G[U]\) and \(Y_{E_j}^2U\)
in Theorem~\ref{thm:entropy}\textup{(d)} hold on a neighborhood
of \(\cK\) in the lifted chart.
\end{assumptions}
Then there are constants \(\theta_0,\alpha>0\), \(M_0\ge2\)
independent of \(N,\delta\) such that
\begin{assertions}
\item \(c\ge\theta_0\), \(\mathcal E_U\le M_0-2\),
\(E_Y\ge\alpha E_W\), and
\begin{equation}\label{eq:rightentropy}
 \mathscr P_\delta S_Y\ge
   \alpha c E_W-Cc(1+\tr_T\Upsilon)+c\beta'(S_Y-S_u),
\end{equation}
\item \(S_Y\le C_N\) and \(\int_{\cK}|S_Y|\le C_N\),
\item \(\displaystyle
 \int_{\cK}\det T\,\tr_T\Upsilon+
 \int_{\cK}g|Q(v,\bar v)|\le C\).
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:rightentropy}{Proposition}{4}
The correction must control derivatives along \(W_a\) without
introducing commutators with \(\cH_\delta\). The fields
\(Y_a\), which commute with \(\cH_\delta\), give the required square. Only the integral of the
remaining full cofactors will be needed.

\proofstep{The square from the determinant}
The upper bounds for \(G,|U|\), the positive lower bound for
\(F\) in a finite set of charts and \(e^\beta\ge1\) give the
bounds for \(c,\mathcal E_U\) in \textup{(i)}. At \(M\),
\(Y_a=W_{ME_aM^{-1}}\), and the inverse of conjugation by
\(M\) has bounded norm on \(K_0\). Hence \(E_Y\ge\alpha E_W\).
Since \(Y_a\) commutes with \(\cH_\delta\), twice differentiating
\(\log\det T=\log\lambda+\log F+\beta\) gives
\[
 \begin{aligned}
 \mathscr P_\delta(Y_a^2U)=c\bigl(&|Y_aT|_T^2+
           Y_a^2\log F-\tr_T(Y_a^2T^0)\\
        &+\beta'Y_a^2r+\beta''|Y_ar|^2\bigr).
 \end{aligned}
\]
A \(G\)-orthonormal basis of the vertical space together with
\(v/\sqrt c\) is \(T\)-orthonormal. The vertical submatrix
therefore gives \(|Y_aT|_T^2\ge |Y_aG|_G^2\).
Summation and \(\beta''\ge0\) give \eqref{eq:rightentropy}.

\proofstep{The negative part of the correction}
The assumed one-sided bounds give \(S_Y\le C_N\) on a
neighborhood of \(\cK\). For a nonnegative cutoff \(\xi\)
supported in this neighborhood and equal to one near \(\cK\),
invariance of the measure under the \(Y_a\) gives
\[
 \int_{\cK}|S_Y|\le
 2\int\xi(S_Y)_+-\int U\sum_aY_a^2\xi\le C_N .
\]

\proofstep{The full cofactors}
Relative coordinates allow the horizontal entry to be integrated
against a nonnegative local cutoff \(\xi\) with compact support.
With respect to \(dV_z\,dm\),
\[
 \int\xi h=\int\xi T^0_{0\bar0}+
                  \int U\mathscr L_\delta^*\xi\le C_\xi.
\]
Every principal minor of size \(n\) is bounded by \(C(1+h)\)
by Hadamard's inequality and the upper bound for \(G\).
The positive cofactor matrix satisfies the same bound on all
entries. A finite covering gives the first estimate of
\textup{(iii)}. The second follows from \(-C\Upsilon\le Q\le
C\Upsilon\) and Lemma~\ref{lem:haar}\textup{(ii)}, since
\[
 g\Upsilon(v,\bar v)+\det T\,\tr_G\omega
                   =\det T\,\tr_T\Upsilon .
\]
\label{endproof:prop:rightentropy}
\end{proof}

We add a multiple of \(\delta S_Y\) to the entropy before
taking its positive part. The coefficient must also absorb
the terms in \eqref{eq:parts} involving \(b'_a\) and \(q_a\).

Let \(0<l,\eta\le1\), and let \(\rho_\eta\) be a smooth
nonnegative probability density supported in \([0,\eta]\).
To distinguish the truncation from the outer cutoff \(\chi\),
write
\begin{equation}\label{eq:convex}
 \begin{aligned}
 K_l&=\frac{2}{\alpha\theta_0}
                      \left(2+\frac{3n+1}{l}\right),\\
 J_l&=\mathcal E_U+K_l\delta S_Y,\qquad
 \Phi_{l,\eta}(x)=\int_\R\rho_\eta(y)
                       \frac{(e^{l(x-y)}-1)_+}{l}\,dy .
 \end{aligned}
\end{equation}
In the following formulas let \(\Phi=\Phi_{l,\eta}\).
For a real function \(J'\) put
\[
 \mathcal G(J')=|\widehat v J'|^2+
     c|\partial_X J'|_G^2+\delta\sum_a|W_a J'|^2 .
\]

\begin{lemma}[The convex truncation]\label{lem:convex}
\auxbookmark{3}{Lemma}{The convex truncation}
Take \(l,\eta,\Phi\) as in \eqref{eq:convex}.
Then the following hold.
\begin{assertions}
\item \(\Phi=0\) on \((-\infty,0]\),
\(\Phi''=l\Phi'+\rho_\eta\), \(0\le l\Phi\le\Phi'\),
and \(\Phi'(x)\ge1\) for \(x\ge\eta\).
For \(x\le M_0\) one has
\(\Phi'(x)\le e^{lM_0}\) and
\(|\Phi(x)-x_+|\le C_{M_0}(l+\eta)\).
\item For every smooth \(J'\),
\(\mathscr P_\delta\Phi(J')=\Phi'\mathscr P_\delta J'
  +\Phi''\mathcal G(J')\). Evaluating at \(J'\), one has
\[
 \begin{aligned}
 \big|2\Phi'\sum_a b'_a W_aJ'\big|
 &\le\tfrac12\Phi''\sum_a|W_aJ'|^2+\frac{2n}{l}\Phi' E_W,\\
 \big|\Phi\sum_a q_a\big|&\le\frac{n+1}{l}\Phi' E_W .
 \end{aligned}
\]
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:convex}{Lemma}{4}
Differentiation of \eqref{eq:convex} gives
\[
 \Phi'(x)=\int_{y<x}\rho_\eta(y)e^{l(x-y)}\,dy,\qquad
 \Phi''=l\Phi'+\rho_\eta .
\]
The support of \(\rho_\eta\) gives the bounds on \(\Phi,\Phi'\).
Taylor's formula on \(0\le(x-y)_+\le(M_0)_+\) and
\(|(x-y)_+-x_+|\le\eta\) give the approximation error.
The product rule in \eqref{eq:entropy-linear} gives the stated
chain rule. For real \(b,z\),
\[
 2\Phi'|bz|\le\tfrac12 l\Phi' z^2+2l^{-1}\Phi' b^2 .
\]
Summation with \(b=b'_a,\ z=W_aJ'\), followed by
Lemma~\ref{lem:haar}\textup{(iii)} and \(l\Phi\le\Phi'\),
gives both estimates.
\label{endproof:lem:convex}
\end{proof}

We first integrate the inequality with \(\beta=0\) to
isolate the errors due to diffusion. For the nonnegative
terms we use the abbreviations
\(A_c=c|\partial_X\log c|_G^2+|\dbar_X v|_G^2+c\tr_G P^0\)
and \(\mathcal G_{1/2}(J')=\mathcal G(J')-
(\delta/2)\sum_a|W_aJ'|^2\).

\begin{proposition}[The integral inequality before truncation limits]\label{prop:full-entropy}
\auxbookmark{3}{Proposition}{The integral inequality before truncation limits}
Let \(\Phi,\Phi',\Phi''\) be evaluated at \(J_l\). Suppose that
\begin{assumptions}
\item the hypotheses of Proposition~\ref{prop:rightentropy}
hold with \(\beta=0\),
\item \(\psi\) is a nonnegative test and
\(K_l\delta\) is small enough that \(J_l\le M_0\) on \(\cK\).
\end{assumptions}
Then
\begin{assertions}
\item the truncated function satisfies
\begin{equation}\label{eq:complete-entropy}
 \begin{aligned}
 \int g\Phi\,\mathscr L_\delta^*\psi
 \ \ge{}&\int\psi\Phi\,\cT_T
             +\int\psi g\Phi'\bigl(A_c+\cB(v,\bar v)\bigr)\\
 &+\int\psi g\bigl(\delta\Phi'(1+\tfrac12\alpha K_l c)E_W
                               +\Phi''\mathcal G_{1/2}(J_l)\bigr)\\
 &-\int\psi\Phi'\bigl((n+1)\lambda F+gQ(v,\bar v)\bigr)\\
 &+\delta\int\psi g\bigl((\Phi'+\Phi)\tr_G\Delta_{\mathscr M}P^0
                                -\Phi'\Delta_{\mathscr M}\log F\bigr)\\
 &-CK_l\delta\int\psi\Phi'\lambda F(1+\tr_T\Upsilon),
 \end{aligned}
\end{equation}
\item in \eqref{eq:complete-entropy}, the integral containing
\(\Delta_{\mathscr M}P^0\), including its prefactor, is
\(O_\psi(\delta)\), and the term containing
\(1+\tr_T\Upsilon\) is \(O_\psi(K_l\delta)\).
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:full-entropy}{Proposition}{4}
The diffusion produces two terms of indefinite sign when the
vertical measure is differentiated. The square supplied by the
right derivatives absorbs both terms with a positive remainder.

\proofstep{Integration of the chain rule}
By \eqref{eq:parts} with \(V=\Phi(J_l)\), the left side of
\eqref{eq:complete-entropy} equals
\[
 \begin{aligned}
 &\int\psi\Phi\,\cT_T+
  \int\psi g\bigl(\Phi'\mathscr P_\delta J_l+
                       \Phi''\mathcal G(J_l)\bigr)\\
 &\quad+\delta\int\psi g\left(
 2\Phi'\sum_a b'_a W_aJ_l+\Phi\sum_a q_a+
                    \Phi\tr_G\Delta_{\mathscr M}P^0\right).
 \end{aligned}
\]
Here the sign of the torsion term is positive because it has
been transferred to the other side of \eqref{eq:parts}.
Lemma~\ref{lem:convex} bounds the loss from the first two
summands in parentheses on the second line by
\[
 \delta\int\psi g\left(
 \tfrac12\Phi''\sum_a|W_aJ_l|^2+
                     \frac{3n+1}{l}\Phi'E_W\right).
\]

\proofstep{Choice of the coefficient}
By \eqref{eq:pointentropy} and \eqref{eq:rightentropy},
the coefficient of \(\delta\Phi'E_W\) after this loss is at least
\[
       \alpha K_l c-1-\frac{3n+1}{l}
                  \ge 1+\tfrac12\alpha K_l c ,
\]
by \(c\ge\theta_0\) and \eqref{eq:convex}.
The remaining square is \(\Phi''\mathcal G_{1/2}(J_l)\).
Combining the two multiples of \(\tr_G\Delta_{\mathscr M}P^0\)
and using \(gc=\lambda F\) gives \eqref{eq:complete-entropy}.

\proofstep{Uniform errors}
On \(\cK\), \(\Phi,\Phi'\) are bounded by Lemma~\ref{lem:convex}.
The coefficients of \(gG^{-1}\) are bounded minors of \(G\).
This controls the integral involving \(\Delta_{\mathscr M}P^0\)
and the smooth term involving \(\log F\). For the last integral
we use \(\lambda F=\det T\) and
Proposition~\ref{prop:rightentropy}\textup{(iii)}.
\label{endproof:prop:full-entropy}
\end{proof}

The error in approximating the positive part is of order
\(l+\eta\), while the coefficient of \(S_Y\) is of order
\(\delta/l\). Taking all three quantities \(l,\eta,\delta/l\)
equal gives the following estimate.

\begin{corollary}[Removal of the diffusion without a penalty]\label{cor:unpenal}
\auxbookmark{3}{Corollary}{Removal of the diffusion without a penalty}
Under the hypotheses of Proposition~\ref{prop:full-entropy}
let \(l=\eta=\sqrt\delta\).
Then
\begin{assertions}
\item \(K_l\delta=O(\sqrt\delta)\) and
\[
 \int_{\cK}g\,|\Phi(J_l)-(\mathcal E_U)_+|
 +\left|\int g\Phi(J_l)\mathscr L_\delta^*\psi
            -\int g(\mathcal E_U)_+\mathscr L^*\psi\right|
                       \le C_\psi\sqrt\delta ,
\]
\item for every nonnegative test \(\psi\),
\[
 \int g(\mathcal E_U)_+\mathscr L^*\psi
    \ge-\int\psi\bigl((n+1)\lambda F+gQ(v,\bar v)_+\bigr)
                             -C_\psi\sqrt\delta .
\]
\end{assertions}
\end{corollary}

\begin{proof}
\proofanchor{cor:unpenal}{Corollary}{4}
With \(l=\eta=\sqrt\delta\), formula \eqref{eq:convex} gives
\(K_l\delta=O(\sqrt\delta)\). The Lipschitz bound for \(x_+\)
and Lemma~\ref{lem:convex} yield
\[
 \int_{\cK}g\,|\Phi(J_l)-(\mathcal E_U)_+|
 \le C(l+\eta)+CK_l\delta\int_{\cK}|S_Y|\le C\sqrt\delta .
\]
Also \(\mathscr L_\delta^*\psi-\mathscr L^*\psi
=\delta\Delta_{\mathscr M}\psi\), proving \textup{(i)}.
The first two lines on the right of \eqref{eq:complete-entropy}
are nonnegative. Since \(0\le\Phi'\le1+C\sqrt\delta\),
Proposition~\ref{prop:rightentropy}\textup{(iii)} bounds the
extra cost of replacing \(\Phi' Q(v,\bar v)\) by \(Q(v,\bar v)_+\)
in the lower estimate by \(C_\psi\sqrt\delta\). The same bound
for the term in \(\lambda F\) and
Proposition~\ref{prop:full-entropy}\textup{(ii)} give \textup{(ii)}.
\label{endproof:cor:unpenal}
\end{proof}

\subsection{The penalty and the vertical trace test}

The sign of \(n-\tr_G\mathsf G[u]\) in
Proposition~\ref{prop:entropy-diff} is undetermined even on
the set \(\{\mathcal E_U>0,\ r>0\}\).
We take the trace with respect to the known fiber metric instead.

\begin{lemma}[Choice of penalty]\label{lem:penalty}
\auxbookmark{3}{Lemma}{Choice of penalty}
Consider \eqref{eq:dirichlet} on
\(\overline{Z(r_0)}\times\mathscr M\) with fixed smooth data
and \(0<\delta\le1\). Assume that
\begin{assumptions}
\item \(F>0\) on the closed domain and \(\lambda>0\),
\item \(U=u\) on the boundary.
\end{assumptions}
Then
\begin{assertions}
\item one can choose \(b>0\) before specifying the penalties,
so that every admissible solution with a nondecreasing penalty
vanishing on \((-\infty,0]\) satisfies \(\beta_N(U-u)\le b\),
\item smooth convex penalties satisfying \eqref{eq:penalty}
exist for all \(N\), with a common \(a>0\).
For the resulting solutions
\(r\le a/N\) and \(0\le\beta\le r_+\beta'\le a\beta'/N\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:penalty}{Lemma}{4}
The penalty needs a large second derivative only on the
range attained by solutions. A bound for that range must
precede the construction.

\proofstep{An upper bound independent of the penalty}
If \(r=U-u\) has positive maximum at \(x_b\), the boundary
data give an interior maximum and
\(0<T_\delta[U](x_b)\le T_\delta[u](x_b)\). Consequently
\[
 e^{\beta_N(r)}\le e^{\beta_N(r(x_b))}
            \le \frac{\det T_\delta[u](x_b)}{\lambda F(x_b)} .
\]
The last expression is bounded above on the compact domain,
uniformly for \(0<\delta\le1\). Otherwise \(\beta_N(r)=0\).
This fixes \(b>0\).

\proofstep{Extension beyond the attained range}
For \(x>0\) put \(p(x)=\int_0^x e^{-1/y}\,dy\), with \(p=0\)
on the negative half-line and at zero. Let \(p(a)=1\).
For \(x<a/N\), the function \(b_N(x)=-N^{-1}\log(1-p(Nx))\)
satisfies
\[
 b_N''=N(b_N')^2+\frac{Np''(Nx)}{1-p(Nx)}\ge N(b_N')^2 .
\]
At the unique \(x_N\) with \(b_N(x_N)=b+1\) the slope is
positive. A smooth nonnegative cutoff equal to \(1\) up to
\(x_N\) and \(0\) near \(a/N\) multiplies \(b_N''\).
Extending this product by zero and integrating twice with
zero data at \(0\) gives \(\beta_N\), convex and eventually
linear with positive slope. The sublevel \(\{\beta_N\le b\}\)
lies below \(x_N\), where \(\beta_N=b_N\). Convexity at the
origin gives \(0\le\beta_N(r)\le r_+\beta'_N(r)\le a\beta'_N(r)/N\).
\label{endproof:lem:penalty}
\end{proof}

For the trace comparison we use the metric \(G_u=\mathsf G[u]\)
and its volume form \(d\mu_u=G_u^n/n!\). We put
\[
       w=\Delta_{G_u}r=\tr_{G_u}G-n,\qquad
       J_w=w+K_1\delta S_Y .
\]
Here \(w\) denotes a scalar trace and \(K_1\) is the constant
in \eqref{eq:convex} for \(l=1\). The variables of integration
are \(z,t,M\).

\begin{lemma}[The trace of the difference]\label{lem:difference}
\auxbookmark{3}{Lemma}{The trace of the difference}
In the setting of Theorem~\ref{thm:entropy}, take a compact
chart as in Proposition~\ref{prop:rightentropy}. Then
\begin{assertions}
\item \(|w|\le C\) and \(w\ge\mathcal E_U+r\),
\item for constants independent of \(N,\delta\),
\[
 \mathscr P_\delta w\ge
   c\bigl(\beta'w+\beta''|\partial_Xr|_{G_u}^2\bigr)
          -Cc(1+\tr_T\Upsilon)-\delta E_W .
\]
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:difference}{Lemma}{4}
The fixed metric \(G_u\) gives the term \(\beta'w\) with
the required sign when \(w>0\). Its derivatives introduce
mixed terms which must be estimated independently of \(N\).

\proofstep{Vertical differentiation}
Since \(G\le C G_u\), \(w\) is bounded. The inequality
\(\log x\le x-1\) on the spectrum of \(G_u^{-1}G\) gives
\[
 w\ge\log(\det G/\det G_u)=\mathcal E_U+r .
\]
For \(a^{i\bar j}=G_u^{\bar j i}\), \(T_u=T_\delta[u]\)
and \(r_{i\bar j}=\partial_i\partial_{\bar j}r\), the commutation
of vertical derivatives with \(\cH_\delta\) gives
\[
 \begin{aligned}
 c^{-1}\mathscr P_\delta r_{i\bar j}
   ={}&(\log F)_{i\bar j}+\beta' r_{i\bar j}
       +\beta''r_i r_{\bar j}-\tr_T(\partial_i\partial_{\bar j}T_u)\\
    &+\tr(T^{-1}\partial_iT\,T^{-1}\partial_{\bar j}T).
 \end{aligned}
\]
After contraction with \(a^{i\bar j}\), the last term
dominates \(c_1\sum_i|\partial_iT|_T^2\) for some \(c_1>0\).

\proofstep{Derivatives of the coefficients}
For \(D_A=D,\partial_1,\ldots,\partial_n\) one has
\[
 D_A r_{i\bar j}=\partial_i(T-T_u)_{A\bar j},\qquad
 \sum_{A,B}T^{\bar B A}\partial_iT_{A\bar j}
       \overline{\partial_iT_{B\bar j}}
 \le G_{j\bar j}|\partial_iT|_T^2 .
\]
The second inequality evaluates a column on \(\partial_j\).
Since \(|\partial_{D,z}a^{i\bar j}|_T^2\le C\tr_T\Upsilon\),
the mixed terms in \(c^{-1}\mathscr P_\delta w\) from these
directions cost at most
\((c_1/2)\sum_i|\partial_iT|_T^2+C\tr_T\Upsilon\).
The remaining mixed terms in \(\mathscr P_\delta w\) satisfy
\[
 \left|2\delta\sum_{k,i,j}(W_k a^{i\bar j})(W_k r_{i\bar j})\right|
       \le\delta E_W+C\delta
\]
because \(G\le C\omega\). All undifferentiated \(r_{i\bar j}\)
are bounded. The smooth data and \(c\ge\theta_0\) bound the
remaining errors by \(Cc(1+\tr_T\Upsilon)\).
\label{endproof:lem:difference}
\end{proof}

Where the penalty is active and the entropy is positive,
the lower bound \(w\ge\mathcal E_U+r\) makes \(w\) a useful
test for the size of \(\beta'\).

\begin{proposition}[The penalty on a positive entropy set]\label{prop:penaltytest}
\auxbookmark{3}{Proposition}{The penalty on a positive entropy set}
In the setting of Theorem~\ref{thm:entropy}, fix \(0<e<1\)
and a nonnegative test \(\psi\in C_c^\infty(\Delta_{r_0}\times O)\).
Then, for \(N\) fixed and
\(\delta>0\) sufficiently small,
\begin{assertions}
\item the corrected trace satisfies
\begin{equation}\label{eq:Jw}
 \int_{\{J_w\ge e/8\}}\psi|\partial_XJ_w|_{G_u}^2\,d\mu_u\,dm
                         \le C_{e,\psi}+C_{e,\psi,N}\delta ,
\end{equation}
\item the derivative of the penalty satisfies
\begin{equation}\label{eq:beta-prime}
 \int_{\{\mathcal E_U>e/2\}}\psi\beta'\,d\mu_u\,dm
                       \le C_{e,\psi}/N+C_{e,\psi,N}\delta .
\end{equation}
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:penaltytest}{Proposition}{4}
The factor \(1/N\) in \eqref{eq:beta-prime} comes from
\(\beta''\ge N(\beta')^2\) after integration by parts against
\(d\mu_u\). The resulting error contains \(\partial_X J_w\).
To control it we first prove \eqref{eq:Jw} with the help of
the moving measure \(d\mu_U\).

\proofstep{Truncating the trace}
We need \(w\) to be positive wherever the truncation has
nonzero derivative. For fixed \(N\), the upper bound on
\(S_Y\) allows us to take \(\delta\) so small that
\(K_1\delta S_Y\le e/32\) on \(\cK\).
With \(\Phi=\Phi_{1,e/32}\) evaluated at \(J_w-e/16\),
we then have \(w\ge e/32\) on \(\supp\Phi'\).
Lemma~\ref{lem:difference} and \eqref{eq:rightentropy} give
\[
 \begin{aligned}
 \mathscr P_\delta J_w\ge{}&
 c\bigl(\beta'w+\beta''|\partial_Xr|_{G_u}^2\bigr)
         +\delta(\alpha K_1c-1)E_W\\
 &-C c(1+\tr_T\Upsilon)+K_1\delta c\beta'(S_Y-S_u).
 \end{aligned}
\]
On \(\supp\Phi'\) both the term involving \(\beta'w\)
and the coefficient of \(E_W\) are nonnegative. For the
remaining penalty term we have
\[
 \int\psi g\Phi' K_1\delta c\beta'|S_Y-S_u|
                         \le C_{e,\psi,N}\delta ,
\]
since \(gc=\lambda F e^\beta\) is bounded and
\(\int_{\cK}|S_Y|\le C_N\).

\proofstep{Integration against the moving measure}
The positive vertical gradient term in \eqref{eq:Jw} arises
from the chain rule for \(V=\Phi(J_w-e/16)\).
In \eqref{eq:parts} the two errors involving \(b'_a,q_a\)
are absorbed by the \(\delta E_W\) term and half of the
parameter gradient term by Lemma~\ref{lem:convex} with \(l=1\).
The remaining cofactor \(g\tr_G\Delta_{\mathscr M}P^0\) is
bounded because \(G\) is bounded above. Proposition~\ref{prop:rightentropy}
controls the term involving \(\det T\,\tr_T\Upsilon\).
Since \(J_w\) is bounded above, the integral against
\(\mathscr L_\delta^*\psi\) is bounded independently of \(N\).
Keeping the vertical gradient in the chain rule gives
\[
 \int\psi gc\Phi''|\partial_XJ_w|_G^2
                    \le C_{e,\psi}+C_{e,\psi,N}\delta .
\]
On \(\{J_w\ge e/8\}\) we have \(J_w-e/16\ge e/16\),
so \(\Phi''\ge1\). The bounds \(gc\ge\lambda F\),
\(G\le C\omega\) and positivity of the fixed metric \(G_u\)
give \eqref{eq:Jw}.

\proofstep{Integration against the fixed measure}
To use the convexity of the penalty, we test
\(w=\Delta_{G_u}r\) against \(\psi\beta'\xi(J_w)\).
Let \(\xi\) be a smooth nondecreasing cutoff, zero on
\((-\infty,e/8]\) and one on \([e/4,\infty)\), with
\(|\xi'|^2\le C_e\xi\). With \(\xi,\xi'\) evaluated at
\(J_w\) and all integrals taken against \(d\mu_u\,dm\),
closedness of \(G_u\) gives
\[
 \begin{aligned}
 \int\psi\beta'\xi w={}&-\int\psi\beta''\xi|\partial_Xr|_{G_u}^2\\
 &-\int\psi\beta'\xi'\operatorname{Re}
                \langle\partial_Xr,\partial_XJ_w\rangle_{G_u}.
 \end{aligned}
\]
By \(\beta''\ge N(\beta')^2\), the absolute value of the
integrand containing \(\xi'\) is at most
\[
 \tfrac12\psi\beta''\xi|\partial_Xr|_{G_u}^2+
   \frac{C_e}N\,\psi\mathbf1_{\{J_w\ge e/8\}}|\partial_XJ_w|_{G_u}^2 .
\]
On \(\{\xi(J_w)>0\}\) we have \(w\ge e/16\).
Thus \eqref{eq:Jw} bounds
\(\int\psi\beta'\xi(J_w)\,d\mu_u\,dm\) by the right side of
\eqref{eq:beta-prime}.

\proofstep{Removal of the trace cutoff}
It remains to control the integral where \(\xi(J_w)<1\).
Since \(\beta'=0\) for \(r\le0\), we need only consider
\[
 A_e=\cK\cap\{\mathcal E_U>e/2,\ r>0,\ J_w<e/4\}.
\]
On \(A_e\), Lemma~\ref{lem:difference} gives \(w>e/2\),
so \(K_1\delta|S_Y|>e/4\). The \(d\mu_u\,dm\)-measure
of \(A_e\) is therefore at most
\[
       (4K_1\delta/e)\int_{\cK}|S_Y|\,d\mu_u\,dm .
\]
For fixed \(N\), boundedness of \(\beta'\) gives
\(\int_{A_e}\psi\beta'\,d\mu_u\,dm\le C_{e,\psi,N}\delta\).
This proves \eqref{eq:beta-prime}.
\label{endproof:prop:penaltytest}
\end{proof}

To apply \eqref{eq:beta-prime} to the determinant equation,
we must relate the support of the derivative of the corrected
truncation to a positive level set of \(\mathcal E_U\).

\begin{lemma}[Returning to the entropy]\label{lem:entropyreturn}
\auxbookmark{3}{Lemma}{Returning to the entropy}
In Proposition~\ref{prop:penaltytest} fix \(0<e<s<1\), take
\(l=\eta=\sqrt\delta<(s-e)/2\), and evaluate \(\Phi\)
at \(J_l-e\). Then, for fixed \(N,e,s\) and sufficiently
small \(\delta\),
\begin{assertions}
\item on \(\cK\cap\{\Phi'>0\}\) one has \(\mathcal E_U>e/2\)
and \(G^{-1}\) is uniformly bounded. In particular
\[
 \int\psi g\Phi'c\Delta_G\beta\ge
       -C\int_{\{\mathcal E_U>e/2\}}\psi\beta'\,d\mu_u\,dm .
\]
On \(\{\Phi'>0\}\) we also have \(0\le e^\beta-1\le e^b a\beta'/N\).
\item If \(\cB\ge H_0\chi\,\ii\,dt\wedge d\bar t\), then
\[
 \int\psi g\Phi'\cB(v,\bar v)
   \ge H_0\int\psi g\chi\mathbf1_{\{\mathcal E_U>s\}}
                                -C_{e,s,\psi,N}\sqrt\delta .
\]
\item The cost of changing the truncation on the left of
\eqref{eq:entropy} is bounded by
\[
 \left|\int g\bigl((\mathcal E_U)_+
            -(\mathcal E_U-e)_+\bigr)\mathscr L^*\psi\right|
               \le e\int g|\mathscr L^*\psi| .
\]
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:entropyreturn}{Lemma}{4}
Only an upper bound for \(S_Y\) is available pointwise.
The loss on the set \(\{\mathcal E_U>s\}\) requires an
integral estimate for its negative part.

\proofstep{The support of the derivative}
For fixed \(N\), Proposition~\ref{prop:rightentropy} and
\(K_l\delta=O(\sqrt\delta)\) give
\(K_l\delta S_Y<e/2\) on \(\cK\) for small \(\delta\).
Thus \(\Phi'>0\) implies \(\mathcal E_U>e/2\).
On this set \(g=Fe^{U+\mathcal E_U}\) is bounded below and
\(G\le C\omega\), so \(G^{-1}\) is bounded. Therefore
\[
 \Delta_G\beta=\beta'(n-\tr_G G_u)
                   +\beta''|\partial_X r|_G^2\ge-C\beta' .
\]
The bounds on \(\Phi'\) and \(gc=\lambda Fe^\beta\) yield
\textup{(i)}, since \(e^\beta-1\le e^b\beta\) and
Lemma~\ref{lem:penalty} gives \(\beta\le a\beta'/N\).

\proofstep{The part missed by the truncation}
On \(\{\mathcal E_U>s,\ J_l-e<\eta\}\) one has
\(K_l\delta|S_Y|>(s-e)/2\).
Hence the integral of \(\psi g\chi\) on this set is at most
\[
 \frac{C_\psi K_l\delta}{s-e}\int_{\cK}|S_Y|
                  \le C_{e,s,\psi,N}\sqrt\delta .
\]
On the remaining part of \(\{\mathcal E_U>s\}\),
\(\Phi'\ge1\) by Lemma~\ref{lem:convex}.
Since \(dt(v)=1\), the lower bound for \(\cB\) gives
\textup{(ii)}. The scalar inequality
\(0\le x_+-(x-e)_+\le e\) gives \textup{(iii)}.
\label{endproof:lem:entropyreturn}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:entropy}]
\proofanchor{thm:entropy}{Theorem}{3}
The trace estimate \eqref{eq:beta-prime} controls the penalty
only above a positive entropy level. We therefore fix \(0<e<s\)
and carry out the integration with \(\Phi=\Phi_{l,\eta}\)
evaluated at \(J_l-e\), where \(l=\eta=\sqrt\delta\).
All estimates are on the compact set \(\cK\) associated with
\(\psi\). For fixed \(N\) and small \(\delta\),
\(J_l-e\le M_0\) and \(\eta<(s-e)/2\).

\proofstep{The additional terms}
A constant shift of \(J_l\) leaves its derivatives unchanged.
The calculation in Proposition~\ref{prop:full-entropy} thus
applies with \(\lambda F\) replaced by \(gc=\lambda F e^\beta\)
and with the following terms added to the lower bound,
by \eqref{eq:pointentropy} and \eqref{eq:rightentropy},
\[
 \int\psi g\Phi' c\Delta_G\beta+
 K_l\delta\int\psi g\Phi' c\beta'(S_Y-S_u).
\]
The second term is \(O_{e,\psi,N}(\sqrt\delta)\), since
\(gc\) is bounded, \(\beta'\) is bounded for fixed \(N\)
on \(\{\beta\le b\}\), and
\(\int_{\cK}|S_Y|\le C_N\).
By Lemma~\ref{lem:entropyreturn}\textup{(i)}, the first term
and the change in \(-(n+1)\int\psi\Phi'\lambda F\) together
contribute at least
\[
 -C\int_{\{\mathcal E_U>e/2\}}\psi\beta'\,d\mu_u\,dm
       \ge -C_{e,\psi}/N-C_{e,\psi,N}\delta .
\]
Here \(F\,dV_z=e^{-u}d\mu_u\), and the last estimate is
Proposition~\ref{prop:penaltytest}. In the cofactor error the
factor \(\lambda Fe^\beta\) is precisely \(\det T\), so
Proposition~\ref{prop:rightentropy}\textup{(iii)} still gives
a bound \(C_\psi K_l\delta\).

\proofstep{The two truncation levels}
The torsion term, \(A_c\), and the derivative squares are
nonnegative. Lemma~\ref{lem:entropyreturn}\textup{(ii)}
gives the contribution of \(\cB\) on \(\{\mathcal E_U>s\}\).
The bound \(0\le\Phi'\le 1+C\sqrt\delta\) and the integral
estimate for \(g|Q(v,\bar v)|\) give
\[
 \begin{aligned}
 \int g\Phi\,\mathscr L_\delta^*\psi
 &\ge H_0\int\psi\chi g\mathbf1_{\{\mathcal E_U>s\}}
           -(n+1)\lambda\int\psi F\\
 &\quad-\int\psi gQ(v,\bar v)_+
           -C_{e,\psi}/N-C_{e,s,\psi,N}\sqrt\delta .
 \end{aligned}
\]
Finally
\[
 \int_{\cK}g\,|\Phi(J_l-e)-(\mathcal E_U-e)_+|
      \le C\sqrt\delta+CK_l\delta\int_{\cK}|S_Y|
      \le C_N\sqrt\delta .
\]
The adjoint changes by \(\delta\Delta_{\mathscr M}\psi\),
whose integral against \(g\Phi\) is \(O_\psi(\delta)\).
This proves \textup{(ii)}. The choice \(e=s/2\) gives
\eqref{eq:entropy}.
\label{endproof:thm:entropy}
\end{proof}

\subsection{Vertical logarithmic integrals}

We now prove Theorem~\ref{thm:log} on a single compact
K\"ahler fiber. Factoring \(G_\kappa^n-P_\kappa^n\) allows us
to transfer derivatives from \(U_\kappa\) to a cutoff.
In this subsection we abbreviate
\(R=R_E\), \(G=G_\kappa\), \(P=P_\kappa\), \(U=U_\kappa\),
and \(\Theta_E=\sum_jm_j\ii\Theta_{h_j}\). Put
\[
 S=\sum_{j=0}^{n-1}G^j\wedge P^{n-1-j},\qquad
       M(L)=\min\{A_\kappa,L^\gamma\},\qquad L\ge1 .
\]
Then \(G^n-P^n=\ddc U\wedge S\). The normalization \(U\le0\)
will be used only for these vertical integrals.

\begin{lemma}[A logarithm with bounded potentials]\label{lem:bounded-log}
\auxbookmark{3}{Lemma}{A logarithm with bounded potentials}
Assume conditions \textup{(a)} and \textup{(b)} of
Theorem~\ref{thm:log}. Then
\begin{assertions}
\item there exist \(c_0,C>0\) with \(\int_Z e^{c_0R}\omega^n\le C\).
The constants can be chosen uniformly on compact parameter
sets with fixed multiplicities, relative simple normal crossings
and uniformly controlled smooth data,
\item if \(\osc_Z U\le C\), then
\[
 \int_Z R\,\omega\wedge S\le C',\qquad
 \int_{\{R>2L\}}R\,G^n\le C'(\kappa+L^{-1}) .
\]
The bound for \(\int_Z R\,\omega\wedge S\) also holds
with \(S\) replaced by any mixed product of degree \(n-1\)
of \(G\) and uniformly bounded smooth closed semipositive forms.
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:bounded-log}{Lemma}{4}
The exponential bound concerns a smooth measure. To transfer
it to \(G^n\) we use the small intersection with \(E\).

\proofstep{Reduction to smooth forms}
On a log resolution, a local expression for \(R\) is
\(O(1)-\sum_i b_i\log|z_i|^2\), with \(b_i\ge0\).
The pullback of \(\omega^n\) has bounded density. Taking
\(c_0 b_i<1\) in finitely many charts proves \textup{(i)}.
For relative normal crossings the same choice works in
relative coordinates on a compact parameter set.

After a constant shift, \(-C\le U\le0\). For a closed
semipositive mixed product \(V\) of degree \(n-1\),
\[
 \int_Z R(G-P)\wedge V
   =\int_Z U(\Theta_E-2\pi[E])\wedge V
   \le C'\int_Z(\omega+[E])\wedge V .
\]
The last integral is bounded by cohomology, since each
factor \(G\) may be replaced by \(P\). Repetition removes
every \(G\) from the integral of \(R\), proving the mixed
bound by \textup{(i)}.

\proofstep{The divisor contribution to the tail}
The function \(W=(R-L)_+\) equals \(R-L\) near \(E\).
Convex approximation off \(E\) gives
\(\ddc W\ge-2\pi[E]-C\mathbf1_{\{R\ge L\}}\omega\).
Consequently
\[
 \begin{aligned}
 \tfrac12\int_{\{R>2L\}}R G^n
 &\le\int_Z W P^n+\int_Z U\ddc W\wedge S\\
 &\le Ce^{-c_0L}+C\int_Z[E]\wedge S
       +\frac C L\int_Z R\,\omega\wedge S .
 \end{aligned}
\]
Here \(W\le c_0^{-1}e^{c_0(R-L)}\) and
\(\int_Z[E]\wedge S=n\int_Z[E]\wedge P^{n-1}=O(\kappa)\).
\label{endproof:lem:bounded-log}
\end{proof}

For potentials whose oscillation may grow with
\(\kappa^{-1}\), we localize the integration by parts
to a shell on which the growth of \(U\) is controlled by
\(M(L)\).

Let \(\xi\) be a smooth function with values in \([0,1]\)
equal to zero below \(1\) and to one above \(2\).
Its composition with \(R/L\) is smooth across \(E\).

\begin{lemma}[A shell estimate]\label{lem:shell}
\auxbookmark{3}{Lemma}{A shell estimate}
For a smooth closed positive \((n-1,n-1)\)-form \(V\) put
\[
        D_L(V)=\int_Z[E]\wedge V+
                      \int_{\{R>L/2\}}\omega\wedge V.
\]
Then, under the assumptions of Theorem~\ref{thm:log},
\begin{assertions}
\item \(\displaystyle
 \int_{\{L<R<2L\}}\ii\partial R\wedge\dbar R\wedge V
                                      \le C L\,D_L(V)\),
\item \(\displaystyle
 \left|\int_Z\xi(R/L)\ddc U\wedge V\right|
                   \le C M(L)L^{-1} D_L(V)\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:shell}{Lemma}{4}
For a convex cutoff \(b\) we may arrange
\(b'=0\) on \((-\infty,1/2]\), \(b''\ge1\) on \([1,2]\)
and \(b'=a\) constant on \([3,\infty)\).
Since \(Lb(R/L)=aR+\mathrm{const}\) near \(E\), Stokes'
formula gives
\[
 \frac1L\int_Z b''(R/L)\ii\partial R\wedge\dbar R\wedge V
 =2\pi a\int_Z[E]\wedge V-\int_Z b'(R/L)\Theta_E\wedge V
 \le C D_L(V).
\]
This proves \textup{(i)}. For \textup{(ii)}, integration by
parts transfers \(\ddc\) to \(\xi(R/L)\). On \(L<R<2L\),
\[
 \ddc\xi(R/L)=L^{-1}\xi'(R/L)\Theta_E+
       L^{-2}\xi''(R/L)\ii\partial R\wedge\dbar R,\qquad
 |U|\le C M(L).
\]
The derivatives vanish off the shell, so \textup{(i)}
gives the claimed bound.
\label{endproof:lem:shell}
\end{proof}

Applying the shell estimate first to the mixed powers in
\(\omega\wedge S\) and then to \(G^n-P^n\) gives an extra
factor \(M(L)/L\) in the estimate for the top power.

\begin{proposition}[Tail masses of the mixed powers]\label{prop:tailpowers}
\auxbookmark{3}{Proposition}{Tail masses of the mixed powers}
For \(0\le\gamma\le1/2\) assume the hypotheses of
Theorem~\ref{thm:log}. Then for \(L\ge1\)
\begin{assertions}
\item \(\displaystyle
 \int_{\{R>2L\}}\omega\wedge S\le C M(L)/L\),
\item \(\displaystyle
 \int_{\{R>2L\}}G^n
       \le C\bigl(M(L)^2/L^2+\kappa M(L)/L\bigr)\),
\item for every \(0<q<1\),
\(\displaystyle\int_{\{R>2L\}}R^q G^n\le C_q L^{q-1}\).
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:tailpowers}{Proposition}{4}
The two terms of \(D_L(S)\) require different estimates.
Cohomology gives a factor \(\kappa\) for the intersection
with \(E\). For the integral over \(\{R>L/2\}\) we first
need a bound for the mass of \(\omega\wedge S\).

\proofstep{Mixed powers}
To compare \(\omega\wedge S\) with the smooth measure
\(n\omega\wedge P^{n-1}\), we expand \(S-nP^{n-1}\)
as \(\ddc U\) times a sum of closed positive mixed products.
For \(n=1\) the difference is zero. For \(n>1\), each
product wedged with \(\omega\) gives a form \(V\) to which
Lemma~\ref{lem:shell}\textup{(ii)} applies.
Both integrals in \(D_L(V)\) are bounded by full cohomological
intersections in which \(G\) can be replaced by \(P\).
The integral \(\int_Z \xi(R/L)\omega\wedge P^{n-1}\) is
\(O(e^{-c_0 L})\) by Lemma~\ref{lem:bounded-log}\textup{(i)}.
This proves \textup{(i)}.

\proofstep{The top power}
For \(G^n-P^n=\ddc U\wedge S\), Lemma~\ref{lem:shell}\textup{(ii)}
gives an error of order \(M(L)D_L(S)/L\).
The divisor term is small by cohomology,
\[
              \int [E]\wedge S=n\int [E]\wedge P^{n-1}
                                    \le C\kappa .
\]
Part~\textup{(i)} at \(L/4\) bounds the integral over
\(\{R>L/2\}\) in \(D_L(S)\) by \(CM(L)/L\) for \(L\ge4\).
The total mass suffices for \(1\le L<4\).
The smooth measure \(P^n\) has an exponential tail, so
the two bounds for \(D_L(S)\) give \textup{(ii)}.

\proofstep{Summing over shells}
For the \(q\)-th moment it suffices to retain the bound
\(\int_{\{R>2L\}}G^n\le C/L\), which follows from
\textup{(ii)} since \(M(L)^2\le L\) and \(\kappa M(L)\le C\).
On \(2^jL<R\le2^{j+1}L\), \(j\ge1\), the integral of
\(R^qG^n\) is at most \(C_q(2^jL)^{q-1}\).
The geometric series converges for \(q<1\).
\label{endproof:prop:tailpowers}
\end{proof}

At \(q=1\) the bound \(C/L\) for the tail mass no longer
gives a summable series. Testing directly with \((R-L)_+\)
allows us to count the intersection with \(E\) only once.

\begin{lemma}[The first moment at the divisor]\label{lem:firstmoment}
\auxbookmark{3}{Lemma}{The first moment at the divisor}
Assume the hypotheses of Theorem~\ref{thm:log} with
\(0\le\gamma<1/2\) and put \(W=(R-L)_+\). Then
\begin{assertions}
\item as currents,
\(\ddc W\ge-2\pi[E]-C\mathbf1_{\{R\ge L\}}\omega\), and
\[
 \int W G^n\le C e^{-c_0 L}+C\kappa A_\kappa+
                   C\int_{\{R\ge L\}} R^\gamma\omega\wedge S ,
\]
\item the integral over \(\{R\ge L\}\) satisfies
\[
 \int_{\{R\ge L\}} R^\gamma\omega\wedge S
 \le C\sum_{j\ge0}(2^j L)^{2\gamma-1}\le C_\gamma L^{2\gamma-1}.
\]
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:firstmoment}{Lemma}{4}
As in Lemma~\ref{lem:bounded-log}, convexity off \(E\) and
\(W=R-L\) near \(E\) give the current inequality.
The growth bound on \(-U\) then yields
\[
 \begin{aligned}
 \int_Z W G^n
 &=\int_Z W P^n+\int_Z U\ddc W\wedge S\\
 &\le Ce^{-c_0L}+C A_\kappa\int_Z[E]\wedge S
     +C\int_{\{R\ge L\}}R^\gamma\omega\wedge S .
 \end{aligned}
\]
The intersection is \(O(\kappa)\). On \(T\le R<2T\),
Proposition~\ref{prop:tailpowers}\textup{(i)} at \(T/4\)
bounds the last integral over the shell by
\(CT^\gamma M(T)/T\le CT^{2\gamma-1}\). For \(1\le T<4\)
the total cohomological mass suffices. Summation over
\(T=2^j L\) proves \textup{(ii)} since \(2^{2\gamma-1}<1\).
\label{endproof:lem:firstmoment}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:log}]
\proofanchor{thm:log}{Theorem}{3}
The tail bound for the total mass suffices for the half moment.
The full first moment requires the intersection with the divisor
to enter before summation.

\proofstep{The half moment}
The mass bound on \(\{R>2L\}\) is \(O(L^{-1})\) even at
\(\gamma=1/2\). Proposition~\ref{prop:tailpowers}\textup{(iii)}
with \(q=1/2\) therefore gives the summable series
\(C\sum_{j\ge1}(2^jL)^{-1/2}\), proving \textup{(i)}.

\proofstep{The first moment}
For \(\gamma<1/2\), the inequality \(R\le 2(R-L)_+\) on
\(\{R>2L\}\) and Lemma~\ref{lem:firstmoment} give
\[
 \int_{\{R>2L\}}R G^n\le 2\int_Z(R-L)_+G^n
    \le C e^{-c_0L}+C\kappa A_\kappa+C_\gamma L^{2\gamma-1}.
\]
The exponential term is bounded by \(C_\gamma L^{2\gamma-1}\)
for \(L\ge1\), proving \eqref{eq:log-tail}.
\label{endproof:thm:log}
\end{proof}

\subsection{The divisor and the regularized equation}

We return to the resolution of Section~\ref{subsec:data}.
The exceptional divisor serves two purposes. Its intersection
with \(P_\kappa^{n-1}\) supplies the small factor in
Theorem~\ref{thm:log}, and its curvature will give a strictly
positive vertical form in the barrier construction.
All estimates in the rest of the appendix are for a fixed
\(\eps>0\) on a relatively compact chart \(\Delta_{r_0}\times O\).
We use \(\omega=\omega_{W,t}\) as a reference metric on the
fibers and \(J\) as a reference form on the total space.
For \(E=\rho E_\mu+\sum_{i<N_0}\lambda_i^{-1} F_i\) we choose
metrics on its components and write \(R=R_E\) as in
Theorem~\ref{thm:log}. We take \(R=1\) if \(E=0\).
The letter \(R\) in this discussion denotes a logarithmic
weight, independently of the radius in \eqref{eq:comparison}.

\begin{proposition}[A metric on the exceptional divisor]\label{prop:Emetric}
\auxbookmark{3}{Proposition}{A metric on the exceptional divisor}
Let \(\kappa_*\) and \(\lambda_i\) be the initial K\"ahler class
and the thresholds of \eqref{eq:normal-coeffs} for the model
\eqref{eq:wall-model}. Write \(\kappa'_t=\pi_t\kappa_*\).
The class \(\kappa'_t\) is independent of the regularization
parameter \(\kappa>0\) in \(P_\kappa\).
Then, after shrinking \(\Delta_{r_0}\times O\),
\begin{assertions}
\item \(E\) is \(r\)-exceptional and its support contains
\(\{\operatorname{Jac}(\mu)=0\}\) and every \(\supp F_i\).
One has
\[
 -\cl(E|_{W_t})=\mu_t^*\kappa'_t-\rho\cl(E_\mu|_{W_t})
                         -r_t^*\mathsf T_t\kappa'_t,
\]
\item the metrics defining \(R\) can be chosen independently
of \(M\), with constants \(c',l_0>0\) such that
\begin{equation}\label{eq:Ecurv}
 P-l\Theta_E|_{W_t}\ge c'(P+l\omega)\qquad (0<l\le l_0),
\end{equation}
\item \(\displaystyle
 \int_{W_t}[E|_{W_t}]\wedge P_\kappa^{n-1}=O(\kappa)\)
uniformly, also for each component of \(E\).
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:Emetric}{Proposition}{4}
The class \(\kappa'_t\) gives a strictly positive representative on
the resolution after a small exceptional correction. Its transform
on the target accounts for the part of the curvature controlled
by \(P\).

\proofstep{The exceptional class}
The choice of scaling data after Theorem~\ref{thm:walls}
gives \(\kappa'_t\in\cK_t\) and \(c_i(\kappa'_t)=-1/\lambda_i\).
The identity in \textup{(i)} follows from \eqref{eq:class-id}.
Every component of the relative Jacobian divisor is
\(\mu\)-exceptional. The support and exceptionality assertions
now follow from the definition of \(E_\mu\), the positivity of
\(\lambda_i\) and Theorem~\ref{thm:walls}\textup{(ii)}.

\proofstep{Two smooth representatives}
There are smooth K\"ahler forms \(\omega'_t\) representing
\(\kappa'_t\) after shrinking the disk. Indeed, the harmonic
representatives vary smoothly, and a smooth extension of a
potential correcting the central representative preserves
positivity on nearby fibers. With the relative metric on
\(-E_\mu\) and \(\rho>0\) sufficiently small,
\[
 A_t=\mu_t^*\omega'_t-\rho\Theta_{E_\mu}|_{W_t}\ge c_1\omega .
\]
For this estimate the second summand is positive on the
unit vectors in \(\ker d\mu_t\), while the first has a
uniform positive lower bound on the compact complement of
any neighborhood of those vectors.

For a fixed frame in the chart let \(\alpha_0(t)\) be the
corresponding class. The openness in
Theorem~\ref{thm:walls}\textup{(iv)} allows a fixed small
\(h>0\) and both classes \(\alpha_0(t),\alpha_0(t)+h\kappa'_t\).
Consequently
\[
 B_t=h^{-1}r_t^*\bigl(\omega_{Y,t,\alpha_0(t)+h\kappa'_t}
                             -\omega_{Y,t,\alpha_0(t)}\bigr)
\]
represents \(r_t^*\mathsf T_t\kappa'_t\) independently of the
variable frame. The smooth ambient potentials in
Proposition~\ref{prop:target} and strict positivity of the
ambient representatives of \(\omega_{Y,t,\alpha}\) give
\(-CP\le B_t\le CP\) uniformly on the smaller chart.

\proofstep{Curvature and intersections}
By \textup{(i)}, \(A_t-B_t\) represents \(-\cl(E|_{W_t})\).
If \(E\ne0\), the fiberwise \(\partial\dbar\)-lemma gives a
smooth potential for the difference from any initial negative
curvature representative. The potential depends smoothly on
\(t\) by inversion of the fiber Laplacian on functions of mean
zero. A change of one component metric, with the potential
divided by its coefficient in \(E\), gives
\(-\Theta_E|_{W_t}=A_t-B_t\).
Thus
\[
 P-l\Theta_E|_{W_t}\ge(1-Cl)P+c_1l\omega .
\]
If \(E=0\), the K\"ahler class \(\cl(A_t)\) is a pullback
under \(r_t\). A positive-dimensional fiber would have a
positive integral of the top power of \(A_t\) on one of
its components, contradicting the pullback identity. Hence
\(r_t\) is finite and bimeromorphic onto a normal space,
so is an isomorphism. Thus \(P\) is K\"ahler, which gives
\eqref{eq:Ecurv} also in this case.
Finally the constant term of
\(\int[D_j|_{W_t}]\wedge(P+\kappa J_t)^{n-1}\) vanishes
by the orthogonality in Theorem~\ref{thm:walls}\textup{(v)}.
The other coefficients are uniformly bounded by compactness
and relative normal crossings. This proves \textup{(iii)}.
\label{endproof:prop:Emetric}
\end{proof}

Since the horizontal operators annihilate the exponents in
\eqref{eq:smoothing}, we can estimate the curvature error in
\eqref{eq:entropy} one component at a time.

For each \(j\) put \(\ell_j=\log(a_j+\tau)\),
\(w_j=\tau/(a_j+\tau)\),
\(Q_{j,\tau}=\Theta_j'+\ddc\ell_j\), and
\(\xi_j=\partial\log a_j\) off \(D_j\). In coordinates
write \(d\mu_\tau=F_\tau\,dV_z\).

\begin{lemma}[Curvature of the regularized density]\label{lem:Q}
\auxbookmark{3}{Lemma}{Curvature of the regularized density}
With the metrics in \eqref{eq:smoothing} independent of \(M\),
let \(0<\tau\le1\). Then
\begin{assertions}
\item the exponents \(d_j\) are bounded below by a positive
constant, \(Dd_j=\bar Dd_j=\mathscr L d_j=0\), and
\[
           \cH\log F_\tau=T_P-\eps\mu^*\Omega+Q_\tau ,
\]
\item each \(Q_{j,\tau}\) is closed with
\[
 Q_{j,\tau}=w_j\Theta'_j+
        w_j(1-w_j)\ii\xi_j\wedge\bar\xi_j\ge-Cw_j J .
\]
The form \(w_j(1-w_j)\ii\xi_j\wedge\bar\xi_j\)
extends smoothly across \(D_j\),
\item the matrix \(\cB\) in \eqref{eq:problem-data}
satisfies \(\cB\ge H_0\chi\,\ii\,dt\wedge d\bar t\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:Q}{Lemma}{4}
The positive lower bound follows from
Theorem~\ref{thm:walls}\textup{(iv)} on the compact parameter
closure and the definition of \(D_j\).
Since \(c_i\in\mathscr R\), Theorem~\ref{thm:periods}\textup{(i)}
gives \(Dd_j=\bar Dd_j=\mathscr L d_j=0\).
Off the divisor the logarithm of the squared holomorphic
Jacobian is pluriharmonic. By \eqref{eq:density} and
\eqref{eq:TP}, for \(d\mu_0=F_0\,dV_z\) we have
\[
 \cH\log F_0=\mu^*\theta+\cH v_0-\sum_i c_i(\alpha)\Theta_i
             =T_P-\eps\mu^*\Omega .
\]
Thus \(\cH\log(F_\tau/F_0)=\sum_jd_j Q_{j,\tau}\).
The identity for \(F_\tau\) extends by smoothness.
Since \(\partial\ell_j=(1-w_j)\xi_j\) and
\(\ddc\log a_j=-\Theta'_j\) off \(D_j\), differentiation gives
\textup{(ii)}. The last summand is smooth as the difference
\(Q_{j,\tau}-w_j\Theta'_j\). Substitution in \eqref{eq:curv}
gives \textup{(iii)} by positivity of \(\Omega\) and \(J\).
\label{endproof:lem:Q}
\end{proof}

The entropy calculation is local in the frame variables.
To solve the auxiliary Dirichlet problem we also need smooth
data on the compact quotient and uniform bounds for the
fiberwise boundary values.

\begin{proposition}[Extension in the real parameters]\label{prop:extendeddata}
\auxbookmark{3}{Proposition}{Extension in the real parameters}
Let \(O\Subset O_1\Subset G_1\) be sufficiently small lifted
charts and fix \(0<\kappa,\tau\le1\). Then
\begin{assertions}
\item the data extend smoothly to \(\mathscr M\) by composition
in the frame variable with a smooth map \(\mathscr M\to O_1\)
equal to the identity on \(O\) and constant on
\(\mathscr M\setminus O_1\), using the chart identifications.
The estimates \eqref{eq:mixed-bound}, \eqref{eq:Ecurv} and
the vertical positivity bounds hold on the quotient,
\item the fiber equation in Section~\ref{subsec:data} has a
unique smooth solution \(u_{\kappa,\tau}\), smooth also in
the parameters, with \(\|u_{\kappa,\tau}\|_\infty\le C\)
independently of \(\kappa,\tau\),
\item after choosing the penalties of Lemma~\ref{lem:penalty},
the smooth solutions of the Dirichlet problem in the original
variables satisfy \(U\le u_{\kappa,\tau}+a/N\).
In particular \(U\le C\) uniformly in \(H_0\).
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:extendeddata}{Proposition}{4}
The compact quotient is needed for the Dirichlet problem. The
fiberwise equation can be solved before introducing the large
horizontal entry, which keeps its estimates independent of
\(H_0\).

\proofstep{Extension of the coefficients}
In a convex coordinate ball \(O_1\) centered at \(M_1\), choose
a smooth cutoff \(\xi\) supported in \(O_1\), equal to one near
\(\overline O\) and taking values in \([0,1]\). In these
coordinates \(M\mapsto M_1+\xi(M)(M-M_1)\) extends by \(M_1\)
to the quotient. Composition of the tensor coefficients and
densities with this map preserves all pointwise estimates
in \textup{(i)}. The same map is used for \(P,T_P,J\),
whereas \(\psi_\sigma,\Theta_E\) are independent of the frame.
The identities involving horizontal derivatives
are used only over \(O\), where the coefficients are unchanged.

\proofstep{The fiber equation}
For fixed positive \(\kappa,\tau\), the compact K\"ahler
manifold \((W_t,P_\kappa/2)\) is complete and has quasi-bounded
geometry by a finite system of charts. In
\cite[Lemma~30]{WY} the operator \(dd^c\) is half our \(\ddc\).
The choice of background \(P_\kappa/2\) and right-hand side
function
\[
                f=\log\frac{n!\,d\mu_\tau}{P_\kappa^n}
\]
therefore gives exactly the required equation. The lemma for
all H\"older orders and uniqueness give a smooth solution.
The linearization \(\Delta_{G_u}-1\) is invertible by the
maximum principle and elliptic Fredholm theory. In a smooth
local trivialization the implicit function theorem gives smooth
parameter dependence, and uniqueness identifies the solutions
on overlaps.

\proofstep{A uniform bound}
Let \(\nu_t\) be a smooth positive probability density on
\(W_t\), and put \(p=u-\sup_{W_t}u\). On the compact parameter
closure we have
\[
 c\le \mathcal V_\kappa:=\int_{W_t}P_\kappa^n/n!\le C,\qquad
 d\mu_\tau\le C\nu_t,\qquad \int_{W_t}d\mu_\tau\ge c.
\]
Indeed \(\int P^n>0\) by \eqref{eq:positive-part}, and
\(d\mu_0\) is positive off the divisor. The bounds follow by
compactness and \eqref{eq:smoothing}. Since \(P_\kappa\) is
uniformly bounded above, Lemma~\ref{lem:exponential} gives
\(\nu_t\{p<-A\}\le C e^{-c_0 A}\). For a sufficiently large
fixed \(A\),
\[
 c'\le e^{-A}\int_{\{p\ge-A\}}d\mu_\tau
     \le\int e^p d\mu_\tau=e^{-\sup u}\mathcal V_\kappa\le C .
\]
Thus \(|\sup u|\le C\). The normalized measure
\(\mathcal V_\kappa^{-1}e^u d\mu_\tau\) has a uniformly bounded density
relative to \(\nu_t\), hence a uniform \(L^2\) bound. The
uniform exponential estimate for all normalized
\(P_\kappa\)-plurisubharmonic functions is again
Lemma~\ref{lem:exponential}. These are the hypotheses of
\cite[Theorem~1.9]{DGG}. Its lower estimate for \(p\) is
uniform since the envelope of zero for \(P_\kappa\) is zero.
This proves \textup{(ii)}.

\proofstep{Return to the original variables}
The vertical block is positive on the closed domain. For
fixed data the shift by \(A\,\ii\,dt\wedge d\bar t\) in
Section~\ref{subsec:data} therefore makes the full background
positive. Subtracting \(A(|t|^2-r_0^2)\) from both unknown and
obstacle preserves the full solution matrix, the difference
\(U-u\), and the boundary condition. Lemma~\ref{lem:penalty}
gives a common bound \(b\) for fixed data and the penalties
vanishing on the negative half-line. The radius in
Theorem~\ref{thm:dirichlet} depends only on the parameter fields
and quotient, so it can be fixed before \(\kappa,\tau,H_0\)
and \(\lambda\). Undoing the shift gives \(U-u\le a/N\).
The number \(a\) in the construction of Lemma~\ref{lem:penalty}
is independent even of \(b\), proving the uniform upper bound.
\label{endproof:prop:extendeddata}
\end{proof}

The constants are independent of the
outer height \(H_0\) unless indicated otherwise. Estimates
requiring small parameters are taken in the order
\eqref{eq:order}.

\subsection{Two lower barriers and a logarithmic trace bound}

To apply Theorem~\ref{thm:log} we need two bounds for
\(-U\), one in terms of \(\kappa\) and one in terms of \(R\).
The mixed estimate \eqref{eq:mixed-bound} allows us to obtain
an exponent strictly below \(1/2\) in the second bound.

We use the Dirichlet problem on
\(\mathcal D=p^{-1}(\overline\Delta_{r_0})\times\mathscr M\)
and put
\(\mathcal D_E=\mathcal D\setminus(\supp E\times\mathscr M)\).
Let \(p_0\ge1\) be an exponent valid in \eqref{eq:mixed-bound}.
Choose
\[
 0<\eta_0<1/(2p_0+2),\qquad
       \gamma=\frac{1-\eta_0}{2-\eta_0}<\tfrac12 .
\]
For \(\kappa\le l\le l_0\), decreasing \(l_0\) if necessary,
set \(\sigma=l^{\eta_0}\) and define
\begin{equation}\label{eq:barrier}
 V_l=-lR+a_0l\psi_\sigma+
       C_1(1+l^{-1+\eta_0})(|t|^2-r_0^2)-C_2 .
\end{equation}
We use the potential in Proposition~\ref{prop:stratified}
and the mixed estimate \eqref{eq:mixed-bound}. Write
\(V_\kappa'=V_\kappa+\kappa R\) for the smooth barrier
obtained by omitting the logarithm.

\begin{proposition}[Barriers with and without a pole]\label{prop:lowerbarrier}
\auxbookmark{3}{Proposition}{Barriers with and without a pole}
For small \(a_0>0\) and sufficiently large \(C_1,C_2\),
let \(0<\kappa\le l\le l_0\). Then
\begin{assertions}
\item on \(\mathcal D_E\) the vertical block of \(T_\delta[V_l]\)
dominates a fixed positive multiple of
\(P+l\omega+l\omega_{\sigma,t}\). Its Schur complement is
at least one and \(V_l\le u_{\kappa,\tau}\).
For \(l=\kappa\) the bounds for the vertical block, Schur
complement and barrier hold for \(V_\kappa'\) on \(\mathcal D\),
\item if \(\lambda\le c_1\kappa^n\) for a sufficiently small
fixed \(c_1>0\), then \(U\ge V_l\) and \(U\ge V_\kappa'\),
\item under the restriction on \(\lambda\) in \textup{(ii)}
there is a constant independent of \(H_0\) such that
\begin{equation}\label{eq:growth}
          -U\le C\min\{\kappa^{-1+\eta_0},1+R^\gamma\}.
\end{equation}
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:lowerbarrier}{Proposition}{4}
The pole in \(V_l\) gives a lower bound in terms of \(R\),
and the smooth barrier \(V_\kappa'\) gives a bound independent
of \(R\). We compare each barrier with \(U\) at fixed \(l\).
Only after comparison do we optimize the bound in \(l\) at
each \(x\in\mathcal D_E\).

\proofstep{The vertical block}
To control the mixed row we need a multiple of
\(l\omega_{\sigma,t}\) in the vertical block \(G_l\)
of \(T_\delta[V_l]\). On \(\mathcal D_E\) we have
\(\ddc(-lR)=-l\Theta_E\), so \eqref{eq:Ecurv} gives
\[
 G_l\ge c'(P+l\omega)+\kappa J_t
                         +a_0l(\omega_{\sigma,t}-\omega).
\]
For \(a_0<c'/2\) this yields the required lower bound.
For \(V_\kappa'\) the term \(\kappa J_t\) supplies the
strictly positive part on all of \(\mathcal D\), after
a further decrease of \(a_0\). Both barriers are independent
of \(M\), so their real diffusion terms vanish.

\proofstep{The Schur complement}
The base entry must dominate the squared dual norm of the
mixed row. In the splitting defined by \(e_0\),
\eqref{eq:mixed-bound} bounds the squared \(G_l\)-dual norm
of the mixed row of \(T_P\) by \(C(\sigma/l+\sigma^{-p_0})\).
The remaining mixed row has background norm at most
\(C(l+l\sigma^{-p_0}+\kappa)\). Its squared dual norm is at
most \(Cl^{1-2p_0\eta_0}\), since \(G_l\ge c'l\omega\).
The horizontal losses from the smooth terms are bounded.
As \(\sigma/l=l^{-1+\eta_0}\) and \(p_0\eta_0<1-\eta_0\),
one choice of \(C_1\) makes the Schur complement at least
one. The term \(H_0\chi\) is nonnegative. The uniform lower
bound for \(u_{\kappa,\tau}\) allows us to choose \(C_2\)
with \(V_l,V_\kappa'\le u_{\kappa,\tau}\).

\proofstep{Comparison and optimization}
Both test matrices have determinant at least \(c_0\kappa^n\)
for a fixed \(c_0>0\). Let \(W\) denote either barrier.
If \(W-U\) had a positive maximum at \(x_b\), then \(x_b\)
would be interior by the boundary values and could not be
a pole of \(W\). Since \(U(x_b)<W(x_b)\le u_{\kappa,\tau}(x_b)\),
the penalty vanishes at \(x_b\). The Hessian comparison gives
\[
 c_0\kappa^n\le\det T_\delta[W](x_b)
       \le\det T_\delta[U](x_b)=\lambda F_\tau(x_b),
\]
which is impossible for \(\lambda\le c_1\kappa^n\) with
\(c_1\) small, by the uniform upper bound for \(F_\tau\).

The comparison with \(V_\kappa'\) gives
\(-U\le C\kappa^{-1+\eta_0}\) on \(\mathcal D\).
Since \(\|\psi_\sigma\|_\infty\le C\sigma^{-p_0}\), comparison
with \(V_l\) gives \(-U(x)\le C(1+lR(x)+l^{-1+\eta_0})\)
on \(\mathcal D_E\). The two powers balance at
\(l(x)=R(x)^{-1/(2-\eta_0)}\). If \(\kappa\le l(x)\le l_0\)
we obtain \(C(1+R(x)^\gamma)\). If \(l(x)>l_0\), the choice
\(l=l_0\) gives a uniform bound. If \(l(x)<\kappa\), then
\(\kappa^{-1+\eta_0}\le R(x)^\gamma\), and the estimate from
\(V_\kappa'\) suffices.
\label{endproof:prop:lowerbarrier}
\end{proof}

The growth bound for \(-U\) controls only one term in
\(\mathcal E_U\). To estimate the determinant of the vertical
block we compare its trace with the boundary trace. We take
\(V_*=-l_0 R+C_3(|t|^2-r_0^2)-C_4\) with \(C_3,C_4\)
large, and write \(V=U-V_*\).
Let \(S=\tr_\omega G\) and \(S_{\rm fib}=\tr_\omega G_u\).
Here \(G_u=P_\kappa+\ddc_X u_{\kappa,\tau}\).
Write \(\log^+ x=\max(0,\log x)\).

\begin{proposition}[Logarithmic growth of the trace]\label{prop:loggrowth}
\auxbookmark{3}{Proposition}{Logarithmic growth of the trace}
Assume \eqref{eq:problem-data} and the parameter restrictions
of Proposition~\ref{prop:lowerbarrier}.
Then, in the order \eqref{eq:order}, the following bounds
hold on \(\mathcal D_E\).
\begin{assertions}
\item \(T_\delta[V_*]\ge c'\Xi\) for a fixed positive form
\(\Xi\), \(1+c'R\le V\le C(1+R)\), and
\(\log^+S_{\rm fib}\le C(1+R)\).
\item For \(A\) sufficiently large the maximum of
\(\log S-AV+1/V\) on \(\mathcal D_E\) is uniformly bounded
above. Consequently
\begin{equation}\label{eq:entropygrowth}
      \log^+ S\le C(1+R),\qquad (\mathcal E_U)_+\le C(1+R).
\end{equation}
These constants are independent of \(H_0\).
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:loggrowth}{Proposition}{4}
The fiber trace \(S_{\rm fib}\) controls \(S\) on the
boundary. In the interior the determinant of \(T\) also
contains the factor \(e^\beta\). We therefore keep the
positive term involving \(\beta'\) in the trace inequality
until we have a bound for the determinant.

\proofstep{The fixed fiber equation}
We first construct the comparison function used in both
trace estimates. By \eqref{eq:Ecurv} the vertical block of
\(T_\delta[V_*]\) is uniformly positive. The mixed terms are
bounded, so increasing \(C_3\) gives \(T_\delta[V_*]\ge c'\Xi\).
The bound \eqref{eq:growth} and the uniform upper bound for
\(U\) give \(1+c'R\le V\le C(1+R)\) after increasing \(C_4\).

Fix \((t,M)\in\overline\Delta_{r_0}\times\mathscr M\).
Lemma~\ref{lem:Q} gives \(\ddc_X\log F_\tau\ge-C\omega\)
in relative charts. The fiber equation thus gives
\(\Delta_\omega\log\det G_u\ge S_{\rm fib}-C\).
On \(\{S_{\rm fib}\ge1\}\) the vertical calculation of
Proposition~\ref{prop:logtrace} without the parameter term yields
\[
       \Delta_{G_u}\log S_{\rm fib}
                       \ge-C(1+\tr_{G_u}\omega).
\]
The comparison on \(W_t\) uses a maximum point \(x_{\rm fib}\) of
\[
 \Phi_{\rm fib}=\log S_{\rm fib}-A_0(u_{\kappa,\tau}-V_*)
       \quad\text{on }(W_t\setminus\supp E)\times\{M\}.
\]
The pole of \(V_*\) forces \(\Phi_{\rm fib}\to-\infty\)
along \(\supp E\). If \(S_{\rm fib}(x_{\rm fib})\ge1\),
the inequality \(\Delta_{G_u}\Phi_{\rm fib}(x_{\rm fib})\le0\)
bounds \((\tr_{G_u}\omega)(x_{\rm fib})\) for a sufficiently
large fixed \(A_0\), since
\(\Delta_{G_u}(u_{\kappa,\tau}-V_*)\le n-c'\tr_{G_u}\omega\).
The upper bound for \(\det G_u\) then gives
\(S_{\rm fib}(x_{\rm fib})\le C\). This is automatic if
\(S_{\rm fib}(x_{\rm fib})<1\). Comparison with
\(\Phi_{\rm fib}(x_{\rm fib})\) proves the bound for
\(\log^+ S_{\rm fib}\) in \textup{(i)}.

\proofstep{A test for the full equation}
To estimate \(S\) in the interior we use the correction
\(1/V\) to obtain a positive gradient term. Let \(x_*\) maximize
\(\Phi=\log S-AV+1/V\) on \(\mathcal D_E\).
On the boundary \(S=S_{\rm fib}\). On
\(\{S\le2(1+S_{\rm fib})\}\) the bounds in \textup{(i)}
give a uniform upper bound for \(\Phi\) if \(A\) is large.
It remains to consider an interior \(x_*\) with
\(\Phi(x_*)>0\) and \(S(x_*)>2(1+S_{\rm fib}(x_*))\).

At \(x_*\) the critical point equation is
\(d\log S(x_*)=b\,dV(x_*)\), where \(b=A+V(x_*)^{-2}\).
We use the linearization \(\cL,\cA\) of \eqref{eq:linear}.
The vertical derivatives of \(H_0\chi\) vanish. The vertical
lower bound \(\Delta_\omega\log F_\tau\ge-C\) follows from the
regularized divisor factors, uniformly in \(\tau\). Thus the
constants from \eqref{eq:logtrace} are uniform in these two
parameters. The penalty in the proof of \eqref{eq:logtrace} contributes
at least \(\beta'/2\) since \((S-S_{\rm fib})/S\ge1/2\)
at \(x_*\). From \(\cL V\le n+1-c'\tr_T\Xi\) and
\(\cL\Phi(x_*)\le0\) we obtain, with all terms evaluated at \(x_*\),
\[
 \begin{aligned}
 0\ge{}&(c'b-C)\tr_T\Xi-C-(n+1)b
             +\tfrac12\beta'+2V^{-3}\cA(dV,dV)\\
 &-\frac{Cb}{S\sqrt c}|\partial_{D,z}V|_T
                -\frac{\delta b^2}{c}\sum_a|W_a V|^2 .
 \end{aligned}
\]

\proofstep{Two absorptions}
To bound \(\tr_T\Xi\) and \(\beta'\) at \(x_*\), we estimate
the two gradient terms separately. Young's inequality gives
\[
 \frac{Cb}{S\sqrt c}|\partial_{D,z}V|_T
    \le V^{-3}\cA(dV,dV)+\frac{C b^2 V^3}{S^2 c}
                         \qquad\text{at }x_* .
\]
Since \(\Phi(x_*)>0\), we have \(S(x_*)\ge e^{AV(x_*)-1}\).
Thus \(V\ge1\) and \(c^{-1}\le C\tr_T\Xi\) allow the term
\(Cb^2V^3/(S^2c)\) to be absorbed into the inverse trace
for a large fixed \(A\). For the real diffusion term,
\(W_aV=W_aU\) and \eqref{eq:uniform-dirichlet} bound the
parameter derivatives with the outer parameters fixed.
Taking \(\delta\) small in the order \eqref{eq:order}
absorbs \((\delta b^2/c)\sum_a|W_aV|^2\) into the inverse
trace. The upper bound for \(\delta\) may depend on \(H_0\),
but the remaining coefficient of \(\tr_T\Xi\) is bounded
below independently of \(H_0\).

\proofstep{An upper bound for the full determinant}
The estimate \((\tr_T\Xi)(x_*)+\beta'(x_*)\le C\) controls
the penalty by convexity,
\[
 \beta(x_*)\le\beta'(x_*)\bigl(U(x_*)-u_{\kappa,\tau}(x_*)\bigr)_+
             \le C .
\]
Consequently \(\det T(x_*)=\lambda F_\tau(x_*)e^{\beta(x_*)}\le C\).
Together with the inverse trace bound this yields \(S(x_*)\le C\),
hence \(\Phi(x_*)\le C\) independently of \(H_0\).
For \(x\in\mathcal D_E\), the inequality \(\Phi(x)\le\Phi(x_*)\)
and \(V(x)\le C(1+R(x))\) give the bound for \(\log^+S(x)\).
The definition \eqref{eq:lift}, \(\log F_\tau\ge-C(1+R)\)
and \eqref{eq:growth} now give the bound for \((\mathcal E_U)_+\).
\label{endproof:prop:loggrowth}
\end{proof}

\subsection{Mass near an exceptional component}

We first estimate the mass near \(D_i\) with \(\kappa,H_0\)
fixed. To record the order of the four inner limits in
\eqref{eq:order}, set
\[
 \mathscr I_{\kappa,H_0}(I)=
 \limsup_{\tau\downarrow0}\limsup_{\lambda\downarrow0}
 \limsup_{N\to\infty}\limsup_{\delta\downarrow0} I .
\]
For a signed integral \(I\), both \(\mathscr I_{\kappa,H_0}(I)\)
and \(\mathscr I_{H_0}(I)\) refer to the signed value of \(I\).
In \(o_\delta(1)\) all other parameters are held fixed.

Put \(\widetilde T=T^0+\cH U\).
For a form \(S\) with mixed row \(H_S\) we use
\(R_S=\dbar_X(\sum_j(H_S)_{\bar j}d\bar z^j)\) on the
resolution and on \(\cX\), in the respective fiber coordinates.

The torsion term in \eqref{eq:polar} involves two alternating
derivatives. In dimension \(n\ge3\), descent of their classes
will give a vanishing intersection on \(D_{i,t}\).

\begin{lemma}[The class of the mixed row]\label{lem:torsionclass}
\auxbookmark{3}{Lemma}{The class of the mixed row}
Let \(T^0,J,\widetilde T\) be the forms on the resolution
with data \eqref{eq:problem-data}.
Then
\begin{assertions}
\item \(R_{\widetilde T}=R_{T^0}=(\eps+\kappa)\mu^*R_\Omega\)
and \(R_J=\mu^*R_\Omega\). The form \(R_\Omega\) is closed on
each fiber and its pullback class descends through \(r_t\),
\item if \(n\ge3\), for \(S,S'\in\{T^0,J\}\) and
\(D_{i,t}=D_i|_{W_t}\) one has
\begin{equation}\label{eq:tor-ortho}
 \int_{D_{i,t}} R_S\wedge\overline{R_{S'}}\wedge P^{n-3}=0 .
\end{equation}
For \(n\le2\) every polarized torsion term with a
\(Q_{i,\tau}\) factor vanishes.
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:torsionclass}{Lemma}{4}
The vanishing in \eqref{eq:tor-ortho} requires descent of
the cohomology class. The mixed row itself is defined using
a local lift of the base direction.

\proofstep{A closed form on the original fiber}
Changing a holomorphic lift adds to the row a contraction
of the vertical form by a holomorphic vertical field.
Its \(\dbar_X\) vanishes by vertical closedness. Thus \(R_\Omega\)
is intrinsic. For the row \(H\) and vertical block \(P_\Omega\)
of \(\Omega\), \eqref{eq:compatibility} gives
\[
 \partial_i(\partial_{\bar k}H_{\bar j}
                 -\partial_{\bar j}H_{\bar k})
 =D(\partial_{\bar k}(P_\Omega)_{i\bar j}
                 -\partial_{\bar j}(P_\Omega)_{i\bar k})=0 .
\]
Hence \(d_X R_\Omega=0\). Under \(\mu\) the additional
row from differentiating \(\mu\) in \(t\) has the same
vanishing \(\dbar_X\), since \(\mu\) is holomorphic.
Closed curvature forms, pure base entries and \(\cH\) of
a function have zero \(R\). The coefficients \(c_i(\alpha)\)
are constant along \(W_t\), so \eqref{eq:TP} and
\eqref{eq:problem-data} give both identities in \textup{(i)}.

\proofstep{The exceptional intersection}
For \(a=[R_\Omega]\in H^{0,2}(X_t)\), complexification gives
\(c_i(a)=c_i(\pi_t a)=0\). Thus \eqref{eq:class-id} reads
\[
 \mu_t^*a=r_t^*\mathsf T_t a .
\]
The conjugate class and \([P]\) also come from \(Y_t\).
Since \(\dim r_t(D_{i,t})\le n-2\), the pushforward of
the fundamental cycle of \(D_{i,t}\) is zero in degree
\(2n-2\). The projection formula gives \eqref{eq:tor-ortho}.
For \(n=2\) both slots of the torsion expression must
supply a mixed derivative, and \(R_{Q_{i,\tau}}=0\).
For \(n=1\) Lemma~\ref{lem:cofactor} gives zero.
\label{endproof:lem:torsionclass}
\end{proof}

Polarization uses the compatibility of \(\widetilde T\),
whereas the positivity estimates use \(T\). We first check
that these two matrices can be interchanged under the integral
as \(\delta\) tends to zero.

\begin{lemma}[Replacing the diffused matrix in a mixed integral]\label{lem:replace}
\auxbookmark{3}{Lemma}{Replacing the diffused matrix in a mixed integral}
In a full polarized determinant integral on a compact chart
suppose that
\begin{assumptions}
\item some factors are \(T\) or \(\widetilde T\),
\item the other factors have uniformly bounded vertical blocks
as \(\delta\downarrow0\) with all other parameters fixed, and
the scalar multiplier is bounded and compactly supported.
\end{assumptions}
Then
\begin{assertions}
\item replacing \(T\) by \(\widetilde T\), or conversely,
changes the integral by \(o_\delta(1)\),
\item the change is \(o_\delta(1)\) also for factors in
\(\{J,T^0,Q_{i,\tau},\cH(U^2),\cH(U\phi)\}\), with \(\phi\)
smooth and independent of \(\delta\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:replace}{Lemma}{4}
The difference
\(T-\widetilde T=\delta\Delta_{\mathscr M}U\,\ii\,dt\wedge d\bar t\)
has only a base entry. Multilinearity kills every term
with two such entries. A term with one contains only vertical
blocks of the other factors, so its absolute integral is at most
\[
 C\delta\int_{\cK}|\Delta_{\mathscr M}U|=o_\delta(1)
\]
by Proposition~\ref{prop:paramL1} with all other parameters
fixed. Indeed, \(W_a^2U\le C\) by Proposition~\ref{prop:rightbound},
and for a cutoff \(\zeta_0\ge0\) equal to one on \(\cK\),
\[
 \int_{\cK}|W_a^2U|\le2C\int\zeta_0+
     \left|\int U(W_a^*)^2\zeta_0\right|\le C' .
\]
Here \(W_a^*\) is the transpose for the fixed smooth density.
For \(\cH(U^2)\) and \(\cH(U\phi)\), the vertical
product rule uses only \(U,\partial_XU,\ddc_XU\) and fixed
smooth data. These are bounded by the vertical trace and
gradient estimates. The remaining vertical blocks are smooth
at fixed \(\tau>0\).
\label{endproof:lem:replace}
\end{proof}

The next estimates concern a single factor of the regularized
density. Absolute values of signed forms of top degree denote
their total variation densities.

Fix a component \(D_i\). In the following estimates write
\[
 Q=Q_{i,\tau},\quad w_i=\frac{\tau}{a_i+\tau},\quad
 \ell=\log(a_i+\tau)-C_0\le-1,\quad d_\tau=|\log\tau|\ge1,\quad
 B_\ell=\ii\partial\ell\wedge\dbar\ell .
\]
Let \(V_k\) be a product of \(k\) vertical forms chosen among
\(P_\kappa,G,J_t\), with \(V_0=1\). For \(0\le j\le n\) write
\(\Lambda_j(A)=[A,T^j,J^{n-j}]\).

\begin{lemma}[Vertical mass of one regularized logarithm]\label{lem:one-log}
\auxbookmark{3}{Lemma}{Vertical mass of one regularized logarithm}
Fix \(\kappa,H_0\), restrict the parameters to a compact chart
and take \(U\) in the range of Proposition~\ref{prop:lowerbarrier}.
Then, for products \(V_k\) of \(k\) factors from
\(\{P_\kappa,G,J_t\}\),
\begin{assertions}
\item \(\int_{W_t}|\ell|V_n\le C_\kappa\) and
\(\int_{W_t}|Q_X\wedge V_{n-1}|\le C\),
\item \(\int_{W_t}B_{\ell,X}\wedge V_{n-1}\le C_\kappa d_\tau\)
and
\(\int_{W_t}|\ddc_X(\ell^2/2)\wedge V_{n-1}|
                       \le C_\kappa d_\tau\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:one-log}{Lemma}{4}
At fixed \(\kappa\), \eqref{eq:growth} and
\(U\le u_{\kappa,\tau}+a/N\) give bounded oscillation.
Since \(|\ell|\le C(1+R)\), Lemma~\ref{lem:bounded-log}
applies to \(V_n\) by the same replacement of \(G\) by
\(P_\kappa\) in its proof. Also \(Q_X\ge-C\omega\) by
Lemma~\ref{lem:Q}. Hence
\[
 \int_{W_t}|Q_X\wedge V_{n-1}|
 \le \int_{W_t}(\Theta_i'|_{W_t}+2C\omega)\wedge V_{n-1}
 \le C
\]
by closedness and cohomology. Finally
\[
 \ddc_X(\ell^2/2)=B_{\ell,X}+\ell(Q_X-\Theta'_i|_{W_t}).
\]
The left side integrates to zero against \(V_{n-1}\).
Since \(B_{\ell,X}\ge0\) and \(|\ell|\le C d_\tau\), the
identity bounds the mass of \(B_{\ell,X}\) and then the
total variation in \textup{(ii)}.
\label{endproof:lem:one-log}
\end{proof}

We next use the vertical estimates to bound the full polarized
determinants, keeping track of the dependence on \(d_\tau\)
in the term containing \(B_\ell\).

\begin{proposition}[Bounds for the polarized integrals]\label{prop:mixedintegrals}
\auxbookmark{3}{Proposition}{Bounds for the polarized integrals}
Fix \(\kappa,H_0\) and a nonnegative
\(\psi\in C_c^\infty(\Delta_{r_0}\times O)\).
Then, up to errors \(o_\delta(1)\), the following hold with
\(C=C_{\kappa,H_0,\psi}\) independent of \(\tau,\lambda,N\)
in the prescribed range.
\begin{assertions}
\item For \(0\le j\le n+1\),
\(\int\psi[T^j,J^{n+1-j}]\le C\).
\item For \(0\le j\le n\),
\[
    \int\psi|\Lambda_j(Q)|\le C,\qquad
    \int\psi\Lambda_j(B_\ell)\le C d_\tau .
\]
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:mixedintegrals}{Proposition}{4}
The horizontal entries of \(T\) need not have uniform
pointwise bounds. We use \eqref{eq:polar} to reduce the
integrals containing \(T\) to vertical integrals and a
smooth background term. Whenever \(\mathscr L^*\psi\)
occurs, we may use a larger cutoff on \(\supp\mathscr L^*\psi\).

\proofstep{Removing one factor at a time}
To reduce the number of factors depending on \(U\), we
replace \(T\) by \(\widetilde T\) using Lemma~\ref{lem:replace}.
For each replacement of \(\widetilde T\) by \(T^0\),
\eqref{eq:polar} expresses the contribution of
\(\widetilde T-T^0=\cH U\) as integrals of \(U\) against
vertical products or against two torsion forms and a vertical
product. The torsion forms are uniformly bounded since
\(R_{\widetilde T}=R_{T^0}\). Cohomology bounds the mass of
every vertical product, and \eqref{eq:growth} gives
\(|U|\le C_\kappa\). Iteration leaves only the integral
with factors \(T^0,J\), which proves \textup{(i)}.

\proofstep{One curvature factor}
For \(\Lambda_j(Q)\) we first need a bound for the signed
integral. Keeping \(Q\) fixed in \eqref{eq:polar} produces
no torsion from \(Q\), since \(Q\) is closed and independent
of the frame. Lemma~\ref{lem:one-log} and \(Q_X\ge-CJ_t\)
bound the absolute integrals of terms involving \(Q_X\).
Smooth factors of indefinite sign lie between \(-CJ\) and
\(CJ\). In the remaining background integral the term
\(w_i(1-w_i)\ii\xi_i\wedge\bar\xi_i\) has normal density
bounded by \(C\tau/(|z_1|^2+\tau)^2\) in a chart with
\(D_i=\{z_1=0\}\). Its integral against smooth forms is
uniformly bounded. To pass to absolute values, positivity
of \(T,J\) and Lemma~\ref{lem:Q} give
\[
          |\Lambda_j(Q)|\le\Lambda_j(Q+2Cw_iJ)
\]
and \textup{(i)} bounds the integral containing \(w_iJ\).

\proofstep{One logarithmic gradient}
For \(B_\ell\) the identity
\(\ddc(\ell^2/2)=B_\ell+\ell(Q-\Theta_i')\) supplies a
closed form to which \eqref{eq:polar} applies.
Its vertical pairings are \(O_\kappa(d_\tau)\) by
Lemma~\ref{lem:one-log}. In the smooth background integral
the normal contribution of \(B_\ell\) is bounded by a
constant times
\[
 \int_0^1\frac{r^3\,dr}{(r^2+\tau)^2}=O(d_\tau)
\]
and the contribution of \(\ell(Q-\Theta_i')\) is
\(O(d_\tau)\) since \(\|\ell\|_\infty\le C d_\tau\).
The absolute bound for \(\Lambda_j(Q)\) and \textup{(i)}
give \(\int\psi|\ell\,\Lambda_j(Q-\Theta_i')|\le C d_\tau\)
up to \(o_\delta(1)\). Subtraction gives the required estimate
for \(\int\psi\Lambda_j(B_\ell)\).
\label{endproof:prop:mixedintegrals}
\end{proof}

To localize near \(D_i\) we divide \(\ell^2\) by \(d_\tau^2\).
The resulting cutoff stays bounded below on \(\{a_i\le\sqrt\tau\}\),
while the integrals involving its derivatives tend to zero.

\begin{proposition}[Mass in a shrinking neighborhood]\label{prop:nearmass}
\auxbookmark{3}{Proposition}{Mass in a shrinking neighborhood}
Under the hypotheses of Proposition~\ref{prop:mixedintegrals}
put \(\phi=\ell^2/d_\tau^2\).
Then, with \(C=C_{\kappa,H_0,\psi}\) and \(0\le j\le n\)
in \textup{(i)} and \textup{(ii)},
\begin{assertions}
\item \(\int_{W_t}\phi V_n\le C_\kappa/d_\tau\), and
\[
 \int\psi|\Lambda_j(\ddc\phi)|+
 \int\psi\Lambda_j(\ii\partial\phi\wedge\dbar\phi)
                        \le C/d_\tau+o_\delta(1),
\]
\item \(\displaystyle
 \left|\int\psi\phi\,\Lambda_j(\cH U)\right|
                    \le C d_\tau^{-1/2}+o_\delta(1)\),
\item \(\mathscr I_{\kappa,H_0}
     \bigl(\int\psi\phi[T^j,J^{n+1-j}]\bigr)=0\)
for \(0\le j\le n+1\). In particular
\begin{equation}\label{eq:wvanish}
       \mathscr I_{\kappa,H_0}
         \Bigl(\int\psi w_i[J,T^n]\Bigr)=0 .
\end{equation}
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:nearmass}{Proposition}{4}
The cutoff \(\phi\) is large close to \(D_i\).
To show that the mass of \(\phi[T^j,J^{n+1-j}]\) tends to
zero, we remove one factor of \(T\) at a time. Integration
by parts then pairs the derivatives of \(\phi\) with those
of \(U\). We estimate both at positive \(\tau\).

\proofstep{The cutoff}
The bound \(|\ell|\le C d_\tau\) gives
\(\phi\le C|\ell|/d_\tau\), so Lemma~\ref{lem:one-log}
yields \(\int_{W_t}\phi V_n\le C_\kappa/d_\tau\).
For the derivatives of \(\phi\) we have
\[
 \ddc\phi=2d_\tau^{-2}(B_\ell+\ell\ddc\ell),\qquad
 \ii\partial\phi\wedge\dbar\phi=4\ell^2 d_\tau^{-4}B_\ell .
\]
Proposition~\ref{prop:mixedintegrals} applied to these two
expressions gives the other bounds in \textup{(i)}.

\proofstep{A gradient of the solution}
To estimate the cross terms in \(\cH(U\phi)\), we need
a uniform integral bound for the Hermitian square \(B_U\)
of \(\partial_{D,z}U\) in \eqref{eq:linear}. The identity
\(\cH(U^2)=2U\cH U+2B_U\) expresses \(B_U\) in terms
of \(\cH(U^2)\) and \(U(\widetilde T-T^0)\).
Applying \eqref{eq:polar} to \(U^2\) and using
Lemma~\ref{lem:replace}, Proposition~\ref{prop:mixedintegrals}
and \(|U|\le C_\kappa\), we obtain
\(\int\psi\Lambda_j(B_U)\le C+o_\delta(1)\).

For \(U\phi\), the vertical and torsion terms on the right
of \eqref{eq:polar} are \(O_{\kappa,H_0,\psi}(d_\tau^{-1})\)
by \textup{(i)}. The contribution of \(U\ddc\phi\) on the
left is \(O_{\kappa,H_0,\psi}(d_\tau^{-1})+o_\delta(1)\).
Cauchy--Schwarz in the positive cofactor matrix of \(\Lambda_j\)
bounds the absolute integral of the cross terms by
\[
 2\left(\int\psi\Lambda_j(B_U)\right)^{1/2}
   \left(\int\psi\Lambda_j(\ii\partial\phi\wedge\dbar\phi)\right)^{1/2}.
\]
The product is \(O_{\kappa,H_0,\psi}(d_\tau^{-1/2})+o_\delta(1)\).
The remaining term is \(\phi\cH U\), which proves \textup{(ii)}.

\proofstep{Induction on the number of solution factors}
We prove \(\mathscr I_{\kappa,H_0}(I_j)=0\) by induction
for \(I_j=\int\psi\phi[T^j,J^{n+1-j}]\).
For \(j=0\) the smooth density \([J^{n+1}]\) is bounded
by a fixed volume density, so \textup{(i)} gives
\(I_0=O(d_\tau^{-1})\). For \(1\le j\le n+1\),
Lemma~\ref{lem:replace} and \(T^0\le CJ\) give
\[
 0\le I_j\le C I_{j-1}
       +\left|\int\psi\phi\,\Lambda_{j-1}(\cH U)\right|
       +o_\delta(1).
\]
By \textup{(ii)}, the middle integral tends to zero in the
order defining \(\mathscr I_{\kappa,H_0}\). Induction gives
\(\mathscr I_{\kappa,H_0}(I_j)=0\).
On \(\{a_i\le\sqrt\tau\}\) we have \(w_i\le C\phi\), while
on \(\{a_i>\sqrt\tau\}\) we have \(w_i\le\sqrt\tau\).
The bound for \(I_n\) and
Proposition~\ref{prop:mixedintegrals}\textup{(i)} now give
\eqref{eq:wvanish}.
\label{endproof:prop:nearmass}
\end{proof}

\subsection{The limit as the vertical perturbation tends to zero}

The factor \(U\) in the polarized formula may grow like
\(\kappa^{-1+\eta_0}\). We need a factor of order \(\kappa\)
in the measure against which it is integrated. For the fixed
component \(D_i\) we use two families of signed vertical
measures given by
\[
 \begin{aligned}
 \nu_j&=Q_X\wedge G^j\wedge P_\kappa^{n-1-j}
                    &&(0\le j\le n-1),\\
 \nu'_j&=Q_X\wedge R_{T^0}\wedge\overline{R_{T^0}}
                 \wedge G^j\wedge P_\kappa^{n-3-j}
                    &&(0\le j\le n-3).
 \end{aligned}
\]
The measures \(\nu_j'\) occur only for \(n\ge3\).
We use \(Q=Q_{i,\tau}\) and \(Q_X=Q|_{W_t}\).

\begin{lemma}[Total variation of the vertical measures]\label{lem:signedmass}
\auxbookmark{3}{Lemma}{Total variation of the vertical measures}
For \(\nu\) any of the measures \(\nu_j,\nu_j'\), let
\(\nu^-\) be its negative part. Fix \(H_0\) and a nonnegative
\(\psi\in C_c^\infty(\Delta_{r_0}\times O)\). Then
\begin{assertions}
\item \(\big|\int_{W_t}\nu\big|\le C\kappa\) uniformly for
\((t,M)\) in compact subsets of \(\Delta_{r_0}\times O\),
\item \(\mathscr I_{\kappa,H_0}\bigl(\int\psi\,d\nu^-\,dm\bigr)=0\)
for every fixed \(\kappa\), and
\[
  \mathscr I_{\kappa,H_0}
       \Bigl(\int\psi\,d|\nu|\,dm\Bigr)\le C_\psi\kappa .
\]
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:signedmass}{Lemma}{4}
To bound \(\int U\,d\nu\) in \eqref{eq:polar}, we need
control of the total variation of \(\nu\) in addition to
its signed mass. The identity
\(|\nu|=\nu+2\nu^-\) separates the cohomological estimate
from the estimate near \(D_i\).

\proofstep{The constant term in the intersection number}
The signed mass depends only on cohomology, since all
factors of \(\nu_j,\nu'_j\) are vertically closed.
We may therefore replace \(G\) by \(P_\kappa\) and \(Q_X\)
by \(2\pi[D_{i,t}]\). For \(\nu_j\) the resulting intersection
is \(O(\kappa)\) by Proposition~\ref{prop:Emetric}.
For \(\nu'_j\) the constant term in \(\kappa\) vanishes by
\eqref{eq:tor-ortho}. The remaining coefficients are bounded
on compact subsets of the parameter chart.

\proofstep{The negative parts}
To bound \(\nu^-\) we use \(Q_X\ge-Cw_iJ_t\).
The factors wedged with \(Q_X\) pair nonnegatively with
positive \((1,1)\)-forms. For \(\nu'_j\) this follows
from the square of the \((0,2)\)-form \(R_{T^0}\).
Replacing \(Q_X\) by \(Cw_iJ_t\) thus gives an upper bound
for \(\nu^-\). At fixed \(\kappa\), the inequality
\(w_i\le C\phi+C\sqrt\tau\) and
Proposition~\ref{prop:nearmass}\textup{(i)} imply
\(\mathscr I_{\kappa,H_0}(\int\psi\,d\nu^-\,dm)=0\).
Combining this with \textup{(i)} gives the total variation bound.
\label{endproof:lem:signedmass}
\end{proof}

The total variation bound offsets the growth of \(U\) in
\eqref{eq:polar}. This leaves a determinant involving only the
background, which we can estimate on \(D_i\) itself.

\begin{proposition}[The curvature of one exceptional component]\label{prop:exception}
\auxbookmark{3}{Proposition}{The curvature of one exceptional component}
Fix \(H_0\ge0\), \(Q=Q_{i,\tau}\) and a nonnegative test
\(\psi\in C_c^\infty(\Delta_{r_0}\times O)\). Then
\begin{assertions}
\item with \(C\) independent of \(\kappa\),
\begin{equation}\label{eq:Qdiff}
 \mathscr I_{\kappa,H_0}
  \left(\left|\int\psi\bigl([Q,T^n]-[Q,(T^0)^n]\bigr)\right|\right)
                                      \le C\kappa^{\eta_0},
\end{equation}
\item the background has the one-sided estimate
\(\limsup_{\tau\downarrow0}\int\psi[Q,(T^0)^n]
                         \le C_{H_0,\psi}\kappa\),
\item \(\mathscr I_{H_0}\bigl(\int\psi g Q(v,\bar v)_+\bigr)=0\).
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:exception}{Proposition}{4}
To estimate \(gQ(v,\bar v)_+\), we compare \([Q,T^n]\)
with the smooth background term \([Q,(T^0)^n]\).
The difference requires an absolute bound because it contains
\(U\). For the background an upper bound suffices, and
restriction to \(D_i\) gives it by the determinant formula.

\proofstep{The difference of the determinants}
Lemma~\ref{lem:replace} reduces the difference in
\eqref{eq:Qdiff} to a sum with one factor
\(\widetilde T-T^0=\cH U\) in each summand.
The other factors are \(Q\) and \(n-1\) copies of
\(\widetilde T\) or \(T^0\). Since \(R_Q=0\) and
\(R_{\widetilde T}=R_{T^0}\), the two terms on the right
of \eqref{eq:polar} are integrals of \(U\) against the
measures \(\nu_j,\nu_j'\) of Lemma~\ref{lem:signedmass},
up to fixed numerical factors. The multipliers \(\psi\)
and \(\mathscr L^*\psi\) have compact support. The total
variation bound and \eqref{eq:growth} give, in the order
of limits in \(\mathscr I_{\kappa,H_0}\), an error at most
\[
       C(1+\kappa^{-1+\eta_0})\,\kappa\le C'\kappa^{\eta_0}.
\]
The limit of the negative parts was taken at fixed \(\kappa\).
The signed intersections are \(O(\kappa)\) uniformly as
\(\kappa\downarrow0\).

\proofstep{The background restricted to the divisor}
For the background term, convergence of \(Q_{i,\tau}\) to
\(2\pi[D_i]\) reduces \textup{(ii)} to an upper bound on
\(D_i\), up to a fixed positive factor. Relative normal
crossings give a bounded local lift of the base direction
tangent to \(D_i\). In the induced splitting of \(TD_i\),
write \(G_D=P_\kappa|_{D_{i,t}}\) for the vertical block
of \(T^0|_{D_i}\). The determinant satisfies
\[
 \det\begin{pmatrix}h_D&H_D\\H_D^*&G_D\end{pmatrix}
     = h_D\det G_D-H_D\operatorname{adj}(G_D)H_D^*
     \le C_{H_0}\det G_D .
\]
By Proposition~\ref{prop:Emetric}, the integral of
\(C_{H_0}\det G_D\) over \(D_i\) against \(\psi\) is
\(O_{H_0,\psi}(\kappa)\), as required in \textup{(ii)}.

\proofstep{The positive part on the horizontal lift}
To pass from a signed determinant to the positive part of
\(Q(v,\bar v)\), let \(B_i=Q+Cw_iJ\ge0\) as in
Lemma~\ref{lem:Q}. The \(T\)-orthogonal splitting gives
\[
 gQ(v,\bar v)_+\le g B_i(v,\bar v)
       \le\det T\,\tr_T B_i=(n+1)[B_i,T^n].
\]
For each fixed \(\kappa\), the contribution of \(w_iJ\)
vanishes by \eqref{eq:wvanish}. Parts \textup{(i)} and
\textup{(ii)} bound the remaining integral by
\(C\kappa^{\eta_0}+C_{H_0,\psi}\kappa\) after applying
\(\mathscr I_{\kappa,H_0}\). Letting \(\kappa\downarrow0\)
proves \textup{(iii)}.
\label{endproof:prop:exception}
\end{proof}

The exponents \(d_i\) are smooth positive functions of the
base and frame. The tests \(\psi d_i\) are admissible in
Proposition~\ref{prop:exception}. This is the componentwise
form of the curvature estimate used in \eqref{eq:exceptional}.

\subsection{The outer cutoff and convergence of the potentials}

With the exceptional curvature term under control, we can
use \eqref{eq:entropy} to estimate the mass of positive entropy
level sets. To recover the integral of the entropy we first
control the contribution from large values of \(R\).

Write \(K_{\rm out}=\supp d\zeta\), where \(\zeta,\chi\)
are the fixed functions in Section~\ref{subsec:data}.
For each \(K\subset\Delta_{r_0}\times O\) the notation
\(\int_{\Pi^{-1}(K)}g\,h\) includes the measure \(dm\)
of \eqref{eq:haar}.

\begin{lemma}[Uniform integrability away from high logarithmic levels]\label{lem:entropytail}
\auxbookmark{3}{Lemma}{Uniform integrability away from high logarithmic levels}
Fix a compact set \(K\Subset\Delta_{r_0}\times O\). Suppose that
\begin{assumptions}
\item \eqref{eq:growth} holds with \(0<\gamma<1/2\),
\item the constants in \eqref{eq:growth} and
\eqref{eq:entropygrowth} are independent of \(H_0\).
\end{assumptions}
Then for \(0<s<1\), \(L\ge1\), with constants independent of \(H_0\),
\begin{assertions}
\item \(\mathscr I_{H_0}
  \bigl(\int_{\Pi^{-1}(K)}g(\mathcal E_U)_+\bigr)\le C_K\)
and
\[
 \mathscr I_{H_0}
 \left(\int_{\Pi^{-1}(K)\cap\{R>2L\}}g(\mathcal E_U)_+\right)
                               \le C_K L^{2\gamma-1},
\]
\item for every \((t,M)\in K\), on the entire fiber \(W_t\)
\[
 \begin{aligned}
 \int_{W_t}(\mathcal E_U)_+\,d\mu_U
  \le{}&Cs+C(1+L)\int_{\{\mathcal E_U>s\}\cap W_t}d\mu_U\\
       &+C_\gamma(\kappa^{\eta_0}+L^{2\gamma-1})
 \end{aligned}
\]
in the parameter range of \eqref{eq:growth} and
\eqref{eq:entropygrowth}. If \(\osc_{W_t}U\) is uniformly
bounded, one may replace \(C_\gamma(\kappa^{\eta_0}+L^{2\gamma-1})\)
by \(C(\kappa+L^{-1})\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:entropytail}{Lemma}{4}
For the vertical estimates a fixed constant may be
subtracted from \(U\) to make it nonpositive, since
\(U\le u_{\kappa,\tau}+a/N\) and the fiber solutions are
uniformly bounded. In the order \eqref{eq:order} we may
assume \(a/N\le1\). This shift leaves \(G\) unchanged.
By \eqref{eq:growth}, Proposition~\ref{prop:Emetric}\textup{(iii)}
and Theorem~\ref{thm:log} with \(A_\kappa=\kappa^{-1+\eta_0}\),
\[
 \int_{\{R>2L\}}(\mathcal E_U)_+\,d\mu_U
 \le C\int_{\{R>2L\}}R\,G^n
 \le C_\gamma(\kappa^{\eta_0}+L^{2\gamma-1}),
\]
where \eqref{eq:entropygrowth} is applied to the original \(U\).
For bounded oscillation Lemma~\ref{lem:bounded-log} gives
the alternative bound. On \(\{R\le2L\}\) the integrand is
at most \(s+C(1+L)\mathbf1_{\{\mathcal E_U>s\}}\).
The mass \(\int_{W_t}P_\kappa^n/n!\) is uniformly bounded,
giving \textup{(ii)}. Integration over \(K\) and
\eqref{eq:order} give the tail in \textup{(i)} and, with
\(L=1\), the total bound.
\label{endproof:lem:entropytail}
\end{proof}

We choose the first test to detect the mass on
\(K_{\rm out}\). In the second test all terms involving derivatives
of the cutoff are supported in \(K_{\rm out}\).

\begin{proposition}[Estimates on the support of the cutoff derivative]\label{prop:outer}
\auxbookmark{3}{Proposition}{Estimates on the support of the cutoff derivative}
For the data of \eqref{eq:problem-data} suppose that
\begin{assumptions}
\item \(H_0\ge1\), \(0<s<1\) and \(L\ge1\),
\item \(\chi\ge1\) near \(K_{\rm out}\).
\end{assumptions}
Then, in the order of limits in \eqref{eq:order}, with
constants independent of \(s,L,H_0\),
\begin{assertions}
\item \(\displaystyle
 \mathscr I_{H_0}\left(
 \int_{\Pi^{-1}(K_{\rm out})}g\mathbf1_{\{\mathcal E_U>s\}}
                         \right)\le C/H_0\),
\item for \(K=K_{\rm out}\) and for \(K=B'\),
\[
 \mathscr I_{H_0}\left(\int_{\Pi^{-1}(K)}g(\mathcal E_U)_+\right)
       \le C\bigl(s+(1+L)/H_0+L^{2\gamma-1}\bigr).
\]
\item If the oscillation of \(U\) on each fiber over
\(K_{\rm out}\) is bounded uniformly in all parameters,
including \(H_0\), one may replace \(L^{2\gamma-1}\)
by \(L^{-1}\) in \textup{(ii)}.
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:outer}{Proposition}{4}
The height \(H_0\) controls the mass above the entropy level
\(s\) on the support of \(d\zeta\). A second test transfers
the resulting integral estimate to the region where \(\chi\)
vanishes.

\proofstep{The outer test}
For each fixed nonnegative test \(\psi\), the sum of the costs
on the right of \eqref{eq:entropy} tends to zero in the order
\eqref{eq:order}. Indeed the \(\sqrt\delta\) and \(1/N\)
errors disappear successively for fixed \(s\). The integral
of \(\lambda F_\tau\) tends to zero with \(\lambda\). Finally
\[
       Q_\tau(v,\bar v)_+\le
                       \sum_i d_i Q_{i,\tau}(v,\bar v)_+ ,
\]
so Proposition~\ref{prop:exception}\textup{(iii)} with the
fixed tests \(\psi d_i\) controls the exceptional terms.
For a nonnegative test \(\psi_{\rm out}\in
C_c^\infty(\Delta_{r_0}\times O)\) with \(\psi_{\rm out}\ge1\)
near \(K_{\rm out}\), the bound
\(\chi\ge1\) near \(K_{\rm out}\) gives
\[
 \begin{aligned}
 H_0\mathscr I_{H_0}\left(
     \int_{\Pi^{-1}(K_{\rm out})}g\mathbf1_{\{\mathcal E_U>s\}}
                             \right)
 &\le\mathscr I_{H_0}\left(
       \int g(\mathcal E_U)_+|\mathscr L^*\psi_{\rm out}|\right)
 \le C .
 \end{aligned}
\]
The last estimate is Lemma~\ref{lem:entropytail}\textup{(i)}.
Integration of part~\textup{(ii)} of that lemma over
\(K_{\rm out}\) now gives the required outer bound, including
the improved rate when the oscillations are bounded.

\proofstep{The inner test}
For \(\psi_{\rm in}=(r_0^2-|t|^2)\zeta\) we have
\[
 \mathscr L^*\psi_{\rm in}=-\zeta+b_{\rm in},\qquad
 \supp b_{\rm in}\subset K_{\rm out},\qquad
 \|b_{\rm in}\|_\infty\le C ,
\]
because \(\mathscr L^*(r_0^2-|t|^2)=-1\) and all other
terms contain derivatives of \(\zeta\). Dropping the nonnegative
height term in \eqref{eq:entropy} and using \(\zeta=1\) on
\(B'\) gives
\[
 \mathscr I_{H_0}\left(
   \int_{\Pi^{-1}(B')}g(\mathcal E_U-s/2)_+\right)
 \le C\mathscr I_{H_0}\left(
   \int_{\Pi^{-1}(K_{\rm out})}g(\mathcal E_U)_+\right).
\]
The mass on each complete fiber is \(\mathcal V_\kappa\le C\).
The cost of restoring \((\mathcal E_U)_+\) on the left is
therefore at most \(Cs\), proving both remaining assertions.
\label{endproof:prop:outer}
\end{proof}

To pass from the entropy bound to an estimate for \(U-u\),
we compare the exponential densities on whole fibers before
taking logarithms off the exceptional locus.

\begin{lemma}[Comparison of the two volume densities]\label{lem:mass-to-u}
\auxbookmark{3}{Lemma}{Comparison of the two volume densities}
Let \(u=u_{\kappa,\tau}\) be the fiberwise solution in
Section~\ref{subsec:data} and \(d\mu_\tau=F_\tau\,dV_z\)
as in \eqref{eq:smoothing}. Then
\begin{assertions}
\item on each complete fiber
\(\int_{W_t}d\mu_U=\int_{W_t}e^u\,d\mu_\tau\), and
\[
 \begin{aligned}
 \int_{\Pi^{-1}(B')}|e^u-e^U|\,d\mu_\tau\,dm
 &\le\int_{\Pi^{-1}(B')}g(\mathcal E_U)_+\\
 &\quad+2(e^{a/N}-1)\int_{\Pi^{-1}(B')}e^u\,d\mu_\tau\,dm ,
 \end{aligned}
\]
\item on every compact \(K'\subset\mathscr D^\circ\),
\(\displaystyle\limsup_{H_0\to\infty}
 \mathscr I_{H_0}(\|U-u_{\kappa,\tau}\|_{L^1(K')})=0\).
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:mass-to-u}{Lemma}{4}
The positive part of the entropy measures only one side
of a density difference. Equality of the total masses
supplies the other side before localization.

\proofstep{Comparison on complete fibers}
Both vertical forms are cohomologous to \(P_\kappa\), so
Stokes' theorem and the equation for \(u\) give
\(\int_{W_t}d\mu_U=\int_{W_t}e^u\,d\mu_\tau\).
For \(x=g\) and \(y=e^U F_\tau\) one has
\(x-y\le x(\log(x/y))_+\). On \(W_t\) this yields
\[
 \begin{aligned}
 \int |e^u-e^U|\,d\mu_\tau
 &=\int (x-y)\,dV_z+2\int(e^U-e^u)_+\,d\mu_\tau\\
 &\le\int(\mathcal E_U)_+\,d\mu_U+
                 2(e^{a/N}-1)\int e^u\,d\mu_\tau ,
 \end{aligned}
\]
using \(U-u\le a/N\). Integration over \(B'\) gives
\textup{(i)}.

\proofstep{Logarithms on the common isomorphism locus}
The last error tends to zero in the \(N\)-limit with
\(\lambda,\tau,\kappa,H_0\) fixed. In
Proposition~\ref{prop:outer}\textup{(ii)}, \(L=\sqrt{H_0}\)
gives a bound \(Cs\) after \(H_0\to\infty\), since
\(2\gamma-1<0\). Now \(s\downarrow0\) gives convergence
of the densities in \textup{(i)} in the stated order.
On \(K'\), the divisor weight \(R\) is bounded and \(d\mu_\tau\)
dominates a fixed smooth positive density. By \eqref{eq:growth}
and the uniform bound for \(u\), both \(e^U\) and \(e^u\)
are bounded below by \(c_{K'}>0\). Thus
\(|U-u|\le c_{K'}^{-1}|e^U-e^u|\) on \(K'\), proving \textup{(ii)}.
\label{endproof:lem:mass-to-u}
\end{proof}

For the limit \(\tau\downarrow0\) recall that
\(\mathcal V_\kappa=\int_{W_t}P_\kappa^n/n!\). The fiber equation
makes \(d\pi_\tau=\mathcal V_\kappa^{-1} e^{u_{\kappa,\tau}}d\mu_\tau\)
a probability measure on \(W_t\).

\begin{proposition}[Removal of the density regularization]\label{prop:taulimit}
\auxbookmark{3}{Proposition}{Removal of the density regularization}
Fix \(\kappa>0\) and let \(0<\tau'<\tau\). Write
\(u'=u_{\kappa,\tau'}\) and \(u=u_{\kappa,\tau}\).
Then
\begin{assertions}
\item \(u'\ge u\), and with the density norm taken relative
to a fixed smooth positive fiber volume,
\[
 \int_{W_t}(u'-u)\,d\pi_\tau
    \le \mathcal V_\kappa^{-1}\int_{W_t}e^{u'}(d\mu_\tau-d\mu_{\tau'})
                         \le C\|F_\tau-F_{\tau'}\|_\infty ,
\]
\item \(u_{\kappa,\tau}\) converges uniformly on \(\Pi^{-1}(K)\)
for each compact \(K\subset\Delta_{r_0}\times O\)
to a continuous function \(u_\kappa\) satisfying
\((P_\kappa+\ddc_X u_\kappa)^n/n!=e^{u_\kappa}d\mu_0\).
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:taulimit}{Proposition}{4}
For fixed \(\kappa>0\) the positive background can absorb the
change of density even where \(d\mu_0\) vanishes.

\proofstep{Monotonicity and the integral bound}
If \(u-u'\) attained a positive maximum at \(x_0\in W_t\),
then \(\ddc_X u(x_0)\le\ddc_X u'(x_0)\). The two equations
and \(d\mu_{\tau'}\le d\mu_\tau\) would give
\[
 e^u d\mu_\tau\le e^{u'}d\mu_{\tau'}<e^u d\mu_\tau
 \qquad\text{at }x_0 .
\]
Thus \(u'\ge u\). The inequality
\((u'-u)e^u\le e^{u'}-e^u\) and equality of the masses give
\[
 \mathcal V_\kappa\int (u'-u)d\pi_\tau
 \le\int(e^{u'}-e^u)d\mu_\tau
 =\int e^{u'}(d\mu_\tau-d\mu_{\tau'}).
\]
Proposition~\ref{prop:extendeddata} now gives \textup{(i)}.

\proofstep{A uniform comparison on a compact parameter set}
For the reference density \(\nu_t\) in the proof of
Proposition~\ref{prop:extendeddata}, take \(c_\kappa>0\) with
\(P_\kappa^n/n!\ge c_\kappa\nu_t\) over \(K\). Put
\[
 h=\sup_{\Pi^{-1}(K)}\frac{d\mu_\tau-d\mu_{\tau'}}{\nu_t},
 \qquad a=(e^C h/c_\kappa)^{1/n},\qquad
 w=(1-a)u'-(C+2n)a ,
\]
where \(|u'|\le C\). The exponents \(d_j\) vary in a compact
subinterval of \((0,\infty)\) by Lemma~\ref{lem:Q}. Hence
\eqref{eq:smoothing} gives \(h\to0\) uniformly for
\(0<\tau'<\tau\downarrow0\). For \(0\le a<1/2\) we have
\(w-u'\le-2na\le n\log(1-a)\). Positivity of the mixed
powers then gives
\[
 \begin{aligned}
 (P_\kappa+\ddc_X w)^n/n!
 &\ge (1-a)^n e^{u'}d\mu_{\tau'}+a^nP_\kappa^n/n!\\
 &\ge e^w d\mu_{\tau'}+e^C h\nu_t
 \ge e^w d\mu_\tau .
 \end{aligned}
\]
A positive maximum of \(w-u\) is impossible by the same
comparison of Hessians. Thus
\(0\le u'-u\le u'-w\le(2C+2n)a\). This proves uniform
convergence on \(\Pi^{-1}(K)\), and the limit is continuous.
Continuity of the Bedford--Taylor products under local uniform
convergence on each fiber gives the equation in \textup{(ii)}.
\label{endproof:prop:taulimit}
\end{proof}

It remains to remove \(\kappa J_t\) from the background.
A small multiple of the logarithmic potential of \(E\)
compensates for the loss of strict positivity in this step.

\begin{lemma}[A subsolution in the limiting class]\label{lem:kap-sub}
\auxbookmark{3}{Lemma}{A subsolution in the limiting class}
Let \(u_\kappa\) be as in Proposition~\ref{prop:taulimit}.
Suppose that
\begin{assumptions}
\item \(\rho_E=-l_0R\) and \(P+\ddc_X\rho_E\ge c'\omega\)
as currents for some \(c'>0\),
\item \(a=C_1\kappa<1/2\) with \(C_1\) large enough that
\(ac'\omega\ge(1-a)\kappa J_t\).
\end{assumptions}
Then for \(C_2\ge2n+\sup(\rho_E-u_\kappa)\) one has
\begin{assertions}
\item \(\widetilde u=(1-a)u_\kappa+a\rho_E-C_2a\)
belongs to \(\PSH(W_t,P)\),
\item its non-pluripolar Monge--Amp\`ere measure satisfies
\[
 \frac{1}{n!}\MA_P(\widetilde u)
       \ge (1-a)^n e^{u_\kappa}\,d\mu_0
       \ge e^{\widetilde u}\,d\mu_0 .
\]
\end{assertions}
\end{lemma}

\begin{proof}
\proofanchor{lem:kap-sub}{Lemma}{4}
The choice of \(a\) gives the current inequality
\[
 \begin{aligned}
 P+\ddc_X\widetilde u
 &=(1-a)(P_\kappa+\ddc_Xu_\kappa)
       +a(P+\ddc_X\rho_E)-(1-a)\kappa J_t\\
 &\ge (1-a)(P_\kappa+\ddc_Xu_\kappa)\ge0 .
 \end{aligned}
\]
Off \(E\), positivity of Bedford--Taylor products and the
equation for \(u_\kappa\) give the first measure inequality.
It extends over \(E\) since \(d\mu_0(E)=0\).
Finally \(\widetilde u-u_\kappa\le-2na\le n\log(1-a)\)
for \(0<a<1/2\), giving the second inequality.
\label{endproof:lem:kap-sub}
\end{proof}

The subsolution gives a quantitative comparison with the
decreasing limit of \(u_\kappa\). On compact sets disjoint
from \(E\) this comparison gives uniform convergence also in
the base and frame variables.

\begin{proposition}[Removal of the vertical perturbation]\label{prop:kappalimit}
\auxbookmark{3}{Proposition}{Removal of the vertical perturbation}
For \(u_\kappa\) as in Proposition~\ref{prop:taulimit}, put
\(\rho_E=-l_0 R\) with \(l_0\) as in \eqref{eq:Ecurv}.
Then
\begin{assertions}
\item \(u_\kappa\) decreases as \(\kappa\downarrow0\)
to a bounded Bedford--Taylor solution \(u_0\) of
\eqref{eq:resolved-equation},
\item for \(a=C_1\kappa<1/2\), with suitable fixed \(C_1,C_2>0\),
\[
 (1-a)u_\kappa+a\rho_E-C_2a\le u_0\le u_\kappa,
 \qquad 0\le u_\kappa-u_0\le C\kappa(1+R)
                                      \quad\text{on }W_t\setminus\supp E ,
\]
\item \(u_0\) is jointly continuous on
\(\Pi^{-1}(\Delta_{r_0}\times O)\setminus(\supp E\times O)\),
and \(u_0=v_{\rm fib}\) on \(\mathscr D^\circ\).
\end{assertions}
\end{proposition}

\begin{proof}
\proofanchor{prop:kappalimit}{Proposition}{4}
The perturbation of the vertical form gives a decreasing family
of solutions. A single potential with logarithmic poles will
control its rate of convergence off the exceptional locus.

\proofstep{A decreasing sequence in local potentials}
If \(0<\kappa'<\kappa\), then \(P_{\kappa'}\le P_\kappa\).
For fixed \(\tau>0\) the maximum principle applied to
\(u_{\kappa',\tau}-u_{\kappa,\tau}\) gives
\(u_{\kappa',\tau}\le u_{\kappa,\tau}\). By
Propositions~\ref{prop:taulimit} and~\ref{prop:extendeddata},
the same ordering holds after \(\tau\downarrow0\), and
the limit \(u_0\) as \(\kappa\downarrow0\) is bounded.
In a fiber coordinate ball let \(p,j\) be local potentials of
\(P,J_t\), with \(j\ge0\) on a smaller ball. The bounded
plurisubharmonic functions \(p+\kappa j+u_\kappa\) decrease
to \(p+u_0\). Bedford--Taylor monotone convergence on the
left of the equation and dominated convergence on the right
give \eqref{eq:resolved-equation}.

\proofstep{Comparison with the logarithmic potential}
By \eqref{eq:Ecurv},
\[
 P+\ddc_X\rho_E=P-l_0\Theta_E|_{W_t}+2\pi l_0[E|_{W_t}]
                         \ge c_2\omega
\]
for some \(c_2>0\). The uniform bounds for \(J_t\) and
\(u_\kappa\), together with \(\rho_E\le0\), allow the constants
\(C_1,C_2\) of Lemma~\ref{lem:kap-sub} to be chosen uniformly.
For \(\widetilde u=(1-a)u_\kappa+a\rho_E-C_2a\), comparison
on \(D=\{u_0<\widetilde u\}\) gives
\[
 \int_D e^{\widetilde u}d\mu_0
 \le \frac1{n!}\int_D\MA_P(\widetilde u)
 \le \frac1{n!}\int_D\MA_P(u_0)
 =\int_D e^{u_0}d\mu_0 .
\]
Since \(P\) is semipositive and big and \(u_0\) is bounded,
\(u_0\) has full mass. The generalized comparison principle
\cite[Corollary~2.3]{BEGZ}, applied as in the proof of
Lemma~\ref{lem:backgrounds}\textup{(i)}, has zero mass defect.
The density \(d\mu_0\) is positive
almost everywhere for smooth volume. Thus \(D\) has measure
zero, and local plurisubharmonic representatives give
\(\widetilde u\le u_0\) everywhere. Off \(\supp E\) we obtain
\[
 0\le u_\kappa-u_0\le a(u_\kappa-\rho_E+C_2)
                         \le C\kappa(1+R).
\]

\proofstep{Identification on the common isomorphism locus}
The last estimate gives locally uniform convergence of the
jointly continuous functions \(u_\kappa\) off \(\supp E\).
Proposition~\ref{prop:descend}, applied to the bounded solution
\(u_0\) of \eqref{eq:resolved-equation} on each fiber, gives
\(u_0=v_{\rm fib}\) on \(\mathscr D^\circ\).
\label{endproof:prop:kappalimit}
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:convergence}]
\proofanchor{thm:convergence}{Theorem}{3}
The entropy estimate concerns complete fibers, whereas the
passage from volume densities to potentials uses a lower bound
for the density only on the common isomorphism locus.

\proofstep{The smooth problems}
Proposition~\ref{prop:extendeddata} gives the extensions and
penalties. With \(H_0,\kappa,\tau,\lambda\) fixed, the estimates
\eqref{eq:uniform-dirichlet} persist after undoing the horizontal
shift, with a change of the bound for \(|U|\) only. In the
original chart \(T_P\) and \(\mu^*\Omega\) satisfy
\eqref{eq:compatibility} by Theorems~\ref{thm:mixed}
and~\ref{thm:periods}. The remaining summands of \(J\) are
closed and independent of \(M\), and \(\chi\) has no vertical
derivatives. Thus \(T^0\) satisfies \eqref{eq:compatibility}. Lemma~\ref{lem:Q} gives the curvature
lower bound. Thus all the hypotheses of
Theorem~\ref{thm:entropy} hold for the original variables.

\proofstep{The limits on complete fibers}
For fixed \(H_0\), the finite sum of the estimates of
Proposition~\ref{prop:exception}\textup{(iii)} with tests
\(\psi d_i\) gives \eqref{eq:exceptional}. With this estimate,
Proposition~\ref{prop:outer}\textup{(ii)} gives, for \(H_0\ge1\)
and \(L=\sqrt{H_0}\),
\[
 \mathscr I_{H_0}\left(\int_{\Pi^{-1}(B')}g(\mathcal E_U)_+\right)
 \le C\bigl(s+H_0^{-1/2}+H_0^{(2\gamma-1)/2}\bigr).
\]
Since \(2\gamma-1<0\), the upper limit as \(H_0\to\infty\)
is at most \(Cs\) for every \(0<s<1\), proving
\eqref{eq:entropy-zero}.

\proofstep{The limit of the potentials}
For compact \(K'\subset\mathscr D^\circ\) the difference
\(U-v_{\rm fib}\) is the sum of
\[
      U-u_{\kappa,\tau},\qquad u_{\kappa,\tau}-u_\kappa,
                   \qquad u_\kappa-u_0 .
\]
The first summand tends to zero in the sense of
\eqref{eq:l1-limit} by Lemma~\ref{lem:mass-to-u}.
For fixed \(\kappa\) the second tends uniformly to zero on
\(K'\) by Proposition~\ref{prop:taulimit}.
The third is bounded by \(C_{K'}\kappa\) by
Proposition~\ref{prop:kappalimit}. The triangle inequality
in the order \eqref{eq:order} proves \eqref{eq:l1-limit}.
\label{endproof:thm:convergence}
\end{proof}

\section*{Use of artificial intelligence}
We used AI tools to help us organize and check the statements and
proofs of the theorems throughout this paper. In particular, AI
tools helped us complete and verify the proofs of the results in
Appendices~\ref{sec:dirichlet} and~\ref{sec:entropy}. We take full
responsibility for the mathematical content of the entire paper.

\clearpage
\setlength{\parskip}{0pt}
\begingroup\raggedright

\endgroup

\end{document}